%% file: directed-all-pairs-flow.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\XeTeXversion
\else
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
  \usepackage{microtype}
\fi
\usepackage[a4paper,margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit}
\usepackage{fancyhdr}
\definecolor{inklink}{RGB}{23,78,133}
\definecolor{guideborder}{RGB}{32,67,103}
\definecolor{guidebg}{RGB}{244,247,251}
\definecolor{algoborder}{RGB}{35,85,75}
\definecolor{algobg}{RGB}{245,249,246}
\definecolor{noteborder}{RGB}{125,72,42}
\definecolor{notebg}{RGB}{251,249,243}
\usepackage[bookmarksnumbered=true,bookmarksdepth=2,colorlinks=true,
  linkcolor=inklink,citecolor=algoborder,urlcolor=inklink]{hyperref}
\hypersetup{
  pdftitle={A Subquartic Algorithm for Directed All-Pairs Maximum Flow},
  pdfsubject={Maximum flows, minimum cuts and algorithms for directed graphs}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\fullversion}{}
\allowdisplaybreaks[2]
\setlist[itemize,enumerate]{topsep=4pt,itemsep=2pt,parsep=1pt}
\title{\color{guideborder}\bfseries
A Subquartic Algorithm for Directed\\All-Pairs Maximum Flow}
\author{Prompted by Benyu Wang\thanks{University of Michigan, \texttt{benyuw@umich.edu}.} \  and Jirong Yang\thanks{University of Texas at Austin, \texttt{polarisyjr@utexas.edu}.}}
\date{\small AI-Generated Research Manuscript, 17 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Given a directed graph on $n$ vertices with polynomially bounded
nonnegative integer capacities, we compute the maximum-flow value and
a minimum cut for every ordered pair of distinct vertices. Our randomized
algorithm is always correct and takes $O(n^{3.9955})$ time in expectation
and with high probability on a word RAM. Within the same time we can
return integral maximum flows with constant-time access to any arc
value, using $O(n^2)$ shared words and $O(n)$ words per pair.
For a single source and all destinations we obtain values, cuts
and integral flows in $O(n^{2.999})$ time.

The difficulty on a dense graph is that even one scan of the arcs for
each terminal pair can take quartic time. We follow a weighted interior-point
method for all pairs together. On a dense expanding subgraph, each arc
has so little influence on the associated electrical network that we can
use a common weight. Its flow then depends on the two endpoint potentials,
up to a correction when we change representations. We evaluate the
resulting vertex sums for many pairs by matrix multiplication. An energy
bound limits the number of arcs that leave these subgraphs, and a second
use of matrix multiplication lets us find them as they leave.
\end{abstract}

\paragraph{AI Disclosure.} This work was motivated by previous hardness results from the Combinatorial 4-Clique Conjecture \cite{AGIKPTUW} and the use of all-pairs max-flow in proving hardness results \cite{FJMY26,SW26}. We want to share the manuscript because we think the result itself may give nice message to fine-grained hardness of graph problems. We will continue trying to simplify, understand, and optimize the result, and we would welcome anyone doing anything to improve the human understanding of the result and related problems.

The results in this manuscript were obtained in a single chat session with GPT 6.3 Astra after approximately four hours of thinking. The current draft is totally AI-generated.

\newpage

\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\addvspace{.31em plus .05em}%
    \begingroup
      \setlength\@tempdima{1.75em}%
      \parindent\z@ \rightskip\@pnumwidth \parfillskip-\@pnumwidth
      \leavevmode\bfseries\advance\leftskip\@tempdima
      \hskip-\leftskip #1\nobreak\hfil
      \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\tableofcontents
\endgroup
\clearpage
\input{sections/01-introduction.tex}
\input{sections/02-preliminaries.tex}
\input{sections/01-overview.tex}
\input{sections/02-circulation.tex}
\input{sections/03-path-following.tex}
\input{sections/04-expanders.tex}
\input{sections/05-dense-rectangles.tex}
\input{sections/06-implicit-flows.tex}
\input{sections/07-regularized-weights.tex}
\input{sections/08-explicit-updates.tex}
\input{sections/09-precision.tex}
\input{sections/10-assembly.tex}
\input{sections/11-verification.tex}
\input{sections/12-flows-and-cuts.tex}
\input{sections/13-batches.tex}

\input{sections/14-full-batch.tex}
\input{sections/15-integral-flows.tex}

\appendix
\input{sections/A-spectral-estimates.tex}
\input{sections/B-square-products.tex}
\input{sections/C-sensitivity.tex}
\input{sections/D-rectangular-products.tex}

\input{sections/E-incremental.tex}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{References}

\input{sections/references.tex}
\end{document}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

How much of a graph computation can be shared across terminal pairs?
Two basic problems ask for one number for each ordered pair of vertices.
All-Pairs Shortest Paths (APSP) asks how cheaply we can go from $s$ to $t$.
All-Pairs Max-Flow (APMF) asks how much we can send from $s$ to $t$ at once.
Both answer matrices have $n^2$ entries. On dense directed graphs,
the natural running times differ by a factor of $n$.

For nonnegative lengths, one shortest-path tree gives the distances
from a source to \emph{every} destination. Repeating this search gives
the familiar cubic bound. For flow, even two destinations may need the
full capacity of the same bottleneck in their respective solutions.
Computing a maximum flow to a supersink would make the two destinations
compete. With the $m^{1+o(1)}$-time algorithm of Chen et al.~\cite{CKLPS},
independent computations on dense graphs take $n^{3+o(1)}$ time
\emph{for one source} and $n^{4+o(1)}$ time for all pairs.

The comparison with APSP has also motivated work on undirected
flows~\cite{AKT21}, where a Gomory--Hu tree~\cite{GH61} represents all values
and can be built in $m^{1+o(1)}$ time~\cite{ALPS23}. Directed
values need not even be symmetric. Alman and Vassilevska
Williams~\cite[Theorem~22]{AV26} obtained a truly subcubic algorithm for directed
APSP with polynomially bounded integer weights. Can we likewise save
a polynomial factor over quartic time for directed APMF? We do so
using a technique from that line of work, computing selected entries
of thin matrix products~\cite{AV26,Maj26}.

\paragraph{Our results.}
Throughout, the input is a directed graph on $n$ vertices and $m$ arcs with
polynomially bounded nonnegative integer capacities. We count operations
on a word RAM with $\Theta(\log n)$-bit words. The algorithms in the
next two theorems are randomized and always correct. The time bounds
hold both in expectation and with high probability.

\begin{theorem}[All-Pairs Max-Flow]\label{thm:apmf}
In $O(n^{3.9955})$ time we can compute the exact maximum-flow value
and a minimum cut for each ordered pair of distinct vertices.
Within the same bound we can return integral maximum flows using
$O(n^2)$ shared words and $O(n)$ words per pair, with worst-case
$O(1)$ access to the flow on any arc. We also return one polynomially
bounded integer cost matrix under which the chosen flow for each
pair is its unique minimum-cost maximum flow.
\end{theorem}

\begin{theorem}[Single-Source Max-Flow and batches]\label{thm:ssmf}
For a fixed source and all other vertices as destinations, we can
compute the values, cuts and integral flows of Theorem~\ref{thm:apmf}
in $O(n^{2.999})$ time, with $O(n^2)$ total output space.
More generally, for $1\le Q\le n^2$ prescribed pairs on a common
graph the time is $O((Q+n)n^{1.999})$, with $O(n^2+Qn)$ output
words and a single cost matrix for all $Q$ requests.
\end{theorem}

\paragraph{Prior work on directed flows.}
For planar digraphs, {\L}\k{a}cki et al.~\cite{LNSW12} compute the
single-source values in $O(n\log^3 n)$ time. On general digraphs,
Haeupler, Jiang and Saranurak~\cite[Lemma~4.20]{HJS26} give an
$n^{o(1)}$-approximation for single-source cuts of value at most $k$.
For unit arc capacities, Akmal and Jin~\cite{AJ23} compute all values
truncated at $k$ in $\widetilde O((kn)^{\omega_{\rm MM}})$ time.

Krauthgamer and Trabelsi~\cite{KT17} give evidence under the Strong
Exponential Time Hypothesis against truly subcubic APMF even on
sparse inputs. Abboud et al.~\cite[Theorem~1.1]{AGIKPTUW} show that
a truly subquartic \emph{combinatorial} algorithm would give one for
$4$-Clique.\footnote{For their unit vertex capacities split each
vertex into an input and an output joined by a unit arc. Give original
arcs capacity $n$, query from source output to sink input and truncate
at $n$. Cuts below $n$ use only split arcs.}
Our algorithm uses fast matrix multiplication. Its exponent exceeds
their algebraic threshold $1+\omega_{\rm MM}$, where $\omega_{\rm MM}$
denotes the matrix multiplication exponent.

Following his unit-capacity result~\cite{Tra25}, Trabelsi%
~\cite[Theorem~1.5]{Trabelsi26} verifies supplied potentials for
APMF in $O(n^{3.614})$ time in our capacity model. Our task is to
\emph{find} suitable potentials. Section~\ref{sec:overview} explains how.

%% file: sections/02-preliminaries.tex
\section{Preliminaries}\label{sec:preliminaries}

\subsection{Networks and conventions}

\begin{definition}[Input and requests]\label{def:input}
A \emph{request} specifies an ordered pair $(s_0,t_0)$, $s_0\ne t_0$.
The graph is given by its capacity matrix or by one record per present
arc. Parallel capacities are aggregated, missing arcs have capacity zero,
and we discard loops. Aggregating a longer list first takes time linear
in its length. All statements about individual arc values concern the
aggregated graph.
\end{definition}

\paragraph{Computation model.}
Each word holds $\Theta(\log n)$ bits. We count integer arithmetic,
access to polynomially many memory locations and the generation of
random bits. Each capacity and each memory address fits in $O(1)$
words. A statement holds \emph{with high probability} if, for any
prescribed constant $a>0$, its failure probability is at most $n^{-a}$.
Constants can depend on
$a$ and on the polynomial bounding the capacities. We write
$\widetilde O$ to suppress powers of $\log n$. All exponent comparisons
are for sufficiently large $n$. Bounded instances can be solved directly.
The matrix products in this paper have large constants.

A \emph{dyadic} number is an integer divided by a power of two.
On dyadic grids of inverse-polynomial mesh, numbers of polynomial magnitude
occupy $O(1)$ words. A factor $n^{o(1)}$ is eventually smaller than
$n^\varepsilon$ for every fixed $\varepsilon>0$.

\begin{definition}[Divergence, flow and cut]\label{def:flow}
The \emph{divergence} of an arc vector is its net outflow at each
vertex. An $(s_0,t_0)$-flow of value $\lambda$ is a vector $0\le f\le u$
with divergence $\lambda(\mathbf e_{s_0}-\mathbf e_{t_0})$, where
$\mathbf e_v$ is the unit vector at $v$. A circulation has divergence
zero. A terminal cut is a set $S$ containing $s_0$ and omitting $t_0$,
of capacity $c(S)=\sum_{i\in S,j\notin S}u_{ij}$.
\end{definition}

Let $E_0$ be the positive-capacity nonloop arcs and put
$U_0=\sum_{e\in E_0}u_e$. Write $\lambda_{s_0t_0}$ for the maximum
flow value.

\begin{theorem}[Max-flow min-cut and integrality]\label{thm:mfmc}
The value $\lambda_{s_0t_0}$ is the minimum terminal cut capacity.
For integral capacities an integral flow attains it.
\end{theorem}
\begin{proof}
We recall the augmenting-path proof of Ford and Fulkerson~\cite{FF56}.
Summing the divergences over $S$ cancels internal arcs and gives
$\lambda\le c(S)$ for every flow of value $\lambda$ and terminal cut $S$.
Start from zero. As long as possible, augment on a path from
$s_0$ to $t_0$, using forward residual capacities $u_e-f_e$ and
backward capacities $f_e$. Each bottleneck is an integer at least one.
When no path remains, the vertices reachable from $s_0$ form a cut
with every outgoing arc full and every incoming arc empty. Its capacity
equals the flow value. There are at most $U_0=\sum_{e\in E_0}u_e$
augmentations, a polynomial bound under our assumptions.
\end{proof}

\subsection{From flows to matrices}

All vectors are columns. We use $\mathbf 1_S$ for a set indicator,
$\mathbf 1$ for the all-ones vector, and $[n]=\{1,\ldots,n\}$.
A symbol such as $\mathbf e_v$ denotes a coordinate vector. A
superscript $\top$ denotes transposition. In particular $x^\top y$
is the sum of the products of corresponding entries.
For a vector $x$, the norms $\|x\|_1,\|x\|_2,\|x\|_\infty$ are the
sum of the absolute entries, the Euclidean length and the maximum
absolute entry. For a matrix $B$, $\|B\|_2$ is the maximum of
$\|Bx\|_2$ over unit vectors.

\begin{definition}[Grounded incidence matrix]\label{def:incidence}
Choose a ground vertex $o$ in a directed network whose underlying
undirected graph is connected. The matrix $A$ has one row per arc
and one column per vertex other than $o$. Put $+1$ at the tail,
$-1$ at the head and zero elsewhere, omitting the entry for $o$.
For vertex potentials $z$ extend $z_o=0$. Then
\[
        (Az)_{ij}=z_i-z_j,
        \qquad (A^\top x)_v=\sum_j x_{vj}-\sum_i x_{iv}.
\]
Thus $A$ takes differences and its transpose sums signed flows.
\end{definition}

The omitted divergence is determined by the others, since they
sum to zero. The columns of $A$ are independent. Indeed, $Az=0$
forces the price to be constant along every edge, and $z_o=0$ fixes
that constant. In Section~\ref{sec:endpoints} we add the ground
vertex to the input graph, leaving one column for each original vertex.

\subsection{Energy and the influence of an arc}\label{sec:energy-recall}

Suppose a calculation leaves an imbalance $b$ at the vertices.
We can repair it in many ways. Correcting an arc close to capacity
is dangerous, so we would like to penalize changes on some arcs more
heavily than on others. Give arc $e$ a conductance $k_e>0$ and charge
$h_e^2/k_e$ for a signed change $h_e$. Here the signs may go either
way. We will check the capacities separately.

\begin{definition}[Laplacian and energy order]\label{def:laplacian}
Write $K=\operatorname{diag}(k)$ for the diagonal matrix with entries
$k_e$. Its powers act entry by entry. The associated \emph{grounded
Laplacian} $L=A^\top K A$ satisfies
\[
             z^\top Lz=\sum_{e=ij}k_e(z_i-z_j)^2.
\]
In particular, the quadratic form ignores the orientation of each arc.
A real symmetric matrix $B$ is \emph{positive semidefinite} if
$z^\top Bz\ge0$ for all $z$, and positive definite if the inequality
is strict for nonzero $z$. We write $B\preceq L$ when $L-B$ is
positive semidefinite. Thus comparing two Laplacians in this order
means comparing their energies on every potential vector.
\end{definition}

For a positive definite $L$, put $\|z\|_L^2=z^\top Lz$.
A real symmetric matrix has an orthonormal basis of eigenvectors,
along each of which it acts by scaling. For a positive definite matrix
these scaling factors, its eigenvalues, are positive. In this basis
$L^{1/2}$ and $L^{-1}$ act by
the square roots and reciprocals of the eigenvalues. In particular
$\|z\|_L=\|L^{1/2}z\|_2$. Here $L$ is positive definite because
zero energy forces the potentials to agree along every path to $o$.

The norm of an imbalance has a dual description,
\[
          \|b\|_{L^{-1}}=\max_{\|z\|_L=1}|b^\top z|.
\]
Indeed $b^\top z=(L^{-1/2}b)^\top (L^{1/2}z)$, so this is
Cauchy--Schwarz with equality in the direction of $L^{-1}b$ for
$b\ne0$. Its flow interpretation is just as useful.

\begin{lemma}[Least energy correction]\label{lem:energy-correction}
The least cost of a change with $A^\top h=b$ is $\|b\|_{L^{-1}}^2$,
attained uniquely at $h=KAL^{-1}b$.
\end{lemma}
\begin{proof}
Set $z=L^{-1}b$. Then $h=KAz$ has the required divergence and costs
$z^\top Lz=b^\top L^{-1}b$. Any other change is $h+f$ for a
circulation $f$. The cross term in its cost vanishes since
$h^\top K^{-1}f=z^\top A^\top f=0$, so the extra cost is precisely
$f^\top K^{-1}f$.
\end{proof}

\begin{definition}[Relative spectral error]\label{def:spectral-error}
We say $\widetilde L$ \emph{approximates} $L$ \emph{to relative
spectral error} $e$ if
$(1-e)L\preceq\widetilde L\preceq(1+e)L$.
\end{definition}
For $0\le e<1$, this gives
\[
 \|(\widetilde L-L)z\|_{L^{-1}}\le e\|z\|_L,\qquad
 \|\widetilde L^{-1}b-L^{-1}b\|_L\le\frac e{1-e}\|b\|_{L^{-1}} .
\]
To see both bounds, use $L^{1/2}z$ and $L^{-1/2}b$ as coordinates.
The matrix $L^{-1/2}\widetilde L L^{-1/2}$ has eigenvalues in
$[1-e,1+e]$. Their distances from one are at most $e$, and those
of their reciprocals are at most $e/(1-e)$.

\begin{definition}[Leverage score]\label{def:leverage}
For a matrix $B$ with independent columns, define
\[
  \sigma_e(B)=\max_{z\ne0}\frac{(Bz)_e^2}{\|Bz\|_2^2}.
\]
For $B=K^{1/2}A$ this is the largest fraction of the energy that
one arc can carry. Parallel arcs of equal conductance, for instance,
have identical contributions, so none of $r$ such arcs can have
score greater than $1/r$.
\end{definition}

\begin{lemma}[Leverage identities]\label{lem:leverage}
The scores are the diagonal entries of the orthogonal projection
onto the column space of $B$. They sum to the number of columns.
If every row is rescaled by a factor in $[l,r]$, $0<l\le r$,
each score changes by at most a factor $(r/l)^2$ in either direction.
For $B=K^{1/2}A$ the least energy correction of
Lemma~\ref{lem:energy-correction} satisfies
\begin{equation}\label{eq:coordinate-correction}
  |h_e|\le\sqrt{k_e\sigma_e(B)}\,\|b\|_{L^{-1}} .
\end{equation}
\end{lemma}
\begin{proof}
Put $G=B^\top B$, the \emph{Gram matrix} of the columns. Changing
variables to $y=G^{1/2}z$ makes the denominator $\|y\|_2^2$.
Cauchy--Schwarz, with equality in the row direction, gives
\begin{equation}\label{eq:leverage-recall}
     \sigma_e(B)=\|\mathbf e_e^\top B G^{-1/2}\|_2^2
                = P_{ee},\qquad P=B G^{-1}B^\top.
\end{equation}
The matrix $P$ projects orthogonally onto the column space of $B$.
This means that $Px$ is a combination of columns of $B$ and the
remainder $x-Px$ is perpendicular to each column. The first assertion
follows from the leading factor $B$ and the second from
$B^\top P=B^\top$. In particular $P^\top=P$, $P^2=P$, and $PB=B$. The columns of $BG^{-1/2}$
are orthonormal. Summing their squared entries by rows or by columns
gives $\sum_e\sigma_e(B)=\operatorname{tr}P$, the sum of the diagonal
entries, equal to the number of columns of $B$.

The rescaling bound follows by comparing the numerator and
denominator of the defining ratio separately. For the last assertion,
apply that ratio to $z=L^{-1}b$ and use $h=KAz$.
\end{proof}

The ratio $\sigma_e(K^{1/2}A)/k_e$ is the \emph{effective resistance}
between the endpoints of $e$. Indeed, if $a_e^\top$ is row $e$ of
$A$, this ratio is $a_e^\top L^{-1}a_e$, the minimum energy of
sending one unit between them by Lemma~\ref{lem:energy-correction}.
On an ungrounded connected graph we may maximize over all potentials
of positive energy, since adding a constant to every price changes
no difference.

\subsection{Costs, scales and weights}\label{sec:scales}

A cost vector $c$ assigns total cost $c^\top x$ to an arc vector $x$.
We will optimize this linear function with a prescribed divergence
and box constraints $0\le x\le u$. To keep the iterates in the
interior we penalize proximity to either endpoint of each interval.

\begin{definition}[Barrier scale and reduced cost]\label{def:barrier}
For an interior point $0<x_i<u_i$ and potentials $z$, write
\[
 \begin{aligned}
  \phi_i(x_i)&=-\log x_i-\log(u_i-x_i),&
  d_i&=\min(x_i,u_i-x_i),\\
  a_i&=(\phi_i''(x_i))^{-1/2}
       =\bigl(x_i^{-2}+(u_i-x_i)^{-2}\bigr)^{-1/2},&
  s&=c-Az .
 \end{aligned}
\]
The scale satisfies $d_i/\sqrt2\le a_i\le d_i$. The \emph{reduced cost}
$s_i$ subtracts the price drop from the cost of an arc. This changes
no circulation cost, since $x^\top Az=0$ for every circulation $x$.
\end{definition}

We write $a_i(x)$ when we need to specify where the scale is evaluated.
Set $C=\operatorname{diag}(a)$. Near a boundary, the same absolute
change consumes more of an arc's remaining capacity. Dividing a change
by $a_i$ measures it in units of that remaining capacity.

\begin{definition}[Regularized Lewis weights and centrality]\label{def:lewis}
Let $A$ have $m$ rows and full column rank at most $n$. Fix $\mu>0$. For any matrix $Y$ of full column
rank write $P(Y)=Y(Y^\top Y)^{-1}Y^\top$
and $\sigma_i(Y)=P(Y)_{ii}$ for its projection and row leverage scores.
Fix
\[
  \alpha = \frac{1}{20\log n},\qquad
  p = 1-\alpha,\qquad
  d = \frac{2}{p}-1,
\]
and the weight floor $q=n^{-1+\delta}$ with $0<\delta<1$. Write
$W=\operatorname{diag}(w)$. The first equation below defines the weights
implicitly. The others define the system matrix $H$, a bound $B$ on the total
weight, and the centrality residuals $v_i$.
\[
\begin{aligned}
  w &= q\mathbf{1}+\sigma(W^{-d/2}CA), & H &= A^\top C^2 W^{-1}A,\\
  B &= n+mq, & v_i &= a_i\left(\frac{s_i}{\mu w_i}+\phi_i'(x_i)\right).
\end{aligned}
\]
\end{definition}

The matrix $H$ is a Laplacian with conductances $a_i^2/w_i$.
An arc of small scale is expensive to change. The weight equation
adds a floor $q$ to each arc's share of the energy in a related
network. By Lemma~\ref{lem:leverage}, $q\le w_i\le 1+q$ and
$\sum_iw_i=mq+\operatorname{rank}(A)\le B$ when $A$ has $m$ rows
and at most $n$ columns. Lemma~\ref{lem:opt-mixed} proves existence
and uniqueness. For fixed weights, $v_i=0$ says precisely that
$x_i$ minimizes $s_i x_i+\mu w_i\phi_i(x_i)$ over its interval.

\subsection{Expansion and sampling}\label{sec:prelim-expansion}

\begin{definition}[Expansion with prescribed volumes]\label{def:expansion}
For positive vertex weights $d(v)$ write $d(S)=\sum_{v\in S}d(v)$.
An undirected graph on $U$ has expansion at least $\psi$ with respect to $d$ if
\[
        |E(S,U\setminus S)|
              \ge\psi\min\{d(S),d(U\setminus S)\}
              \qquad(S\subseteq U).
\]
With $d(v)=d_F(v)$ the degree in $F$, write
$d(S)=\operatorname{vol}_F(S)$. The largest such $\psi$ for $F$
itself is its \emph{conductance}, ignoring cuts with a zero-volume side.
On a subgraph we will often keep the original degrees in this inequality.
This implies the ordinary conductance bound, and the singleton cut
gives at least $\psi d_F(v)$ surviving neighbors if
$d_F(v)\le\operatorname{vol}_F(U)/2$.
\end{definition}

A weighted median leaves at most half the weight strictly on each
side. The normalized Laplacian has quadratic form
$\sum_{uv\in E}(y_u/\sqrt{d_u}-y_v/\sqrt{d_v})^2$ at $y$.
The following form of Cheeger's inequality~\cite{Chung97} controls
how far prices can spread when their edge differences are small.

\begin{lemma}[Conductance bound]\label{lem:conductance-gap}
Let an undirected graph without isolated vertices have conductance
$\varphi>0$, degrees $d_v$ and real vertex labels $x_v$. If $m$ is
a median with weights $d_v$ and $\bar x=\sum_v d_vx_v/\sum_v d_v$,
then
\[
 \sum_v d_v(x_v-\bar x)^2\le\sum_v d_v(x_v-m)^2
                 \le\frac{2}{\varphi^2}\sum_{uv\in E}(x_u-x_v)^2.
\]
In particular all nonzero eigenvalues of the normalized Laplacian
are at least $\varphi^2/2$.
\end{lemma}

We will also need a sample that preserves energy for every possible
choice of prices at once. The following form of matrix
Chernoff~\cite{Tropp12} is used conditionally on the state just
before each fresh sample. Appendix~\ref{sec:concentration} proves
both inequalities.

\begin{lemma}[Relative spectral sampling]\label{lem:sample-concentration}
Let $X_1,\ldots,X_m$ be independent symmetric positive semidefinite
matrices of dimension $d\le n^{O(1)}$. Suppose
$\mathbb E\sum_i X_i=I$ and $0\preceq X_i\preceq R I$ almost surely.
For $0<e\le1$ and fixed $a>0$, if $R\le c_a e^2/\log n$ then
\[
          \Pr\left(\left\|\sum_i X_i-I\right\|_2>e\right)\le n^{-a}.
\]
Here $\|\cdot\|_2$ is the operator norm. The sufficiently small
constant $c_a>0$ can also depend on the exponent bounding $d$.
\end{lemma}

\begin{remark}[Changing the unit of energy]\label{rem:change-energy}
If the expectation is $G\succeq0$ and each random term is at most
$RG$ in the matrix order, restrict to the range of $G$. On its
orthogonal complement every term vanishes almost surely, since the
nonnegative energies on each of a fixed basis of null vectors have
expectation zero. On the range replace each term $X$ by
$G^{-1/2}XG^{-1/2}$. The expected sum is now the identity.
The conclusion in the original coordinates is
$(1-e)G\preceq\sum_i X_i\preceq(1+e)G$.
An unchanged positive semidefinite contribution can be included by
splitting it in the proof into sufficiently many equal deterministic
pieces. For a sampled edge, verifying $X\preceq RG$ means exactly
bounding the fraction of energy it can carry after rescaling.
\end{remark}

\subsection{Algorithmic tools on a word RAM}\label{sec:tools}

A Laplacian solve turns an imbalance into a price vector. We use
the cycle corrections of Kelner et al.~\cite{KOSZ}. Section~\ref{sec:precision}
proves the following version with explicit accuracy guarantees.

\begin{lemma}[Grounded Laplacian solver]\label{lem:word-solver}
Let $G$ be a grounded Laplacian on $O(n)$ vertices, given as a list
of $m_G$ positive edge weights between $n^{-C}$ and $n^C$, with
$n^{-C}I\preceq G\preceq n^CI$ for a fixed $C$. For a polynomially
bounded right side $b$ and any fixed $K>0$, one can compute
$\tilde x$ with
\[
      \|\tilde x-G^{-1}b\|_2\le n^{-K},
      \qquad \|\tilde x-G^{-1}b\|_G\le n^{-K}
\]
in $(m_G+n)n^{o(1)}$ word operations with high probability.
Inputs may be given on dyadic grids or evaluable to the required
inverse-polynomial accuracy in $n^{o(1)}$ time per entry.
\end{lemma}

Matrix products will sum contributions over many requests at once.
The two bounds below include the cost of integer arithmetic. We give
uniform constructions in Appendices~\ref{sec:square-product}
and~\ref{sec:long-product}, respectively.

\begin{lemma}[Exact square multiplication]\label{lem:square-product}
For some fixed $\omega<2.388$, two $n$-by-$n$ matrices of integers
of magnitude $n^{O(1)}$ can be multiplied exactly by a deterministic
uniform algorithm using $O(n^\omega)$ operations on a RAM with
logarithmic word size.
\end{lemma}

\begin{lemma}[Exact rectangular multiplication]\label{lem:long-product}
On a logarithmic-word RAM a deterministic uniform algorithm can
multiply an $n$-by-$n$ integer matrix by an $n$-by-$n^2$ integer
matrix exactly in $O(n^{3.272})$ word operations, provided the
entries are polynomially bounded.
\end{lemma}

For some products we need only a few adaptively chosen entries.
Their index and its proof appear together in Section~\ref{sec:thin}.

%% file: sections/01-overview.tex
\section{Overview}\label{sec:overview}

On a dense graph, even a single scan of all arcs for each pair costs
$\Theta(n^4)$. We first explain how to avoid these scans. Once we
have a polynomial saving, we will use the same algorithm with larger
matrix products to get the exponent in Theorem~\ref{thm:apmf}.

\begin{theorem}[Basic bound]\label{thm:main}
On the inputs of Theorem~\ref{thm:apmf}, a randomized algorithm
using $O(n^{3.999})$ word operations returns the exact values and
one minimum cut for every ordered pair of distinct vertices,
simultaneously with high probability.
\end{theorem}

The proof has three parts. First we show that sorting approximate
prices suffices to recover exact cuts. Next we construct those prices
by running all the flow computations together. The central question
is which arcs can be represented by their two endpoint prices.
Finally we check the answers deterministically and vary the batch size
to obtain both main theorems.

\subsection{Finding a cut by sorting vertex prices}

Suppose we had already found the source sides $S$ of all the cuts.
Write $U$ for the capacity matrix. With one column
$\mathbf 1_{V\setminus S}$ per request, a single product computes
$U\mathbf 1_{V\setminus S}$ for all requests. Summing each column
over its own $S$ gives the cut capacities. Even unrelated cuts can
share the work. Our goal is to find similar products \emph{while
looking for the cuts}.

We replace the search for a set by the search for one price
$z_i$ at each vertex. Write $r_+=\max\{0,r\}$. For terminals
$s_0,t_0$, define
\begin{equation}\label{eq:price-bound}
 \mathcal P(z)=\sum_{ij\in E_0} u_{ij}(z_i-z_j)_+
          +(U_0+1)(1-z_{s_0}+z_{t_0})_+ .
\end{equation}
At the indicator of a terminal cut this is exactly its capacity.
The last term charges for failing to separate the terminals by one
unit. The following result lets us stop the continuous optimization
before we find the exact minimum.

\begin{theorem}[From prices to a minimum cut]\label{thm:round-prices}
Every price vector satisfies $\mathcal P(z)\ge\lambda_{s_0t_0}$.
If $\mathcal P(z)<\lambda_{s_0t_0}+1/n$, then $z_{s_0}>z_{t_0}$.
The vertices above the
midpoint of a largest gap between consecutive prices in
$[z_{t_0},z_{s_0}]$ form the source side of a minimum cut. For $O(\log n)$-bit dyadic
prices, the computation takes $O(n\log n)$ time.
\end{theorem}

Indeed the terminal prices are almost a unit apart, so some gap
exceeds the entire error. Integrality then forces all outgoing arcs
across this gap to be full and all incoming arcs to be empty in an
integral optimum. Section~\ref{sec:endpoints} proves the assertion.
The difficult part is constructing the prices.

\begin{theorem}[Batched construction of prices]\label{thm:prices}
For the input of Theorem~\ref{thm:main}, in $O(n^{3.999})$ word
operations we can produce $O(\log n)$-bit dyadic prices for each
ordered pair. With high probability they simultaneously satisfy
$\mathcal P(z)<\lambda_{s_0t_0}+1/n$ for their respective pairs.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:prices}]
Sort the prices for each pair and apply Theorem~\ref{thm:round-prices}.
The total cost is $O(n^3\log n)$. Evaluate the cut capacities as above
in $n-1$ groups of $n$ columns. Lemma~\ref{lem:square-product} gives
$O(n^{1+\omega})$ total time, with $\omega<2.388$. Both costs fit
within the time for constructing the prices.
\end{proof}

Table~\ref{tab:results-panorama} lists the tasks in the construction.
The path argument specifies what each operation must achieve.
The running time depends on implementing all of them without
reading every arc of every request.

\begin{table}[tb]
\centering
\caption{Proof of Theorem~\ref{thm:prices}. Each row describes what
the next part of the algorithm can assume.}\label{tab:results-panorama}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Task & Guarantee & Result\\
\midrule
Start and stop & A feasible midpoint and a stopping rule for prices
 & Lemmas~\ref{lem:circulation-opt}, \ref{lem:cut-round}\\
Choose the steps & Reach the target in $n^{0.525004+o(1)}$ steps
 & Theorem~\ref{prop:hybrid}\\
Find dense regions & Retain expansion and list arcs that leave
 & Theorem~\ref{thm:dense-interface}\\
Sum implicit flows & Compute net outflows from prices for all pairs
 & Theorem~\ref{thm:implicit-sums}\\
Update stored flows & Maintain weights and sample corrections
 & Theorems~\ref{thm:weight-maintenance}, \ref{thm:explicit-step}\\
Control rounding & Preserve the step guarantees on a word RAM
 & Theorem~\ref{thm:precision}\\
Combine the bounds & Pay for all operations within $O(n^{3.999})$
 & Section~\ref{sec:assembly}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{How one price update changes many flows}

First consider one request. We give the flow a way back from $t_0$ to
$s_0$ and pay it one unit per unit returned. The problem becomes a
minimum-cost circulation. A small auxiliary star, described in
Section~\ref{sec:endpoints}, makes the half-capacity vector a feasible
starting point. We decrease a parameter $\mu$ that measures how much we
are willing to pay to stay away from the boundaries of the capacity
intervals.

On an original arc $i\to j$ of capacity $u>0$, the cost is zero and the
penalty for sending $x$ units is a positive multiple $\mu w$ of
\[
                    \phi_u(x)=-\log x-\log(u-x).
\]
Let $z_i$ be a price at vertex $i$. Increasing the flow by a small
amount changes the penalty at rate $\mu w\phi'_u(x)$. At balance this
equals $z_i-z_j$. For example, equal prices give $x=u/2$, and a larger
price at $i$ sends more flow to $j$. If many arcs have the same weight
$q$, set $y_i=z_i/(\mu q)$. Solving this scalar equation gives
\[
 x_{ij}=X(u_{ij},y_j-y_i),\qquad
 X(u,r)=\frac u2\left(1-\frac{ur}{2+\sqrt{4+(ur)^2}}\right).
\]
Thus $n$ prices can determine a quadratic number of arc values.

What we need to know at a vertex is the sum of these flows going out,
less the sum coming in. For example, approximate $X$ on a suitable
range by a polynomial. A term $u_{ij}^h y_i^b y_j^c$ contributes
\[
           y_i^b\sum_j u_{ij}^h y_j^c
\]
to the outgoing sum. The coefficients $u_{ij}^h$ are common to the
requests, and each request supplies one column of powers $y_j^c$.
This is the cut-capacity computation again. In the algorithm a common
zero-one matrix also restricts the sum to a range of capacities.
Section~\ref{sec:smooth} proves that the number of ranges is small and
the polynomials can be evaluated to the required precision.

\paragraph{How many updates?}
To change the prices, we solve a Laplacian system whose right-hand
side includes the net outflows. This is the least energy correction
of Lemma~\ref{lem:energy-correction} applied to the current imbalance.
The arc scales and weights determine how much each arc can safely
move. We must also bring each flow close to its preferred value
at the new prices.

The step count grows roughly as the square root of the total weight.
Unit weights give a sum
of order $n^2$ on a dense graph. Instead we assign each arc a small
positive floor $q$ plus a measure of its influence, called its
\emph{leverage score}. The scores sum to $n$, one unit for each
independent vertex constraint. Thus with $q=n^{-1+\delta}$ the sum is
$O(n^{1+\delta})$.

\begin{definition}[Representations and epochs]\label{def:epoch}
An \emph{explicit} arc has an individually stored flow.
An \emph{implicit} arc has a flow specified by the two prices
and a temporary correction. An \emph{epoch} is a block of steps
during which an arc may become explicit but cannot become implicit.
We choose the implicit arcs anew at each epoch boundary.
\end{definition}

\paragraph{The target of Section~\ref{sec:optimization}.}
Theorem~\ref{prop:hybrid} shows that
$\widetilde O(n^{(1+\delta)/2+\beta})$ steps suffice, provided
the implicit arcs have weights close to $q$, their scales stay
comparable to their initial scales, and few of them change
representation. Here $n^{-\beta}$ sets the tolerance for the
centrality residual. With $\delta=0.05$ and $\beta=0.000004$
the step exponent is $0.525004$. This leaves less than
$n^{1.475}$ work per request per step on average. Even the explicit
arcs can be too numerous to scan on every step.

\subsection{Which arcs can use a common weight?}

If an arc is the only edge across an undirected cut, put price one on
one side and zero on the other. That arc carries all the energy.
Now suppose its endpoints are also joined by $r$ disjoint two-edge
paths, all conductances being one. If the endpoints differ in price
by $t$, the two differences on each path sum to $t$ and their squares
sum to at least $t^2/2$. Thus the direct arc accounts for at most a
$1/(1+r/2)$ fraction of the energy, whatever the prices.
Expansion gives a similar estimate without exhibiting these paths. We prove that on a suitable expander
the score is so small compared with $q$ that we can use $q$ in the
scalar formula. This is an approximation to the weight. The analysis
keeps track of the exact weight throughout.

We group arcs by capacity and price difference, and split their
endpoints into left and right vertex copies. Within each group the
scales are comparable. Theorem~\ref{thm:dense-interface} partitions
the graph into dense expanding pieces and a small remainder, using
the pruning and partitioning lemmas of Section~\ref{sec:expanders}.
For a piece of minimum degree $k$ and conductance $\varphi$,
Lemma~\ref{lem:opt-weight-cover} bounds $w_i/q-1$ by
$O(1/(qk\varphi^2))$. With $q=n^{-0.95}$, $k\ge n^{0.96-o(1)}$
and $\varphi\ge n^{-o(1)}$, this is $o(n^{-\beta})$, as required.

Two problems arise at a boundary. First, an arc about to become
implicit may carry a flow different from the formula. We preserve this
difference initially and gradually reduce its coefficient from one to
zero before decreasing $\mu$ again. Second, an arc that ceases to fit
its scale during an epoch must be found and made explicit. We track the
motion of vertices relative to a median in each expander. When a vertex
moves too far, we list its incident arcs. We may have to remove some
other vertices to restore expansion. Figure~\ref{fig:architecture}
shows how these operations fit together.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[
  >=Latex, node distance=8mm and 10mm,
  state/.style={draw=guideborder,rounded corners=2pt,fill=guidebg,
  align=center,inner sep=5pt,font=\small},
  transition/.style={->,semithick,guideborder}]
\node[state,text width=38mm] (e) {Stored arc values\\and prices};
\node[state,text width=41mm,right=of e] (d) {Dense regions\\with common weight};
\node[state,text width=37mm,right=of d] (r) {Price differences\\and corrections};
\node[state,text width=41mm,below=12mm of d] (v) {Net outflows and\\a potential update};
\draw[transition] (e)--(d);
\draw[transition] (d)--(r);
\draw[transition] (r.south) |- (v.east);
\draw[transition] (e.south) |- (v.west);
\draw[transition] (v.north) -- node[font=\footnotesize,right,black] {check motion} (d.south);
\end{tikzpicture}
\caption{One epoch. The explicit arcs contribute directly to the net
outflows. On the right we sum the flows by matrix multiplication.
Vertices that move too far send their incident arcs back to explicit
storage.}\label{fig:architecture}
\end{figure}

\paragraph{Paying for changes of representation.}
The choice of epoch length balances two costs. Let there be $n^\kappa$
epochs, ignoring rounding and subpolynomial factors. During $t$ steps,
the number of arcs removed because of motion is bounded, up to these
factors, by the sum of the squared step lengths times $t/q$. Indeed, a vertex must move by a
fixed fraction of its scale to trigger a deletion. Cauchy--Schwarz
charges that motion to its squared increments, and expansion lets us
pay for these with the squared differences on edges. With step length
$n^{-\beta+o(1)}$ and $t=n^{(1+\delta)/2+\beta-\kappa+o(1)}$, this gives
\[
             \frac{t^2 n^{-2\beta+o(1)}}q=n^{2-2\kappa+o(1)}
\]
arcs per epoch, including a smaller allowance for the sparse remainder
of the decomposition. Summed over all epochs, this is still subquadratic
for one request. Section~\ref{sec:dense} proves this estimate at every
prefix, as required by the optimization argument.

Finding the arcs is more expensive than counting them. For each
request we know a list of possible neighbors, and the common graph
tells us which ones are actually present. We build a tree of sublists.
An entry in a matrix product counts the neighbors in a subtree, so a
zero lets us skip that entire subtree. We store just enough of the
product to answer individual queries. This saves time even when the
choice of the next vertex depends on the previous answers.

The index of Lemma~\ref{lem:thin-entry} answers exactly these count
queries. In the basic algorithm its products have inner dimension
$n^{0.04}$. Lists of size at most $n^a$ are scanned directly.
Ignoring the small slack for the explicit arc bound, the exponents
of the two costs, building and searching the index, are
\[
                  4+\kappa-a-0.075(0.04)
         \qquad\text{and}\qquad
                  4-\kappa+a .
\]
Choosing $\kappa=0.019$ and $a=0.0175$ makes both $3.9985$.

\subsection{Implementing a step and closing the induction}

We can now follow one step in the order used in Section~\ref{sec:assembly}.

\begin{enumerate}
\item \textbf{Implicit arcs.}
Theorem~\ref{thm:implicit-sums} evaluates the net outflows from the
price formula by the polynomial products above. A separate sample
approximates the Laplacian on the surviving pieces
(Lemma~\ref{lem:dense-hessian}). The sample must preserve
energies, whereas the net outflows must be accurate even when large
positive and negative terms cancel.

\item \textbf{Explicit arcs.}
Theorem~\ref{thm:weight-maintenance} charges changes of the approximate
weights to the motion of the flows. Theorem~\ref{thm:explicit-step}
updates a sample of the explicit arcs and maintains their divergence
exactly. Sampling one combined correction keeps the error small
when its two terms nearly cancel. Lemma~\ref{lem:explicit-account}
bounds the total work over all epochs.

\item \textbf{Order of operations.}
Use the surviving graph at the \emph{start} of the step to bound the
energy of the price change. Only then prune vertices, report their
arcs and restore the weight estimates. Thus the motion bound never
assumes expansion of a graph we have yet to construct.
Theorem~\ref{thm:precision} accounts for rounding and sampling on
a word RAM. Section~\ref{sec:assembly} proves Theorem~\ref{thm:prices}
by combining these estimates.
\end{enumerate}

Table~\ref{tab:three-schedules} shows the effect of processing a larger
number of columns at once. In all three columns the same optimization
and rounding proofs apply.

\begin{table}[tb]
\centering
\caption{Three choices of parameters for $n(n-1)$ requests. Entries
are exponents of $n$, up to $o(1)$, for the value and cut computation.
The reporting line includes the slack in the explicit arc bound.
The last line rounds up to allow a deterministic time limit per trial.}
\label{tab:three-schedules}
\small
\begin{tabularx}{\linewidth}{@{}Xrrr@{}}
\toprule
& Basic & Wider index & Rectangular products\\
& \S\ref{sec:assembly} & \S\ref{sec:wide} & Appendix~\ref{sec:faster}\\
\midrule
Weight floor $q$ & $-0.95$ & $-0.9296$ & $-0.883$\\
Epochs & $0.019$ & $0.035$ & $0.056$\\
Minimum degree at the start & $0.96$ & $0.9299$ & $0.887$\\
Steps over all epochs & $0.525004$ & $0.535204$ & $0.558504$\\
Explicit arcs per request and epoch & $1.962002$ & $1.930002$ & $1.888002$\\
Interval width & $0.04$ & $0.07$ & $0.112$\\
Leaf size & $0.0175$ & $0.03096$ & $0.05144$\\
\midrule
Index construction & $3.998500$ & $3.995920$ & $3.995432$\\
Reporting & $3.998502$ & $3.995962$ & $3.995442$\\
Batched sums & $3.953004$ & $3.993304$ & $3.943504$\\
Sampled systems and solves & $3.765004$ & $3.805304$ & $3.871504$\\
Explicit updates and weights & $3.981030$ & $3.965030$ & $3.944030$\\
\midrule
Time limit & $3.999$ & $3.996$ & $3.9955$\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{From the basic bound to the main results}

\paragraph{Certifying the answers.}
A cut of capacity $C$ is an upper bound. For a matching lower bound,
a candidate flow of value $C$ may have some conservation error.
If the sum of absolute errors is less than two, every cut has
capacity greater than $C-1$, hence at least $C$ by integrality.
Theorems~\ref{thm:certificate-check} and~\ref{thm:las-vegas} turn
this observation into a deterministic batch check and a zero-error
algorithm. Theorems~\ref{thm:primal}
and~\ref{thm:rank-certificate} give exact dyadic flows and a
checkable representation of all minimum cuts.

\paragraph{Varying the batch size.}
A group of $n$ requests suffices to fill the square products. This
gives the single-source bound, even with a sparse list of extra arcs
for each request (Corollary~\ref{cor:private-cuts}). We apply this
flexibility to incremental flow in Section~\ref{sec:incremental}
and to sensitivity queries in Appendix~\ref{sec:sensitivity}.
Theorem~\ref{thm:offline-fast} uses different group sizes for the
two types of products to handle $O(n^2)$ offline updates and queries
in $O(n^{3.9955})$ time. Appendix~\ref{sec:online-extensions} gives
online bounds under restrictions on the inserted arcs.

With all $n(n-1)$ pairs available, we can give the index more
columns and use longer products for the sums. Theorem~\ref{lem:batch-work}
counts the work for these choices.

\paragraph{Integral flows.}
To answer a query on one arc, we would like a strict price comparison
to decide whether it is full or empty. Theorem~\ref{thm:digit-reduction}
chooses a sequence of costs that leaves few ties. A final random cost
selects a unique optimum. Theorem~\ref{thm:forest-recovery} shows
that the remaining ties form a forest. A parent and a flow value at each
nonroot vertex suffice for constant-time lookup.

\begin{proof}[Proof of Theorems~\ref{thm:apmf} and~\ref{thm:ssmf}]
For a full batch, Theorem~\ref{thm:wide} gives certified answers in
$O(n^{3.996})$ time, including the outputs of Theorem~\ref{thm:primal}.
Theorem~\ref{thm:integral} supplies the integral flows and common
costs. Theorem~\ref{thm:faster} uses rectangular products to place
both constructions within $O(n^{3.9955})$ time.

For $Q$ prescribed pairs, apply Corollary~\ref{cor:private-cuts}
with empty private lists and Corollary~\ref{cor:small-integral}
on the same graph. Both take $O((Q+n)n^{1.999})$ time and have
zero error. Each cut and each flow description uses $O(n)$ words
in addition to the shared $O(n^2)$ words. Set $Q=n-1$ for one source.
\end{proof}

%% file: sections/02-circulation.tex
\section{A circulation and a cut}\label{sec:endpoints}

Fix one request $(s_0,t_0)$. We want an optimization problem with two
properties. It should have a readily available starting flow strictly
between the bounds on every arc. At the other end, we want to recover
an exact cut even though the last flow will still be approximate.

We use the notation of Definition~\ref{def:flow} and the total
capacity $U_0$ of the original graph. We will prove
Theorem~\ref{thm:round-prices} and give sufficient conditions on
an approximate solution for its price bound to hold.

\subsection{Starting at half capacity}

Add a return arc $t_0\to s_0$ with capacity $U_0+1$ and cost $-1$.
Keep every original arc at cost zero. At half capacity on these arcs
let $b_v^0$ be the divergence at $v$. To cancel it, add a new vertex
$o$ and a pair of arcs for each $v\in V$, both of cost $2$, with
\[
     u_{vo}=2+2\max(0,-b_v^0),
     \qquad u_{ov}=2+2\max(0,b_v^0).
\]
For example, a vertex with excess outflow $3/2$ needs star arcs of
capacities $2$ out and $5$ in. Their midpoint flows supply exactly the
missing $3/2$ units. This is the midpoint construction of
\cite[Section~7.2]{BLL21} specialized to a circulation.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[
  >=Latex,
  vtx/.style={circle,draw=guideborder,fill=guidebg,minimum size=8mm,
              inner sep=1pt,font=\small},
  arc/.style={->,semithick},star/.style={<->,dashed,algoborder,semithick}]
  \node[vtx] (s) at (0,0) {$s_0$};
  \node[vtx] (u) at (3,0) {$i$};
  \node[vtx] (v) at (6,0) {$j$};
  \node[vtx] (t) at (9,0) {$t_0$};
  \node[vtx,draw=algoborder,fill=algobg] (o) at (4.5,-1.75) {$o$};
  \draw[arc] (s) -- (u);
  \draw[arc] (u) -- node[above,font=\small] {cost $0$} (v);
  \draw[arc] (v) -- (t);
  \draw[arc,guideborder] (t) to[bend right=28]
     node[above,font=\small] {return arc of cost $-1$} (s);
  \foreach \k in {s,u,v,t}{\draw[star] (\k) -- (o);}
  \node[below=1mm of o,font=\small,algoborder] {two arcs of cost $2$ per vertex};
\end{tikzpicture}
\caption{The augmentation for a path. The dashed pairs balance the
midpoint. An optimum uses none of them.}\label{fig:ground-star}
\end{figure}

Since $b_v^0$ is half-integral and $|b_v^0|\le U_0+1/2$, the largest
augmented capacity $U$ is at most $2U_0+4$. We compute the imbalances
of the original arcs once in $O(n^2)$ time. Each request adds just
$2n+1$ arcs, which stay explicit.

Write $m=|E_0|+2n+1$. Use the grounded incidence matrix $A$ of
Definition~\ref{def:incidence}, with one row per augmented arc.
The omitted conservation equation follows from the others because all
divergences sum to zero. The rows $v\to o$ form an identity matrix, so
$Az=0$ implies $z=0$. This is what full column rank means here.
With $c$ and $u$ denoting the augmented costs and capacities, we solve
\begin{equation}\label{eq:circulation-lp}
             \min\{c^\top x\mid A^\top x=0,\ 0\le x\le u\}.
\end{equation}

\begin{lemma}[Midpoint and optimum]\label{lem:circulation-opt}
The vector $x^0=u/2$ is a strictly interior feasible circulation.
The optimum of~\eqref{eq:circulation-lp} is $-\lambda_{s_0t_0}$.
\end{lemma}
\begin{proof}
The midpoint divergence on the star at $v$ is
$(u_{vo}-u_{ov})/2=-b_v^0$. Close a maximum flow by the return arc
and leave the star empty to get cost $-\lambda_{s_0t_0}$.
Conversely, let $f$ be the return flow and $J$ the sum of all star
flows of any feasible circulation. Summing conservation on an original
minimum cut, with $o$ outside, gives $f\le\lambda_{s_0t_0}+J$. Hence
$2J-f\ge J-\lambda_{s_0t_0}$, as required.
\end{proof}

\subsection{How close to optimality is a centered point?}

Use the scales $a_i$ and reduced costs $s=c-Az$ of
Definition~\ref{def:barrier}.
A positive reduced cost favors the lower endpoint of a capacity interval,
and a negative one favors the upper endpoint. Minimizing independently
on all intervals gives the lower bound
\[
              D(z)=\min_{0\le y\le u}s^\top y
                   =\sum_i u_i\min(0,s_i).
\]
For $r_+=\max(0,r)$ and any feasible circulation $x^\circ$ we have
the following exact accounting identity.
\begin{equation}\label{eq:box-gap}
 c^\top x^\circ-D(z)
     =\sum_i\bigl((s_i)_+x_i^\circ+
              (-s_i)_+(u_i-x_i^\circ)\bigr).
\end{equation}
All summands are nonnegative. The identity will give both a bound on
the size of the numbers and a way of reading a cut from the prices.

Let $C=\operatorname{diag}(a)$ and $W=\operatorname{diag}(w)$ with
$q\le w_i\le2$. We use the Laplacian $H=A^\top C^2W^{-1}A$.
It makes a unit change expensive when the arc is near a boundary.
The algorithm maintains, for positive $\mu$,
\begin{equation}\label{eq:endpoint-invariants}
\begin{split}
 s &= c-Az,\qquad
 \left|a_i\left(\frac{s_i}{\mu w_i}+\phi_i'(x_i)\right)\right|
       \le \frac{1}{80},\qquad
 \|A^\top x\|_{H^{-1}}\le\rho,\\
 \sigma_i(W^{-1/2}CA)&\le C_\sigma w_i,\qquad
 \rho\sqrt{C_\sigma}\le \frac12 .
\end{split}
\end{equation}
The first inequality says that the marginal costs, measured in local
arc units, nearly balance the prices. The second bounds the energy
needed to restore conservation. The last line turns this into a
guarantee on every arc. For the weights of Section~\ref{sec:optimization},
$w_i=q+\sigma_i(W^{-d/2}CA)$ with $d=1+O(1/\log n)$, this leverage
bound holds with $C_\sigma=O(1)$. Indeed, as $q=n^{-O(1)}$ the factors
$w_i^{(d-1)/2}$ are bounded above and below by positive constants,
so the row rescaling observation applies.

At $x^0=u/2$, $z=0$, all barrier derivatives vanish and conservation
is exact. To make the first residual at most $\epsilon_{\rm start}$
we take $\mu_0$ to be the smallest power of two at least
$2U/(q\epsilon_{\rm start})$, using $|c_i|\le2$ and $a_i\le U$.
Here $\epsilon_{\rm start}$ is inverse polynomial, for example
$\epsilon/100$ for the tolerance in Section~\ref{sec:optimization}.
We stop at a dyadic
\[
           \frac1{2048nm}\le\mu_f\le\frac1{1024nm}.
\]
The ratio $\mu_0/\mu_f$ is polynomial. In a batch use common upper
bounds $m_{\max},U_{\max}$ on $m,U$ throughout these choices.

\begin{lemma}[Objective gap and numerical range]\label{lem:endpoint-range}
Assume~\eqref{eq:endpoint-invariants} and $\mu_f\le\mu\le\mu_0$. Put
\[
 T_0=2mU+10m\mu_0,\qquad
 d_*=\min\left\{\frac14,\frac{\mu_f q}{16T_0}\right\}.
\]
Then
\begin{align*}
 0&\le -\lambda_{s_0t_0}-D(z)\le10m\mu,\\
 d_i&\ge d_*,\qquad |s_i|\le 8T_0,\qquad \|z\|_\infty\le2+8T_0,\\
 \frac{d_*^2}{4}I&\preceq H\preceq\frac{2mU^2}{q}I .
\end{align*}
\end{lemma}
\begin{proof}
First restore conservation for the analysis. For $b=-A^\top x$ and
$K=C^2W^{-1}$, the least energy correction $h=KAH^{-1}b$ satisfies
\[
        |h_i|\le a_i\sqrt{\sigma_i(W^{-1/2}CA)/w_i}\,\rho
                   \le d_i/2
\]
by~\eqref{eq:coordinate-correction}. Thus $\widehat x=x+h$ is feasible.

To bound its cost, put $l=x_i$, $r=u_i-x_i$. Since
$a_i^{-1}\le l^{-1}+r^{-1}$, centrality gives
\[
     \frac{s_i}{\mu w_i}=\frac1l-\frac1r+\xi_i,\qquad
     |\xi_i|\le\frac1{80}\left(\frac1l+\frac1r\right).
\]
In particular $(s_i)_+l$ and $(-s_i)_+r$ are both at most
$(81/80)\mu w_i$. Either distance to an endpoint grows by at most
a factor $3/2$ under the correction. Only one term per arc in
\eqref{eq:box-gap} can be positive, so
\[
 0\le -\lambda_{s_0t_0}-D(z)\le c^\top\widehat x-D(z)
         \le 2\mu\sum_i w_i\le4m\mu .
\]
The argument also bounds the cost gap of \emph{any} feasible
$\widehat x$ with $|\widehat x_i-x_i|\le d_i/2$. A smaller final
$\mu_f$ is allowed throughout if $\mu_0/\mu_f$ stays polynomial.

Now apply the same identity at the midpoint. Since both $x^0$ and
$\widehat x$ are feasible,
\[
          \frac12\sum_i u_i |s_i|
          =c^\top x^0-D(z)
          \le c^\top(x^0-\widehat x)+10m\mu\le T_0 .
\]
In particular $|s_i|\le2T_0$ because $u_i\ge1$. If $d_i\le u_i/4$,
the farther endpoint is at distance at least $3d_i$, so the estimate
on $\xi_i$ gives $|s_i|\ge\mu w_i/(2d_i)$. Otherwise $d_i>1/4$.
This proves the stated margin. The row $v\to o$ gives $z_v=2-s_{vo}$.
Finally, $d_*^2/4\le a_i^2/w_i\le U^2/q$. For the lower energy bound
keep only the rows $v\to o$. For the upper bound use
$(z_v-z_w)^2\le2\|z\|_2^2$ on every row.
\end{proof}

\begin{remark}[Prescribed divergence]\label{rem:prescribed}
If $A^\top x=b$ and the midpoint has this divergence, use
$D_b(z)=b^\top z+D(z)$ and correction $KAH^{-1}(b-A^\top x)$.
The summands of~\eqref{eq:box-gap} are unchanged. For
$\|c\|_\infty\le C_\star$ take $T_0=C_\star mU+10m\mu_0$ and replace
the additive $2$ in the potential bound by $C_\star$. These are the
only changes in the proof. We will use this observation for the
integral flows in Section~\ref{sec:integral}.
\end{remark}

\subsection{Recovering a cut from prices}

\begin{proof}[Proof of Theorem~\ref{thm:round-prices}]
Write $\lambda=\lambda_{s_0t_0}$, $d=z_{s_0}-z_{t_0}$ and
$r_{ij}=z_i-z_j$. Fix any integral maximum flow $f$.
Conservation gives $\sum_{ij}f_{ij}r_{ij}=\lambda d$. Subtract this
sum from the arc terms of~\eqref{eq:price-bound} and add it back
to the terminal term. The excess $\Delta=\mathcal P(z)-\lambda$ is
\[
 \begin{aligned}
  \Delta={}&(U_0+1-\lambda)(1-d)_+ +\lambda(d-1)_+\\
    &+\sum_{ij\in E_0}\big((u_{ij}-f_{ij})(r_{ij})_+
                              + f_{ij}(-r_{ij})_+\big).
 \end{aligned}
\]
Every term is nonnegative, so $\mathcal P(z)$ is an upper bound.
Since $U_0+1-\lambda\ge1$ and each positive flow or slack is at
least one, we have
\begin{equation}\label{eq:gap-forcing}
 \begin{aligned}
 z_{s_0}-z_{t_0}&\ge1-\Delta,\\
 z_i-z_j>\Delta&\ \Longrightarrow\ f_{ij}=u_{ij},\\
 z_j-z_i>\Delta&\ \Longrightarrow\ f_{ij}=0 .
 \end{aligned}
\end{equation}

Consider the interval from $z_{t_0}$ to $z_{s_0}$. Its length is at
least $1-\Delta$, and the vertex prices split it into at most $n-1$
gaps. The largest gap has length at least
$(1-\Delta)/(n-1)>\Delta$, since $\Delta<1/n$. Take $S$ to be
the vertices above the midpoint of this gap. Every arc leaving $S$
is full and every arc entering $S$ is empty by~\eqref{eq:gap-forcing}.
Thus $c(S)=\lambda$. Sorting the prices suffices to find $S$.
We never need $f$ or $\Delta$ to perform this computation.
\end{proof}

\begin{lemma}[Final prices and cut capacities]\label{lem:cut-round}
From final potentials satisfying~\eqref{eq:endpoint-invariants} at
$\mu_f$, one can produce dyadic prices as in
Theorem~\ref{thm:round-prices} and a minimum cut in
$\widetilde O(n)$ deterministic time per request. The capacities of
all $n(n-1)$ cuts can be evaluated in $O(n^{1+\omega})$ total time
with the exponent of Lemma~\ref{lem:square-product}.
\end{lemma}
\begin{proof}
Keep the original potentials for the subsequent algorithms. Round
a copy to a dyadic grid of mesh at most $1/(128nm_{\max}U_{\max})$,
keeping $z_o=0$. We use $z$ for the rounded vector. Each reduced
cost changes by at most twice the mesh. In $-D(z)$, the contributions
of the original and return arcs give exactly $\mathcal P(z)$, and
the remaining star terms are nonnegative. Lemma~\ref{lem:endpoint-range}
therefore gives
\[
  \mathcal P(z)-\lambda_{s_0t_0}
   \le -D(z)-\lambda_{s_0t_0}
   \le 10m\mu_f+1/(64n)<1/n.
\]
The prices use $O(\log n)$ bits by the same lemma.
Apply Theorem~\ref{thm:round-prices}.
Sorting and writing the cut take $O(n\log n)$ time. In each group of $n$
requests put their complement indicators in the columns of a matrix
$B$. Multiply $B$ on the left by the original capacity matrix and sum
each column over its own $S$. There are $n-1$ such products, giving the
claimed time by Lemma~\ref{lem:square-product}.
\end{proof}

\subsection{Rounding all reduced costs}

The largest gap suffices for one cut. Later, to describe all minimum
cuts and to recover integral flows, we will need integer potentials
that preserve many comparisons simultaneously.

An integer price difference has a useful feature. If an arc of integer
cost has very small reduced cost, we would like its rounded reduced
cost to be exactly zero. Rounding each price to the nearest integer
can separate two prices arbitrarily close to one another. A common
shift avoids this problem on \emph{all} pairs at once.

\begin{lemma}[A common shift]\label{lem:shift-floor}
Given $n$ prices $y_i$, one can choose $0\le\theta<1$ so that
$Z_i=\lfloor y_i+\theta\rfloor$ has the following property. For every
pair $i,j$ and integer $h$, put $r=h-y_i+y_j$ and $R=h-Z_i+Z_j$.
Then
\[
 \begin{aligned}
 |R-r|&\le 1-1/n,\\
 r<1/n&\ \Longrightarrow\ R\le0,\qquad
 r>-1/n\ \Longrightarrow\ R\ge0 .
 \end{aligned}
\]
In particular $|r|<1/n$ gives $R=0$, and $|r|\ge1$ preserves the
strict sign. For dyadic prices of $O(\log n)$ bits the construction
uses $O(n\log n)$ word operations.
\end{lemma}
\begin{proof}
Place the fractional parts on a circle of circumference one. Some
consecutive gap, possibly across zero, has length at least $1/n$.
Rotate its midpoint to zero. The fractional parts of the shifted
prices now lie in $[1/(2n),1-1/(2n)]$. Their pairwise differences
give the first bound. The remaining assertions follow since $R$ is
an integer. Sorting finds a longest gap, and its midpoint is dyadic
when the input is dyadic.
\end{proof}

%% file: sections/03-path-following.tex
\section{Hybrid path following for directed all-pairs flow}\label{sec:optimization}

Changing one vertex potential changes the reduced costs of all incident arcs.
Updating their flows one by one would already cost too much on a dense graph.
Instead we shall recover the flow on many arcs from the two endpoint potentials.
The difficulty is that the relation between a flow and a reduced cost depends on
a weight that can change at every step. On suitable dense subgraphs we prove that
all these weights are close to the same number $q$. This lets us use one inverse
function per capacity, with a temporary correction when an arc changes representation.

We build on the weighted central path of Lee and Sidford~\cite[Section~4.4]{LS19}
and the two-sided stochastic method of van den Brand et al.~\cite[Section~4 and Appendix~A]{BLL21}.
The use of vertex potentials is motivated by Trabelsi's cut verifier~\cite{Trabelsi26}.
Theorem~\ref{prop:hybrid} gives the convergence guarantee and specifies the
accuracy needed from the data structures in the following sections.

\subsection{Local scales and the central path}

Let $A$ be the arc-by-vertex incidence matrix with one vertex column removed.
Suppose $A$ has full column rank at most $n$ and $m=O(n^2)$ rows. We consider
\[
  \min\{c^\top x:A^\top x=b,\quad 0\le x\le u\}.
\]
We maintain a strictly interior flow $0<x<u$ and vertex potentials $z$.
Write $s=c-Az$ for the vector of reduced costs, also called dual slacks.
We decrease a positive parameter $\mu$ from $\mu_{\mathrm{start}}$ to
$\mu_{\mathrm{end}}$, where their ratio is polynomially bounded in $n$.
By adjusting constants, we can make each high-probability assertion in
this section hold with failure probability at most $n^{-a}$ for any fixed $a>0$.
Use the local scale $a_i$ and diagonal matrix $C$ of
Definition~\ref{def:barrier}. A change of less than one local scale
in either direction keeps the flow inside the box.

We will repeatedly use
\[
  |a_i'|\le 1,\qquad |a_i\phi_i'|\le 1,\qquad |a_i a_i''|\le 3.
\]
Indeed, put $l=1/x$ and $r=1/(u_i-x)$. Then $\phi_i''=l^2+r^2$, which
also proves the comparison with $d_i$. Differentiation gives
\[
\begin{gathered}
  \phi_i'=r-l,\qquad a_i=(l^2+r^2)^{-1/2},\qquad a_i'=a_i^3(l^3-r^3),\\
  a_i a_i''=3a_i^6(l^3-r^3)^2-3a_i^4(l^4+r^4).
\end{gathered}
\]
Here $|r-l|\le a_i^{-1}$, $|l^3-r^3|\le a_i^{-3}$ and $l^4+r^4\le a_i^{-4}$,
giving the three bounds. The derivative $\phi_i'$ increases strictly from
$-\infty$ to $+\infty$, so it has a smooth inverse on $\mathbb R$.

Take the regularized weights of Definition~\ref{def:lewis} with
$\delta=0.05$ for the basic algorithm. When $v_i=0$,
$\phi_i'(x_i)=-s_i/(\mu w_i)$. Thus knowing $w_i$ lets us recover
$x_i$ by inverting the derivative.

For an arc vector $h$ we use the norms
\[
  \|h\|_w^2=\sum_i w_i h_i^2,\qquad
  N(h)=\max\{\|h\|_\infty,L\|h\|_w\},\qquad L=(\log n)^3.
\]
For a flow change in local units, $N(h)\le1$ imposes two budgets.
No arc can move more than one scale, and $\sum_i w_i h_i^2\le L^{-2}$.
The first keeps individual changes small. The second controls the
resulting imbalance at the vertices, as the next estimates show.

\paragraph{Energy estimates.}
The matrix $H$ is the grounded Laplacian with conductance $a_i^2/w_i$
on arc $i$. The leverage scores used to define $w$ instead use
$a_i^2/w_i^d$. The ratio is bounded above and below by positive constants
since $d-1=O(1/\log n)$ and $|\log w_i|=O(\log n)$.

By the row comparison in Section~\ref{sec:energy-recall},
$\sigma_i(W^{-1/2}CA)=O(w_i)$. For a vertex vector $h$ and an
arc vector $g$ we obtain
\[
  \|W^{-1}CA h\|_\infty = O(\|h\|_H),\qquad
  \|W^{-1}CA h\|_w = \|h\|_H,\qquad
  \|A^\top Cg\|_{H^{-1}} \le \|g\|_w.
\]
Indeed, $w_i(W^{-1}CAh)_i^2$ is the energy on arc $i$. Its fraction
of the total is at most the leverage score. This proves the first
two estimates. For the third, the imbalance $A^\top Cg$ can be routed
by $Cg$ itself at cost $\|g\|_w^2$. The
least energy correction of Lemma~\ref{lem:energy-correction} costs
no more.

\subsection{How the weights change}

The derivative of the weights has a useful graph interpretation.
We form an auxiliary graph whose vertices are the arcs of the flow problem.
Differentiating the leverage scores gives its Laplacian. A maximum principle
on this graph will bound the change of every individual weight.

\begin{lemma}[Sensitivity of the regularized weights]\label{lem:opt-mixed}
For every positive vector $a$, the weights $w$ exist, are unique, and depend
smoothly on $\log a$. Let $J$ be the derivative of $\log w$ with respect
to $\log a$. For every arc vector $h$,
\[
  N(Jh)\le (p+2/L)N(h),\qquad \|Jh\|_\infty\le 4\|h\|_\infty .
\]
\end{lemma}
\begin{proof}
\emph{The auxiliary graph.}
For any scaled matrix $Y$ of full column rank abbreviate $\sigma(Y)$ to
$\sigma$ and $P(Y)$ to $P$. Put
\[
   K_{ij}=P_{ij}^2,\qquad \Lambda=\operatorname{diag}(\sigma)-K.
\]
Since $P=P^\top=P^2$, we have $\sum_j K_{ij}=\sum_j P_{ij}^2=\sigma_i$.
Thus $\Lambda$ is the Laplacian on the arc set with edge weights $K_{ij}$,
so $\Lambda\succeq0$. Also $K\succeq0$. Indeed, if $p_i$ is column $i$
of $P$, the matrices $p_i p_i^\top$ have pairwise inner products
$\operatorname{tr}(p_i p_i^\top p_j p_j^\top)=(p_i^\top p_j)^2=K_{ij}$.
Hence $0\preceq K,\Lambda\preceq\operatorname{diag}(\sigma)$.

Suppose the rows of $Y$ change at logarithmic rates $r_i$, so that
$Y'=R_0Y$ with $R_0=\operatorname{diag}(r)$. For $G=Y^\top Y$,
differentiating $G^{-1}G=I$ gives $(G^{-1})'=-2G^{-1}Y^\top R_0YG^{-1}$.
The product rule applied to $P=YG^{-1}Y^\top$ and then its diagonal gives
\[
  P'=R_0P+PR_0-2PR_0P,\qquad \sigma'=2\Lambda r.
\]
Thus a common rescaling has no effect on the scores. Increasing a single
row scale increases its score weakly at the expense of the other rows.

\emph{Existence by averaging.}
For any positive trial vector $b$, let $Y=\operatorname{diag}(b)^{-d/2}CA$
and consider the map
\[
   \mathcal T_i(b)=\bigl(b_i^3(q+\sigma_i(Y))\bigr)^{1/4}.
\]
Its fixed points are exactly the desired weights. To see how the map
responds to larger trial weights, write the effective resistance as
\[
  R_i(b)=\max_{z\ne0}
  \frac{(Az)_i^2}{\sum_j a_j^2 b_j^{-d}(Az)_j^2}.
\]
Increasing any $b_j$ decreases the energy in the denominator or leaves
it unchanged. Thus $R_i(b)$ can only increase. By the definition of
leverage,
\[
   \mathcal T_i(b)^4=q b_i^3+a_i^2 b_i^{3-d} R_i(b).
\]
Since $d<3$, the map is nondecreasing in every coordinate. Also
$\mathcal T(cb)=c^{3/4}\mathcal T(b)$ for $c>0$, since a common
rescaling preserves all scores. Put $r=\|\log b-\log\hat b\|_\infty$.
Applying the map to $e^{-r}b\le\hat b\le e^r b$ gives
\[
 \|\log\mathcal T(b)-\log\mathcal T(\hat b)\|_\infty
     \le \tfrac34\|\log b-\log\hat b\|_\infty.
\]
Start from any positive $b$. Each successive logarithmic change is at
most $3/4$ of the preceding one in maximum norm, so the iterates converge.
The limit is a fixed point by continuity and is unique by contraction. Section~\ref{sec:iter-weight} uses this same
iteration to maintain the weights.

\emph{The derivative at the fixed point.}
Evaluate $P,K,\Lambda$ at $Y=W^{-d/2}CA$ and put $S=W+d\Lambda$.
Here $\operatorname{diag}(\sigma)\preceq W$ since $w_i=q+\sigma_i$.
The derivative of $w-q\mathbf1-\sigma$ with respect to $\log w$ is $S$,
which is positive definite. The implicit function theorem gives smooth
dependence on $\log a$. Along a path let $h=(\log a)'$ and $l=(\log w)'$.
Then $Wl=\sigma'=2\Lambda(h-\tfrac d2l)$, so $Sl=2\Lambda h$ and
\[
  l=Jh,\qquad J=2S^{-1}\Lambda=\tfrac2d(I-D),\qquad D=S^{-1}W.
\]

Each row of $D$ gives a probability distribution. Indeed, $D\mathbf{1}=\mathbf{1}$
since $\Lambda\mathbf{1}=0$. To see nonnegativity, suppose $Sy=f\ge0$ and
let $y_i$ be a minimum entry. If $y_i<0$, then
\[
  f_i=w_i y_i+d\sum_j K_{ij}(y_i-y_j)<0,
\]
a contradiction. Thus $S^{-1}$ and $D$ are entrywise nonnegative. Averaging
cannot increase the maximum absolute entry, giving
$\|Jh\|_\infty\le(4/d)\|h\|_\infty\le4\|h\|_\infty$.

\emph{Contraction in the mixed norm.}
The change of variables $h\mapsto W^{1/2}h$ turns $\|h\|_w$ into Euclidean
length. Put $T=W^{-1/2}\Lambda W^{-1/2}$, so $0\preceq T\preceq I$. Then
\[
  W^{1/2}JW^{-1/2}=2(I+dT)^{-1}T,\qquad
  W^{1/2}DW^{-1/2}=(I+dT)^{-1}.
\]
On an eigenvector of $T$ with eigenvalue $t\in[0,1]$, the two matrices
multiply by $2t/(1+dt)\le 2/(1+d)=p$ and $1/(1+dt)\le1$, respectively.
This proves $\|Jh\|_w\le p\|h\|_w$ and $\|Dh\|_w\le\|h\|_w$.

To improve the maximum-entry estimate, use $2h-dl=2Dh$ in $Sl=2\Lambda h$
and collect the diagonal terms. This gives
\[
  Jh = 2(W+d\operatorname{diag}(\sigma))^{-1}\bigl(\operatorname{diag}(\sigma)\,h - KDh\bigr).
\]
The coefficient of $h_i$ in the first term is
$2\sigma_i/(w_i+d\sigma_i)\le p$. For the other term, Cauchy--Schwarz
gives $K_{ij}=P_{ij}^2\le\sigma_i\sigma_j\le w_iw_j$. Using also
$\sum_j K_{ij}\le w_i$, its absolute value in row $i$ is bounded by
\[
\begin{aligned}
  \frac{2}{w_i+d\sigma_i}\sum_j K_{ij}|(Dh)_j|
  &\le \frac{2}{w_i}\left(\sum_j K_{ij}\right)^{1/2}\left(\sum_j K_{ij}(Dh)_j^2\right)^{1/2}\\
  &\le \frac{2}{w_i}\cdot w_i^{1/2}\left(\sum_j w_i w_j(Dh)_j^2\right)^{1/2}
   = 2\|Dh\|_w \le 2\|h\|_w.
\end{aligned}
\]
Hence both terms in the maximum satisfy the required bound,
\[
  \|Jh\|_\infty\le p\|h\|_\infty+2\|h\|_w\le(p+2/L)N(h),
  \qquad L\|Jh\|_w\le pN(h).
\]
Adding the two component estimates gives the same contraction factor
for the sum norm $\|h\|_\infty+L\|h\|_w$. We use the maximum because
the two separate budgets make it easy to choose the direction in
Section~\ref{sec:explicit}.
\end{proof}

\paragraph{Errors in a sampled step.}
A sampled step can move many arcs at once. We need a bound on the
largest individual movement on every draw. For the weighted budget it
suffices to average the absolute movement of each arc \emph{first},
then take the norm. For a random arc vector $h$ put
\[
   \mathcal N(h)=\max\left\{\sup_{\text{draws}}\|h\|_\infty,\;
                                    N(\mathbb E|h|)\right\}.
\]
Use the weights at the starting point throughout. Both terms satisfy
the triangle inequality since $N$ is monotone in the absolute entries.
For deterministic $h$ this norm is just $N(h)$. For random $h$ we
have $N(\mathbb E h)\le\mathcal N(h)$, and for coordinatewise products
\[
   \mathcal N(hk)\le \left(\sup_{\text{draws}}\|h\|_\infty\right)
                   \mathcal N(k)\le\mathcal N(h)\mathcal N(k).
\]
In particular $N(\mathbb E h^2)\le\mathcal N(h)^2$. This lets us
estimate every quadratic Taylor error by the same rule.

A fixed entrywise nonnegative matrix $T$ that contracts both $\|\cdot\|_\infty$
and $\|\cdot\|_w$ also contracts $\mathcal N$, since
$\mathbb E|Th|\le T\mathbb E|h|$. This applies to $D$ above and to
$F_0=W^{-1}K$, whose row sums are at most one and for which
$0\preceq W^{-1/2}KW^{-1/2}\preceq I$. From $J=\tfrac2d(I-D)$ we get
$\mathcal N(Jh)\le4\mathcal N(h)$. We will need the sharper contraction
of Lemma~\ref{lem:opt-mixed} only for the deterministic mean.

\begin{lemma}[Stochastic Taylor estimate]\label{lem:opt-taylor}
Fix an interior point $x$ and let $\gamma=o(1)$ be positive.
Suppose the random step $e=C^{-1}\Delta x$ satisfies
\begin{equation}\label{opt:1}
   \mathcal N(e)=O(\gamma).
\end{equation}
Then for $j=\log w(x+\Delta x)-\log w(x)$,
\begin{equation}\label{opt:2}
  \mathcal N(j)=O(\gamma),\qquad
  \mathcal N\bigl(j-J\operatorname{diag}(a_i')e\bigr)=O(\gamma^2).
\end{equation}
\end{lemma}
\begin{proof}
Write $h=\Delta\log a$. The local scale bounds give
$h=\operatorname{diag}(a_i')e+O(e^2)$, so $\mathcal N(h)=O(\gamma)$.
Integrating Lemma~\ref{lem:opt-mixed} gives $\|j\|_\infty=O(\gamma)$
on every draw.
The logarithmic row changes of $Y=W^{-d/2}CA$ are
$r=h-\tfrac d2 j$.

\emph{A finite change of leverage.}
Write $Q_0=Y(Y^\top Y)^{-1/2}$, so $Q_0^\top Q_0=I$ and $Q_0Q_0^\top=P$.
Changing the basis of the columns does not change a projection. Thus the new
projection is the one obtained by multiplying row $i$ of $Q_0$ by $e^{r_i}$.
The new Gram matrix in this basis is $I+T$, where
\[
 U=\operatorname{diag}(e^{2r_i}-1),\qquad T=Q_0^\top UQ_0.
\]
For $\omega_i=Q_0^\top\mathbf e_i$ (column $i$ of $Q_0^\top$) the new score is
$e^{2r_i}(\omega_i)^\top(I+T)^{-1}\omega_i$. Use the identity
\[
   (I+T)^{-1}=I-T+T(I+T)^{-1}T .
\]
Since $\|T\|_2\le\|U\|_2=O(\gamma)$, the inverse has bounded norm.
The last term therefore contributes at most a constant times
\[
   \|T\omega_i\|_2^2\le \|UQ_0\omega_i\|_2^2
     =\sum_j (e^{2r_j}-1)^2P_{ji}^2=O((Kr^2)_i).
\]
The linear term has $(\omega_i)^\top T\omega_i=\sum_j K_{ij}(e^{2r_j}-1)$.
Expanding the scalar exponentials and using
$2|r_i r_j|\le r_i^2+r_j^2$ and $\sum_jK_{ij}=\sigma_i$ now gives
\[
   |\Delta\sigma_i-2(\Lambda r)_i|
   \le O\bigl(\sigma_i r_i^2+(Kr^2)_i\bigr).
\]

\emph{Averaging the quadratic error.}
Since $\Delta\sigma_i=\Delta w_i=w_i(j_i+O(j_i^2))$, we can move the term
$-d\Lambda j$ to the left and solve with $S=W+d\Lambda$.
Using $D=S^{-1}W\ge0$ entrywise, $r^2=O(e^2+j^2)$ and $\sigma_i\le w_i$,
we get
\[
   j=Jh+\rho,\qquad
   |\rho|\le O(1)D(I+F_0)(e^2+j^2).
\]
Here $D$ and $F_0$ are fixed at the starting point, so we can use
their contraction in $\mathcal N$. Bound just one factor of $j^2$ by
the maximum entry on each draw to get
\[
  \mathcal N(\rho)\le O(1)\bigl(\mathcal N(e^2)+\mathcal N(j^2)\bigr)
           \le O(\gamma^2)+O(\gamma)\mathcal N(j).
\]
Now $\mathcal N(j)\le4\mathcal N(h)+\mathcal N(\rho)$. As $\gamma=o(1)$,
moving the last term of the display to the left gives
$\mathcal N(j)=O(\gamma)$ and hence $\mathcal N(\rho)=O(\gamma^2)$.
Substitute the expansion of $h$ in $j=Jh+\rho$ to finish.
\end{proof}

\subsection{The hybrid update}

Fix the exponent and step-size parameters
\[
\begin{gathered}
  \kappa = 0.019,\qquad
  \beta = 0.000004,\qquad
  \epsilon = n^{-\beta},\\
  \gamma = \frac{\epsilon}{(\log n)^6},\qquad
  \eta = (\log n)^{-4},\qquad
  \lambda = \frac{C_*\log n}{\epsilon},
\end{gathered}
\]
for a sufficiently large constant $C_*$. All asymptotic estimates below hold for sufficiently
large $n$, with bounded small values of $n$ solved separately.

\paragraph{Which arcs can be implicit?}
An \emph{epoch} is a block of steps with a fixed schedule for $\mu$ and
for the offsets defined below. At its start partition the arcs into an
explicit set $E$ and an implicit set $D_{\mathrm{imp}}$. During the epoch
we may \emph{activate} an implicit arc by moving it to $E$. An explicit arc
can become implicit only at the next epoch boundary.

For an implicit arc we invert the centrality equation with $q$ in place
of $w_i$. Put
\[
   f_i(t)=(\phi_i')^{-1}(-t/q),\qquad \breve x_i=f_i(s_i/\mu).
\]
We require two properties up to activation.
\begin{enumerate}
\item At the start of each step, every implicit arc satisfies $0\le w_i/q-1=o(\epsilon)$.
\item The scale $a_i(\breve x_i)$ stays within a fixed factor $J_0$ of its
epoch-start value, including the state produced by the activating step.
\end{enumerate}

\paragraph{Changing representation.}
At the beginning of an epoch we assume $\|v\|_\infty\le\epsilon$ and
$\|A^\top x-b\|_{H^{-1}}\le\eta\gamma/L$. Replacing $x_i$ directly by
$\breve x_i$ could introduce an imbalance at both endpoints of each implicit
arc. Instead, record the initial difference $\Delta_i=x_i-\breve x_i$ and use
\begin{equation}\label{opt:3}
  x_i = f_i(s_i/\mu) + \theta\Delta_i,\qquad 1\ge\theta\ge 0.
\end{equation}
Starting at $\theta=1$ preserves the flow. To bound $\Delta_i$ at this
time, use the first property above and $|a_i\phi_i'|\le1$ to get
\[
\begin{aligned}
  \left|a_i(x_i)\left(\phi_i'(x_i)+\frac{s_i}{\mu q}\right)\right|
  &\le |v_i| + \left|\frac{w_i}{q}-1\right|\bigl(|v_i|+|a_i(x_i)\phi_i'(x_i)|\bigr)\\
  &\le \epsilon + (1+\epsilon)o(\epsilon).
\end{aligned}
\]
Throughout $[x_i-4\epsilon a_i,x_i+4\epsilon a_i]$, the derivative
$\phi_i''$ equals $(1+O(\epsilon))a_i^{-2}$ since $|a_i'|\le1$.
The values of $\phi_i'$ at the endpoints thus bracket $-s_i/(\mu q)$.
In particular, $|\Delta_i|\le4\epsilon a_i(x_i^{\mathrm{start}})$.
By the second property, $|\theta\Delta_i|=O(J_0\epsilon)a_i(\breve x_i)$
throughout the epoch. Equation~\eqref{opt:3} therefore stays strictly
inside the box.

The same derivative bounds give
$a_i(x_i)|\phi_i'(x_i)-\phi_i'(\breve x_i)|=O(J_0\epsilon)$.
Replacing $q$ by $w_i$ in the equation for $\breve x_i$ costs another
$o(\epsilon)$ in $v_i$. Thus $|v_i|\le C_0\epsilon$ for a constant
$C_0$ depending only on $J_0$, and $|v_i|=o(\epsilon)$ once $\theta=0$.
We justify the weight estimate for a newly activated arc below
Lemma~\ref{lem:opt-weight-cover}.

On activation we store the current value in~\eqref{opt:3}, leaving all
variables unchanged. Each epoch ends with $\theta=0$, so an arc that stays
implicit across the boundary acquires zero offset. Only previously explicit
arcs can acquire nonzero offsets. In the first epoch all implicit arcs have
zero slack and start at $f_i(0)=u_i/2$, so there are no offsets to store.

\paragraph{One hybrid step.}
Write $U\subseteq D_{\mathrm{imp}}$ for the implicit arcs carrying a nonzero
offset. This set can only shrink during the epoch. Choose the parameter
changes subject to
\begin{equation}\label{opt:4}
  |\Delta\log\mu| \le \frac{\eta\gamma}{C_1 L\sqrt{B}},\qquad
  |\Delta\theta| \le \frac{\eta\gamma}{C_1\epsilon\bigl(1+L\sqrt{q|U_{\mathrm{start}}|}\bigr)},
\end{equation}
where $C_1$ is sufficiently large in terms of $J_0$. Either parameter can
stay fixed. If there are no offsets, we can take $\theta=0$ immediately.

The step uses approximations $\tilde C,\tilde W$ to $C,W$. On explicit
arcs we require entrywise relative error $O(\gamma)$. On implicit arcs set
$\tilde w_i=q$ and $\tilde a_i=a_i(\breve x_i)$, giving relative error
$O(\epsilon)$. Let $\tilde H$ be a positive definite spectral approximation to
$A^\top\tilde C^2\tilde W^{-1}A$ with relative error $O(\epsilon)$.

First choose a direction $g$ to decrease the potential
\[
  \Psi_E = \sum_{i\in E}\psi(v_i),\qquad \psi(t) = \cosh(\lambda t).
\]
The function $\psi$ penalizes residuals of either sign and grows exponentially
in their magnitude. Let $\tilde y=\psi'(\tilde v)_E$, where
$\|\tilde v-v\|_{\infty,E}=O(\gamma)$. Set $g_i=0$ outside $E$ and
$g_E=-\gamma\tilde y^\flat$. Here $\tilde y^\flat$ is a vector in the unit
ball of the mixed norm on $E$ with weights $\tilde w$, maximizing
$\tilde y^\top h$ there up to relative error $o(\alpha)$. The comparison
of weights gives $N(g)\le(1+o(\alpha))\gamma$.

Next compute the potential change on vertices by solving
\begin{equation}\label{opt:5}
\begin{aligned}
  h_* &= \tilde H^{-1}\bigl(A^\top\tilde C g + A^\top x - b\bigr),\\
  r_* &= \tilde W^{-1}\tilde C A h_*,\qquad
  \Delta s = \mu A h_*,
\end{aligned}
\end{equation}
and update $z$ to $z-\mu h_*$. We allow an error of $O(\epsilon\gamma/L)$
in $H$-norm in the solution $h_*$.

The right-hand side includes the current vertex imbalance $A^\top x-b$.
In Algorithm~1 of~\cite{BLL21} the primal step alone corrects that imbalance.
Here a change of potential must also correct the implicit arcs. At fixed
$\mu$ and $\theta$, the first-order response of~\eqref{opt:3} to $\Delta s_i$
is $-\tilde a_i^2\Delta s_i/(\mu q)=-\tilde a_i r_{*,i}$, exactly the
correction required on those arcs.

Finally, update each implicit arc by~\eqref{opt:3} at the new parameters.
On explicit arcs use a single sample for the direction and its correction,
\[
   \Delta x_i=\tilde a_i R_i(g_i-r_{*,i}).
\]
Thus a missed arc keeps its old flow. This saves work, but sampling $g$
introduces a new source of vertex imbalance. We give the required bounds
and prove both with one application of matrix concentration.

Put $R=\operatorname{diag}(R_i)$, with $R_i=1$ on implicit arcs, and
$\bar H=A^\top\tilde C^2\tilde W^{-1}A$. Conditional on the current state,
$g$ and the solve in~\eqref{opt:5}, require the following properties.
\begin{itemize}
\item The multipliers are nonnegative with $\mathbb E R_i=1$.
\item For a fixed $F\ge1$, every draw satisfies
$|R_i-1|\max\{|g_i|,|r_{*,i}|\}\le\gamma/F$.
\item With high probability $A^\top\tilde C^2\tilde W^{-1}RA$ approximates
$\bar H$ to relative spectral error $O(\epsilon)$ and
\[
     \|A^\top\tilde C(R-I)g\|_{H^{-1}}=O(\epsilon\gamma/L).
\]
\end{itemize}

\begin{claim}[Sampling the whole explicit step]\label{clm:whole-step}
Independently sample each $i\in E$ with probability
\[
   p_i\ge\min\!\left(1,\frac{C_2 L^2 w_i\log n}{\epsilon^2}
         +\frac F\gamma \max\{|g_i|,|r_{*,i}|\}\right).
\]
Set $R_i=1/p_i$ on success and $R_i=0$ otherwise. For sufficiently large
$C_2$ the three properties hold. One may replace $w_i$ by $\tilde w_i$
by increasing $C_2$.
\end{claim}
\begin{proof}
We have $\mathbb E R_i=1$. If $p_i<1$ then $|R_i-1|\le1/p_i$, giving
the cap, and otherwise $R_i=1$.

We want one sample to control two errors. In addition to a vertex
vector $h$, introduce a single real variable $t$ and consider
\[
 E_i(h,t)=\left((\tilde W^{-1/2}\tilde C A h)_i+
                    t(L/\gamma)\sqrt{\tilde w_i}\,g_i\right)^2,
 \qquad E(h,t)=\|h\|_{\bar H}^2+t^2 .
\]
At $t=0$ the first expression is just the energy on arc $i$.
Its term linear in $t$ measures the interaction of the potential
difference with the proposed change $g_i$. Since
$\|g\|_{\tilde w}\le\gamma/L$ we have $\sum_i E_i\le2E$. Also
\[
 \begin{aligned}
 E_i(h,t)
    &\le \left(\sigma_i(\tilde W^{-1/2}\tilde C A)
                +(L/\gamma)^2\tilde w_i g_i^2\right)E(h,t)\\
    &\le O(L^2w_i)\, E(h,t)
 \end{aligned}
\]
by Cauchy--Schwarz, the leverage comparison and $|g_i|\le\gamma$.
Thus if $p_i<1$ the sampled term is at most
$O(\epsilon^2/(C_2\log n))E$. Add the fixed nonnegative quadratic
form $2E-\sum_i E_i$ to the sampled sum so that its expectation
is $2E$. Lemma~\ref{lem:sample-concentration} and its change of
energy units give, with high probability, simultaneously for all $h,t$,
\[
             \left|\sum_i(R_i-1)E_i(h,t)\right|
                    \le O(\epsilon)E(h,t).
\]
Taking $t=0$ proves spectral accuracy. For $\|h\|_{\bar H}=1$,
subtract the two signed sums for $t=1$ and $t=-1$. The difference
is $4(L/\gamma)h^\top A^\top\tilde C(R-I)g$ and has magnitude
$O(\epsilon)$. Maximizing over $h$ gives exactly the required
imbalance bound in the $\bar H^{-1}$ norm. The $H^{-1}$ norm is
equivalent since $\bar H$ approximates $H$ to relative error
$O(\epsilon)$.
\end{proof}

Section~\ref{sec:explicit} draws this sample without scanning $E$.

\subsubsection{Feasibility and moments}

Fix the current state, the direction $g$, and a solve satisfying the
accuracy bound in~\eqref{opt:5}. Since
$\|A^\top\tilde Cg\|_{H^{-1}}=O(\|g\|_w)=O(\gamma/L)$ and
$\|A^\top x-b\|_{H^{-1}}\le\eta\gamma/L$, the energy estimates give
\[
   \|h_*\|_H=O(\gamma/L),\qquad
   \|r_*\|_\infty+\|r_*\|_w=O(\gamma/L).
\]
Put $e=C^{-1}\Delta x$. We first show how to write the two kinds of update
in the same form,
\begin{equation}\label{opt:6}
  \Delta x = \tilde C R(g-r_*) + C u_*,\qquad
  N(u_*) \le \frac{\eta\gamma}{10},\qquad
  (u_*)_E = 0.
\end{equation}
Only implicit arcs need checking. At such an arc $g_i=0$, $R_i=1$,
$\tilde w_i=q$. Write $\tau_i=-s_i/(\mu q)$, so $\phi_i'(\breve x_i)=\tau_i$.
Implicit differentiation gives
\[
  \frac{d\breve x_i}{d\tau_i}=a_i(\breve x_i)^2,\qquad
  \left|\frac{d^2\breve x_i}{d\tau_i^2}\right|\le2a_i(\breve x_i)^3.
\]
The change of argument is
\[
\begin{aligned}
  \Delta\tau_i
  &= -\frac{\Delta s_i}{\mu q} + \left(1-\frac{\mu}{\mu^+}\right)\frac{s_i+\Delta s_i}{\mu q}\\
  &= -\tilde a_i^{-1}r_{*,i} + \tilde a_i^{-1}\cdot O\bigl(|\Delta\log\mu|(1+|r_{*,i}|)\bigr),
\end{aligned}
\]
since $\tilde a_i\Delta s_i/(\mu q)=r_{*,i}$ and
$\tilde a_i|\phi_i'(\breve x_i)|\le1$. Along this interval
$|d(1/a_i(\breve x_i))/d\tau_i|=|a_i'(\breve x_i)|\le1$. Thus
$a_i(\breve x_i)$ remains within a factor
$1+O(\|r_*\|_\infty+|\Delta\log\mu|)$ of $\tilde a_i$.
Taylor's formula gives the leading change $-\tilde a_i r_{*,i}$.
Adding the offset change $\Delta\theta\,\Delta_i$ and dividing the error by
$a_i\asymp\tilde a_i$ yields
\[
  |u_{*,i}| \le O\bigl(r_{*,i}^2 + |\Delta\log\mu| + \epsilon|\Delta\theta|\mathbf{1}_{i\in U}\bigr).
\]
Here we used $|\Delta_i|=O(J_0\epsilon a_i)$ on $U$. The mixed norm of
$r_*^2$ is at most $\|r_*\|_\infty N(r_*)=O(\gamma^2/L)$.
The other two terms contribute at most a constant times
\[
 |\Delta\log\mu|(1+L\sqrt B)
 +\epsilon|\Delta\theta|\bigl(1+L\sqrt{q|U_{\mathrm{start}}|}\bigr),
\]
since $w_i=(1+o(\epsilon))q$ on $U$. Equation~\eqref{opt:4} now proves
\eqref{opt:6} for sufficiently large $C_1$.

\paragraph{Maintenance of primal feasibility.}
Substitute~\eqref{opt:6} in the residual and use the solve~\eqref{opt:5}
to cancel $A^\top x-b+A^\top\tilde Cg$. This gives
\[
\begin{aligned}
   A^\top(x+\Delta x)-b
    &=\bigl(\tilde H-A^\top\tilde C^2\tilde W^{-1}RA\bigr)h_*\\
    &\quad + A^\top\tilde C(R-I)g+A^\top C u_*,
\end{aligned}
\]
up to a solve error of $O(\epsilon\gamma/L)$ in $H^{-1}$-norm.
With high probability the two matrices in parentheses approximate $H$
to relative error $O(\epsilon)$. Thus the first term has $H^{-1}$-norm
$O(\epsilon)\|h_*\|_H=O(\epsilon\gamma/L)$. The sampling claim gives the
same bound for the second term. The last term has norm at most
$\|u_*\|_w\le\eta\gamma/(10L)$.

The displacement cap on both $g_i$ and $r_{*,i}$ gives
$\|e\|_\infty=O(\gamma)$ on every draw by~\eqref{opt:6}. The flow remains
interior, and the changes
in $C$ and $W$ are relatively $O(\gamma)$ by the local scale bounds and
Lemma~\ref{lem:opt-mixed}. Thus the change of metric costs a factor
$1+O(\gamma)$. Since $\epsilon=o(\eta)$, with high probability
\[
   \|A^\top x^+-b\|_{(H^+)^{-1}}\le\eta\gamma/(2L).
\]
The factor of two leaves room for rounding in Section~\ref{sec:precision}.
All expectations below include every draw of $R$, even those on which
the spectral approximation fails.

\paragraph{Mean and absolute movement.}
We first establish the sharp mean estimate
\begin{equation}\label{opt:7}
  N(\mathbb{E}e) \le (1+o(\alpha))\gamma,\qquad
  N\bigl(\mathbb{E}e + C W^{-1}\Delta s/\mu - g\bigr) = o(\alpha\gamma).
\end{equation}
By~\eqref{opt:6}, $\mathbb{E}e=C^{-1}\tilde C(g-r_*)+u_*$.
Since $N(r_*)=O(\gamma)$ and $N(u_*)\le\eta\gamma/10$, replacing the
diagonal factors by their exact values gives
\[
 N\bigl(\mathbb E e-g+W^{-1}CAh_*\bigr)=O((\epsilon+\eta)\gamma).
\]
This proves the second estimate, as $\Delta s=\mu Ah_*$.

For the first estimate, let $h_0=H^{-1}A^\top Cg$. The imbalance in
\eqref{opt:5} contributes $O(\eta\gamma/L)$ to $\|h_*-h_0\|_H$.
Replacing $\tilde C$ by $C$ changes the right-hand side by at most
$O(\epsilon)\|g\|_w$ in $H^{-1}$-norm. Replacing $\tilde H$ by $H$
costs $O(\epsilon)\|h_0\|_H$ in solution norm. Including the solve error,
$\|h_*-h_0\|_H=O((\epsilon+\eta)\gamma/L)$. Thus $\mathbb E e$ differs by
$o(\alpha\gamma)$ in $N$ from $g-r_0$, where $r_0=W^{-1}CAh_0$.
The vector $Cr_0$ is precisely the least energy routing of the
imbalance $A^\top Cg$. Subtracting it leaves a circulation. The
vanishing cross term in Section~\ref{sec:energy-recall} gives
\[
               \|g\|_w^2=\|r_0\|_w^2+\|g-r_0\|_w^2 .
\]
Thus the weighted norm cannot increase. The correction has maximum
entry $O(\|h_0\|_H)=O(\gamma/L)$. Since $1/L=o(\alpha)$ and
$N(g)\le(1+o(\alpha))\gamma$, the first estimate follows.

Using one sample for both terms of the explicit step now helps.
With $g$ and the solve fixed, each explicit $e_i$ is a fixed number times
$R_i\ge0$. Each implicit $e_i$ is deterministic. Thus each movement has
only one possible sign apart from zero, and
\[
    \mathbb E|e|=|\mathbb E e|,\qquad
    N(\mathbb E|e|)=N(\mathbb E e)\le(1+o(\alpha))\gamma.
\]
Together with $\|e\|_\infty=O(\gamma)$ on every draw this gives
$\mathcal N(e)=O(\gamma)$, precisely~\eqref{opt:1}.

\subsubsection{Centrality}

Assume $\|v\|_\infty\le C_3\epsilon$, with $C_3$ fixed below. Put
$j=\Delta\log w$, $l_a=\Delta\log a$, $\nu=\Delta\log\mu$,
$b_*=C\phi'(x)$ and $r=CW^{-1}\Delta s/\mu$.
We first estimate the error in treating $g$ as the
expected change of $v$. Use
\[
 \begin{aligned}
   \phi_i'(x_i+\Delta x_i)&=\phi_i'(x_i)+a_i^{-1}(e_i+O(e_i^2)),\\
   a_i^+&=a_i(1+l_{a,i}+O(e_i^2)),\\
   \frac{s_i+\Delta s_i}{\mu^+w_i^+}
     &=\exp(-j_i-\nu)\left(\frac{v_i}{a_i}-\phi_i'(x_i)
                        +\frac{\Delta s_i}{\mu w_i}\right).
 \end{aligned}
\]
Collecting first-order terms gives
\[
  \Delta v = e + r + b_*(j+\nu) + v(l_a-j-\nu) + \mathcal{R},
\]
where products are coordinatewise and
$|\mathcal R|\le O(e^2+j^2+\nu^2+r^2)$, since
$l_a=\operatorname{diag}(a_i')e+O(e^2)$. In particular
$\mathcal N(l_a)=O(\gamma)$. We have
$N(r)=O(\gamma)$ by the solve bound and
$N(\nu\mathbf1)\le|\nu|(1+L\sqrt B)=O(\eta\gamma)$ by~\eqref{opt:4}.
Lemma~\ref{lem:opt-taylor} gives $\mathcal N(j)=O(\gamma)$, so
$\mathcal N(\mathcal R)=O(\gamma^2)$.

Replace $j$ in $b_*j$ by its linear term from~\eqref{opt:2}.
Since $\|b_*\|_\infty\le1$, this costs $O(\gamma^2)$ in $\mathcal N$.
Absorb the parameter shift and the terms multiplied by $v$ into the
error as well. We obtain
\[
\begin{aligned}
  \Delta v&=e+r+\operatorname{diag}(b_*)J\operatorname{diag}(a_i')e+\rho,\\
  \mathcal N(\rho)&=O\bigl((\gamma+\eta+C_3\epsilon)\gamma\bigr)
               =o(\alpha\gamma).
\end{aligned}
\]
In particular $\mathcal N(\Delta v)=O(\gamma)$, giving
$\|\Delta v\|_\infty=O(\gamma)$ on every draw and
$N(\mathbb E[(\Delta v)^2])=O(\gamma^2)$.

For the linear term, take expectations \emph{before} applying
Lemma~\ref{lem:opt-mixed}. As $|a_i'|,|b_{*,i}|\le1$, we get
\begin{equation}\label{opt:8}
\begin{aligned}
  N(\mathbb{E}\Delta v-g)
  &\le N(\mathbb E e+r-g)+(p+2/L)N(\mathbb E e)+\mathcal N(\rho)\\
  &\le (p+o(\alpha))\gamma
\end{aligned}
\end{equation}
by~\eqref{opt:7}. The strict gap $1-p=\alpha$ will pay for all
errors in the potential estimate.

\paragraph{One-step potential drop.}
Write $y=\psi'(v)_E$. For a vector supported on $E$ the dual norm is
$N^*(y)=\max_{N(h)\le1}y^\top h$. It measures the greatest linear
decrease attainable by a unit step. We have
$\psi'(t)=\lambda\sinh(\lambda t)$ and
$\psi''(t)\le\lambda|\psi'(t)|+\lambda^2$. Since
$\|\tilde v-v\|_{\infty,E}=O(\gamma)$ and $\lambda\gamma=o(\alpha)$,
the mean value theorem gives
$|\tilde y-y|\le O(\lambda\gamma)(|y|+\lambda\mathbf1_E)$.
\begin{claim}[Progress in the computed direction]\label{clm:computed-direction}
For the explicit direction $g$ computed from $\tilde y$, we have
\[
  y^\top g \le -(1-o(\alpha))\gamma N^*(y) + O(\lambda^2\gamma^2)|E|.
\]
\end{claim}
\begin{proof}
The approximate maximization and the comparison of norms yield
$\tilde y^\top g\le-(1-o(\alpha))\gamma N^*(\tilde y)$.
The dual norm is monotone in the absolute entries, since the unit ball
allows independent sign changes. Also $N^*(\mathbf1_E)\le |E|$.
Thus
\[
 N^*(y-\tilde y)\le O(\lambda\gamma)(N^*(y)+\lambda|E|).
\]
Use this to bound both $|N^*(\tilde y)-N^*(y)|$ and the error
$|(y-\tilde y)^\top g|\le N^*(y-\tilde y)N(g)$.
\end{proof}

Next, second-order Taylor expansion of $\psi(v_i+\Delta v_i)$ on each $i\in E$ (noting that
$\lambda\|\Delta v\|_\infty=o(1)$, so $\psi''$ changes by at most a constant factor across the
step) gives
\[
  \mathbb{E}\Psi_E^+
  \le \Psi_E + y^\top g + N^*(y)N(\mathbb{E}\Delta v-g)
      + O\!\left(N^*\bigl(\psi''(v)_E\bigr)N\bigl(\mathbb{E}[(\Delta v)^2]\bigr)\right).
\]
The linear error in~\eqref{opt:8} costs at most
$(1-\alpha+o(\alpha))\gamma N^*(y)$. Since
$\psi''(v)_E\le\lambda |y|+\lambda^2\mathbf1_E$, the quadratic error
is $O(\lambda\gamma^2)N^*(y)+O(\lambda^2\gamma^2)|E|$. As
$\lambda\gamma=o(\alpha)$, this leaves
\[
  \mathbb{E}\Psi_E^+ \le \Psi_E - \frac{1}{2}\alpha\gamma N^*(y) + O(\lambda^2\gamma^2)|E|.
\]
To express the decrease in terms of $\Psi_E$, test $N^*(y)$ with
$h=\operatorname{sign}(y)/(1+L\sqrt{n+q|E|})$. This is feasible since
$\sum_{i\in E}w_i\le n+q|E|$. Using $|\sinh t|\ge\cosh t-1$ gives
\[
  N^*(y) \ge \frac{\|y\|_1}{1+L\sqrt{n+q|E|}} \ge \frac{\lambda(\Psi_E-|E|)}{1+L\sqrt{n+q|E|}}.
\]
Substitution gives, before any new activations and using $|E|=O(n^2)$,
\begin{equation}\label{opt:9}
  \mathbb{E}\Psi_E^+
  \le \left(1 - \frac{\alpha\lambda\gamma}{2\bigl(1+L\sqrt{n+q|E|}\bigr)}\right)\Psi_E + O(n^2).
\end{equation}

\begin{claim}[Centrality through an epoch]\label{clm:epoch-centrality}
Suppose $|E|\le M$ throughout the epoch for a deterministic $M$, and the
epoch starts with $\|v\|_\infty\le\epsilon$. With high probability
$\|v\|_\infty\le C_3\epsilon$ throughout. Moreover, once all offsets are
zero, we can restore $\|v\|_\infty\le\epsilon/2$ by taking
\begin{equation}\label{opt:10}
  O\!\left(\frac{\bigl(1+L\sqrt{n+qM}\bigr)\log n}{\alpha\lambda\gamma}\right)
\end{equation}
steps at fixed $\mu$ and $\theta=0$.
\end{claim}
\begin{proof}
Condition on a valid epoch start. Set
\[
  \sigma_0 = \frac{\alpha\lambda\gamma}{2\bigl(1+L\sqrt{n+qM}\bigr)},\qquad
  C' = \max(C_0,1).
\]
Let $Z_j$ equal the potential after step $j$, including new activations,
with two stopping rules. If the explicit centrality bound first fails at
step $j$, keep $Z_j$ and set all later values to zero. For a failure of
the structural hypotheses, the size bound, a solve or a spectral approximation,
set the potential to zero starting with the failing step. We account for the
probabilities of these latter failures separately up to the first bad state.

At a valid state condition on $g$ and the successful solve before sampling
$R$. Equation~\eqref{opt:9} bounds the expectation for the old explicit
set. Setting the sum to zero on a failed draw can only reduce this
expectation. On all other draws each activated arc contributes at most
$\exp(\lambda C_0\epsilon)$, or $n^{o(1)}$ when $\theta=0$.
This bound holds even on the first step that violates explicit centrality,
as we check after Lemma~\ref{lem:opt-weight-cover}. Averaging gives
\[
  \mathbb{E}Z_{j+1} \le (1-\sigma_0)\mathbb{E}Z_j + O(n^2) + m\exp(\lambda C_0\epsilon),
\]
with the final term improving to $mn^{o(1)}$ once $\theta=0$ (and the finite-precision analysis
of Section~\ref{sec:precision} simply replaces $\sigma_0$ by $\sigma_0/2$ throughout).

Initially $Z_0\le m\cosh(\lambda\epsilon)\le mn^{C_*}$. Over at most
$n^h$ steps, even ignoring contraction, $\mathbb E Z_j=O(n^{h+3+C_* C'})$.
A first violation forces $Z_j\ge\cosh(\lambda C_3\epsilon)\ge n^{C_*C_3}/2$.
Choose $C_3>C'+2$ and then take $C_*$ sufficiently large for the desired
failure exponent. Markov's inequality and a union bound over all $j\le n^h$
give the first assertion.

Let $j_0$ be the start of recentering. Iterating the recurrence with
contraction rate $\sigma_0/2$ gives
\[
  \mathbb{E}Z_{j_0+k} \le e^{-k\sigma_0/2}O(n^{h+3+C_* C'}) + n^{h+2+o(1)}.
\]
Choose $k$ as in~\eqref{opt:10} with a sufficiently large constant to make
the first term at most one. Markov's inequality at
$\cosh(\lambda\epsilon/2)\ge n^{C_*/2}/2$ gives the second assertion
on the explicit arcs. The implicit residuals are already $o(\epsilon)$.
\end{proof}

\subsection{Why the weights are nearly constant on dense subgraphs}

Which arcs can use $q$ in the inverse barrier equation? Suppose the arcs
of a dense subgraph have comparable capacities and reduced costs on the
scale $\mu q/u_i$. We bound the largest weight on that subgraph by comparing
the energy of its arc with the energy of all the other arcs together.

\begin{lemma}[A weight bound on a dense component]\label{lem:opt-weight-cover}
Cover the implicit arcs by unweighted bipartite expanders on vertex copies,
each with minimum degree at least $k$ and conductance at least $\varphi$.
Within each expander require distinct LP arcs as edges, and identify copies
of each original vertex when forming $A$. Suppose that within each expander
the capacities $u_i$ are comparable within a constant factor, and so are
the numbers
\[
   t_i=1+\frac{|s_i|u_i}{\mu q}.
\]
If $\|v\|_\infty\le1/20$ and $qk\varphi^2\to\infty$, then
\[
  \frac{w_i}{q} - 1 = O\!\left(\frac{1}{qk\varphi^2}\right)
\]
uniformly across the implicit set.
\end{lemma}
\begin{proof}
We first compare the true and inverse barrier scales. For any interior $x$,
\[
  |\phi_i'(x)|\le a_i(x)^{-1}
       \le \frac1x+\frac1{u_i-x}
       =|\phi_i'(x)|+\frac{2}{\max(x,u_i-x)}
       \le|\phi_i'(x)|+\frac4{u_i}.
\]
Since $a_i\le u_i$, this yields
$a_i^{-1}\asymp u_i^{-1}+|s_i|/(\mu w_i)$ by
$|\phi_i'(x_i)+s_i/(\mu w_i)|\le 1/(20a_i)$.
For $\breve x_i=f_i(s_i/\mu)$ the same calculation gives
$a_i(\breve x_i)\asymp u_i/t_i$ without a centrality assumption.
Writing $\xi_i=w_i/q\ge1$ we get
\[
  a_i(x_i) \asymp \frac{u_i\xi_i}{\xi_i+t_i},\qquad
  a_i^2 w_i^{-d} \asymp q^{-d}u_i^2\,\frac{\xi_i^{2-d}}{(\xi_i+t_i)^2}.
\]
Fix one expander $F$. Let $T=\max_{i\in E(F)}\xi_i$ and choose an arc
$e=(u,v)$ attaining this maximum. Put $c'_j=a_j^2w_j^{-d}$.
For every arc $j$ of $F$, comparability of $u_i,t_i$ gives
\[
  \frac{c'_e}{c'_j}
  \le O(1)\left(\frac{T}{\xi_j}\right)^{2-d}
          \left(\frac{\xi_j+t_j}{T+t_e}\right)^2
  =O(T^{2-d}) .
\]
We need this ratio only for the arc of largest \emph{weight}.

Take any vertex potential $h$ and give every copy the potential of its
original vertex. Let $\bar h$ be the degree-weighted mean on $F$. Applying
the conductance inequality (Lemma~\ref{lem:conductance-gap}, or
\cite[Chapter~2]{Chung97}) gives
\[
\begin{aligned}
  (h_u-h_v)^2
  &\le \frac2k\sum_{z\in V(F)}\deg_F(z)(h_z-\bar h)^2\\
  &\le \frac4{k\varphi^2}\sum_{j\in E(F)}(Ah)_j^2 .
\end{aligned}
\]
Multiply by $c'_e$ and use the ratio above. The sum of energies on $F$
is at most the full energy $\sum_j c'_j(Ah)_j^2$, since its arcs are
distinct. Maximizing the fraction of the full energy on arc $e$ gives
its leverage. Thus, as $0<2-d<1$,
\[
  q(T-1) = w_e-q = \sigma_e(W^{-d/2}CA)
  \le O\!\left(\frac{T^{2-d}}{k\varphi^2}\right)
  \le O\!\left(\frac{T}{k\varphi^2}\right).
\]
Dividing by $qT$ gives $1-1/T=O(1/(qk\varphi^2))=o(1)$.
Thus $T$ is bounded and $T-1=O(1/(qk\varphi^2))$.
\end{proof}

The relative error is $o(\epsilon)$ if $qk\varphi^2\epsilon\to\infty$.
For the basic schedule, $k\ge n^{1-\delta_D-o(1)}$ with $\delta_D=0.04$
and $\varphi\ge n^{-0.001}$ suffice, since
$\delta-\delta_D-0.002-\beta>0$.

\paragraph{When to apply the lemma.}
At an epoch boundary apply Lemma~\ref{lem:opt-weight-cover} to the new
expanders before defining the offsets, using $\|v\|_\infty\le\epsilon$.
At the start of any later valid step we can apply it to the remaining
expanders since $C_3\epsilon\le1/20$. For an arc activated at the end of
that step, the bound $\|e\|_\infty=O(\gamma)$ holds on every draw. Hence
Lemma~\ref{lem:opt-mixed} gives
\[
  \|\Delta\log w\|_\infty\le4\|\Delta\log a\|_\infty=O(\gamma)=o(\epsilon).
\]
So the pre-step bound $w_i/q=1+o(\epsilon)$ still holds at activation,
even if explicit centrality fails for the first time on that step.
This is the estimate used in the stopping argument. Reapplying the lemma
at each valid state prevents the one-step errors from accumulating.

\subsection{Explicit movement and sampling counts}

Suppose $|E|\le M$ throughout $t$ steps. Since $w_i\ge q$ and
$\|g\|_w+\|r_*\|_w=O(\gamma/L)$, Cauchy--Schwarz gives
\[
   \sum_{\text{steps}}\sum_{i\in E}\max\{|g_i|,|r_{*,i}|\}
     \le\sum_{\text{steps}}\sqrt{\frac{|E|}{q}}\,
                        \bigl(\|g\|_w+\|r_*\|_w\bigr)
  \le O\!\left(\frac{t\gamma\sqrt{M/q}}{L}\right).
\]
For the Bernoulli rule with the displayed lower bound on $p_i$ taken
as equality, $\sum_{i\in E}w_i\le n+qM$ now bounds the sum of the
conditional expected sample counts by
\[
  O\!\left(\frac{t(n+qM)L^2\log n}{\epsilon^2}+\frac{Ft\sqrt{M/q}}L\right).
\]
Section~\ref{sec:explicit} implements a rule with larger probabilities
and proves the same bound up to subpolynomial factors. A lower bound on
individual probabilities alone would not control the number of samples.

\begin{claim}[Accumulated sample counts]\label{clm:sample-counts}
For either rule, with high probability the total sample count is at
most $e-1$ times the sum of its conditional means plus $O(\log n)$.
\end{claim}
\begin{proof}
If $Z_j$ counts the samples at step
$j$ and $b_j$ is its mean given the pre-sampling history $\mathcal F_{j-1}$,
conditional independence gives
\[
 \mathbb E[\exp(Z_j)\mid\mathcal F_{j-1}]
     =\prod_i(1-p_i+p_i e)\le\exp((e-1)b_j).
\]
Iterating yields $\mathbb E\exp(\sum_j(Z_j-(e-1)b_j))\le1$.
Markov's inequality gives the claim even for adaptive histories.
\end{proof}

\subsection{Epoch budget}

Let $B_0=C_6n^{1+\delta}\ge B$. We use $P_0=\lceil n^\kappa\rceil$
epochs, where $2\kappa<\delta$. The combinatorial bound we need from
Theorem~\ref{thm:dense-interface} and~\eqref{eq:dense-prefix} is that
after every prefix of $t$ steps in an epoch,
\begin{equation}\label{opt:12}
  |E| \le C_7 n^{2-2\kappa} + \frac{n^\chi(\gamma t)^2}{q},\qquad
  0 < \chi < \frac{\beta}{2}.
\end{equation}
The first term covers both the initial remainder and all deletions
charged to discrepancies between sampled and true degrees. The second
pays for motion. At step $j$ let $h^{(j)}$ have entries
$(\tilde a_i/q)\Delta(s_i/\mu)$ on currently implicit arcs and zero
elsewhere. By~\eqref{opt:4} and~\eqref{opt:5} its $w$-norm is
$O(\gamma/L)$. Since $w_i\ge q$,
\[
     t\sum_{j=1}^t\|h^{(j)}\|_2^2=O(t^2\gamma^2/(qL^2)).
\]
Section~\ref{sec:smooth} relates these increments to the differences
of vertex labels. Lemma~\ref{lem:dense-energy} charges removals to
this bound up to $n^{o(1)}$ factors, absorbed by $n^\chi$.

\begin{theorem}[Hybrid path following]\label{prop:hybrid}
Use the updates and approximation guarantees above, and suppose the two structural guarantees
on implicit edges and~\eqref{opt:12} hold at all prefixes of each epoch. Start at a feasible
midpoint with $\|v\|_\infty\le\epsilon$, requiring zero slack on the initially implicit edges.
For any prescribed polynomial ratio $\mu_{\mathrm{start}}/\mu_{\mathrm{end}}\ge 1$, the method
reaches $\mu_{\mathrm{end}}$ in $\widetilde{O}(n^{(1+\delta)/2+\beta})$ steps with high
probability. Throughout, it maintains
\[
  0 < x < u,\qquad
  s = c-Az,\qquad
  \|A^\top x-b\|_{H^{-1}} \le \frac{\eta\gamma}{L},\qquad
  \|v\|_\infty \le C_3\epsilon.
\]
At every epoch end, $\|v\|_\infty\le\epsilon$. The explicit set size stays below $M=\lceil
n^{2-2\kappa+2\chi}\rceil$.
\end{theorem}
\begin{proof}
Divide $\log(\mu_{\mathrm{start}}/\mu_{\mathrm{end}})=O(\log n)$ evenly
among the $P_0$ epochs. In each epoch use the following schedule, taking
the least sufficient number of equal increments in the first two phases
and padding with zero changes if needed.
\begin{enumerate}
\item Remove offsets from $\theta=1$ to $\theta=0$ at fixed $\mu$ according to~\eqref{opt:4},
budgeting up to $M$ previously explicit arcs for $|U_{\mathrm{start}}|$.
\item Reduce $\mu$ across its assigned $1/P_0$ share of the log-range according
to~\eqref{opt:4} with $B$ replaced by $B_0=C_6 n^{1+\delta}$.
\item Run the zero-offset recentering steps~\eqref{opt:10} at fixed $\mu$ and $\theta=0$.
\end{enumerate}

Since $2\kappa<\delta$, we have $qM=\Theta(n^{1+\delta-2\kappa+2\chi})\gg n$.
Summing the three step counts from~\eqref{opt:4} and~\eqref{opt:10}
and using $\lambda=C_*\log n/\epsilon$ gives
\[
\begin{aligned}
  \gamma t
  &\le \operatorname{polylog}(n)\left(\frac{\sqrt{B_0}}{P_0} + \epsilon\bigl(1+\sqrt{n+qM}\bigr)\right)\\
  &\le \operatorname{polylog}(n)\left(n^{(1+\delta)/2-\kappa} + \epsilon n^{(1+\delta)/2-\kappa+\chi}\right)\\
  &\le \operatorname{polylog}(n)\,n^{(1+\delta)/2-\kappa},
\end{aligned}
\]
where the final inequality uses $\epsilon n^\chi=n^{-\beta+\chi}=o(1)$ (as $0<\chi<\beta/2$).
Substituting this bound into~\eqref{opt:12} yields
\[
\begin{aligned}
  |E| &\le C_7 n^{2-2\kappa} + \operatorname{polylog}(n)\,n^{\chi+(1+\delta)-2\kappa+(1-\delta)}\\
      &= C_7 n^{2-2\kappa} + \operatorname{polylog}(n)\,n^{2-2\kappa+\chi} < M
\end{aligned}
\]
for sufficiently large $n$, since $\chi>0$. This holds at every prefix,
so the first violation of the budget cannot occur. Initially all offsets
vanish. At each subsequent epoch boundary at most $M$ previously explicit
arcs can acquire nonzero offsets, as budgeted in phase~1.

The feasibility estimate and the preceding centrality claim apply
inductively in each epoch. A union bound over epochs gives the required
high-probability guarantee. Multiplying the per-epoch count
$\widetilde O(n^{(1+\delta)/2-\kappa}/\gamma)$ by $P_0$ gives
\[
  \widetilde{O}\bigl(n^{(1+\delta)/2+\beta}\bigr).\qedhere
\]
\end{proof}

The gap between $\chi$ and $2\chi$ in this argument absorbs any
polylogarithmic losses in~\eqref{opt:12}. Substituting the total step
count, $q=n^{-1+\delta}$, $\epsilon=n^{-\beta}$ and the bound on $M$
in the sample estimate above gives, for fixed $F\ge1$,
\[
  \widetilde{O}\bigl(n^{3(1+\delta)/2+3\beta} + n^{2-\kappa+\chi+\beta}\bigr)
\]
explicit correction samples with high probability. The implementation
in Section~\ref{sec:explicit} has the same bound up to logarithmic factors. With $\delta=0.05$, $\kappa=0.019$, $\beta=0.000004$ and
$\chi=\beta/4$, the exponents are $1.575012$ and $1.981005$,
respectively. Sections~\ref{sec:weights}--\ref{sec:assembly} account
for the cost of the implementation.

%% file: sections/04-expanders.tex
\section{Pruning and partitioning expanders}\label{sec:expanders}

Deleting a few edges of an expander can isolate a vertex. More subtly,
a surviving vertex can lose almost all its neighbors even when the new
graph still has high conductance. A single edge has conductance one,
whatever the original degrees of its two endpoints. To pay for a
vertex using the edges it still has, we need a guarantee in terms of
the degrees it \emph{used to have}.

We measure expansion with the original degrees as in
Definition~\ref{def:expansion}.

We give the graph routines we need from the pruning and decomposition
method of Saranurak and Wang~\cite{SW19}. One elementary flow calculation
will do two jobs. It repairs an expander after deletions and removes
a sparse boundary at the end of a partitioning algorithm.

\subsection{How to trim a boundary}

Imagine injecting mass at vertices that have lost neighbors. Vertex
$v$ can absorb $d(v)$ units. If some region has too much mass to route
out through its boundary, we remove the region. The important part is
to pay for the \emph{new} boundary created by this removal. We use
a height limit in the preflow method of Goldberg and Tarjan~\cite{GT88}.

\begin{lemma}[Trimming by a preflow]\label{lem:preflow}
Let $F$ be an undirected graph, let $d(v)\ge\max\{1,d_F(v)\}$ be
integers, put $N=d(V(F))$, and give each edge an integer capacity
$C\ge1$. Inject nonnegative integer amounts at the vertices, at most
$2Cd(v)$ in total at any $v$. Write $b(v)$ for the amount injected
there, $b(S)=\sum_{v\in S}b(v)$ and $\Delta=\sum_v b(v)$.
Injections can arrive online.

In total time $O(NC^2\log(2N))$ plus the input time, we can maintain
a growing set $P$ of removed vertices. For $U=V(F)\setminus P$ we have
\begin{align}
 \tfrac12 d(P)+b(U)+C|E(P,U)|&\le\Delta,\label{eq:trim-budget}\\
 b(S)+C|E(S,P)|&\le d(S)+C|E(S,U\setminus S)|
                   \qquad(S\subseteq U).\label{eq:trim-cut}
\end{align}
Here and below the integer parameters are polynomially bounded.
\end{lemma}
\begin{proof}
Initially $P$ is empty. Keep an antisymmetric flow $f(v,w)=-f(w,v)$
of magnitude at most $C$ on the edges of $F[U]$, treating parallel
edges separately. The amount held at a surviving vertex is
\[
     r(v)=b(v)+C|E(\{v\},P)|-\sum_{w\in U:\,vw\in E}f(v,w).
\]
Thus each edge to a removed vertex supplies $C$ extra units. Initially
all flows and heights $\ell(v)$ are zero. We maintain
\[
 r(v)\ge0,\qquad
 \ell(v)>0\ \Longrightarrow\ r(v)\ge d(v),\qquad
 f(v,w)<C\ \Longrightarrow\ \ell(v)\le\ell(w)+1.
\]
A vertex with $r(v)>d(v)$ has excess. Push as much of this excess as
possible to a neighbor one level lower with $f(v,w)<C$, respecting
capacity. If there is no such neighbor, raise the height by one,
up to $H=4C\lceil\log_2(2N)\rceil+1$. These rules preserve all three
invariants. In particular raising the height is allowed because all
neighbors reachable by residual edges are then at least as high.
At a state without excess, summing $r(v)\le d(v)$ over $S$ and
canceling internal flows proves~\eqref{eq:trim-cut}.

Suppose an excess vertex at height $H$ cannot push. Let
$M_i=d(\{v\in U:\ell(v)\ge i\})$. Since $1\le M_H\le M_1\le N$,
some $2\le i\le H$ satisfies
\[
                    M_{i-1}-M_i\le M_i/(4C).
\]
Otherwise $M_1\ge(1+1/(4C))^{H-1}>N$, since
$(1+1/(4C))^{4C}\ge2$. Remove all vertices of height
at least $i$. Their mass is at least $M_i$. On a crossing edge from
a removed $u$ to a survivor $w$ the latter's mass increases by
$C-f(u,w)\in[0,2C]$. If this is positive then the height inequality
forces $\ell(w)=i-1$. The total increase is therefore at most
$2C(M_{i-1}-M_i)\le M_i/2$. This preserves the invariants and
decreases the mass on $U$ by at least $M_i/2$. Since the mass on $U$
is $b(U)+C|E(P,U)|$, this proves~\eqref{eq:trim-budget} after every
removal. Injections at already removed vertices can be ignored.
After each injection we continue until there is no excess.

For the running time, every push lowers $\sum_{v\in U}r(v)\ell(v)$
by at least one. At all times $r(v)\le4Cd(v)$, and the total amount
added by injections and new boundaries is at most $4CN$. Thus all
height increases and mass additions raise this nonnegative sum by
$O(CNH)$ in total. This bounds the number of pushes. Keep a list
of excess vertices and a scan pointer for each adjacency list.
At a fixed height, a skipped neighbor can only rise. A saturated
edge can regain residual capacity only by receiving a push from a
higher neighbor. Thus each failed test advances the pointer until
the next height increase. Scans beyond the pushes cost $O(NH)$ in
total. Lists and volumes by height find a level in $O(H)$ per removal,
and we scan each removed vertex and its incident edges once.
This proves the bound.
\end{proof}

\begin{lemma}[Pruning after edge deletions]\label{lem:unweighted-prune}
Let $F$ have $m_F\ge1$ edges, no isolated vertices and conductance at
least $\psi$, a reciprocal power of two. For every prefix of
$j\le\psi m_F/100$ adaptive edge deletions one can deterministically
maintain an increasing set $P_j$ of original volume at most $16j/\psi$.
The undeleted edges on $V(F)\setminus P_j$ have expansion at least
$\psi/4$ with respect to the original degrees. The total time is
$O(m_F\psi^{-2}\log(2+m_F))$.
\end{lemma}
\begin{proof}
Use the trimming lemma with $d=d_F$ and $C=2/\psi$. Keep even the
deleted edges in the auxiliary graph. For each deletion inject $2C$
at each endpoint. This respects the injection limits, and
\eqref{eq:trim-budget} gives $d(P_j)\le8Cj$.

Consider the side $S$ of a survivor cut with smaller original volume
$v=d(S)$. Let $x$ count edges from $S$ to $P_j$, and let $d_0$ and
$y$ count deleted and undeleted edges crossing the survivor cut.
Since $v\le m_F$, original expansion gives $\psi v\le x+d_0+y$.
Inequality~\eqref{eq:trim-cut} gives
\[
        Cx+2Cd_0\le v+C(d_0+y).
\]
The factor two pays for the use of deleted edges in the auxiliary
graph. Combining the bounds gives $\psi v\le v/C+2y$, as required.
\end{proof}

\subsection{Finding the parts}

The partition must control the number of edges between different parts.
Simply cutting whenever expansion fails gives a useful counting
argument but leaves a computational question. How do we find a sparse
cut quickly, or certify that no such cut is needed? We use the cut--matching
game of Khandekar, Rao and Vazirani~\cite{KRV09} in the form developed
for expander decomposition in~\cite[Appendix~B]{SW19}.
A matching averages pairs of labels. A cut that obstructs the
matching can be removed cheaply. If the labels mix, the paths of the
matchings certify expansion.

\begin{lemma}[Partition with original volumes]\label{lem:dense-strong}
Let $G_0$ be a simple undirected graph with $m$ edges, at most $2n$
vertices and no isolated vertices. Take
\[
 C\in\left\{2^{\lceil\sqrt{\log_2 n}\rceil},
             2^{\lceil6\log_2\lceil\log_2(n+2)\rceil\rceil}\right\},
 \qquad \phi=1/C,\qquad \phi_*=\phi^2/32.
\]
In $m C^{O(1)}\log^{O(1)}n$ time, with high probability we can partition
the vertices so that at most $O(\phi\log^3 n)m$ edges cross between
parts. Each part has internal expansion at least $\phi_*$ with respect
to the original degrees in $G_0$.
\end{lemma}
\begin{proof}
Keep the weights $d(v)=d_{G_0}(v)$ fixed throughout the recursion.
In a call on $P$ put $N=d(P)$ and give $v$ exactly $d(v)$ distinct
tokens. Our goal is to divide $P$ into two substantial pieces or
finish one part of volume at least $N/2$. When $N\le32$, return the
connected components of $G_0[P]$. Each nontrivial cut in a component
has at least one crossing and smaller volume at most $16$.

For $N>32$ start with $A=P$ active and $R=P\setminus A$ empty.
Run up to $B=K\lceil\log_2 n\rceil^2$ rounds for a sufficiently
large integer constant $K$. Move vertices from $A$ to $R$ as specified below.
If $d(R)\ge N/(64B)$ at the end of any round, stop and recurse
on $A$ and $R$. At the start of each round there are therefore
$|I|=d(A)>N(1-1/(64B))$ active tokens $I$.

\paragraph{What to mix.}
Give each token $e$ a probability distribution $F_e$ on the original
tokens. Initially its entire mass is at $e$. Matching two tokens
replaces both distributions by their average. The rows of the
resulting matrix $F$ still sum to one, and so do its columns.
Removed tokens keep their rows. For the active rows measure
\[
  \mu=\frac1{|I|}\sum_{e\in I}F_e,\qquad
  \Psi=\sum_{e\in I}\|F_e-\mu\|_2^2 .
\]
If all active distributions are close to $\mu$, no small set of
active tokens can have received its mass only from itself.

\paragraph{Choosing the two sides of a matching.}
We never form the matrix $F$. Assign independent random signs $r_f$
to all original tokens, and replay the earlier matchings on these
numbers to get $u_e=F_e r$. Put $\bar u=\mu r$ and
$V=\sum_{e\in I}(u_e-\bar u)^2$. Try $O(\log n)$ fresh sign vectors
and keep one with largest $V$. With high probability,
\begin{equation}\label{eq:mix-projection}
 V\ge\Psi/2,\qquad
 |u_e-u_f|^2\le L\|F_e-F_f\|_2^2,\qquad
 |u_e-\bar u|^2\le L\|F_e-\mu\|_2^2
\end{equation}
for every active pair, where $L=O(\log n)$. Indeed, expanding the
second and fourth powers and cancelling terms with odd multiplicity
gives $\mathbb E(x^\top r)^2=\|x\|_2^2$ and
$\mathbb E(x^\top r)^4\le3\|x\|_2^4$. Thus $\mathbb EV=\Psi$ and
$\mathbb EV^2\le3\Psi^2$ by Cauchy--Schwarz. The contribution of
$V\ge\Psi/2$ to its expectation is at least $\Psi/2$, so another
Cauchy--Schwarz gives probability at least $1/12$ when $\Psi>0$.
For the upper bounds,
$\mathbb E\exp(t x^\top r)=\prod_f\cosh(tx_f)\le
\exp(t^2\|x\|_2^2/2)$ by comparing series using $(2j)!\ge 2^j j!$.
Markov's inequality with
$t=\sqrt L/\|x\|_2$ for $x\ne0$, applied to both signs, gives
$\Pr[|x^\top r|>\sqrt L\|x\|_2]\le2\exp(-L/2)$.
Take a union bound over pairs, deviations from the mean and trials.
If $V=0$, we may finish the mixing rounds.

Take a median $z$ of the active $u_e$ and score each token by
\[
                 w_e=\min\{(u_e-z)^2,(u_e-\bar u)^2\}.
\]
The two distances allow us to make progress whether the token is
matched or removed. To see that the scores add to at least $V/2$,
reflect signs if needed so $a=\bar u-z\ge0$. With $x_e=u_e-z$ we have
$w_e=x_e^2$ for $x_e\le0$, and $w_e\ge x_e^2/2-a^2$ otherwise.
At most $|I|/2$ entries are positive, whence
\[
           \sum_{e\in I}w_e
             \ge\tfrac12\left(\sum_e x_e^2-|I|a^2\right)=V/2 .
\]
Choose the strict side of $z$ of larger total score. Its
$\lfloor |I|/8\rfloor$ highest scores, or the whole side if smaller,
specify the source tokens. They capture at least $V/32$ total score,
since we take at least one eighth of the chosen side and its total
score is at least $V/4$.
Use all tokens on the opposite weak side as targets. There are at
least $|I|/2$ of them.

\paragraph{Routing or cutting.}
Replace each edge of $G_0[A]$ by $C$ unit arcs in each direction.
Attach one unit arc per source token from a supersource and one per
target token to a supersink. Starting with zero flow, compute residual
distances from the supersource by breadth-first search. Stop if the
supersink is unreachable or its distance exceeds
$h=C\lceil\log_2(2N)\rceil+2$.

Otherwise use only residual arcs that advance one level. Repeatedly
find a path to the supersink by depth-first search and send one unit
along it. Each successful path exhausts all its arcs. The new reverse
arcs go down one level, so we can discard each failed arc for the rest
of this phase. When no path remains in the level graph, every residual
path to the supersink is strictly longer than the old distance.
Recompute the distances and repeat. There are at most $h$ phases of
$O(CN)$ work each.

Cancel opposite flows. In a copy of the used arcs identify the two
terminals. Every vertex now has equally many used arcs entering and
leaving it. Follow unused
arcs and splice closed walks to form directed Euler tours in linear
time. Split the tours at the identified vertex.
The resulting walks between source and target tokens give a partial
matching with at most $C$ walks on each edge.

If a source is unmatched, return to the residual network. Let $S_i$ be
the vertices of $A$ at distance at most $i$ from the supersource. Since
$1\le d(S_1)\le d(S_h)\le N$, some $1\le i\le h-2$ satisfies
$d(S_{i+1})\le(1+1/C)d(S_i)$, since $(1+1/C)^C\ge2$.
Put $S=S_i$. It contains all unmatched sources and no unmatched
targets, so at least $3|I|/8$ tokens remain outside $S$.
An edge leaving $S$ with net flow less
than $C$ leads to $S_{i+1}\setminus S_i$. At most $d(S)/C$ edges
do so, and each can bring at most $C$ units back in. Net flow leaving
$S$ is at most $d(S)$, so at most $2d(S)/C$ further edges leave
$S$. This proves
\[
                |E_{G_0}(S,A\setminus S)|\le3d(S)/C.
\]
If all sources are matched use $S=\varnothing$. Average the rows of
all matched pairs, then move $S$ to $R$. Throughout the rounds,
$|E_{G_0}(R,A)|\le3d(R)/C$.

\paragraph{Why the rounds certify expansion.}
For a matched source $e$ with target $f$ the decrease in squared
distance to the old mean from averaging is
$\|F_e-F_f\|_2^2/2\ge w_e/(2L)$ by~\eqref{eq:mix-projection}.
An unmatched source leaves the active set, saving at least $w_e/L$.
Recomputing the mean only decreases the sum. Thus $\Psi$ contracts
by a factor at most $1-1/(128L)$. Starting at $\Psi\le N$, if there
was no early split we finish with $\Psi\le1/16$, since
$N\le 4n^2$ and we took $B$ of order $\log^2 n$.

Fix $S\subseteq A$ with $d(S)\le d(A)/2$, and let $J$ be its tokens.
Color the initial mass of these tokens red. The red fraction at token
$e$ is $F_e(J)=\sum_{f\in J}F_{ef}$. The final average over active
tokens satisfies $\mu(J)\le |J|/|I|\le1/2$ because there are only
$|J|$ red units in all. Apply Cauchy--Schwarz to the $|J|^2$ entries
$F_{ef}-\mu_f$ with $e,f\in J$ to get
\[
        \sum_{e\in J} F_e(J)\le |J|\mu(J)+|J|\sqrt{\Psi}\le 3|J|/4 .
\]
Thus at least $|J|/4$ red units have left $J$. Only a matched pair
across the cut can decrease the red mass in $J$, by at most $1/2$.
Each such pair uses a walk crossing the cut in $G_0[P]$, and each
edge carries at most $C$ walks per round. Consequently
\[
             |E_{G_0}(S,P\setminus S)|\ge\xi d(S),
             \qquad \xi=1/(2BC).
\]

\paragraph{Trimming the boundary.}
This last inequality counts edges to $R$. To obtain expansion entirely
inside a part, apply the trimming lemma on $G_0[A]$ with capacity
$C'=2/\xi=4BC$ and inject $C'$ at the active endpoint of each edge
to $R$. The total is at most $12B d(R)$. By~\eqref{eq:trim-budget}
the extra volume removed is at most $24B d(R)$ and the final
boundary has at most $3d(R)/C$ edges. Since $d(R)<N/(64B)$,
the survivors $U$ have $d(U)>N/2$.

For $S\subset U$ with $d(S)\le d(U)/2$ put
$x=|E_{G_0}(S,P\setminus U)|$ and $y=|E_{G_0}(S,U\setminus S)|$.
We just proved $x+y\ge\xi d(S)$, and~\eqref{eq:trim-cut} gives
$C'x\le d(S)+C'y$. Hence $y\ge(\xi/4)d(S)\ge\phi_*d(S)$
since $C\ge B$ for large $n$. Output $U$ and recurse on $P\setminus U$
if nonempty.

\paragraph{Cost and recursion.}
At an early split both children have volume at least $N/(64B)$.
After a completed part the residual child has volume less than $N/2$.
Thus the depth is $O(B\log n)$. At each depth the sum of call
volumes is at most $2m$, and a call cuts at most $3N/C$ edges.
This proves the claimed crossing bound. Each call uses
$NC^{O(1)}\log^{O(1)} n$ work. In particular, replaying $B$ rounds of
averages requires at most $B$ fractional bits and $O(BN)$ scalar
operations per sign vector. Multiply by $|I|$ when comparing with the
mean, so all comparisons use $\log^{O(1)}n$ bits. A union bound over
the polynomially many conditional trials proves the probability claim.
\end{proof}

\subsection{An edge partition under insertions and deletions}

We will sample explicit arcs by looking at the lists incident to each
vertex of each expander. The relevant size of the partition is therefore
the number of times we encounter a vertex over all these lists.
We adapt the dynamic expander decomposition of Bernstein et al.%
~\cite[Theorem~4.3]{BBG20}, also used in~\cite[Lemma~5.3]{BLN20}.

\begin{lemma}[Dynamic edge partition]\label{lem:dynamic-edge-partition}
Starting from an empty simple graph on at most $2n$ vertices, we can
partition its current edges into nonempty graphs of conductance
$(\log n)^{-O(1)}$. The sum of their numbers of incident vertices is
$O(n\log^2 n)$. Insertions and deletions take amortized
$\log^{O(1)}n$ time, including reporting every change in the part of
a live edge. These bounds hold with high probability for any adaptive
sequence of polynomial length.
\end{lemma}
\begin{proof}
First build a static partition of $m$ edges. Use the second choice of
$C$ in Lemma~\ref{lem:dense-strong}, with the global value of $n$.
The fraction of crossing edges is $O(\log^3 n/C)\le1/2$.
Keep the nonempty internal graphs and repeat on the crossing edges.
There are $O(\log n)$ layers of disjoint vertex sets. The total
vertex count is $O(n\log n)$, and every graph has conductance at
least $\psi=1/(32C^2)$. Form each vertex list from its incident
edges, dropping isolated vertices, so the work is
$m\log^{O(1)} n$ even on a sparse input.

Store insertion records in blocks, at most one of each power-of-two
size. An insertion creates a singleton. Merge equal sizes as in a
binary counter, rebuilding the static partition on the live edges of
the final block. A deleted record stays as an empty slot for counting
the block size. In any polynomial sequence, each record participates
in $O(\log n)$ rebuilds.

Between rebuilds, handle an external deletion in its current part $F$
by Lemma~\ref{lem:unweighted-prune}. Write $m_0$ for the size of $F$
at construction. When a vertex is pruned, scan its original adjacency
list and collect its still live edges for reinsertion. If a deletion
brings the count above $\psi m_0/100$, dissolve the entire part and
collect all surviving edges. In either case deactivate their old
records before processing the collected insertions.

After $j$ external deletions in a part, at most $16j/\psi$ edges
have been collected by pruning, or $O(j/\psi)$ including a dissolution.
Reinsertion creates no external deletion. Thus $I$ insertions and $D$
deletions create at most $I+O(D/\psi)$ records in total. This pays for
all rebuilds, pruning and changes of membership. There are $O(\log n)$
blocks, each with at most its initial $O(n\log n)$ incidences of
vertices in parts. Rebuilds use fresh randomness after the live edges
are fixed. The record bound gives only polynomially many calls before
a first failure, so a union bound suffices.
\end{proof}

%% file: sections/05-dense-rectangles.tex
\section{Maintaining dense rectangles}\label{sec:dense}

At the start of an epoch the potentials decide which arcs have
comparable scales. Each request can make different choices, even
though the underlying graph is the same. We need to find expanding
regions in all these graphs without scanning the arcs of each.
We also need to tell when a region is no longer suitable.

\begin{definition}[Rectangle]\label{def:rectangle}
For a shared zero-one matrix $A$ and lists $X,Y\subseteq[n]$, the
rectangle $(A,X,Y)$ is the bipartite graph whose edges are the pairs
$uv\in X\times Y$ with $A_{uv}=1$. We take disjoint left and right
copies of the vertices. A subrectangle restricts the two lists.
Here $A$ denotes an adjacency matrix, local to this section.
\end{definition}

One way such lists arise is the comparison $b(u)<c(v)$ of two
integer labels. Group the pairs by the common binary prefix and
the first bit at which the labels differ. For each prefix put the
left vertices with next bit zero on one list and the right vertices
with next bit one on the other. Every qualifying pair occurs exactly
once. Equality uses the whole label as key. For $O(\log n)$-bit
labels this copies each vertex $O(\log n)$ times. A constant number
of comparisons can be combined by refining the lists successively.
Sorting the keys suffices to construct the nonempty lists.

We use the parameters of the basic algorithm here. Section~\ref{sec:wide}
checks the same inequalities for the other choices. Put
\[
 \begin{gathered}
 \kappa=0.019,\qquad \delta=0.05,\qquad \delta_D=0.04,\qquad
 \beta=0.000004,\qquad \chi=\beta/4,\\
 q=n^{-1+\delta},\qquad D=\lceil n^{1-\delta_D}\rceil,\qquad
 T=n^{(1+\delta)/2+\beta}=n^{0.525004}.
 \end{gathered}
\]
Integer sizes and dyadic probabilities can be rounded within constant
factors. We state the guarantee before describing the implementation.

\begin{theorem}[Dense rectangle maintenance]\label{thm:dense-interface}
Consider at most $n^2$ requests. In each of $n^{\kappa+o(1)}$ epochs,
the arcs of each request are given as an edge-disjoint union of
rectangles from $n^{o(1)}$ shared matrices. In one request the sum
of the list sizes is $n^{1+o(1)}$. There are at most
$T_{\rm ep}=T n^{-\kappa+o(1)}$ steps in an epoch.
With high probability the following guarantees hold simultaneously.
\begin{enumerate}
\item At the start of an epoch, list at most $n^{2-\delta_D+o(1)}$
remainder edges per request. Partition the rest into at most
$n^{\delta_D+o(1)}$ induced subrectangles of the input rectangles.
Their total list size is $n^{1+o(1)}$, their minimum degree is at least
$D$, and each has conductance $n^{-o(1)}$.

\item Give each retained rectangle $R$ a scale $s_R>0$. At step $i$,
receive increments $z_i(v)$ on its surviving vertex copies.
Let $G_{R,i}$ be the induced graph of survivors just before the step.
Suppose that in each request
\begin{equation}\label{eq:dense-energy}
  q E_i\le n^{-2\beta+o(1)},\qquad
  E_i=\sum_R\sum_{uv\in E(G_{R,i})}
      \min\left\{1,\frac{(z_i(u)-z_i(v))^2}{s_R^2}\right\}.
\end{equation}
For any fixed $0<\tau\le1$, we can delete vertices and list all newly
removed edges immediately so that each edge $uv$ surviving step $t$
satisfies
\[
             \left|\sum_{i=1}^t(z_i(u)-z_i(v))\right|<2\tau s_R.
\]
Every nonempty surviving graph still has conductance $n^{-o(1)}$,
and each surviving vertex keeps at least an $n^{-o(1)}$ fraction
of its original degree in $R$.

\item Per request and epoch, the total number of edges listed is
$n^{2-2\kappa+o(1)}$ or less, with the prefix bound
\eqref{eq:dense-prefix} below. The total work for all requests
and epochs is at most $n^{3.9985+2\chi+o(1)}=n^{3.998502+o(1)}$.
\end{enumerate}
The lists in a new epoch and the increments in each step can depend
on all earlier outputs. The bound assumes polynomially bounded
dyadic increments and threshold comparisons on an inverse-polynomial
grid. It excludes the cost of producing the increments.
\end{theorem}

\subsection{Which facts about a sample survive adaptive choices?}

At a sampling stage give each shared matrix a fresh mask of independent
Bernoulli bits with probability $p=\Theta(n^{-0.7})$. Retain an edge
if its bit is one. We can generate all masks in $n^{2+o(1)}$ time.
With high probability a mask contains $O(n^2p)$ ones. A rectangle
therefore yields its sample in $n^{1.3+o(1)}$ work by testing the
listed positions against its two vertex sets and the matrix.
Requests sharing a mask need no independence from each other.

For one fixed graph $G$ and its sample $H$, a \emph{test} assigns a
multiplicity in $\{0,1,2\}$ to each edge. Write $g(F),h(F)$ for the
resulting counts in $G,H$. For any predetermined family with at most
$\exp(O(n\log n))$ tests, with high probability every test satisfies
\begin{equation}\label{eq:dense-concentration}
   \tfrac12 p\,g(F)-M_{\rm cut}\le h(F)\le2p\,g(F)+M_{\rm cut},
   \qquad M_{\rm cut}=C_{\rm cut} n\log n .
\end{equation}
Indeed $X=h(F)/2$ is a sum of independent variables in $[0,1]$,
with mean $\mu=p\,g(F)/2$. For $0\le x\le1$ convexity gives
$e^{\pm x}\le1+(e^{\pm1}-1)x$. Multiply the resulting expectation
bounds, using $1+y\le e^y$, to get
\[
             \mathbb E e^{\pm X}\le \exp((e^{\pm1}-1)\mu).
\]
Since $e-1<2$ and $1-e^{-1}>1/2$, Markov's inequality bounds each
tail in~\eqref{eq:dense-concentration} by $\exp(-M_{\rm cut}/2)$.
Choose $C_{\rm cut}$ large enough for the union bound.
This covers cuts and volumes of arbitrary induced subgraphs,
edges touching a specified set and crossings of any vertex partition.
We may choose which of these tests to use \emph{after} seeing $H$.

One further test counts degrees at different times. For a marked set
$B$ let $U_v$ be the surviving vertices when $v\in B$ was marked.
Write $g(v,U_v)$ and $h(v,U_v)$ for the true and sample degrees into
$U_v$. If the sets decrease over time, then
\begin{equation}\label{eq:dense-exception}
           \sum_{v\in B}h(v,U_v)
           \le 2p\sum_{v\in B}g(v,U_v)+M_{\rm cut}.
\end{equation}
Indeed, each edge is counted at most once from each endpoint. Record
each vertex's deletion rank, and the rank of the set in which it was
marked or a symbol for no mark. Include initial and final membership.
There are at most $2n$ strict decreases, so $O(n\log n)$ bits describe
the entire test. We pay the additive error once for all marks, even
when they depend on the sample.

\subsection{The initial partition}

We keep the sample used to find a part and prune that same sample
throughout the epoch. The following lemma constructs candidate parts.
The next lemma gives a single deletion rule that certifies their
true degrees both at the start and later.

Put
\[
 \phi=2^{-\lceil\sqrt{\log_2 n}\rceil},\qquad
 \psi=\phi^2/32,\qquad J=\lceil2\sqrt{\log_2 n}\rceil .
\]

\begin{lemma}[Partition into candidate rectangles]\label{lem:dense-decompose}
With high probability, in $n^{3.43+o(1)}$ time per epoch over all
requests, we can partition the edges of each request into the
following subrectangles.
\begin{itemize}
\item A remainder of at most $n^{2-\delta_D+o(1)}$ edges.
\item At most $n^{\delta_D+o(1)}$ candidates, each with at least $D$
vertices. Within each candidate we obtain the true degrees and a sample
with conductance at least $\psi$ and minimum degree at least $32pD/\psi$.
\end{itemize}
All subrectangles are represented by vertex lists, with total length
$n^{1+o(1)}$ per request. The sample obeys~\eqref{eq:dense-concentration}
and~\eqref{eq:dense-exception} for the tests above.
\end{lemma}
\begin{proof}
Process the input rectangles for $J$ levels. Only edges between
different parts of a partition continue to the next level. At a given
level draw fresh shared masks after the input rectangles are fixed.

\paragraph{Peeling and partitioning.}
A rectangle with a side shorter than $D$ contributes at most
$D(|X|+|Y|)$ edges. Send it directly to the remainder. For any
other rectangle $G$, form the sample $H$ and repeatedly peel
vertices of current sample degree below $32pD/\psi^2$. Each sample
edge lost is charged at most once, to its first peeled endpoint.
By~\eqref{eq:dense-concentration} the true number of edges lost is
\[
           O\bigl(|V(G)|D/\psi^2+M_{\rm cut}/p\bigr).
\]
These edges form two disjoint rectangles. Take the peeled vertices on
the left against the entire right list, then the unpeeled left list
against the peeled vertices on the right.

Partition the unpeeled sample by Lemma~\ref{lem:dense-strong}.
Apply~\eqref{eq:dense-concentration} to the full edge set and to
the crossing edges of this partition. The true crossing count is at most
\begin{equation}\label{eq:dense-cross}
            O(\phi\log^3 n)|E(G)|+O(M_{\rm cut}/p).
\end{equation}
Use the first differing bit of the two class numbers to express the
crossings as disjoint rectangles for the next level, copying each
vertex only $O(\log n)$ times. At the last level send them directly
to the remainder.

Send the internal edges of every part of fewer than $D$ vertices
directly to the remainder. This costs at most $D$ edges per vertex.
Keep each larger part $W$ as a candidate. Inside $W$ the sample
has expansion at least $\psi$ with respect to the degrees in the
unpeeled sample. Both sides of every singleton cut have unpeeled
volume at least $32pD/\psi^2$. Thus every vertex has at least
$32pD/\psi$ sample neighbors inside $W$. The conductance bound
follows since internal degrees can only be smaller than the unpeeled degrees. All the required tests on
this candidate are among the tests on its parent.

\paragraph{Size and implementation.}
Because $(O(\log n))^J=n^{o(1)}$, all lists together have size
$n^{1+o(1)}$ per request. There are at most $n^{\delta_D+o(1)}$
parents of size at least $D$, and as many candidates. Summing
the charges for short sides, peeling and small parts gives $n^{2-\delta_D+o(1)}$
edges. The additive errors contribute at most
$n^{1.7+\delta_D+o(1)}$. The initial $n^2$ edges in the recurrence
\eqref{eq:dense-cross} are multiplied by
$(O(\phi\log^3 n))^J\le n^{-2+o(1)}$.
This proves the remainder bound.

For each candidate put its right indicator in a column, multiply
all such columns by the shared matrix $A$, and read the entries on
the left list. Use $A^\top$ for the other degrees. These two products
give the true degrees. We can batch all levels together since only
the crossings passed to the next level.
Over all requests at most $n^{2+\delta_D+o(1)}$ columns are needed.
In square blocks the cost is $n^{1+\omega+\delta_D+o(1)}$ by
Lemma~\ref{lem:square-product}, with $\omega<2.388$. Forming and
partitioning the samples takes $n^{2+1.3+\delta_D+o(1)}$ operations.
Both costs fit the stated time.
\end{proof}

\subsection{One deletion rule for the whole epoch}

Expansion of the sample alone does not certify large true degrees.
A vertex can lose almost all its true neighbors and keep most of
its sampled ones. We maintain the true degrees and feed any such
vertex back to the pruning algorithm.

\begin{lemma}[Online vertex deletions]\label{lem:dense-prune}
Assume the conclusions of Lemma~\ref{lem:dense-decompose}. In any
candidate $G$ we can deterministically honor adaptive batches of
vertex deletions. The initial batch is empty.
After each batch the surviving induced graph is empty or has conductance
$\Omega(\psi)$. Every survivor $v$ keeps at least
$\max\{D,\psi d_v/32\}$ neighbors, where $d_v=\deg_G(v)$.
At every prefix, if $K$ is the sum of $d_v$ over externally requested
vertices, the sum over all removed vertices is at most
\[
                        n^{o(1)}K+n^{1.7+o(1)}.
\]
The work per candidate for the whole epoch is $n^{1.3+o(1)}$ plus
input time and the cost of listing the removed edges, with constant
extra work per listed edge.
\end{lemma}
\begin{proof}
Let $H$ be the candidate's sample, $h_v=\deg_H(v)$ and $m_H=|E(H)|$.
Write $d(S),h(S)$ for sums of these two original degrees over $S$.

\paragraph{The deletion rule.}
Apply the trimming lemma of Section~\ref{sec:expanders} directly
to $H$, with capacities $C=2/\psi$ and vertex weights $h_v$. To
remove $v$, inject $2C h_v$ units there, just once. If $v$ survived,
\eqref{eq:trim-cut} on $\{v\}$ would give
$2C h_v\le h_v+C h_v$, impossible since $C>1$. If the removed set
$P$ ever has $h(P)\ge m_H$, discard the whole candidate.

Otherwise consider the survivors $U$. For $S\subseteq U$ with
$h(S)\le h(U)/2$, let $x$ count sample edges to $P$ and $y$ sample
edges to $U\setminus S$. Expansion of $H$ and~\eqref{eq:trim-cut}
give
\[
           x+y\ge\psi h(S),\qquad Cx\le h(S)+Cy.
\]
Combining them gives
\begin{equation}\label{eq:dense-retained-cut}
                 y\ge(\psi/4)h(S).
\end{equation}
In particular every survivor has at least $\psi h_v/4$ sample
neighbors in $U$, since $h_v\le n$ and
$h(U)>m_H\ge16pD^2/\psi\gg n$.

After each batch, including the initial empty one, while some survivor
has
\[
                 g(v,U)<\max\{D,\psi d_v/32\},
\]
mark it and request its deletion by the same rule. Each iteration
removes a vertex or ends the candidate. At termination the degree
guarantee holds by construction.

\paragraph{Why marking is cheap.}
Let $B$ be all vertices marked up to the current time, including
a possible last mark that causes the whole candidate to be discarded. At its test
a marked vertex $v$ has at least $\psi h_v/4$ sample neighbors, yet too few
true neighbors. Since $D\le\psi h_v/(32p)$, we have
$g(v,U_v)\le(\psi/32)(h_v/p+d_v)$. Summing gives
\[
 \begin{aligned}
   \tfrac{\psi}4 h(B)
      &\le \sum_{v\in B}h(v,U_v)
       \le 2p\sum_{v\in B}g(v,U_v)+M_{\rm cut}\\
      &\le \tfrac{\psi}{16}\bigl(h(B)+p\,d(B)\bigr)+M_{\rm cut}
       \le \tfrac{3\psi}{16}h(B)+(1+\psi/8)M_{\rm cut}.
 \end{aligned}
\]
Here we used~\eqref{eq:dense-exception}, then
$p\,d(B)\le2h(B)+2M_{\rm cut}$ from~\eqref{eq:dense-concentration}.
Hence $h(B)=O(M_{\rm cut}/\psi)$.

For the set $Q$ of external requests, $h(Q)\le2pK+M_{\rm cut}$.
By~\eqref{eq:trim-budget} the removed set $P$ has sample volume at
most $4C(h(Q)+h(B))$. Discarding a whole candidate once half its
volume is gone costs at most another factor two. Converting back to true volume,
\[
        d(P)\le\frac{2h(P)+2M_{\rm cut}}{p}
           =O\left(\frac K\psi+\frac{M_{\rm cut}}{p\psi^2}\right).
\]
This gives the stated prefix bound, even at initialization when $K=0$.

\paragraph{Expansion and work.}
For a cut in $G[U]$, if one side has fewer than $D/2$ vertices,
at least half its volume crosses by simplicity. Otherwise the smaller
true volume $v$ is at least $D^2/2$. Both sides have true volume at
least $v$ in the original candidate, so their original sample volumes
are at least $pv/4$ by~\eqref{eq:dense-concentration}, since
$M_{\rm cut}=o(p\psi D^2)$. Apply~\eqref{eq:dense-retained-cut} to the
side of smaller original sample volume to get at least $\psi pv/16$
sample crossings. The other inequality
in~\eqref{eq:dense-concentration} gives $\Omega(\psi v)$ true
crossings. Here $pD^2=n^{1.22+o(1)}$ for the basic schedule.

Start from the true degrees supplied by Lemma~\ref{lem:dense-decompose}.
Whenever a vertex is removed, list the lost edges and decrement the
counts at their surviving endpoints. Queue a vertex the first time it
fails the degree test, including at initialization. Process the queue
only after the preflow has settled, skipping vertices already removed.
Degrees can only decrease, so each vertex enters the queue at most once. The sample has
$O(n^{1.3})$ edges and its preflow work is $n^{1.3+o(1)}$ by the trimming lemma.
\end{proof}

After processing the empty batch call the nonempty survivor graphs
the \emph{retained rectangles}. For the next lemma take original
degrees in their candidates, before this initial pruning. The guaranteed
fraction of those degrees also implies the same fraction of the degrees
at the start of a retained rectangle.

\subsection{How much can the vertices move?}

An entire rectangle can move by a large common amount at no cost
in~\eqref{eq:dense-energy}. The reference price must follow this motion.
A median works even when a few of the increments are very large.

\begin{lemma}[Paying for deletions]\label{lem:dense-energy}
The drift condition of Theorem~\ref{thm:dense-interface}(2) can be
enforced by deletion requests of cumulative original volume
\[
                 K\le n^{o(1)}t\,\tau^{-2}\sum_{i=1}^t E_i
\]
in every prefix of $t$ steps. The bound is deterministic given the
degree and expansion guarantees of Lemma~\ref{lem:dense-prune}.
\end{lemma}
\begin{proof}
In a surviving rectangle $R$ let $d_i$ denote the current degrees.
Choose a weighted median $m_i$ of $z_i$ with weights $d_i$.
Thus each strict side of $m_i$ has at most half the volume. Define
\[
    x_i(v)=\operatorname{clip}_{[-1,1]}
                   \left(\frac{z_i(v)-m_i}{s_R}\right).
\]
Clipping replaces numbers outside the interval by the nearer endpoint.
Request deletion of $v$ as soon as $\sum_{j\le i}|x_j(v)|\ge\tau$.
For any surviving vertex no increment has been clipped since $\tau\le1$.
The two medians cancel on each edge, so the triangle inequality gives
the required strict bound $2\tau s_R$ on cumulative drift.
The test can use the unnormalized amounts
$\min(s_R,|z_i(v)-m_i|)$.

Zero is still a weighted median after clipping. By the median form of
Lemma~\ref{lem:conductance-gap}, for current conductance $\varphi$,
\[
 \sum_v d_i(v)x_i(v)^2
       \le\frac{2}{\varphi^2}\sum_{uv\in E(G_{R,i})}
                           (x_i(u)-x_i(v))^2.
\]
Each square on the right is at most four times its term in $E_i$,
because clipping is $1$-Lipschitz and the clipped values differ by
at most two. If $v$ is requested at time $t_v\le t$, Cauchy--Schwarz
gives $\sum_{j\le t_v}x_j(v)^2\ge\tau^2/t$. Multiply by its initial
degree, which is at most $n^{o(1)}d_j(v)$ for every $j\le t_v$.
Sum over all requests for deletion and all rectangles. The preceding
energy estimate gives the claim.
\end{proof}

Combining the last three lemmas, the number of arcs made explicit
by step $t$, including the initial remainder, is bounded by
\begin{equation}\label{eq:dense-prefix}
    n^{2-\delta_D+o(1)}+n^{1.7+\delta_D+o(1)}
                           +\frac{n^{o(1)}t^2n^{-2\beta}}q .
\end{equation}
The first term pays for the initial remainder, the second for all
marks and the last for motion. The same bound covers the sum of
original candidate degrees over removed vertices plus the size of
the remainder before pruning. Since $\min(\delta_D,0.3-\delta_D)>2\kappa$, the expression
in~\eqref{eq:dense-prefix} is at most
\[
        n^{2-2\kappa}+\frac{n^\chi(\gamma_{\rm step}t)^2}{q}
\]
for $\gamma_{\rm step}=n^{-\beta+o(1)}$ and sufficiently large $n$.
This is the prefix estimate needed in~\eqref{opt:12}.

\input{sections/05a-thin-products.tex}

\subsection{Which neighbors must be listed?}

\begin{lemma}[A common index for all rectangles]\label{lem:dense-report}
Set $a=0.0175$. In one epoch, all candidate and remainder rectangles,
in both orientations and over all requests, admit a deterministic index
with construction time
\[
              n^{4-a-0.075\delta_D+o(1)}=n^{3.9795+o(1)} .
\]
For a vertex $u$ and its opposite list $Y$, it reports the
$d(u,Y)$ neighbors $\{v\in Y:A_{uv}=1\}$ in
$n^{a+o(1)}(n^{1-\delta_D}+d(u,Y))$ time per adaptive query.
\end{lemma}
\begin{proof}
Split the column coordinates into intervals of width
$r=\lfloor n^{\delta_D}\rfloor$, padding the last with zeros.
Bucket each opposite list $Y$ by its nonempty intersections with
these intervals. We want to avoid scanning a long intersection
just to learn that $u$ has no neighbor in it.

Take $L=\lceil n^a\rceil$. Store an intersection of size at most $L$
as a flat list. For one of size $s>L$, make a balanced binary tree
on $\lceil s/L\rceil$ consecutive chunks of at most $L$ vertices.
Each node represents the union of its leaves. For a fixed interval
$I$, make one column of length $r$ per node, the indicator of the
represented subset of $I$. Group the columns in sets of $n$, padding
the last group. Apply Lemma~\ref{lem:thin-entry} with left matrix
$A[:,I]$ and these columns on the right. A single entry query now
counts the neighbors of $u$ below a given node.

The list lengths sum to $n^{3+o(1)}$ over all requests. A tree uses
$O(s/L)$ nodes, so the total number of groups, including incomplete
ones, is at most
\[
               n^{2-a+o(1)}+n^{1-\delta_D+o(1)}.
\]
This includes the $n^{o(1)}$ shared matrices and both orientations.
The per-group cost $\widetilde O(n^2/r^{0.075})$ dominates writing
the columns. Multiplying proves the preprocessing bound.

For a query, scan the flat lists and test each tree root. Descend
to both children of a positive internal node and scan a leaf only
if its count is positive. Disjointness gives at most $d(u,Y)$
positive nodes at each depth. We use
$O(n^{1-\delta_D}+d(u,Y)\log n)$ entry queries and scan at most
$O(n^{1-\delta_D}+d(u,Y))$ lists of length at most $L$. Each entry
query costs $\widetilde O(r^{0.40})=n^{0.016+o(1)}\le n^a$,
which proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense-interface}]
Build the index on the lists from Lemma~\ref{lem:dense-decompose}
before any pruning. For each remainder rectangle query all rows in
one orientation. In a candidate keep this same index for the whole
epoch. On every removal, including at initialization, query the vertex
against the \emph{original candidate list} on the opposite side, skipping
neighbors already removed. Process simultaneous removals in any fixed
order. This lists each lost edge exactly once and supplies all degree
updates in Lemma~\ref{lem:dense-prune}. The initial losses join the
remainder. With $K=0$ they contribute at most $n^{1.7+\delta_D+o(1)}$
edges per request, below $n^{2-\delta_D+o(1)}$.

At $t=T_{\rm ep}$ the last term in~\eqref{eq:dense-prefix} is
$n^{2-2\kappa+o(1)}$, since $T^2 n^{-2\beta}/q=n^2$. The first
two terms are smaller. In one request and one epoch there are
$n^{1+o(1)}$ queries and the sum of their output sizes, even
before skipping old neighbors, is at most $n^{2-2\kappa+o(1)}$.
Thus the total reporting time is at most
\[
 n^{2+\kappa+a+o(1)}
   \bigl(n^{2-\delta_D}+n^{2-2\kappa}\bigr)
          =n^{4-\kappa+a+o(1)}=n^{3.9985+o(1)} .
\]
Building the indices takes $n^{4+\kappa-a-0.075\delta_D+o(1)}$,
the same bound. All decompositions take $n^{3.43+\kappa+o(1)}$
time. Pruning the same samples costs at most
$n^{2+\kappa+\delta_D+1.3+o(1)}$, and scanning the vertex lists
and sorting for medians costs at most $n^{3+0.525004+o(1)}$.
All these costs fit the theorem. Each new mask is drawn after its
input is fixed. For subsequent choices depending on that mask we
used simultaneous estimates, so a union bound suffices for all
requests and epochs.
\end{proof}

\subsection{Sampling the Laplacian of a surviving rectangle}

We use the effective resistance sampling principle of Spielman
and Srivastava~\cite{SS11}. Expansion gives a common upper bound
on all the leverage scores within a rectangle, so we can sample
its edges at the same rate.

\begin{lemma}[Weighted Laplacian sample]\label{lem:dense-hessian}
Suppose the positive edge weights in each surviving rectangle have
ratio at most $n^{o(1)}$. Draw a fresh shared mask at rate
$p'=\Theta(n^{-0.8})$ and divide each retained weight by $p'$.
With high probability every quadratic form of the sampled Laplacian
is within relative error $n^{-0.07}$ of its original value in the
basic algorithm. This holds also after summing rectangles, identifying
copies, grounding vertices and adding an unchanged positive semidefinite
matrix. If a sampled weight takes $n^{o(1)}$ time to evaluate, the cost
per step over all requests is $n^{3.2+\delta_D+o(1)}$.
\end{lemma}
\begin{proof}
For vertex prices $z$ with degree-weighted mean $\bar z$ and any
edge $uv$, use Lemma~\ref{lem:conductance-gap} to obtain
\[
   (z_u-z_v)^2
    \le\frac{2}{d_{\min}}\sum_w d_w(z_w-\bar z)^2
    \le\frac{4}{d_{\min}\varphi^2}
                          \sum_{ij\in E}(z_i-z_j)^2 .
\]
Multiplying by the largest weight and using the weight ratio shows
that any one edge contributes at most $n^{-1+\delta_D+o(1)}$
of the weighted energy. This is precisely the leverage bound of
Section~\ref{sec:energy-recall}. With rescaling, each summand in the
sample therefore has relative size at most $n^{-0.2+\delta_D+o(1)}$.
Lemma~\ref{lem:sample-concentration} applies since
$0.2-\delta_D-2(0.07)=0.02>0$. The same argument gives error
$n^{-0.03}$ throughout the later parameter choices with
$\delta_D\le0.113$.

Adding energy inequalities and restricting to potentials that agree
on identified vertices and vanish at ground proves the assertions
about the full matrix. Each mask has $O(n^{1.2})$ ones with high
probability. Test those positions on each surviving rectangle.
Taking a union bound and summing the work proves the result.
\end{proof}

%% file: sections/05a-thin-products.tex
\subsection{Single entries of thin products}\label{sec:thin}

Let $I$ be an interval of $r$ vertices, let $X$ consist of the columns
in $I$ of an adjacency matrix, and let the columns of $Y$ be indicators
of sets $Y_v\subseteq I$. Then
\[
                (XY)_{uv}=|N(u)\cap Y_v|.
\]
The reporting algorithm below chooses which counts to ask for as it
searches a tree. Storing all counts for $n$ sets takes $n^2$ entries,
whereas computing one from scratch takes $r$ inspections. We use the
following tradeoff.

\begin{lemma}[Single entries of a thin product]\label{lem:thin-entry}
Let $2\le r\le n^{0.04}$, and let $X\in\mathbb Z^{n\times r}$ and
$Y\in\mathbb Z^{r\times n}$ have polynomially bounded entries.
A deterministic data structure using $\widetilde O(n^2/r^{0.075})$
preprocessing time and space returns any specified entry of $XY$ in
$\widetilde O(r^{0.40})$ word operations.
\end{lemma}

Alman and Vassilevska Williams~\cite[Section~4, Corollary~31]{AV26}
use ten products to build an index for individual entries.
Majdoddin~\cite[Sections~3, 4 and~7]{Maj26} uses five products and
re-indexes shared variables. We combine these ideas with a seven-product
form of Sch\"onhage's partial-product construction~\cite{Schonhage81,Cop82}.
We color lists of words to assign the indices. The same seven-term identity
will also handle the $n^2$ columns needed in Section~\ref{sec:thin-wide}
and Appendix~\ref{sec:faster}. We give the common construction here.

The saving comes from sharing partial sums. Each query starts with
a partly filled word and tries ways of filling more positions.
Different starting words can reach the same partial assignment.
We use one binomial estimate to count both the choices in a query
and the queries that share a partial assignment.

For $a,b>0$ put
\[
 F(a,b)=\frac{(a+b)^{a+b}}{a^a b^b}.
\]
For positive integers $a,b$ we have
\[
            \frac{F(a,b)}{a+b+1}\le\binom{a+b}{a}\le F(a,b).
\]
Indeed, the term $\binom{a+b}{a}a^a b^b$ is largest in the expansion
of $(a+b)^{a+b}$. The ratio of the term with $i+1$ factors of $a$
to that with $i$ is $(a+b-i)a/((i+1)b)$, above one for $i<a$ and
below one thereafter. Compare the largest term with the average
and with the sum. We will also use $F(ma,mb)=F(a,b)^m$.

\begin{lemma}[Thin products with $w$ columns]\label{lem:thin-general}
Let $2\le r\le n$ and $n\le w\le n^2$. Let $X\in\mathbb Z^{n\times r}$
and $Y\in\mathbb Z^{r\times w}$ have polynomially bounded entries.
Fix an integer $c>6$ and a rational constant $0<\theta\le 0.1$. Set
\[
 \begin{gathered}
 m=\lceil\log_3 r\rceil,\qquad \ell=(c+1)m,\qquad
 A_0=2^{cm},\qquad B_*=\binom{\ell}{m}3^{cm},\\
 Q=6^\theta F(\theta,1-\theta),\qquad J=F(\theta,c).
 \end{gathered}
\]
Suppose that for constants $\eta,\nu>0$,
\[
 A_0 r^\eta=O(n),\qquad B_* r^\eta=O(w),\qquad
 Q\le3^\nu,\qquad J/Q\ge3^\eta .
\]
There is a deterministic index for entries of $XY$ with
$\widetilde O(nw/r^\eta)$ preprocessing time and space. Each query
takes $\widetilde O(r^\nu)$ word operations.
\end{lemma}

\begin{proof}
We will use $m$ ternary digits to name a term of a dot product. The
other $cm$ positions in a word of length $\ell$ will specify the row
and column. Choosing \emph{which} $m$ positions carry the inner index
lets us address many blocks of columns with the same array of rows.

\paragraph{One coordinate.}
Each of six \emph{ordinary} symbols $ij$ denotes a pair of digits
$i\in\{0,1,2\}$ and $j\in\{0,1\}$. Add a special symbol $*$ and
write $\mathcal A$ for this seven-element alphabet. We use the
following identity of Sch\"onhage type.
\[
\begin{array}{c|ll}
  a & L_a & R_a\\ \hline
  00&x_0&y_0+p_0\\
  10&x_0-q_1&y_1\\
  20&x_0-q_2&y_2\\
  01&x_1&y_0-p_1-p_2\\
  11&x_1+q_1&y_1+p_1\\
  21&x_1+q_2&y_2+p_2\\
  *&x_0+x_1&-y_0-y_1-y_2
\end{array}
\qquad
  \sum_{a\in\mathcal A}L_aR_a=x_0p_0+q_1p_1+q_2p_2 .
\]
Each product $L_aR_a$ is bilinear, meaning linear in either list of
variables when the other is fixed. There are two ways to use it.
\begin{itemize}
\item Summing over all seven symbols gives a dot product of length
three. Indeed the star cancels all $x_j y_i$ terms. The $q_i y_i$
terms cancel in pairs, as do the $x_1p_i$ terms.
\item Fixing an ordinary symbol $ij$ leaves exactly one term using
two \emph{outer} letters, namely $x_jy_i$ with coefficient one.
\end{itemize}
The letter $x_0$ serves both as a row digit and as the partner of
$p_0$ in the dot product. Thus a left word need not reveal which
positions carry the inner index.

\paragraph{Naming the indices.}
Give each $m$-set $S\subseteq[\ell]$ its own block of columns.
Write $\bar S=[\ell]\setminus S$. In this block we must be able
to name any row by a set $U\subseteq\bar S$ and any inner index by
a ternary word $z$ that is zero outside $S$. The same $U$ must name
the same row wherever it occurs, since the left array is shared
across blocks. The same holds for $z$. We can afford several names
for each index. This turns the problem into coloring lists of words.

Here is a useful counting observation. Given $K\le 2^\ell$ lists,
each containing $1\le A\le 2^\ell$ distinct words of length $\ell$
over a fixed alphabet, we can color the words
so that each list contains every one of
\[
                   h(A)=\max\{1,\lfloor A/(3\ell)\rfloor\}
\]
colors. A word gets just one color even if it belongs to several lists.

To see this, put $h=h(A)$ and suppose $h>1$. A list with $j$ words
already colored and $u$ colors still missing receives charge $u W(j)$,
where
\[
            W(j)=2^{\lfloor j/h\rfloor}\big(h+(j\bmod h)\big).
\]
This is linear interpolation between the values $h,2h,4h,\ldots$
at $j=0,h,2h,\ldots$, using only integers. The weight doubles every
$h$ steps, with $W(j+1)\le(1+1/h)W(j)$.
Process each word once. Averaged over the $h$ possible colors, the
number of missing colors in each list containing the word drops from
$u$ to $u(1-1/h)$. Thus its average new charge is at most its old
charge. Pick a color minimizing total charge. Initially this total is
$Kh^2$, whereas a single missing color at the end would cost at least
$h2^{3\ell}>Kh^2$. This proves the observation.

Sort occurrences by word to visit just the lists affected by each
choice. Trying all $h$ colors takes $\widetilde O(KAh)$ time,
including recording one representative of each color in each list.
Keep the colors and representatives in sorted tables for lookup.
All charges fit in $O(\ell)$ bits since $A/h\le 6\ell$.

Apply the observation twice, with one list per $S$ and
$K=\binom{\ell}{m}$.
\begin{itemize}
\item The list of indicator words of all $U\subseteq\bar S$ has
$A_0=2^{cm}$ members.
Color these sets by $\rho(U)\in[a_0]$, where $a_0=h(A_0)$.
\item Choose $k$ maximizing $A_1=\binom mk2^k$. List all length-$\ell$
ternary words $z$ with exactly $k$ nonzero digits, all in $S$.
Color them by $\iota(z)\in[r_0]$, where $r_0=h(A_1)$.
Write $z_S(i)$ for the recorded representative of color $i$ in this list.
\end{itemize}
Restricting to one $k$ will rule out unwanted terms. It costs little,
since $\sum_{j=0}^m\binom mj2^j=3^m$ gives $A_1\ge 3^m/(m+1)$.

\paragraph{Placing the entries.}
Split the inner dimension into pieces of length $r_0$ and add the
answers for all pieces. There are $O(\ell(m+1))$ pieces since
$h(A)\ge A/(6\ell)$ and $r\le 3^m$. For each piece group the rows
into panels of $a_0$ rows and the columns into panels of $B_*$ columns.
Pad all incomplete groups with zeros. In each right panel give each
$S$ a block $Y_S$ of $3^{cm}$ columns.

Form one array per panel, indexed by words of length $\ell$ over
that panel's variables.
\begin{itemize}
\item For a left panel $X_0$, a word uses $x_0,x_1,q_1,q_2$.
Let $U$ consist of the positions of $x_1$. Set $z_d=i$ at each
$q_i$ and $z_d=0$ elsewhere. If both colors are defined, store
$X_0[\rho(U),\iota(z)]$.
\item For a right panel, a word uses $y_0,y_1,y_2,p_0,p_1,p_2$.
Let $S$ consist of the positions of $p$-letters. Set $z_d=i$ at
each $p_i$ and $z_d=0$ elsewhere. If $|S|=m$ and $z=z_S(i')$
for some $i'$, store $Y_S[i',v]$, where $v$ lists the $y$-digits
on $\bar S$ in increasing position order.
\end{itemize}
Set all other entries to zero.

\paragraph{Applying the forms.}
Transform each array one coordinate at a time. Hold the other
coordinates fixed and replace the four entries on the left by
the seven values of $L_a$, or the six entries on the right by the
seven values of $R_a$. For example, if $l_a(u)$ is the coefficient
of letter $u$ in $L_a$, applying this map to both coordinates of
an array $Z$ gives
\[
               U_{ab}=\sum_{u,v} l_a(u)l_b(v)Z_{uv}.
\]
In $\ell$ coordinates the coefficient of an input word is the
product of its $\ell$ individual coefficients.

For a panel pair, write $P_\lambda$ for the
product of the two transformed entries at $\lambda\in\mathcal A^\ell$.
Store the two arrays separately and multiply only as needed.
In a sum of $P_\lambda$ over independent choices of symbols at
each position, the coefficient of any pair of input words factors
over positions by distributivity.

\paragraph{Recovering one entry.}
Consider row $u$ of $X_0$ and column $v$ of block $Y_S$. Take the
recorded $U\subseteq\bar S$ of color $u$. At each position
$d\in\bar S$ prescribe the symbol $a_d=ij$, where $i$ is the
corresponding digit of $v$ and $j$ is the indicator of $d\in U$.
\begin{claim}[Recovering one entry]\label{clm:thin-recovery}
With these prescribed symbols,
\begin{equation}\label{eq:thin-entry}
        (X_0Y_S)[u,v]=
        \sum_{\lambda:\,\lambda_{\bar S}=a}P_\lambda .
\end{equation}
\end{claim}
\begin{proof}
Expand the right side in pairs of input words. At each position in
$S$ the seven-term identity allows only $(x_0,p_0)$, $(q_1,p_1)$,
or $(q_2,p_2)$, each with coefficient one. This accounts for all
$m$ right $p$-letters. Exactly $k$ of these
letters have nonzero digits, accounting for all $k$ left $q$-letters
as well. Hence only outer letters occur outside $S$. At each such
position the prescribed symbol selects exactly the required outer
pair. The surviving terms are therefore
\[
      \sum_{i=1}^{r_0}X_0[\rho(U),\iota(z_S(i))]Y_S[i,v]
          =\sum_{i=1}^{r_0} X_0[u,i]Y_S[i,v].
\]
There is just one term for each $i$ because the right array keeps
only its recorded representative for $S$.
\end{proof}

\begin{example}[Excluding an extra term]\label{ex:thin-word}
Take $S=\{1,2\}$, $k=1$ and a representative beginning
with $10$. Prescribe $21$ at position three. The first three letters
of the matching words are $q_1x_0x_1$ and $p_1p_0y_2$.
Although $L_{21}R_{21}$ also contains $q_2y_2$, the left word
$q_1x_0q_2\cdots$ has two $q$-letters, so its array entry is zero.
\end{example}

\paragraph{Storing partial sums.}
We now reduce the work of summing $7^m$ products per query.
For $V\subseteq[\ell]$ with $|V|\le m$, an assignment $b$ of ordinary
symbols on $\bar V$, and $0\le j\le\ell$, define
\[
 B(V,b,j)=\sum_{\substack{\lambda_{\bar V}=b\\
                          \lambda_i=*\ (i\in V\cap[j])}}P_\lambda .
\]
Only positions of $V$ after $j$ are free. Let $P(V,b)$ be the one
product with stars everywhere on $V$. Every other word in this sum
has a first ordinary symbol in $V$, at some position $i>j$. Thus
\[
 B(V,b,j)= P(V,b)+
   \sum_{\substack{i\in V\\i>j}}\ \sum_{a'\ne *}
   B(V\setminus\{i\},b\cup\{i\mapsto a'\},i).
\]
For instance, if $V$ starts with $2,4,5,8$ and the first ordinary
position is $5$, positions $2,4$ must be stars and $8$ is still free.

Set $t=\lceil\theta m\rceil$. Store the sums for $|V|\le m-t$ only,
computing them by this recurrence in increasing order of $|V|$.
Each key has $O(\ell)$ bits and a sorted dictionary suffices.
To answer~\eqref{eq:thin-entry}, use the same recurrence starting at
$B(S,a,0)$ and stop each branch when it reaches a stored sum.

\paragraph{Query time.}
On each branch the chosen positions increase strictly. Hence there
are exactly $T_d=\binom md6^d$ nodes at depth $d\le t$, one per
choice of positions in $S$ and ordinary symbols there. These counts
increase up to depth $t$, since $T_{d+1}/T_d=6(m-d)/(d+1)>1$ for
$d<t$. The term $\binom mt\theta^t(1-\theta)^{m-t}$ in the expansion
of $\big(\theta+(1-\theta)\big)^m$ is at most one. Therefore
\[
 T_t\le\frac{6^t}{\theta^t(1-\theta)^{m-t}}
       =O(Q^m)=O(r^\nu).
\]
Here $t$ differs from $\theta m$ by less than one and $3^m<3r$.
There are only polylogarithmically many depths and pieces. The work
per node, including table lookups, is also polylogarithmic.

\paragraph{How many queries share the same partial sum?}
For $|V|=m-d$, the number of pairs $(V,b)$ is
\[
 C_d=\binom{\ell}{m-d}6^{cm+d},\qquad C_0=A_0 B_*.
\]
Count all $C_0$ possible starting pairs $(S,a)$, even those never
queried. Each produces $T_t$ pairs $(V,b)$ at depth $t$. Conversely,
from a depth-$t$ pair we can erase any $t$ of the $cm+t$ assigned
symbols to recover a starting pair. The erased positions, in increasing
order, give the unique path back down to $(V,b)$. Thus
\[
            C_t\binom{cm+t}{t}=C_0T_t .
\]
The last chosen position $j$ can vary between paths, so we store
all $\ell+1$ possibilities at only a logarithmic cost.
The binomial estimate gives
\[
 \binom{cm+t}{t}\ge\frac{F(t,cm)}{\ell+1}
      \ge\frac{F(\theta m,cm)}{\ell+1}=\frac{J^m}{\ell+1}.
\]
Indeed $F$ increases in its first argument since
$\partial_a\log F(a,b)=\log(1+b/a)>0$. Consequently
\[
 C_t=\widetilde O\big(C_0(Q/J)^m\big)
     =\widetilde O(C_0/r^\eta).
\]
The table includes only $d\ge t$. Since
$C_{d+1}/C_d=6(m-d)/(cm+d+1)\le6/c<1$, these levels together
have $O(C_t)$ pairs. Including every $j$ and the $O(m)$ summands per key costs
$\widetilde O(A_0 B_*/r^\eta)$ time and space per panel pair.
Since $A_0/(6\ell)\le a_0\le A_0=O(n)$ and $B_*=O(w)$,
there are $\widetilde O(nw/(A_0 B_*))$ such pairs across all pieces.

\paragraph{Cost of the transforms.}
Every product accessed by a query or by the table has at most $m$
stars. During the coordinate transforms discard any prefix already
containing more than $m$ stars. Subsequent coordinates never change
that prefix. At any stage there are at most $\sum_{d=0}^m C_d=O(A_0B_*)$
entries left, since the untransformed letters on either side inject
into the six ordinary symbols. Enumerate these entries directly by
the set of star positions in the transformed prefix and all remaining
letters. Each uses at most six entries from the preceding stage.
This costs $\widetilde O(A_0B_*)$ per panel, including initialization.

Reuse the transformed panels across panel pairs. By the first two
hypotheses of the lemma the total transform cost is
\[
 \widetilde O\big((n/A_0+w/B_*)A_0B_*\big)
     =\widetilde O(nB_*+wA_0)
     =\widetilde O(nw/r^\eta).
\]
Both colorings together take $\widetilde O(K(A_0^2+A_1^2))$ time,
which fits since $A_1\le 3^m\le A_0\le 3^{cm}$ and $K6^{cm}=A_0B_*$.
Finally, each transformed value is bounded
by $6^\ell$ times the largest input magnitude and each stored sum
contains at most $7^\ell$ products per piece. As $\ell=O(\log n)$,
all matrix calculations use exact integers of $O(\log n)$ bits.
\end{proof}

\paragraph{Three choices of parameters.}
The table gives bounds $A_0\le3^{p_A m}$ and $B_*\le3^{p_B m}$
on panel sizes, as well as the exponents $\nu,\eta$ for queries
and construction. The first row is for $w=n$. We use the last two
rows for $w=n^2$. The last row also supports the intermediate
width used in Theorem~\ref{thm:offline-fast}.
\begin{table}[htb]
\centering
\caption{Parameters for the three thin products. The last column clears
denominators in the integer comparisons.}\label{tab:thin-parameters}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$c$ & $\theta$ & $p_A$ & $p_B$ & $\nu$ & $\eta$ & $d$\\
\midrule
$18$ & $3/40$   & $12$   & $22$   & $0.40$  & $0.075$  & $40$\\
$22$ & $19/200$ & $14$   & $26$   & $0.442$ & $0.116$  & $1000$\\
$14$ & $1/10$   & $8.84$ & $17.5$ & $0.459$ & $0.0815$ & $2000$\\
\bottomrule
\end{tabular}
\end{table}
The panel bounds follow from $2^c\le3^{p_A}$ and
$3^c F(c,1)\le3^{p_B}$ by the binomial estimate.
To check these and the two bounds on $Q,J$, raise both sides to the
power $d$ in the last column. With $u=d\theta$ the four comparisons
in each row are the integer inequalities
\[
\begin{aligned}
  2^{cd}&<3^{p_A d},&
  (c+1)^{(c+1)d}&<3^{(p_B-c)d}c^{cd},\\
  6^u d^d &<3^{\nu d}u^u(d-u)^{d-u},&
  (cd+u)^{cd+u}(d-u)^{d-u}&>3^{\eta d}6^u(cd)^{cd}d^d .
\end{aligned}
\]
For example, the query bound for $c=14$ reduces after cancellation
to $(6\cdot10^{10})^{100}<3^{459}9^{900}$.

\begin{proof}[Proof of Lemma~\ref{lem:thin-entry}]
Take $w=n$ and the row $c=18$ of Table~\ref{tab:thin-parameters}. Since $3^m<3r$,
both panel sizes are $O(r^{22})$. Multiplying by $r^{0.075}$ still
gives $O(n)$, since $0.04(22+0.075)<1$.
\end{proof}

%% file: sections/06-implicit-flows.tex
\section{Summing the implicit flows}\label{sec:smooth}

We can read one implicit flow from its two endpoint prices. Even for
one terminal pair, however, the vertex sums can contain $\Theta(n^2)$
terms. How can we add them without reading each one? We group arcs
so that a single polynomial works throughout a group. Each monomial
then separates the contributions of the two endpoints.

Write $y=z/(\mu q)$. On an original arc $e=(i,j)$ of cost zero put
$r_e=y_j-y_i=s_e/(\mu q)$. The scalar equation
$\phi'_u(x)=-r$ has the unique solution
\begin{equation}\label{eq:inverse-scalar}
                 X(u,r)=\frac u2
               \left(1-\frac{ur}{2+\sqrt{4+(ur)^2}}\right).
\end{equation}
Indeed, with $t=1-2x/u$ the equation is $ur(1-t^2)=4t$.
The displayed fraction is the root with $|t|<1$, including at $r=0$.
An implicit flow is $X(u_e,r_e)+\theta\Delta_e$, where the offset is
as in~\eqref{opt:3}. We handle the first term in batches and the
second by a short list.

\subsection{Choosing the approximation range}

Use a shared adjacency matrix for each dyadic capacity interval
$[U,2U)$. Round $y$ to a common dyadic grid of mesh $\nu$, writing
$Y$ for the result. We use this rounding for comparisons and evaluation.
The underlying potential is still $z$. Set $\widehat r_e=Y_j-Y_i$.

\begin{definition}[Difference ranges]\label{def:difference-ranges}
At the start of an epoch use the central range $|\widehat r_e|<1/U$
of scale $R=1/U$. Outside it use separate signs and ranges
$R\le|\widehat r_e|<2R$ of scale $R=2^j/U$, $j=0,1,\ldots$.
Keep the initial scale of a retained rectangle until the epoch ends.
\end{definition}

There are $O(\log n)$ choices for each of the capacity and difference
ranges by Lemma~\ref{lem:endpoint-range}. Each comparison is between
two endpoint labels after adding a fixed threshold to one of them.
The binary prefix construction of Section~\ref{sec:dense} therefore
gives the required lists with total size $n^{1+o(1)}$ per request.
Theorem~\ref{thm:dense-interface} supplies the initial expanders and
the explicit remainder.

\begin{claim}[Stability of a range]\label{clm:range-stability}
Use increments $Y^+-Y$ and threshold $\tau=1/128$ in
Theorem~\ref{thm:dense-interface}. Before every step on an implicit
arc of scale $R$,
\[
 |r_e|\le 3R,\qquad 1+u_e|r_e|\asymp UR,\qquad
       a_e(X(u_e,r_e))\asymp 1/R .
\]
These estimates also hold immediately after the step that makes the
arc explicit. Here $\asymp$ denotes bounds in both directions by
positive absolute constants. The increments satisfy~\eqref{eq:dense-energy}.
\end{claim}
\begin{proof}
Successive rounded differences telescope. On a surviving arc, drift
in the true difference since the start of the epoch is less than
$2\tau R+4\nu$. There is no factor equal to the number of steps in
the rounding error. Take $\nu$ inverse polynomial and negligible
compared with every $R$. If $R>1/U$, then $|r_e|$ stays between
$(31/32)R$ and $3R$ before the step. If $R=1/U$, the additive one in
$1+u_e|r_e|$ supplies the lower bound. The scale estimate follows
from $a_e(X(u,r))\asymp u/(1+u|r|)$ in Lemma~\ref{lem:opt-weight-cover}.

For the current step, $z^+=z-\mu h_*$ before rounding, so
$s^+-s=\mu Ah_*$. On an implicit row $\tilde w_e=q$,
$\tilde a_e=a_e(X(u_e,r_e))$ up to the prescribed accuracy.
Write $r_*=\tilde W^{-1}\tilde C A h_*$ as in~\eqref{opt:5}.
Since $a_e(X)|r_e|=a_e(X)|\phi'_e(X)|\le1$,
\[
 \tilde a_e|\Delta r_e|
     \le (1+o(1))|r_{*,e}|+O(|\Delta\log\mu|)+n^{-K}
     =O(\gamma)
\]
for any required fixed $K$ by Section~\ref{sec:precision}.
Thus a single step changes $r_e$ by $O(\gamma R)=o(R)$ even if the
arc is now removed. The constants above have room for this change.

For the energy, sum squares over the arcs implicit at the start of
the step. Use $w_e\ge q$, the step bound on $\|r_*\|_w$ and the
parameter change bound in Section~\ref{sec:optimization} to obtain
\[
       q\sum_e\frac{|\Delta r_e|^2}{R_e^2}
        =O\left(\|r_*\|_w^2+mq\bigl(|\Delta\log\mu|^2+n^{-2K}\bigr)\right)
        =O(\gamma^2).
\]
Here $R_e$ denotes the scale of $e$'s rectangle. Replacing $r_e$ by
$\widehat r_e$ costs at most a factor of two and an additive
$O(qm\nu^2\max_e u_e^2)$, which is negligible. This proves the
hypothesis needed for the current update of the rectangles. In
particular the argument uses only the pre-step graph to bound
the movement that determines the next graph.
\end{proof}

The degree and conductance in Theorem~\ref{thm:dense-interface}
now give all the conditions of Lemma~\ref{lem:opt-weight-cover}.
The same movement bound gives~\eqref{opt:12} via~\eqref{eq:dense-prefix}.

\subsection{An elementary polynomial for one pair of cells}

Use half-open label cells $[jR/1024,(j+1)R/1024)$ on both sides.
The number of occupied cells in one expander is $n^{o(1)}$.
Indeed a breadth-first ball increases in volume by a factor at least
$1+\varphi$ until it contains more than half the volume, where
$\varphi=n^{-o(1)}$ is the conductance. Two such balls intersect,
so the diameter is $O(\varphi^{-1}\log n)$. Along one edge the
labels differ by at most $3R$. Consequently their full span is at
most $O(R\varphi^{-1}\log n)$. Each left cell has only constantly
many possible neighboring cells on the right.

Subdivide $[U,2U)$ into $1024$ equal half-open intervals, using a
shared matrix for each. Let $c_L,c_R$ be the midpoints of two label
cells, $u_0$ the capacity midpoint, and $r_0=c_R-c_L$. It suffices
to process triples satisfying $|r_0|\le4R$ and either $R=1/U$ or
$|r_0|>R/2$. These tests follow from the preceding range bounds
and require no individual edge inspection. Our goal is a sum of
products in which each factor depends only on the capacity, the
left label or the right label. This is why we expand in three
variables, even though $X$ itself has only two arguments.

\begin{lemma}[A separated approximation]\label{lem:separated-polynomial}
For any fixed $A>0$, on such a triple there is a polynomial in
\[
            u/U,\qquad d_L=(Y_i-c_L)/R,\qquad d_R=(Y_j-c_R)/R
\]
that approximates $X(u,Y_j-Y_i)$ to absolute error at most $n^{-A}$.
It has $O(\log^3 n)$ monomials and polynomially bounded coefficients.
The coefficients and the separate powers of the three variables
can be computed deterministically on dyadic grids with
$\log^{O(1)} n$ word operations per triple or per argument, respectively.
The error bound includes these roundings.
\end{lemma}
\begin{proof}
Write $r=Y_j-Y_i$ and use the local units
\[
   D_0=\sqrt{4+(u_0r_0)^2},\qquad b=\frac{u_0r_0}{D_0},\qquad
   a=\frac2{D_0},\qquad h=\frac{ur-u_0r_0}{D_0}.
\]
Then $a^2+b^2=1$ and $D_0\ge UR/2$. The two cell widths give
\[
 |ur-u_0r_0|\le 2U(R/1024)+(U/2048)4R=UR/256.
\]
In particular $|h|\le1/128$. We will use only $|h|\le1/32$.

The fraction $t$ in~\eqref{eq:inverse-scalar} satisfies
$(b+h)(1-t^2)=2at$. At the center $h=0$ its value is
$t_0=b/(1+a)$, for which $a+bt_0=1$. Substituting $t=t_0+v$
and canceling the constant terms gives
\begin{equation}\label{eq:quadratic-series}
           v=\tfrac12 h(1-t_0^2)-ht_0v-\tfrac12(b+h)v^2
             =:\mathcal F_h(v).
\end{equation}
This identity is a recurrence for polynomial coefficients. Start
with $v=0$ and substitute the right side $k$ times, discarding
terms of degree greater than $k$ after each substitution. Call the
result $p_k$. All these polynomials have zero constant term.
Consequently the coefficient of degree $j$ on the right only uses
coefficients of $v$ of degrees below $j$. It follows by induction
that $p_k-\mathcal F_h(p_k)$ has no terms of degrees $0,\ldots,k$.

Here is a direct error estimate. For a polynomial
$P=\sum_j c_jh^j$ put $|P|_*=\sum_j |c_j|8^{-j}$. Multiplication
and the triangle inequality give $|PQ|_*\le|P|_*|Q|_*$, and
truncation can only decrease this sum. For $|P|_*\le1/4$,
\[
            |\mathcal F_h(P)|_*
            \le\frac1{16}+\frac1{32}+\frac9{256}<\frac14 .
\]
Thus $|p_k|_*\le1/4$, its degree-$j$ coefficient is at most $8^j$
in magnitude and the residual has norm at most $1/2$. As the residual
starts in degree $k+1$, its value at $|h|\le1/32$ has magnitude
at most $4^{-k-1}/2$.

For real $|h|\le1/8$, the same estimate maps the interval
$[-1/4,1/4]$ strictly inside itself. The exact $v=t-t_0$ starts at
zero and is continuous, so~\eqref{eq:quadratic-series} prevents it
from reaching the boundary of this interval. There the derivative
of $\mathcal F_h$ with respect to $v$ has magnitude at most
$1/8+(9/8)/4<1/2$. Hence $|v-p_k|$ is at most twice the residual.
Choosing $k=O(\log n)$ with a sufficiently large constant absorbs
the factor $u/2$ in $X$ and leaves half the error allowance.

Finally substitute $r=r_0+R(d_R-d_L)$ and $u=U(u/U)$ in $h$.
The resulting polynomial for $h$ has total degree at most two
and absolute coefficient sum $O(1)$, since $UR/D_0\le2$ and
$|r_0|\le4R$. The polynomial for $X$ has total degree at most
$2k+1$, with individual degrees at most $k+1,k,k$. There are
at most $(k+2)^3$ monomials. Substituting for $h$ grows absolute
coefficient sums by at most a constant to the power $k$, times
a polynomial factor from $U$. The factors themselves are powers
of numbers of magnitude at most two.

For a deterministic implementation, bracket the square root by
bisection and round all scalar operations to sufficiently fine dyadic
grids, with fixed tie breaking. For clarity, a circuit of
$\log^{O(1)}n$ additions and multiplications of numbers of size
$n^{O(1)}$ amplifies elementary absolute errors by at most
$2^{\log^{O(1)} n}$, by induction over the gates. The bounds on
$|P|_*$ and on the coefficient sums above hold also for intermediate
products up to a constant factor. Divisions here have denominators
bounded away from zero after normalization. Thus $\log^{O(1)}n$
guard bits suffice. Round the final coefficients and separate powers
to prescribed inverse-polynomial meshes. There are only
$\log^{O(1)} n$ products of four polynomially bounded factors,
so sufficiently fine meshes leave their total error below the other
half of the allowance.
\end{proof}

\subsection{Batched sums and access to earlier states}

The right side of~\eqref{opt:5} needs the net outflow at each vertex.
Since the offsets in~\eqref{opt:3} are sparse, it is useful to
distinguish the cost of adding the $X$ terms from the cost of
maintaining the offsets.

\begin{theorem}[Divergence of the implicit flows]\label{thm:implicit-sums}
Suppose at most $n^2$ requests on one capacitated graph run the
basic schedule synchronously. Use the surviving rectangles of
Theorem~\ref{thm:dense-interface}, with
capacities and labels as in Definition~\ref{def:difference-ranges}
and Claim~\ref{clm:range-stability}. For any fixed $K>0$ we can
compute, at every step and in every request,
\[
  A_{D_{\rm imp}}^\top x_{D_{\rm imp}}
  \quad\text{to absolute error at most } n^{-K}
  \text{ in each coordinate}.
\]
Given the lists and activation reports, the products for the $X$
terms take $n^{3.953004+o(1)}$ word operations over the whole batch
and all steps. Maintaining offsets and saving past states take
$\widetilde O(M+nT_{\rm ep})$ additional work per request per epoch,
where $M$ bounds the explicit set and $T_{\rm ep}$ bounds the steps
in an epoch. A query for one past implicit flow in that epoch takes
$\log^{O(1)}n$ time to the same accuracy.
\end{theorem}
\begin{proof}
Consider one monomial $\alpha(u_{ij}/U)^p d_L^b d_R^c$ of the
polynomial in Lemma~\ref{lem:separated-polynomial}. Let $B_p$ be
the shared matrix with $(i,j)$ entry $(u_{ij}/U)^p$ on the chosen
capacity subinterval and zero elsewhere. Let $l_i=d_L^b$ on the
left cell of this rectangle and zero elsewhere, and define $r_j$
similarly with $d_R^c$ on the right. Then its contributions are
\[
 \begin{array}{ll}
   \text{outflow at }i & \alpha l_i(B_pr)_i,\\
   \text{inflow at }j  & \alpha r_j(B_p^\top l)_j .
 \end{array}
\]
This uses the fact that a surviving rectangle contains \emph{all}
edges of its mask between the two lists. There is no list of
individual excluded edges to check.

Round the four factors separately as above and clear common powers
of two. The products on $O(\log n)$-bit integers can be evaluated
exactly. The earlier rounding of $y$ changes the flow per arc by
at most $2\nu u^2$ since $|\partial X/\partial r|=a_e(X)^2\le u^2$.
Choose the mesh and the polynomial accuracy so that each arc incurs
at most $n^{-K-3}$ error, including its offset. Each vertex sum has
only $O(n^2)$ terms, giving the required accuracy.

There are $n^{\delta_D+o(1)}$ rectangles per request and $n^{o(1)}$
cell pairs and monomials per rectangle. Group the resulting
$n^{2+\delta_D+o(1)}$ columns by shared matrix. In square blocks,
Lemma~\ref{lem:square-product} gives the following cost over all steps,
including writing the columns and reading the outputs,
\[
          n^{1+\delta_D+2.388+0.525004+o(1)}
                      =n^{3.953004+o(1)}.
\]

\paragraph{Offsets.}
For the set $D_{\rm imp}$ of implicit arcs, also add
$\theta A_{D_{\rm imp}}^\top\Delta_{D_{\rm imp}}$. At the first
midpoint every offset is zero. Thereafter a previously implicit arc
that stays implicit has zero new offset, because the preceding epoch
ends at $\theta=0$ with the same prices and parameter. Thus only
the at most $M$ arcs that were explicit at the preceding boundary
can have nonzero offsets, where $M$ is the explicit arc limit.
Compute their aggregate once. When such an arc becomes explicit,
subtract its contribution at its two endpoints. Use the same dyadic
approximation of the offset for these two operations to avoid drift.
Section~\ref{sec:precision} gives the error bound.

\paragraph{Access to earlier states.}
The comparison procedure in Lemma~\ref{lem:dynamic-leverage} sometimes
asks for an earlier scale on a particular arc. Save $(z,\mu,\theta)$
at every step, including the unnormalized potentials $z$, and record
the initial explicit arcs and the first time each further arc becomes
explicit. Keep the offset dictionary until the end of the epoch.
These records determine membership at any earlier time, and
\eqref{eq:inverse-scalar} reconstructs the implicit flow to any fixed
inverse-polynomial accuracy in $\log^{O(1)}n$ word operations.
The records require $\widetilde O(M+nT_{\rm ep})$ writes per request
and epoch. This bound also covers building the offset dictionary,
subtracting each entry at most once and reading its aggregate at all
vertices once per step.
\end{proof}

%% file: sections/07-regularized-weights.tex
\section{Maintaining regularized weights with implicit rows}
\label{sec:weights}

An arc whose own scale has stayed fixed can still change weight. For example,
if two arcs join the same endpoints, increasing the conductance of one lowers
the fraction of energy carried by the other. How can we find the arcs whose
weights have changed substantially without visiting every arc?

We compare the two ends of selected time intervals, following
\cite[Section~5 and Appendix~C]{BLL21}. Every arc participates in the linear system from
the beginning of the epoch, even if we only start storing its weight after
activation. We first show how to find changes in leverage scores. Then we
bound the extra work caused by updating the weights themselves.

\begin{definition}[Weighted variation]\label{def:weighted-variation}
For a positive diagonal scaling $V$ of the grounded incidence matrix $A$,
write $V_i=V_{ii}$, and write $\log V$ for the vector of logarithms of
these entries. Put $l_i=\sigma_i(VA)$. Join consecutive discrete states by
linear interpolation in $\log V$. The \emph{weighted variation} along
the resulting path is
\[
 \mathcal{V}(V)=\int \sum_i \sigma_i(VA)\, |d\log V_i|.
\]
\end{definition}

In particular, an arc of small leverage contributes little even if its
scale changes frequently. This same quantity controls how much the
scores of \emph{all} arcs can change.

\begin{lemma}[Variation of the leverage scores]\label{lem:proj-var}
Fix a matrix $U$ of full column rank. Along a piecewise smooth path of
positive diagonal matrices $V$, write $z=\log V$, $P=P(VU)$ and
$l_i=P_{ii}$. Then
\[
 \int\|dl\|_1\le 4\int\sum_i l_i\,|dz_i|.
\]
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:opt-mixed}, the derivative is
$dl_i=2\sum_j P_{ij}^2(dz_i-dz_j)$. Since the squares in row or column
$i$ sum to $l_i$,
\[
 \|dl\|_1\le 2\sum_{i,j}P_{ij}^2(|dz_i|+|dz_j|)
            =4\sum_i l_i|dz_i|.
\]
Integrate along the path.
\end{proof}

\begin{remark}[Variation of the full projection]\label{rem:projection-variation}
There is a useful endpoint bound for the entire projection, even
though the algorithm needs only selected rows. Write
$\|M\|_F^2=\sum_{i,j}M_{ij}^2=\operatorname{tr}(M^\top M)$ for
the squared Frobenius norm. Along any path as in the lemma,
\[
     \|P_1-P_0\|_F^2
          \le (z_1-z_0)^\top(l_1-l_0)
          \le 4\|z_1-z_0\|_\infty\int\sum_i l_i\,|dz_i| .
\]
For the first inequality use a straight segment in logarithmic
coordinates, $z(t)=z_0+t h$ for $h=z_1-z_0$, $0\le t\le1$.
Put $R=\operatorname{diag}(h)$ and $B=(I-P)RP$.
The derivative formula in Lemma~\ref{lem:opt-mixed} gives
$P'=B+B^\top$. Since $P(I-P)=0$, we have $B^2=0$ and thus
\[
 \begin{aligned}
 \|P'\|_F^2
 &=2\|B\|_F^2
 =2\operatorname{tr}(PR^2)-2\operatorname{tr}(PRPR)\\
 &=2\sum_i l_i h_i^2-2\sum_{i,j}P_{ij}^2 h_i h_j
 =h^\top l'.
 \end{aligned}
\]
Cauchy--Schwarz on each entry gives
$\|P_1-P_0\|_F^2\le\int_0^1\|P'\|_F^2\,dt=h^\top(l_1-l_0)$.
For the second inequality we may return to the original path, since
$\|l_1-l_0\|_1\le\int\|dl\|_1$ there too. Apply
Lemma~\ref{lem:proj-var}.
\end{remark}

\paragraph{Reporting large potential differences.}
Given vertex potentials $h$ and positive arc scales $G_i$, we need to list
the arcs where the scaled potential difference $|(GAh)_i|$ exceeds a
threshold $\tau>0$. This incidence heavy-hitter query takes
$\widetilde O(n+\|GAh\|_2^2/\tau^2)$ time, with $\widetilde O(1)$
amortized work per scale change for polynomial scale ratios. A zero scale
disables an arc. See \cite[Lemma~F.1]{BLL21} or the construction in
Lemma~\ref{lem:explicit-sample}, using Lemma~\ref{lem:dynamic-edge-partition}.
The latter also supports insertions and deletions. All linear solves below
use fresh grounded Laplacian systems to inverse-polynomial absolute precision
in energy norm (Lemma~\ref{lem:word-solver}, based on~\cite{KOSZ}).

\begin{lemma}[Maintaining leverage scores]\label{lem:dynamic-leverage}
Let $n^{-0.95}\le q\le n^{-0.88}$ and $\xi=n^{-\beta+o(1)}$ with
$\beta=0.000004$. Fix a full column rank grounded incidence matrix $A$ with
$O(n)$ columns. Assume the arcs form a constant number of simple undirected
layers, with names given by layer and endpoints. The presence of a name
can be tested in $n^{o(1)}$ time.

Consider states $V_0,\ldots,V_K$ of a positive diagonal scaling on $O(n^2)$
rows, where $K=n^{O(1)}$. Assume polynomial upper and inverse-polynomial lower
bounds on the scales, and $\|\Delta\log V\|_\infty\le1/10$ between states.
Suppose the following hold.
\begin{itemize}
\item At time zero we receive the list of explicit rows and their scales.
The explicit set only grows and has final size at most $M$.
Let $J$ count activations and explicit scale changes with multiplicity.
\item Every implicit row satisfies $\sigma_i(VA)\le q$. We can query
membership and the scale of one implicit row at a saved state in $n^{o(1)}$
time. The cost of maintaining these saved states is charged separately.
\item At each transition, after saving the new implicit state, we receive
a list of activated or explicitly rescaled rows with their old and new scales.
\end{itemize}
There is a randomized data structure that maintains estimates of
$q+\sigma_i(VA)$ on all explicit rows to logarithmic error at most $\xi$.
It reports only newly initialized or refreshed entries. With high probability
its total work, up to $n^{o(1)}$ factors, is at most
\[
 \xi^{-6}\left(M+J+(K+1)n^{1.3}+q^{-1}\mathcal{V}(V)\right).
 \tag{W1}\label{eq:w1}
\]
This guarantee holds against adaptive update sequences using the realized right-hand
quantities, stopping upon the first violation of any hypothesis.
\end{lemma}

\begin{proof}
We first specify which comparisons suffice for accuracy. We then show how
to make one comparison and charge its work to the variation in its interval.

\emph{When to compare.}
Put $H_0=\lceil\log_2(K+2)\rceil$ and $\tau=\xi/(32H_0)$.
At time $0$ estimate every explicit score to logarithmic error $\xi/8$.
At time $t>0$ compare the endpoints of each interval
\[
   I=(s,t]=(t-2^j,t],\qquad 2^j\mid t,\quad 2^j\le t .
\]
For example, at time $12$ the comparisons start at $11,10,8$. Let $J_I$
be the rows activated or explicitly rescaled during $I$. We nominate all
of $J_I$ for a fresh estimate. Of the rows already explicit at $s$ with
unchanged scale throughout $I$, we must nominate at least those satisfying
\[
 \left|\log\frac{q+\sigma_i(V_tA)}{q+\sigma_i(V_sA)}\right|>\tau .
\]
After the comparisons ending at $t$, refresh the union of nominees to
logarithmic error $\xi/8$.

Why does this suffice? Suppose the last refresh of row $i$ was at time $t_0$.
Partition $(t_0,t]$ into maximal dyadic intervals of the displayed form.
There are at most two of each length, since the parent of each maximal
interval crosses a boundary of $(t_0,t]$. The row passed the tests on all
these intervals. Thus its total logarithmic drift is at most
$2H_0\tau=\xi/16$. Adding the refresh error still gives less than $\xi$.
This proves accuracy by induction, provided each comparison can rely on
the estimates already stored through time $t-1$.

\emph{One sample for both endpoints.}
Fix $I=(s,t]$ and condition on the history before the comparison.
Let $F$ be the rows explicit at $s$ whose scales were unchanged during $I$.
We draw a fresh independent sample of rows. The diagonal matrix $S$ has
$S_i=1/\sqrt{p_i}$ if row $i$ is selected and $S_i=0$ otherwise.
The following three cases partition the rows.
\begin{itemize}
\item Include $J_I$ with certainty. Also include any row of $F$ whose
estimate was refreshed strictly between $s$ and $t$. Inclusion for this
second reason alone does not nominate the row.
\item On all remaining rows of $F$ the stored estimate $\widehat l_i$ of
$q+\sigma_i(VA)$ was the same at times $s,\ldots,t-1$. Set
$p_i=\min\{1,C\tau^{-2}\log n\,\widehat l_i\}$, rounded up to a
power of two within a factor of four.
\item Each row still implicit at $t$ was implicit throughout the interval.
For these rows take $p_i=p_0$ with a dyadic $n^{-0.7}\le p_0<2n^{-0.7}$.
\end{itemize}

Use subscripts $0,1$ locally for the endpoints $s,t$. Put $B_j=V_jA$
and $l_{j,i}=\sigma_i(B_j)$. At both endpoints we have
\[
    l_{j,i}/p_i=O(\tau^2/(C\log n))\qquad(p_i<1).
\]
Indeed, the same stored estimate on an explicit row was accurate at
$s$ and $t-1$, and the last step changes each leverage by at most a
constant factor. On an implicit row use
$q/p_0\le n^{-0.18}=o(\tau^2/\log n)$. Thus for sufficiently large $C$,
with high probability
\[
 L_j=B_j^\top S^2 B_j\quad\text{approximates}\quad B_j^\top B_j
 \quad\text{to relative error }\tau/100\qquad(j=0,1).
\]
Indeed, row $i$ after sampling contributes at most the fraction
$l_{j,i}/p_i$ of the original energy for every vector. Apply
Lemma~\ref{lem:sample-concentration} at the two endpoints, keeping
all rows with $p_i=1$ as a fixed contribution.
These systems have polynomial condition numbers. Indeed full column
rank gives every vertex a path of $O(n)$ edges to ground. Summing
potential differences along such paths gives
$\|h\|_2^2\le O(n^2)\|Ah\|_2^2$. The scale bounds and the spectral
approximations transfer this lower bound up to polynomial factors,
and the upper bound follows by summing over the rows.

\emph{Turning a comparison into a potential query.}
Set
\[
 Y_j=L_j^{-1}B_j^\top S,\qquad Z_j=B_jY_j.
\]
For any arc vector $y$, the potentials $Y_j y$ minimize
$\|SB_jh-y\|_2$ over $h$ on the sampled graph. The vector $Z_jy$ gives
their weighted differences on the full graph. For $i\in F$, the row
$u_j=\mathbf e_i^\top Z_j$ has squared length
\[
  \|u_j\|_2^2=V_{j,i}^2 A_{i,:}L_j^{-1}A_{i,:}^\top
\]
because $Y_jY_j^\top=L_j^{-1}$. Thus it estimates the leverage even when
$i$ is absent from the sample. Append one coordinate $\sqrt q$ to both
$u_0$ and $u_1$. The squared lengths now approximate the regularized scores
to relative error at most $\tau/50$. If the true log scores differ by more
than $\tau$, the logarithms of the two lengths differ by at least $\tau/3$.
Each length is at least $\sqrt q$, so their difference in absolute value
is at least $\tau\sqrt q/4$. The appended coordinates cancel, giving
\[
  \|\mathbf e_i^\top V_0A(Y_1-Y_0)\|_2=\|u_1-u_0\|_2\ge\tau\sqrt q/4 .
\]

We apply the projection method of Spielman and Srivastava%
~\cite[Theorem~2]{SS11} to the difference of the two maps.
Draw a matrix $R$ of independent random signs divided by $\sqrt r$, with
$r=O(\log n)$ columns. Only sampled rows of $R$ are needed. Compute
$(Y_1-Y_0)R$ by $2r$ Laplacian solves. Conditional on $S$, the sign
projection preserves all the relevant lengths within a factor two with high
probability (Claim~\ref{clm:sign-projection}). Thus for every row we must
nominate, at least one projected coordinate divided by $\sqrt q$ has
magnitude at least $\tau/(8\sqrt r)$. Query each column with scales
$V_0/\sqrt q$ on $F$, zero elsewhere, at threshold $\tau/(100\sqrt r)$.
Nominate every result. The gap between these thresholds absorbs solve error.

\emph{The cost of the potential queries.}
One row scale may have grown while another shrank. For the analysis
compare both endpoints to a third graph that uses the larger scale
on every row. Put $V_{*,i}=\max(V_{0,i},V_{1,i})$, $B_*=V_*A$ and
use the same sample $S$ for all three graphs. For $j=0,1,*$ write
\[
  U_j=SB_j,\qquad L_j=U_j^\top U_j,\qquad
  Y_j=L_j^{-1}U_j^\top,\qquad P_j=U_jY_j .
\]
On spectral success $L_*\succeq L_0,L_1$ is positive definite.
We can charge the change of the solved potentials to the changes
of the row scales. For either endpoint $j$ we have
\[
  \|U_j(Y_j-Y_*)\|_F
     =\|P_j-U_jY_*\|_F
     =\|P_*-U_jY_*\|_F
     =\|(U_*-U_j)Y_*\|_F .
\]
For the middle equality, square the norms. The two orthogonal
projections have the same rank and hence the same squared norm.
Their inner products with $U_jY_*$ are both $\operatorname{tr}(U_jY_*)$
since $P_jU_j=U_j$ and $Y_*P_*=Y_*$.

Let $\delta_i=\min\{1,|\log(V_{1,i}/V_{0,i})|\}$ and choose an
endpoint $k(i)$ attaining the larger scale. The last squared norm is
\[
  \sum_i(1-V_{j,i}/V_{*,i})^2(P_*)_{ii}
        \le 2\sum_i \delta_i^2 S_i^2 l_{k(i),i}.
\]
Indeed $0\le1-V_{j,i}/V_{*,i}\le\delta_i$. Row $i$ of $U_*$
agrees with that of $U_{k(i)}$, so $L_*\succeq L_{k(i)}$ and
spectral success give $(P_*)_{ii}\le(P_{k(i)})_{ii}\le2 S_i^2 l_{k(i),i}$.
Here $l_{k(i),i}$ is the leverage in the full graph at that endpoint.
Since $B_0$ and $B_1$ agree on $F$, the triangle inequality through
$Y_*$ and $B_j^\top B_j\preceq 2 L_j$ now give
\[
  \|(B_0(Y_1-Y_0))_{F,:}\|_F^2
    \le 4\sum_{j=0}^1\|U_j(Y_j-Y_*)\|_F^2
    \le 16\sum_i \delta_i^2 S_i^2 l_{k(i),i}.
\]

Condition only on the history before drawing $S$. The variables
$X_i=\delta_i^2 S_i^2 l_{k(i),i}$ are independent. Along the actual
path in $I$, $l_{k(i),i}\le\inf_I l_i+\int_I |dl_i|$ and
$\delta_i^2\le\min\{1,\int_I |d\log V_i|\}$. By
Lemma~\ref{lem:proj-var} the total mean satisfies
\[
  \sum_i\mathbb E X_i=\sum_i\delta_i^2 l_{k(i),i}
  \le\sum_i\int_I \bigl(l_i|d\log V_i|+|dl_i|\bigr)
  \le5\mathcal V_I ,
\]
where $\mathcal V_I$ is the variation on $I$. For $p_i<1$ we have
$X_i\le l_{k(i),i}/p_i\le A_0=O(\tau^2/(C\log n))$.
For independent $0\le X_i\le A_0$, convexity gives
$e^{X_i/A_0}\le 1+(e-1)X_i/A_0$. Multiplying expectations and
applying Markov's inequality bounds their sum with high probability by
$(e-1)\sum_i\mathbb E X_i+O(A_0\log n)$. Adding back the deterministic
terms and intersecting with spectral success and the sign projection's
upper bounds on row lengths gives
\[
 \|(B_0(Y_1-Y_0)R)_{F,:}\|_F^2
   =O(\mathcal V_I+\tau^2).
\]
The query scales supply a factor $1/q$ in squared length, and the
inverse squared threshold is $O(r/\tau^2)$. Since $r=O(\log n)$ and
intervals of one length have disjoint interiors, summing the query
costs, including their output lists, gives
\[
  \widetilde O\left((K+1)n+\tau^{-2}q^{-1}\mathcal V(V)+K/q\right).
\]
The last term is at most $Kn$.

\emph{Refreshing scores.}
At time $t>0$ use $Y_1$ from the length-one comparison, corresponding to
the current state. After deciding the nominees draw a fresh sign matrix
$R$, with $r=O(\xi^{-2}\log n)$ columns scaled by $1/\sqrt r$.
For each nominee compute
$q+\|\mathbf e_i^\top V_t A Y_1R\|_2^2$ by subtracting endpoint
potentials. Conditional on the sample and nominee list, the sign estimate
and the spectral approximation give logarithmic error at most $\xi/8$
with high probability. At initialization use the same procedure with all
explicit rows included deterministically and rate $p_0$ on implicit rows.

\emph{Generating the sample and accounting for the work.}
For each dyadic level keep a list of rows activated, rescaled or
refreshed since the left endpoint, together with their old scales as
needed. Include each distinct row on this list once with probability one.
Keep the explicit estimates from $t-1$ in lists by their rounded
probability. Use independent geometric skips on these lists, discarding
hits on the rows already included with certainty. Finally use geometric
skips at rate $p_0$ through the $O(n^2)$ possible arc names, keeping
only names present and implicit at $t$. Read the implicit endpoint
scales from the saved states.

Each level also maintains a potential query structure on the unchanged
explicit rows. Disable a row on its first scale change, and insert it at
its new scale when the level resets, along with any newly activated rows.
Refreshing a score alone leaves this structure unchanged.

The estimates at $t-1$ sum to $O(n+mq)$, where $m=O(n^2)$. Apart from
deterministic inclusions, the preceding scalar tail bound gives sample
size
\[
   O\bigl(n^{1.3}+\tau^{-2}(n+mq)\log n\bigr)=O(n^{1.3})
\]
with high probability. This bound also pays for the generated names
discarded in both passes. Here $mq=O(n^{1.12})$ and
$\tau^{-2}=n^{2\beta+o(1)}$. Writing $R_*$ for the total number of refreshes, the total size of the
lists of changes is $O((J+R_*)\log(K+2))$. Indeed, each event occurs in one
list per level until its next reset. The number of refreshes is at most
$M+\sum_I|J_I|$ plus the number of potential query reports, and
$\sum_I|J_I|=O(J\log(K+2))$. In particular, including past refreshes in
a sample never creates another nomination merely by inclusion.

There are $O((K+1)\log(K+2))$ samples, each requiring at most
$O(\xi^{-2}\log n)$ solves, with the same factor for the cost per
refreshed score. By Lemma~\ref{lem:word-solver}, the work per solve is
near-linear in the sample size plus $n$. Combining these bounds gives
\eqref{eq:w1}, with room in the factor $\xi^{-6}$. Inverse-polynomial
solve errors of sufficiently high degree preserve the threshold gaps
and contribute negligible squared length. At every comparison the history
is fixed before the sample is drawn, so the union bound over the polynomial
number of tests also applies to adaptive sequences.
\end{proof}

\subsection{A stable iteration for the regularized weights}
\label{sec:iter-weight}

In Lemma~\ref{lem:dynamic-leverage} the row scales were supplied externally. For Lewis
weights the row scaling $V_i$ depends on the weight being computed. We
now bound the extra variation this dependence creates.

At a solver state write $C_0$ for the stored approximation to the diagonal
matrix $C$ of local scales. On explicit arcs require logarithmic error at
most $\zeta=\gamma/(\log n)^5$. On implicit arcs use the actual scale
$a_i(x_i)$, including the offset in~\eqref{opt:3}. In this subsection $b$
denotes a positive trial vector of weights. Set
\[
  V_i=(C_0)_i b_i^{-d/2},\qquad l_i=\sigma_i(VA),\qquad F_i(b)=q+l_i-b_i .
\]
A zero of $F$ is the exact weight vector for $C_0$. Write $\widehat l_i$
for the estimate of the \emph{regularized} score $q+l_i$ returned by
Lemma~\ref{lem:dynamic-leverage} at tolerance $\xi=\zeta/1000$.

Keep $b_i=q$ on all implicit arcs. Their leverage is small even when
the trial weights of the explicit arcs are arbitrary. Indeed, in every
surviving expander of Section~\ref{sec:dense}, the scales
$a_i(x_i)q^{-d/2}$ are comparable. Applying the energy estimate in
Lemma~\ref{lem:opt-weight-cover} within the expander gives
\[
  l_i\le n^{-1+\delta_D+o(1)}\le n^{-0.955}=o(q\zeta)
\]
for the basic schedule, where $\delta_D=0.04$. Other rows can only
increase the total energy. The argument below needs just $l_i=o(q\zeta)$
on the implicit arcs.

\paragraph{The update rule.}
Use the same averaging as in Lemma~\ref{lem:opt-mixed}.
In each round update the selected explicit rows simultaneously by
\[
     b_i^+=\bigl(b_i^3\widehat l_i\bigr)^{1/4}.
\]
All other entries stay fixed.
\begin{enumerate}
\item At the start of an epoch set every $b_i=q$ and take $O(\log n)$
rounds selecting every explicit row. Use a new static initialization of
Lemma~\ref{lem:dynamic-leverage} for each round. Then initialize the
dynamic structure at the resulting $b$.
\item After each path step, supply the changes of $C_0$ with $b$ fixed.
Activate new explicit rows with their old value $b_i=q$. Take $O(\log n)$
rounds, selecting exactly those explicit rows for which
$|\log(\widehat l_i/b_i)|>\zeta$. Supply the resulting batch of changes
of $V$ after each round, obtaining refreshed estimates for the next round.
\end{enumerate}
A list of eligible rows avoids a scan. Recheck eligibility only when
$b_i$ or $\widehat l_i$ changes or the row first becomes explicit. Every
row selected in a round changes $b_i$ and is therefore rechecked.

\begin{claim}[Accuracy of the stored weights]\label{clm:weight-accuracy}
After initialization and after each path step,
$\|\log b-\log w\|_\infty\le 10\zeta$, where $w$ denotes the true weights
for $C$. All changes of $V$ after initialization satisfy the single-step
hypothesis of Lemma~\ref{lem:dynamic-leverage}.
\end{claim}
\begin{proof}
Let $w^0$ denote the exact weights for $C_0$ and
$E_b=\|\log b-\log w^0\|_\infty$. The exact unrestricted map
$\mathcal T_i(b)=(b_i^3(q+l_i))^{1/4}$ contracts logarithmic errors by
$3/4$ globally, as proved in Lemma~\ref{lem:opt-mixed}.
On selected rows the logarithmic error in evaluating this map is at most
$\xi/4$. On a skipped explicit row the error is at most $(\zeta+\xi)/4$.
On an implicit row it is $\tfrac14\log(1+l_i/q)=o(\zeta)$. Hence
\[
     E_{b^+}\le\tfrac34 E_b+0.3\zeta ,
\]
with slack for rounding. At initialization the starting error is
$O(\log n)$ and no explicit row is skipped. After $O(\log n)$ rounds
$E_b\le2\zeta$. By Lemma~\ref{lem:dynamic-leverage} at $K=0$, the total
initialization work is $n^{o(1)}\xi^{-6}(M+n^{1.3})$.

Between path steps the true scales change by $O(\gamma)$ in logarithm.
The stored scales are within $\zeta$ of them, so
$\|\Delta\log C_0\|_\infty=O(\gamma)$ as well. By
Lemma~\ref{lem:opt-mixed}, $\|\Delta\log w^0\|_\infty=O(\gamma)$ and
$\|\log w^0-\log w\|_\infty\le4\zeta$. Thus each new step starts with
$E_b=O(\gamma)$ and the displayed recurrence keeps it there, returning
$E_b$ to at most $2\zeta$ by the last round. In particular the logarithmic
error relative to $w$ is at most $6\zeta$, leaving margin in the claim.
Each online batch changes $\log V$ by $O(\gamma)<1/10$. This conclusion
uses only estimates from earlier batches, justifying the calls inductively.
\end{proof}

\paragraph{Charging updates to a residual.}
A small error per coordinate does not by itself bound the number of updates.
For this we track the sum $\|F(b)\|_1$ over all arcs, including implicit arcs.

\begin{claim}[Cost of a simultaneous round]\label{clm:weight-round}
With $C_0$ fixed, every online update batch $\Delta b=b^+-b$ satisfies
\[
    \|F(b+\Delta b)\|_1\le\|F(b)\|_1-\|\Delta b\|_1 .
\]
Moreover each changed entry has $|\Delta b_i|=\Omega(\zeta b_i)$.
\end{claim}
\begin{proof}
During an online round $b$ is within $O(\gamma)$ in logarithm of $w^0$.
Gram comparison gives $q+l_i=(1+O(\gamma))b_i$, also along the line segment
from $b$ to $b+\Delta b$. On a selected row the estimated log ratio exceeds
$\zeta$ in magnitude, while the estimate has error at most $\zeta/1000$.
Thus the update has the sign of $F_i(b)$. Expanding the fourth root at one,
\[
 \Delta b_i=\tfrac14(1+O(\gamma))(\widehat l_i-b_i),\qquad
 c\zeta b_i\le|\Delta b_i|\le 0.3|F_i(b)|
\]
for an absolute $c>0$. The strict slack in these estimates permits the
rounding of Section~\ref{sec:precision}.

To understand the change of $F$, vary one weight $b_j$. Its effect on
the scores has nonnegative entries away from $j$, and totals zero because
the sum of the scores is the rank. More precisely, the projection derivative
in Lemma~\ref{lem:opt-mixed} gives
\[
  DF=-I-d\bigl(\operatorname{diag}(l)-P\circ P\bigr)
                    \operatorname{diag}(b)^{-1},\qquad P=P(VA),
\]
where $\circ$ means entrywise multiplication. Each column sums to $-1$,
with nonnegative off-diagonal entries. The diagonal entry in column $j$
is $-1-d(l_j-l_j^2)/b_j$, between $-2.2$ and $-1$ for large $n$.
These properties pass to $G=\int_0^1 DF(b+s\Delta b)\,ds$.

We have $F(b+\Delta b)=F(b)+G\Delta b$. First apply the diagonal part of
$G$. Since $2.2\cdot0.3<1$, this reduces $|F_i|$ by precisely
$|G_{ii}||\Delta b_i|$ without changing its sign. The off-diagonal part
can add back at most $(|G_{jj}|-1)|\Delta b_j|$ from column $j$.
Thus
\[
 \|F(b+\Delta b)\|_1
 \le \|F(b)\|_1-\sum_j\left(|G_{jj}|-\sum_{i\ne j}G_{ij}\right)|\Delta b_j|
 = \|F(b)\|_1-\|\Delta b\|_1 .
\]
\end{proof}

Let $\mathcal A$ denote the variation of $V$ from all changes of $C_0$
in an epoch, with $b$ held fixed during each such change. These external
changes can increase $\|F(b)\|_1$ by at most $4\mathcal A$ in total, by
Lemma~\ref{lem:proj-var}. Activation alone leaves $b_i=q$ unchanged.
At the start of the online phase $\|F(b)\|_1=O(n+qM)$. Indeed, implicit
rows contribute $\sum_{i\ \mathrm{implicit}}l_i\le n$ and explicit rows
have $|F_i|=O(\zeta b_i)$ with $\sum_{i\in E}b_i=O(n+qM)$.
Summing Claim~\ref{clm:weight-round} over all rounds gives
\[
 \sum_{\mathrm{batches}}\|\Delta b\|_1 = O(n+qM+\mathcal{A}),\qquad
 \mathcal{V}(V) = O(n+qM+\mathcal{A}).
 \tag{W2}\label{eq:w2}
\]
For the second bound, during a weight update
$|d\log V_i|=\tfrac d2|d\log b_i|$ and $l_i=O(b_i)$ along the
log-linear interpolation. Each coordinate changes monotonically, so its
contribution to the variation is $O(\int b_i|d\log b_i|)=O(|\Delta b_i|)$.
Also, every changed entry moves by $\Omega(q\zeta)$. The total number of
individual weight changes in an epoch is therefore
$O((n+qM+\mathcal A)/(q\zeta))$, summed over all rounds.

\paragraph{External variation.}
Let $\mathcal A_E=\sum w_i|\Delta\log(C_0)_i|$, summed over changes of
stored explicit scales in one epoch, excluding initialization. On activation
include only the switch from the new exact scale to its stored value.
This changes the logarithm by at most $\zeta$ when $w_i=O(q)$, so all
such switches contribute $O(\zeta qM)$ to $\mathcal A_E$.
Gram comparison gives $l_i=O(w_i)$ throughout each scale change, so
the contribution to $\mathcal A$ is $O(\mathcal A_E)$.

For rows implicit at the start of a step, include the whole movement of
the exact scale, even for rows activated at the end. On these rows
\eqref{opt:6} has $R_i=1$ and $g_i=0$, so
$\sum_{i\ \mathrm{implicit}}w_i|\Delta\log a_i|^2=O(\gamma^2)$.
By Cauchy--Schwarz, $l_i=O(w_i)$ and $\sum_i l_i\le n$,
\[
   \sum_{i\ \mathrm{implicit}}l_i|\Delta\log a_i|
   \le \left(\sum_i l_i\right)^{1/2}
       \left(\sum_{i\ \mathrm{implicit}}l_i|\Delta\log a_i|^2\right)^{1/2}
   = O(\sqrt n\,\gamma).
\]
The bound holds at each point of the interpolation. Thus over $t$ steps,
\[
 \mathcal{A} = O\bigl(\mathcal{A}_E + qM + t\sqrt{n}\,\gamma\bigr).
 \tag{W3}\label{eq:w3}
\]
Thus the analysis sums the implicit contribution over the whole graph.
The algorithm reads the scales of implicit arcs only on sampling or
activation. We can now express its work using the changes to the
explicit scales alone.

\begin{theorem}[Maintaining the regularized Lewis weights]\label{thm:weight-maintenance}
Consider one epoch of $t$ valid path steps with at most $M$ explicit
arcs, under the graph, scale range and access assumptions of
Lemma~\ref{lem:dynamic-leverage}. Take $n^{-0.95}\le q\le n^{-0.88}$
and use $C_0$ as above with
$\zeta=\gamma/(\log n)^5$ and $\xi=\zeta/1000$. Assume every implicit
row has leverage $o(q\zeta)$ for the scalings $V$ used in the iteration.
Let $J_E$ count changes of stored explicit scales after initialization,
including activations, and let $\mathcal A_E$ be their weighted
variation as above. Put
\[
       B_{\rm move}=n+qM+\mathcal A_E+t\sqrt n\,\gamma .
\]
With high probability the algorithm maintains
$\|\log b-\log w\|_\infty\le10\zeta$ at initialization and after
every step, keeping $b_i=q$ on implicit arcs. It makes
$O(B_{\rm move}/(q\zeta))$ individual online weight changes. Excluding
the cost of saving implicit states, the total work is at most
\[
 n^{o(1)}\xi^{-6}
 \left(M+J_E+(t+1)n^{1.3}+\frac{B_{\rm move}}{q\zeta}\right).
\]
\end{theorem}
\begin{proof}
Claim~\ref{clm:weight-accuracy} gives accuracy and the successive
scale bound needed in Lemma~\ref{lem:dynamic-leverage}. By
\eqref{eq:w2} and~\eqref{eq:w3}, both the variation $\mathcal V(V)$
and the total absolute movement of the online weights are
$O(B_{\rm move})$. Each changed entry consumes $\Omega(q\zeta)$
of this movement by Claim~\ref{clm:weight-round}. Therefore the
change count $J$ in~\eqref{eq:w1} is at most
$J_E+O(B_{\rm move}/(q\zeta))$. Substitution in~\eqref{eq:w1}
with $O((t+1)\log n)$ rounds, including the static initializations,
gives the work bound. The eligibility list costs at most logarithmic
work per changed weight or refreshed estimate.
\end{proof}

Section~\ref{sec:explicit} bounds $J_E$ and $\mathcal A_E$ by analyzing
the sampled flow updates.

%% file: sections/08-explicit-updates.tex
\section{Explicit edges and independent correction samples}
\label{sec:explicit}

Even the explicit set can be too large to scan at every step.
Suppose a high-degree vertex changes its potential. How can we make
independent decisions for all its incident arcs without computing the
change of each reduced cost? We use the fact that at least one endpoint
of an arc with a large potential difference must be far from the median
in its expander. This lets us sample many arcs at once from adjacency
lists. We use a single sample for both terms of the explicit flow update.
Only sampled flows change, and the same sample tells us when to refresh
the reduced costs.

All work bounds in this section are for one terminal pair. Use the
notation of Section~\ref{sec:optimization}. With $P_0=\lceil n^\kappa\rceil$
epochs, let
\[
  T=\widetilde O(n^{(1+\delta)/2+\beta}),\quad
  M=\lceil n^{2-2\kappa+2\chi}\rceil,\quad
  \zeta=\gamma/(\log n)^5,\quad 0<\chi<\beta/2.
\]
Here $T$ bounds the total number of steps and $M$ bounds $|E|$ in every
epoch. We give the work bounds in terms of $T,M,P_0,q$. Inequalities
that substitute $\delta$ and $\kappa$ are for the basic schedule.
All estimates used in a step are fixed before drawing its correction
sample. As in Section~\ref{sec:optimization}, we bound failure
probabilities up to the first violation of the hypotheses.

\subsection{Independent sampling from an incidence product}

We adapt the expander sampling argument of van den Brand et al.~\cite[Section~5]{BLN20}.

\begin{lemma}[Sampling arcs by potential difference]\label{lem:explicit-sample}
Suppose the explicit arcs $E$ lie in a constant number of simple undirected
layers. Let $G$ be positive diagonal with polynomial scale ratios.
For a query potential $h$, put $r=GA_Eh$. Given $F,\gamma>0$, we can
sample the arcs independently with probabilities
$p_i\ge\min(1,F|r_i|/\gamma)$ and return each sampled arc with its exact
probability. Both the conditional expected work and a high-probability
bound on the work per query are
\[
 \widetilde O\!\left(n+\frac{F}{\gamma}\sqrt{|E|}\,\|r\|_2\right).
\]
With valid partitions the same structure deterministically lists all rows
satisfying $|r_i|\ge b_0$, for $b_0>0$, in
$\widetilde O(n+\|r\|_2^2/b_0^2)$ work.
Insertions, deletions and scale changes cost $\widetilde O(1)$ amortized.
The guarantees hold with high probability for adaptive polynomial-length
sequences.
\end{lemma}
\begin{proof}
Restore the grounded vertex $o$ with $h_o=0$. We may use separate layers
for opposite orientations, the return arc and each orientation of the
ground star. Split each layer into dyadic buckets $D/2<G_i\le D$.
A change of bucket costs a deletion and an insertion. In every bucket
maintain the partition of Lemma~\ref{lem:dynamic-edge-partition}, with
conductance $\varphi=(\log n)^{-O(1)}$. For each part $Q$ keep indexed
adjacency lists, recording each edge's positions at both ends. The lemma
reports changes of membership, so maintaining these lists costs only a
polylogarithmic factor per update.

For each part $Q$ choose a median $m_Q$ of the potentials $h_u$
with weights $\deg_Q(u)$, as in Section~\ref{sec:dense}. Sorting
lets us take an actual stored potential as the median.
At each $u$ in $Q$, use a separate independent trial for every incident
edge, all with probability
\[
 p_{Q,u} = \min\!\left(1,\,\frac{2FD\,|h_u-m_Q|}{\gamma}\right),
\]
rounded up to a dyadic probability within a factor of two, allowing
an additional inverse-polynomial floor. The probability is constant on
the adjacency list of $(Q,u)$, so geometric skips generate just the
successful positions (Lemma~\ref{lem:geometric-skips}). Report $e=uv$ once
if either end succeeds, with probability
\[
 p_e = 1 - (1-p_{Q,u})(1-p_{Q,v}).
\]
The two trials for each edge are disjoint from the trials for all other
edges, even at a shared endpoint. This proves independence. Also
$|h_u-h_v|\le2\max\{|h_u-m_Q|,|h_v-m_Q|\}$, so
\[
   p_e\ge\max\{p_{Q,u},p_{Q,v}\}
        \ge\min(1,FG_e|h_u-h_v|/\gamma).
\]

The median bound of Lemma~\ref{lem:conductance-gap} and $D<2G_i$ give
\[
 \sum_{u\in V(Q)}\deg_Q(u)\,D^2(h_u-m_Q)^2
 \le \frac{2D^2}{\varphi^2}\sum_{uv\in E(Q)}(h_u-h_v)^2
 \le \frac{8}{\varphi^2}\sum_{i\in E(Q)} r_i^2.
\]
Apply Cauchy--Schwarz over the $2|E|$ incidences, writing $D_Q$ for
the bucket upper bound of $Q$. The expected number of successful trials
is bounded by
\[
\begin{aligned}
  \sum_{Q,u}\deg_Q(u)p_{Q,u}
     &\le O(1)+O\!\left(\frac F\gamma\right)\sqrt{2|E|}
       \left(\sum_{Q,u}\deg_Q(u)D_Q^2(h_u-m_Q)^2\right)^{1/2}\\
     &=\widetilde O\!\left(1+\frac F\gamma\sqrt{|E|}\,\|r\|_2\right).
\end{aligned}
\]
Here the additive constant pays for the small floors. A scalar Chernoff
bound gives the same estimate with high probability up to an additive
$O(\log n)$. Computing all the medians and starting the skips costs
$\widetilde O(n)$ by the bound on total vertex occurrences in
Lemma~\ref{lem:dynamic-edge-partition}.

To list all $|r_i|\ge b_0$, inspect the whole list at $(Q,u)$ exactly when
$D_Q|h_u-m_Q|\ge b_0/2$. Every required edge appears in such a list.
Testing individual edges and suppressing duplicates costs at most the
number of inspected incidences, up to logarithmic factors. That number is
bounded by
\[
  \frac4{b_0^2}\sum_{Q,u}\deg_Q(u)D_Q^2(h_u-m_Q)^2
       \le \frac{32}{\varphi^2 b_0^2}\|r\|_2^2 .
\]
This gives the deterministic query used in Section~\ref{sec:weights}.
To disable a row, delete it from its bucket.
\end{proof}

\paragraph{The two samples in a step.}
We use the same lists to form the system matrix before the solve and
to sample the flow update with fresh randomness afterwards.
Lemma~\ref{lem:explicit-direction} below groups the explicit arcs into
polylogarithmically many classes $J$. Each class has a common step
$g_J=g_i$ and a common rounded weight $b'_J=(1+o(1))\tilde w_i$ for
$i\in J$. Even arcs with $g_i=0$ belong to such classes. For the
class probabilities let $\operatorname{up}(p)$ be a stored dyadic
number in $[p,\min(1,2p)]$. The inputs to this rounding are at least
inverse polynomial.

\begin{lemma}[Sampling before and after the solve]\label{lem:explicit-pair-samples}
Given these class lists at every valid step, one can sample the
explicit contribution to the system in~\eqref{opt:5} with additive
spectral error at most $\pm O(\epsilon)\bar H$ with high probability.
After the solve, one can draw independent corrections conditional on
the history through the solve, with the probabilities required in
Section~\ref{sec:optimization}. The total work for both samples
over $T$ steps, excluding changes to the lists, is with high probability
\begin{equation}\label{eq:explicit-draws}
 \widetilde O\!\left(T\left(n+(n+qM)\epsilon^{-2}
                                  +F\sqrt{M/q}\right)\right).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Before the solve.}
On each class list, use geometric skips to sample the arcs independently
with probability
\[
   p_J^{\mathrm{wt}}=\operatorname{up}\!\left(
     \min\!\left\{1,\frac{CL^2 b'_J\log n}{\epsilon^2}\right\}\right)
\]
for a sufficiently large constant $C$. For the explicit contribution
to $\tilde H$, divide each sampled Gram term by $p_J^{\mathrm{wt}}$.
The term itself still uses the individual weight $\tilde w_i$. The explicit
subgraph may be disconnected. Accordingly apply matrix Chernoff relative
to the full matrix $\bar H=A^\top\tilde C^2\tilde W^{-1}A$, treating its
implicit part as a deterministic summand. Each explicit row has leverage
$O(\tilde w_i)=O(b'_J)$ in the full matrix by Section~\ref{sec:optimization}.
The sampling error is therefore bounded above and below by
$\pm O(\epsilon)\bar H$ with high probability. The approximation of
Section~\ref{sec:dense} to the implicit part adds at most this much error,
since the implicit part is bounded by $\bar H$ in positive semidefinite
order. This gives the matrix for~\eqref{opt:5}.

\emph{After the solve.}
We sample often enough to control both terms of the explicit step and
to detect accumulated changes in reduced cost. Let $F\ge1$ be the
constant of Section~\ref{sec:optimization} and set
\[
     F'=\max\{2F,C_9(\log n)^6\},
\]
where $C_9$ is a sufficiently large constant. With fresh randomness use
the following independent trials.
\begin{itemize}
\item Apply Lemma~\ref{lem:explicit-sample} with $F'$ in place of $F$,
$G_i=\tilde a_i/\tilde w_i$ and $h=h_*$. Thus $r$ is the explicit
restriction of $r_*$ from~\eqref{opt:5}.
\item Sample each arc on the class list $J$, again by geometric skips,
with probability
\[
  p_J^{\mathrm{cl}}=\operatorname{up}\!\left(
    \max\{p_J^{\mathrm{wt}},\min(1,F'|g_J|/\gamma)\}\right).
\]
This one draw covers both the weight and the direction.
\end{itemize}
For $i=uv$ in class $J$ and expander $Q$, keep the union of all
successes and use its actual probability
\[
  p_i^{\mathrm{tot}}=1-(1-p_{Q,u})(1-p_{Q,v})(1-p_J^{\mathrm{cl}}).
\]
Finish all draws and record the probability of each sampled arc before
changing any lists. Set $R_i=1/p_i^{\mathrm{tot}}$ on success and zero otherwise.
Conditional on all data before these draws, the multipliers are independent
and have mean one. The union probability dominates each component probability.
In particular, the endpoint and class trials together give a lower
bound $\min(1,F'\max\{|g_i|,|r_{*,i}|\}/\gamma)$. Since $F'\ge2F$ and
$b'_J\ge w_i/2$ for large $n$, taking $C\ge 4C_2$ gives
\[
  p_i^{\mathrm{tot}}\ge
     \min\!\left(1,\frac{C_2 L^2w_i\log n}{\epsilon^2}
                  +\frac F\gamma\max\{|g_i|,|r_{*,i}|\}\right).
\]

Indeed $\max\{\min(1,2a),\min(1,2b)\}\ge\min(1,a+b)$ for $a,b\ge0$.
This is the probability required in Section~\ref{sec:optimization}.

The expected size of the first sample is
$\sum_J |J|p_J^{\mathrm{wt}}=\widetilde O((n+qM)\epsilon^{-2})$
since $\sum_{i\in E}w_i\le n+qM$. For the second sample,
\[
 \sum_J |J|p_J^{\mathrm{cl}}
   \le 2\sum_J |J|p_J^{\mathrm{wt}}
           +\frac{2F'}{\gamma}\sum_{i\in E}|g_i|.
\]
For the endpoint and class draws, respectively, we use
\[
 \|r\|_2\le q^{-1/2}\|r_*\|_w=O(\gamma/(L\sqrt q)),\qquad
 \sum_{i\in E}|g_i|\le\sqrt{M/q}\|g\|_w=O(\gamma\sqrt{M/q}/L).
\]
Thus the factor $F'/F$ costs only logarithms. Apply
Lemma~\ref{lem:explicit-sample} to the endpoint trials and scalar
concentration to the class trials at each step. Summing gives
\eqref{eq:explicit-draws}, including the cost of reading the samples.
\end{proof}

\subsection{Updating the stored flows and scales}

Store $x_i$ on every explicit row, together with its local scale
$\tilde a_i=(C_0)_i=a_i(x_i)$ to the precision of Section~\ref{sec:precision}.
On a sampled row add
\[
    \Delta x_i=\frac{\tilde a_i}{p_i^{\mathrm{tot}}}(g_i-r_{*,i})
\]
using the old scale, and recompute the scale at the new flow. All other
explicit flows and scales stay fixed. In particular the scale used by
Section~\ref{sec:weights} tracks the current flow at every step.

\begin{lemma}[Movement of the explicit scales]\label{lem:explicit-move}
With high probability, for a single terminal pair the total number $J_x$
of explicit flow initializations and sampled updates over all $P_0$ epochs
satisfies
\[
 J_x = \widetilde O\!\left(P_0 M + T\sqrt{M/q}\right).
\]
Let $\mathcal A_E$ be the sum over epochs of the stored-scale variation
in Section~\ref{sec:weights}, including the switch of scales on activation
but excluding epoch initialization. Simultaneously,
\[
 \mathcal{A}_E
 = \widetilde O\!\left(T\gamma\sqrt{n+qM} + \zeta q P_0 M\right)
 \le n^{1+\delta-\kappa+\chi+o(1)}.
\]
\end{lemma}
\begin{proof}
There are at most $P_0M$ initializations. Each subsequent update uses
one correction sample. Since $n\le qM$ and
$qM\epsilon^{-2}=o(\sqrt{M/q})$ in our schedules, \eqref{eq:explicit-draws}
gives the bound on $J_x$. For the latter comparison use
$q^{3/2}\sqrt M\epsilon^{-2}\le n^{-0.32+2\beta}$ when $q\le n^{-0.88}$
and $M\le n^2$, up to constants.

For the weighted variation, condition on the state, direction, solve
and sampling probabilities just before the correction sample. On every
explicit arc $i$ the magnitude of the normalized step $e_i$ is at most
\[
     X_i=\frac{\tilde a_i}{a_i}R_i\bigl(|g_i|+|r_{*,i}|\bigr)
\]
up to negligible rounding. These variables are independent conditional
on the given data. The displacement caps on $g_i$ and $r_{*,i}$ give
$X_i=O(\gamma)$ on every draw. Since $\mathbb E R_i=1$ and
$\sum_{i\in E}w_i\le n+qM$, Cauchy--Schwarz gives
\[
 \mathbb E\sum_{i\in E}w_i X_i
 \le O(1)\sqrt{n+qM}\bigl(\|g\|_w+\|r_*\|_w\bigr)
 =O\!\left(\frac{\gamma\sqrt{n+qM}}{L}\right).
\]
Apply the bounded-variable tail estimate in the proof of
Lemma~\ref{lem:dynamic-leverage} with $w_iX_i=O(\gamma)$ and take a union
bound over the steps. With high probability
\[
   \sum_{\text{steps}}\sum_{i\in E}w_i|e_i|
       =\widetilde O(T\gamma\sqrt{n+qM}).
\]
This event is used only to bound work. The potential estimate
in Section~\ref{sec:optimization} still uses the entire distribution
of the correction sample.

Since $|a_i'|\le1$ and $\|e\|_\infty=O(\gamma)$, the change of
$\log(C_0)_i$ is $O(|e_i|)$ up to negligible rounding. The weight at
the end of the step is within a factor $1+O(\gamma)$ of the weight at
the start by Lemma~\ref{lem:opt-mixed}. Thus the same bound applies to
$\mathcal A_E$ on previously explicit rows. On activation the logarithmic
error in storing a scale is at most $\zeta$ and the weight is $O(q)$.
All such switches together cost $O(\zeta qP_0M)$, giving the claimed
estimate.
For the basic schedule, $T\gamma\sqrt{n+qM}$ has exponent at most
$1+\delta-\kappa+\chi$ and $\zeta qP_0M$ has exponent
$1+\delta-\kappa+2\chi-\beta$, up to $o(1)$.
\end{proof}

\paragraph{Interaction with regularized weight maintenance.}
After updating the sampled flows and initializing newly activated arcs,
supply the changes of $C_0$ to the algorithm of
Theorem~\ref{thm:weight-maintenance}. Their count over all epochs
is bounded by $J_x$, since a stored scale changes only on a sampled
update or an activation.
The saved states for implicit arcs include the offsets in~\eqref{opt:3}.
On explicit arcs the weight structure maintains $\tilde w_i=b_i$ with
logarithmic error $O(\zeta)$. Let $J_w$ count all online changes of
explicit weight entries, including every intermediate round. Each change
has magnitude $\Omega(q\zeta)$. Summing the change bound of
Theorem~\ref{thm:weight-maintenance} over epochs and applying
Lemma~\ref{lem:explicit-move} gives
\[
 J_w
 = \widetilde O\!\left(\frac{P_0(n+qM) + \mathcal{A}_E + T\sqrt{n}\,\gamma}{q\zeta}\right)
 \le n^{2-\kappa+2\chi+\beta+o(1)}.
\]
For the basic schedule, the three numerator terms have exponents at most
$1+\delta-\kappa+2\chi$, $1+\delta-\kappa+\chi$ and $1+\delta/2$.
The first dominates since $2\kappa<\delta$. Updating the sampling
lists and gradient classes costs polylogarithmic amortized work per
changed stored value. All new estimates are for the next step.

\subsection{Keeping reduced costs current}

A flow stays fixed between samples, but its reduced cost may move in
either direction. The logarithmic factor in $F'$ bounds the total absolute
movement before the next sample, even for a sequence of adaptive solves.

\begin{claim}[Drift between samples]\label{clm:explicit-drift}
With high probability, for every explicit arc $i$ and every interval of
steps in an epoch on which $i$ is explicit and never sampled,
\[
    \sum_{\text{interval}} |r_{*,i}|\le \zeta/16 .
\]
\end{claim}
\begin{proof}
Fix the arc and a possible starting step. At any step write $d=|r_{*,i}|$
and $a=C_9\log n/\zeta$. The value of $d$ is known before the draw.
Since $F'\ge C_9(\log n)^6$ and $\zeta=\gamma/(\log n)^5$, the sampling
probability is at least $\min(1,ad)$. Thus
\[
  \mathbb E\bigl[\mathbf1_{\{i\ \mathrm{missed}\}}e^{ad}
                   \mid\text{history before the draw}\bigr]\le1 .
\]
For $ad\le1$ use $(1-ad)e^{ad}\le1$, and for $ad>1$ a miss is impossible.
Iterate the conditional bound to any fixed end step, setting the product
to zero if the arc is ineligible or a prior hypothesis has failed.
Markov's inequality bounds the probability of an unbroken run of misses
with sum above $\zeta/16$ by $\exp(-a\zeta/16)=n^{-C_9/16}$.
Take a union bound over all arcs and intervals. There are only polynomially
many, so a sufficiently large $C_9$ gives the desired failure probability.
\end{proof}

Store a common value $\bar\mu$ within logarithmic error $\zeta$ of $\mu$.
Refresh it when the error first reaches $\zeta/2$, and at epoch starts.
Since $\mu$ decreases monotonically over a polynomial range, these events
cost $\widetilde O((P_0+1/\zeta)M)$ in all, even if we scan the entire
explicit set each time.

On each explicit arc store $\bar s_i$. Set it to the current reduced cost
$c_i-(Az)_i$ on initialization, on every correction hit and whenever
$\tilde a_i,\tilde w_i$ or $\bar\mu$ changes. On a hit use the updated
potential $z$, even if the flow increment was zero. This costs one endpoint
lookup per such event.

\begin{claim}[Accuracy of the stored reduced costs]\label{clm:stored-slack}
With high probability, at the start of every step, each explicit arc satisfies
\[
 B_i|s_i-\bar s_i|\le\zeta,\qquad B_i=\frac{\tilde a_i}{\bar\mu\tilde w_i}.
\]
\end{claim}
\begin{proof}
Since the last refresh of $\bar s_i$, all steps were misses for $i$ and
$B_i$ stayed fixed. At each step~\eqref{opt:5} gives
$B_i\Delta s_i=(\mu/\bar\mu)r_{*,i}$, up to negligible rounding.
The ratio $\mu/\bar\mu$ is at most two. Claim~\ref{clm:explicit-drift}
therefore bounds the accumulated error by $\zeta/8$ before rounding.
\end{proof}

\subsection{Computing the direction and maintaining divergence}

For each explicit arc store the approximate centrality residual
\[
  \tilde v_i=\tilde a_i\left(\frac{\bar s_i}{\bar\mu\tilde w_i}
                         +\phi_i'(x_i)\right),
\]
rounded to a fixed dyadic grid containing zero with mesh in
$[\zeta/2,\zeta]$. Recompute it only when an input changes.
Then $\|\tilde v-v\|_{\infty,E}=O(\zeta)$. Indeed,
$|a_i s_i/(\mu w_i)|\le1+C_3\epsilon$, so the relative errors in
$a_i,w_i,\mu$ contribute $O(\zeta)$ to the first term. Replacing $s_i$
by $\bar s_i$ costs at most $\zeta$ by Claim~\ref{clm:stored-slack}.
The barrier term uses the current flow and $|a_i\phi_i'(x_i)|\le1$.

\begin{lemma}[A grouped steepest direction]\label{lem:explicit-direction}
Given the stored residuals and weights, we can compute the direction $g$
required in Section~\ref{sec:optimization} and the product
$A_E^\top\tilde C_Eg_E$ in $\widetilde O(n)$ work per step plus
polylogarithmic work per changed explicit row. The representation partitions
$E$ into polylogarithmically many classes, with a common value $g_J$ on
each class $J$.
\end{lemma}
\begin{proof}
Put $\vartheta=(\log n)^{-3}$. To form the classes, round
$\tilde w_i$ and each nonzero magnitude $|\tilde y_i|=|\psi'(\tilde v_i)|$
to powers of $1+\vartheta$. Denote the results by $b_i'$ and $y_i'$,
restoring the sign of the gradient and retaining zeros.
The pairs $(b_i',y_i')$ define the classes. There are only
polylogarithmically many pairs. Indeed $\tilde w_i\in[q/2,3]$ and
$\lambda\|\tilde v\|_\infty=O(\log n)$, so the magnitudes are polynomially
bounded. For a nonzero gradient the mesh gives
$|\tilde y_i|\ge\lambda\sinh(\lambda\zeta/2)\ge\lambda^2\zeta/2$.

We first maximize $(y')^\top h$ subject to the two budgets
\[
       |h_i|\le1,\qquad \sum_i b_i'h_i^2\le L^{-2}.
\]
If $h_i=\operatorname{sign}(y_i')$ is feasible, with $\operatorname{sign}(0)=0$,
it maximizes every term separately. Otherwise use
\[
   h_i=\operatorname{sign}(y_i')\min\!\left(1,\frac{u|y_i'|}{b_i'}\right),
   \qquad \sum_i b_i' h_i^2=L^{-2}.
\]
The sum increases continuously from zero until every nonzero entry
reaches its cap, so the required $u>0$ exists. Each $h_i$ maximizes
$y_i't-b_i't^2/(2u)$ on $[-1,1]$. Summing shows that $h$ maximizes
the objective minus the quadratic penalty. It also uses the largest
allowed penalty, so it maximizes the objective itself.

Sort the breakpoints $b_i'/|y_i'|$ for the nonzero classes. Between
consecutive breakpoints the sum is affine in $u^2$, with coefficients
given by the class sizes and their two rounded values. Thus a scan
and one linear equation suffice. With dyadic representatives for the
classes and the budget, the comparisons and the equation for $u^2$
use rational arithmetic on at most polylogarithmically many bits.

Set $g=-\gamma(1-C'\vartheta)h$. Rounding the weights changes the
mixed norm by a relative $O(\vartheta)$. The objective has the same
relative accuracy because in both problems we can align all signs
with the gradient, so every summand is nonnegative. Thus a sufficiently
large constant $C'$ ensures feasibility for $\tilde w$ with relative
loss $O(\vartheta)=o(\alpha)$, allowing also for the numerical rounding
of Section~\ref{sec:precision}.

\emph{Forming the vertex vector.}
For each class $J$ store its indexed list, its size and
$v_J=\sum_{i\in J}\tilde a_i A_{i,:}^\top$.
Changing an arc affects at most its two endpoints in each of its old
and new classes. We obtain $A_E^\top\tilde C_Eg_E=\sum_J g_Jv_J$ in
$\widetilde O(n)$ time. The same lists support both class draws above.
\end{proof}

\paragraph{Divergence of the explicit flow.}
Use $A_E^\top\tilde C_Eg_E$ and the old divergence to form the right-hand
side of~\eqref{opt:5} before drawing the correction sample. For each sampled
arc round $\Delta x_i$ once on the explicit grid and add this very same
increment to the stored flow and, with the appropriate incidence signs,
to the divergence at its two endpoints. This maintains $A_E^\top x_E$
exactly for the stored flows. Changing a weight or a class alone leaves
the divergence unchanged.

\paragraph{Activation and epoch boundaries.}
After updating $z,\mu,\theta$, an activated arc enters the explicit
structures with the value~\eqref{opt:3} at these new parameters. Remove
it from the implicit set and add $x_iA_{i,:}^\top$ to the explicit
divergence. The implicit divergence is the smooth sum from
Section~\ref{sec:smooth} plus $\theta$ times the vector
\[
    \sum_{i\ \mathrm{implicit}}\Delta_i A_{i,:}^\top .
\]
Subtract $\Delta_iA_{i,:}^\top$ from this vector on activation.

At an epoch boundary $\theta=0$. Retain the old explicit table while
obtaining the new explicit set from Theorem~\ref{thm:dense-interface}.
For each new explicit entry read its flow from the old table or evaluate
$f_i(s_i/\mu)$ if it was implicit. On
$E_{\mathrm{old}}\setminus E_{\mathrm{new}}$ store
$\Delta_i=x_i-f_i(s_i/\mu)$ in the new epoch's offset dictionary.
Any arc implicit on both sides already has zero offset, so the transition
costs $\widetilde O(M+n)$.

Keep the epoch's offset dictionary unchanged for historical queries,
even after an arc activates. Save the activation time of each explicit
arc and a snapshot of $(z,\mu,\theta)$ at each step. All weight rounds
at the same path state use the same snapshot. Thus
Lemma~\ref{lem:dynamic-leverage} can query any past implicit row in
$n^{o(1)}$ time. The snapshots occupy $O(nT)$ words over all steps.

\begin{theorem}[Explicit updates for one request]\label{thm:explicit-step}
Use the hypotheses and parameters of this section for $T$ steps in
$P_0$ epochs, with at most $M$ explicit arcs at a time. Assume access
to the activation lists, the weight changes of
Theorem~\ref{thm:weight-maintenance} and a solver for~\eqref{opt:5}.
With high probability, up to the first violation of the path hypotheses,
we can supply the direction, the explicit part of the sampled system
and the independent corrections required by
Section~\ref{sec:optimization}. We maintain the exact divergence
of the stored explicit flows throughout. The additional work is
\[
  \widetilde O\!\left(
   (P_0+1/\zeta)M+J_x+J_w+
   T\bigl(n+(n+qM)\epsilon^{-2}+F\sqrt{M/q}\bigr)\right),
\]
where $J_x$ counts initializations and sampled flow updates and $J_w$
counts individual online weight changes. This includes saving the
implicit states and maintaining the offset sums of
Theorem~\ref{thm:implicit-sums}. The dense products, weight computations
and linear solves are charged separately.
\end{theorem}
\begin{proof}
At the start of a step Claim~\ref{clm:stored-slack} gives the accuracy
needed in Lemma~\ref{lem:explicit-direction}. Its classes allow
Lemma~\ref{lem:explicit-pair-samples} to form the system sample, then
to draw the corrections once the solve returns. The two endpoint
updates above preserve the divergence on each hit and each activation.

Initializing the tables and scanning them at refreshes of $\bar\mu$
costs $\widetilde O((P_0+1/\zeta)M)$. Between scans we touch a row
only on a flow initialization, a sample hit or a weight change, apart
from the sampling work in~\eqref{eq:explicit-draws}. These events cost
$\widetilde O(J_x+J_w)$ in all. Reading the direction, saving the
vertex data and adding the offset vector cost $\widetilde O(n)$ per
step. Summing proves the bound.
\end{proof}

%% file: sections/09-precision.tex
\section{Finite precision on a word RAM}\label{sec:precision}

There are two distinct issues with rounding. A small error in a
potential creates a small error on each incident arc. A small change
in a probability, on the other hand, can change the outcome of a
random trial. We handle the first by allowing slack in a single step.
For the second we use the actual sampling probability in the
multiplier and generate the trials by a comparison with random bits.

All accuracies in this section can be any fixed inverse polynomial in
$n$. A dyadic of polynomial magnitude on such a grid occupies $O(1)$
words. Temporary computations with $\log^{O(1)}n$ bits take
$\log^{O(1)}n$ operations by ordinary integer arithmetic.

\subsection{A Laplacian solve by correcting cycles}

We now prove Lemma~\ref{lem:word-solver}.

We give the details to specify the precision needed from the solver.
By Section~\ref{sec:energy-recall}, the solution determines the least
energy flow routing $b$. A feasible flow can be found on any spanning
tree. To lower its energy, send flow around a cycle. With a suitable
tree, repeatedly using just the cycles formed by one extra edge gives
a fast solver~\cite{KOSZ}.

\begin{definition}[Stretch]\label{def:stretch}
Give an edge $e$ resistance $r_e$, the reciprocal of its conductance.
For a tree $T$, the stretch of $e=uv$ is the sum of the resistances
on the unique tree path from $u$ to $v$, divided by $r_e$. The
total stretch is the sum over all edges, including those in $T$.
\end{definition}

We build the tree by a variant of the clustering and contraction
method of Alon, Karp, Peleg and West~\cite{AKPW95}.

\begin{claim}[A tree of small total stretch]\label{clm:stretch-tree}
On a connected graph with $m$ edges and positive resistances of
polynomial ratio, a spanning tree of total stretch $mn^{o(1)}$
can be constructed deterministically in $(m+n)n^{o(1)}$ time.
\end{claim}
\begin{proof}
For tree construction only, scale by a common power of two so the
smallest resistance is in $[1,2)$. Put $B=2^{\lceil\sqrt{\log_2 n}\rceil}$
and assign edge $e$ to class $k_e$ when
$B^{k_e}\le r_e<B^{k_e+1}$. Give it auxiliary weight $B^{-k_e}$.
If $D=\max_e k_e$ then $D=O(\sqrt{\log n})$, and multiplying all
weights by $B^D$ makes them polynomial integers.

Start with singleton trees. In phase $i=0,1,\ldots$, contract the
trees built so far. Keep the nonloop edges in classes at most $i$,
of total auxiliary weight $W_i$. Partition this graph into clusters
of hop radius $h=O(B\log n)$, leaving crossing weight at most $W_i/B$.
Join the trees inside each cluster using its breadth-first tree.

For the partition, grow a ball in the as yet unassigned graph until its
boundary weight is at most $1/(2B)$ times its weighted volume, counting
internal edges twice. Take that ball as one cluster and remove it.
Isolated vertices can be taken immediately. Each unsuccessful test
multiplies the volume by at least $1+1/(2B)$ upon adding the next
layer. Volumes start at least $B^{-D}$ and never exceed $2m$, which
proves the radius bound. Summing the successful tests proves the
crossing bound. One scan of adjacency lists as vertices enter their
balls updates volumes and boundaries. Hence each phase costs
$\widetilde O(m+n)$.

If $m_i$ edges belong to class $i$, then
\[
       W_0\le m_0,\qquad
       W_{i+1}\le W_i/B+B^{-(i+1)}m_{i+1},
       \qquad W_i\le m B^{-i}.
\]
By phase $J=D+\lceil\log_B m\rceil+1$ this is less than
$B^{-D}$, so all edges have their ends connected. The selected edges
form a tree since every phase only joins earlier components along
trees on the contracted graph.

Let $a_i$ be the largest resistance diameter among the trees after
phase $i$. A path in a selected breadth-first tree uses at most
$2h$ new edges. It passes through at most $2h+1$ old components.
Consequently
\[
    a_{-1}=0,\qquad a_i\le(2h+1)a_{i-1}+2h B^{i+1}
           \le B^{i+2}(c\log n)^{i+1}
\]
by induction with $c$ sufficiently large. Charge an edge when its
ends first become connected. In phase $i$ the sum of inverse
resistances of edges charged is at most $W_i+mB^{-i-1}$, the second
term allowing edges of later classes whose ends connect early.
Tree paths already formed never change. Thus the total stretch is
at most
\[
       \sum_{i=0}^J a_i(W_i+mB^{-i-1})
             \le 2mB^2\sum_{i=0}^J(c\log n)^{i+1}=mn^{o(1)} .
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:word-solver}]
Restore the ground vertex $o$ with demand $-\mathbf1^\top b$.
The graph is connected, since a component missing $o$ would give
a nonzero vector of zero energy. Round the resistances and $b$
to mesh $\nu$ before balancing at $o$. This changes the matrix to
$G+E$ with $\|E\|_2\le n^{O(1)}\nu$ in operator norm. For sufficiently
small $\nu$, $G+E\succeq n^{-C}I/2$. The identity
\[
        (G+E)^{-1}-G^{-1}=-(G+E)^{-1}EG^{-1}
\]
bounds both errors in the solution by $n^{O(1)}\nu$ including the
change in $b$. We can therefore work with the rounded data.

Let $R=\operatorname{diag}(r)$ and
$\langle x,y\rangle_R=x^\top R y$. Route the demands on the tree
of Claim~\ref{clm:stretch-tree}, using subtree sums to determine the flow on each
tree edge. Call this flow $f$, and let $f^\star$ be the least energy
flow. By the least energy calculation in Section~\ref{sec:energy-recall},
$f^\star$ is orthogonal in this inner product to every circulation.

\paragraph{Which cycles to use.}
Each non-tree edge $e$ forms a cycle $c_e$ with its tree return path.
The signed vector $c_e$ has entry $1$ at $e$ and entries $\pm1$ on
that path. Set
\[
      w_e=\|c_e\|_R^2/r_e=1+\operatorname{stretch}_T(e),
      \qquad \tau=\sum_{e\notin T}w_e\le m_G n^{o(1)}.
\]
If there are no such edges the initial flow is optimal. Otherwise
round each $w_e$ up to a power of two and round their new sum up to
a power of two $W$. Sample by these integer lengths in $[0,W)$ using
uniform bits, doing nothing on unused positions. The probability of
each cycle is at least $w_e/(4\tau)$, and prefix sums and binary search
implement the draw exactly.

On selecting $e$, set
\[
                   f^+=f-\frac{\langle c_e,f\rangle_R}
                                       {\|c_e\|_R^2}c_e .
\]
This minimizes the energy on the line $f+\mathbb R c_e$, preserving
divergence. Write $g=f-f^\star$ and $\mathcal E=\|g\|_R^2$. Then
$g=\sum_{e\notin T}g_e c_e$ since the difference is a circulation
supported on a tree and hence zero. Cauchy--Schwarz gives
\[
   \mathcal E^2
    =\left(\sum_{e\notin T}g_e\langle c_e,f\rangle_R\right)^2
    \le\mathcal E\sum_{e\notin T}
                         \frac{\langle c_e,f\rangle_R^2}{r_e}.
\]
The decrease in $\mathcal E$ is
$\langle c_e,f\rangle_R^2/\|c_e\|_R^2$ on this draw. Its conditional
expectation is at least $\mathcal E/(4\tau)$. The initial energy is
polynomial, so $O(W\log n)$ iterations followed by Markov's inequality
give any required inverse-polynomial error with high probability.

\paragraph{Tree operations and roundoff.}
Root the tree at $o$, orient its edges toward $o$ and mark a largest
child subtree at each vertex. Paths of marked edges form chains.
A root path meets $O(\log n)$ chains since each unmarked upward step
at least doubles subtree size. On each chain use a binary interval
tree storing $\sum r_e$ and $\sum r_e f_e$. Adding $t$ to all flows
of an interval adds $t\sum r_e$ to its second sum. Store the addition
until a child is needed. Path updates and queries then take
$O(\log^2 n)$ operations. Splitting at the common ancestor handles
the two signs on a tree path. These same sums supply the initial
cycle weights.

Round only the scalar multiplying $c_e$ to mesh $\nu$. For a fixed
sequence of cycles the exact updates are orthogonal projections
in the $R$-inner product. They cannot increase distances, so the
errors from rounding add to at most $\nu\sum\|c_e\|_R=n^{O(1)}\nu$,
summing over the draws. Maintain flow sums and voltage sums exactly
on the corresponding dyadic product grids. Starting with potential zero
at $o$, sum the signed voltage drops $r_e f_e$ along each root path.
For $f^\star$ this gives the exact potentials. On any path $P$ the
error is at most $(\sum_{e\in P}r_e)^{1/2}\|f-f^\star\|_R$.
Conversion to the two required norms costs only polynomial factors.
A sufficiently small inverse-polynomial mesh and the stated iteration
count therefore suffice.
\end{proof}

\subsection{Random signs and sampling from lists}

For the sign projections in Section~\ref{sec:weights} it is useful to
state what is random and what is being approximated. First fix the
vectors, then draw the random signs, then account for the arithmetic
error in the solves.

\begin{claim}[Random sign projections]\label{clm:sign-projection}
Let $R$ have $r$ columns with independent entries $\pm1/\sqrt r$,
each sign equally likely. For any list of polynomially many vectors
$u$ fixed before drawing $R$, with high probability
\[
       \bigl|\|u^\top R\|_2^2-\|u\|_2^2\bigr|
                      \le b\|u\|_2^2
\]
simultaneously for all of them when $0<b\le1$ and
$r\ge C b^{-2}\log n$ for a sufficiently large $C$.
\end{claim}
\begin{proof}
Zero vectors need no estimate. Otherwise scale to $\|u\|_2=1$.
For independent uniform signs $s_i$ let
$X=\sum_i u_i s_i$. As in~\eqref{eq:mix-projection},
$\mathbb E X^2=1$ and $\Pr(|X|\ge t)\le2\exp(-t^2/2)$.
Integrating the last bound against $2k t^{2k-1}$ gives
$\mathbb E|X|^{2k}\le2^{k+1}k!$. Thus
$\mathbb E|X^2-1|^k\le8^k k!$ for $k\ge2$. In the exponential series
the linear term vanishes, so for $|t|\le1/16$,
\[
         \mathbb E e^{t(X^2-1)}
             \le1+\sum_{k\ge2}(8|t|)^k\le e^{128t^2}.
\]
For $r$ copies, Markov's inequality with $t=\pm b/256$ bounds
the probability of either deviation by $2\exp(-rb^2/512)$ in total.
Take a union bound over the list.
\end{proof}

For example, for $G=M^\top M$, the row $a^\top G^{-1}M^\top$
has squared length $a^\top G^{-1}a$. We estimate this by applying
Claim~\ref{clm:sign-projection} to the exact row and computing its projection by solves
with right sides $M^\top R$. On a valid state, the eigenvalue bounds
of Lemma~\ref{lem:endpoint-range} extend to the Gram matrices of
Section~\ref{sec:weights} because the row factors differ by bounded
ratios. At initialization even polynomial ratios suffice for the
present purpose. A relative spectral approximation within a constant
less than one preserves polynomial conditioning. All positive sampling
probabilities have inverse-polynomial lower bounds, so the sampled
weights and their reciprocals are polynomial as well. A solve with
input and output errors bounded by $\nu$ changes the computed squared
length by at most $n^{O(1)}\nu$. For an individual nonzero incidence
row the exact quadratic form is at least
$\|a\|_2^2/\lambda_{\max}(G)\ge n^{-O(1)}$. For a difference of two
projected rows, we use the same signs and require only absolute error
small compared with the reporting threshold.

\begin{lemma}[Skipping a run of failures]\label{lem:geometric-skips}
For a list of $\ell\le n^{O(1)}$ independent trials with one common
dyadic probability $p$ of $\log^{O(1)}n$ bits, the successful positions can be generated
in $\widetilde O(1)$ time per reported position plus $\widetilde O(1)$
per list. The procedure agrees with the exact experiment except for
a timeout of arbitrarily small inverse-polynomial probability.
\end{lemma}
\begin{proof}
For $p=0$ or $1$ the list is immediate. Otherwise the probability
that the first $j$ trials fail is $(1-p)^j$. Draw the first
$B=C\lceil\log_2 n\rceil$ bits of a uniform $U$ on $[0,1)$.
Binary search for the largest $0\le j\le\ell$ with $U<(1-p)^j$.
If $j=\ell$, stop. Otherwise report position $j+1$ and start a
fresh search on the remaining suffix.

The exact powers can have very long numerators. Enclose each queried
power in an interval of width at most $2^{-B}$ by repeated squaring
with directed rounding. Since all factors are in $[0,1]$, a product
adds the operand errors plus the last rounding error. Expanding the
squarings as a tree gives at most $O(\ell)$ such errors. Hence
$B+O(\log(\ell+2))$ bits suffice. If the power interval meets the
interval for $U$, report a timeout. Even though the search is adaptive,
this can happen only if $U$ is within $2^{1-B}$ of one of the
$\ell+1$ possible thresholds. Its probability is at most
$4(\ell+1)2^{-B}$. Choosing $C$ large covers all polynomially many
searches during the algorithm. Couple to a full uniform $U$ at each
search. Before a timeout every returned position is exactly that
of the coupled experiment.
\end{proof}

We apply this argument to the individual lists. For an explicit
arc $i=uv$ in class $J$ and expander $Q$, the actual probability
after the solve is
\[
               p_i=1-(1-p_{Q,u})(1-p_{Q,v})(1-p_J^{\rm cl}).
\]
The three component draws use separate random bits, including when
two edges share a vertex. We record their union before changing any
list. On success use the rational multiplier $1/p_i$, then round
the resulting \emph{whole} increment
$\tilde a_i(g_i-r_{*,i})/p_i$ once. In the analysis the multiplier
on a miss is zero and its conditional expectation, including both
outcomes, is exactly one. We bound the probability of a timeout
separately. Conditioning this expectation on successful comparisons
would not be justified.

\subsection{Which quantities are stored?}

We describe a grid of mesh $\nu$ as fine if $\nu\le n^{-K'}$ for
a sufficiently large fixed $K'$. A fixed number of additional grids
can be chosen finer to cover intermediate computations. The symbol
$\xi$ in Section~\ref{sec:weights} denotes a statistical tolerance
and is kept distinct from these meshes.

\paragraph{Vertex potentials and implicit arcs.}
Store the grounded vertex potentials on a common fine grid and
define $s=c-Az$ exactly. The intended internal epoch targets
$\mu_0(\mu_f/\mu_0)^{j/P_0}$ need not be dyadic. Approximate each
to within $2\nu$ on the same grid. Clamp it to the interval between
$\mu_f$ and the preceding stored target, keeping $\mu_0,\mu_f$ exact.
Since the intended targets are nonincreasing, the error remains
at most $2\nu$ by induction. This changes the logarithmic range of
an epoch by $O(\nu/\mu_f)$.
The nominal rates in~\eqref{opt:4} are at least inverse polynomial.
Use common dyadic changes of $\mu,\theta$ within the bounds there
and at least half the nominal rates, shortening the last step to
reach each rounded target exactly.

For $f_i(t)=(\phi_i')^{-1}(-t/q)$ we have
\[
                 |f_i'(t)|=a_i(f_i(t))^2/q\le U^2/q.
\]
The formula~\eqref{eq:inverse-scalar}, with a square root evaluated
by bisection, gives an individual value to any fixed inverse-polynomial
accuracy. An implicit arc is defined by its exact formula. When an
explicit arc becomes implicit, store its old dyadic flow and the
initial arguments of $f_i$ to specify the offset exactly. The
stored aggregate of offsets uses a fixed dyadic evaluation of each
such difference. There is only one previous root in this formula,
since $\theta=0$ at an epoch boundary. The same information gives
historical access in Section~\ref{sec:weights}. On conversion to
explicit storage round the flow on the new grid, including at an
epoch boundary.

\paragraph{Explicit arcs and their sums.}
The stored flow $x_i$ of each explicit arc is a dyadic. Use the very
same rounded increment for $x_i$ and its two contributions to
$A_E^\top x_E$. Thus the stored divergence is exact. Evaluate
$\tilde a_i$ from this value. Keep the last reduced cost $\bar s_i$
exact at its refresh, using the new $z$ on a hit. It may be reused
only while the factors in Section~\ref{sec:explicit} stay fixed.

Class sums in that section and the polynomial sums of
Section~\ref{sec:smooth} use exact additions on their product grids.
A matrix of dyadics with a common mesh can be converted to integers by
clearing a power of two. For $\log^{O(1)}n$-bit entries, split these
integers into $\log^{O(1)}n$ digits of $\Theta(\log n)$ bits, multiply
every pair of digit matrices exactly and recombine with their shifts.
This adds only logarithmic factors. In particular cancellation between
large sums causes no loss of digits. An absolute error $\nu$ per arc in
an approximation to the implicit flow changes the vertex vector in
$H^{-1}$-norm by at most
\[
              \frac{2}{d_*}\sqrt{2m}\sqrt m\,\nu .
\]
Indeed $H\succeq(d_*^2/4)I$ and $\|A\|_2\le\|A\|_F\le\sqrt{2m}$.

\paragraph{Scalar choices and comparisons.}
Use fixed tie rules on stored grids. Compute the logarithm of a positive
quantity after scaling it by a power of two into $[1,2]$. In this
interval the power series for $2\operatorname{arctanh}((x-1)/(x+1))$
converges geometrically to $\log x$. For exponentials at arguments
of size $O(\log n)$ the factorial remainder bound gives any fixed
inverse-polynomial accuracy in $O(\log n)$ terms with guard bits.
These operations also evaluate the real powers of positive row
scales and the hyperbolic functions, since
$\lambda\|v\|_\infty=O(\log n)$ while the state is valid.

In a comparison involving a computed real quantity use a narrow
interval around the threshold. If the enclosure meets the threshold,
either choice is allowed provided it satisfies the estimates on
the two sides of this interval. We record how much slack each comparison has.
\begin{itemize}
\item For the online fourth-root update in Section~\ref{sec:iter-weight},
compare the estimated absolute log ratio with $\zeta$ to additive
error $o(\zeta)$. A skipped entry has ratio in logarithm at most
$(1+o(1))\zeta$ in magnitude. An updated one had magnitude at least
$(1-o(1))\zeta$. Round its new value with absolute error at most
$q\zeta\gamma^2$. The error is $o(b_i\zeta)$, so the sign of the
change and the bound $|\Delta b_i|\le0.3|F_i(b)|$ remain valid.
The constant $q$ itself can be kept symbolically on untouched
entries and evaluated to the same relative precision when needed.
\item In the lists of Lemma~\ref{lem:explicit-sample}, a scale
$G_i$ may involve a real power, for instance $V_{0,i}/\sqrt q$ in
Section~\ref{sec:weights}. Use the upper endpoint $\widehat G_i$ of
a dyadic enclosure with $G_i\le\widehat G_i\le(1+o(1))G_i$. Assign
the bucket by an exact comparison with $\widehat G_i$. The larger
scale still gives the required probability and misses no large
difference. It changes the work bound by a factor $1+o(1)$.
\item For threshold queries on potential differences, allow a
factor two between the reporting threshold and the value that
must be found. Test rounded data against the smaller threshold.
The bound on inspected incidences changes by only a constant factor
plus a negligible additive error. For sampling round probabilities
up within the allowed factor, using a tiny inverse-polynomial floor
when needed. A floor at most $n^{-C'}$ adds at most $O(m n^{-C'})$
expected draws per list family. Cap probabilities at one.
\item In the direction calculation use rounded representatives for
the classes and shrink the direction as in Lemma~\ref{lem:explicit-direction}.
An entrywise gradient error $\nu$ changes the dual norm by at most
$m\nu$ because every coordinate in the unit ball is at most one in
magnitude. Hence rounding the objective costs at most $2m\gamma\nu$
additively in descent. The grid for the stored residual contains
zero. Its nonzero entries are separated from zero as in that lemma.
\end{itemize}

\subsection{Stability of a single step}

\begin{theorem}[The path algorithm on a word RAM]\label{thm:precision}
Assume the hypotheses of Theorem~\ref{prop:hybrid}, the polynomial
ranges of Lemma~\ref{lem:endpoint-range} on valid states and the
sampling and access guarantees of
Sections~\ref{sec:dense}--\ref{sec:explicit}. For any fixed failure
exponent we can choose dyadic grids in advance so that the word RAM
implementation retains the conclusions and step bound of
Theorem~\ref{prop:hybrid} with high probability. In particular the
feasibility tolerance remains $\eta\gamma/L$. For the coupled trials
of Lemma~\ref{lem:geometric-skips}, the potential
recurrence~\eqref{opt:9} holds with contraction rate at least
\[
          \frac{\alpha\lambda\gamma}{4(1+L\sqrt{n+qM})}
\]
before new activations. The arithmetic overhead is $n^{o(1)}$,
with solves charged as in Lemma~\ref{lem:word-solver}.
\end{theorem}
\begin{proof}
We compare two updates starting at the \emph{same stored state}.
In the first, use the admissible approximate direction, the computed
solve vector and the actual rounded probabilities, but exact arithmetic
for the updates. In the second, also perform the final dyadic roundings.
Use the same random outcomes. This comparison avoids propagating errors
through a long sequence of adaptive decisions.

The estimates on the right side of~\eqref{opt:5} and
Lemma~\ref{lem:word-solver} give any required accuracy for $h_*$ in
$H$-norm, in particular $O(\epsilon\gamma/L)$. We store this vector
before choosing the correction probabilities. Rounding $z-\mu h_*$
gives a reduced-cost change within $O(\nu)$ of $+\mu Ah_*$ on
every arc. The implicit response is Lipschitz with a polynomial
constant. The sampled explicit increment is also polynomially bounded
because $p_i$ is at least inverse polynomial whenever it is used.
By the normalized displacement bound $O(\gamma)$, all distances to
capacity bounds stay within a factor $1+O(\gamma)$ of their previous
values during the update. Thus the polynomial ranges used for rounding
apply before we test the new state.

For any fixed $K$, choose fine enough meshes so that, for every
realization of the draws, the errors $\delta x,\delta s$ in the two
updates satisfy
\[
              N(C^{-1}\delta x)\le n^{-K},\qquad
              N(CW^{-1}\delta s/\mu)\le n^{-K}.
\]
This includes conversion of newly explicit flows, charging a boundary
conversion to the preceding step. Indeed
$N(h)\le(1+L\sqrt{2m})\|h\|_\infty$, and all factors are polynomial.
The grid at the midpoint can represent half-integral flows exactly.

Since $|a_i'|\le1$, this changes each $\log a_i$ by $O(n^{-K})$.
Lemma~\ref{lem:opt-mixed} then bounds the change of each $\log w_i$
by $O(n^{-K})$ as well. In particular the new Laplacian changes by
a relative $O(n^{-K})$. The extra error in conservation satisfies
\[
           \|A^\top\delta x\|_{H^{-1}}
                 \le\|C^{-1}\delta x\|_w\le n^{-K}
\]
by the least energy property. This fits the unused half of the
feasibility allowance $\eta\gamma/L$ in Section~\ref{sec:optimization}.

Each centrality coordinate changes by $O(n^{-K})$. The inequality
$\cosh(t+u)\le e^{|u|}\cosh t$ therefore bounds the multiplicative
loss in the potential by $\exp(O(\lambda n^{-K}))$. Take $K$ so large
that this factor is at most $1+\sigma_0/4$, where $\sigma_0$ is the
lower bound on the contraction rate in~\eqref{opt:9} obtained by
replacing $|E|$ by $M$. The additive direction error fits in the
$O(n^2)$ term there. Since $(1+\sigma_0/4)(1-\sigma_0)\le
1-\sigma_0/2$, the claimed rate follows. Including newly
activated arcs as in Section~\ref{sec:optimization}, we may use
$\sigma_0/2$ in the recurrence. At an epoch boundary the recentering
margin absorbs the conversion errors.

All grids can consequently be fixed in advance. First fix the
polynomial step bound and failure exponent. Next choose the error
power $K$ to fit the feasibility and descent margins. Finally choose
the meshes, solver accuracies and guard bits to cover the polynomial
amplification in a single update. An excessive sample count, work
count or bit requirement causes a failed trial at the prescribed cap.
Lemma~\ref{lem:geometric-skips} couples all correction samples to
the independent trials up to timeout. Apply the stopped potential
argument of Section~\ref{sec:optimization} to these trials, charging
timeouts and other failed estimates separately. A union bound over
the polynomially many calls, each with sufficiently small failure
probability on valid histories, completes the proof.
\end{proof}

%% file: sections/10-assembly.tex
\section{The algorithm and its running time}\label{sec:assembly}

We now assemble the algorithm. Two kinds of sharing play different
roles. A matrix product computes exact sums for many requests.
A sample mask saves work in finding the relevant edges, and may
introduce dependence between requests. We will need independence
between specified draws \emph{within} a request.

\subsection{One bound for the work on explicit arcs}

Here is the calculation that we will also use for the later parameter
choices. Write $N$ for the vertex bound in a request, allowing for
auxiliary vertices, $P_0$ for its number of epochs, $T$ for its total
number of steps and $M$ for the maximum explicit set size. Use
$\zeta=\gamma/(\log N)^5$ and $\xi=\zeta/1000$ as in
Section~\ref{sec:weights}.

\begin{lemma}[Explicit work estimate]\label{lem:explicit-account}
Under the hypotheses of Theorems~\ref{thm:weight-maintenance}
and~\ref{thm:explicit-step},
suppose $M=O(N^2)$, $N^{-0.95}\le q\le N^{-0.88}$ and
\[
       N\le qM,\qquad T\gamma\le N^{o(1)}P_0\sqrt{qM}.
\]
With high probability the time per request for the explicit updates,
the weight computations and the explicit part of the sampled solves
is at most
\[
         N^{o(1)}\xi^{-6}
               \left(\frac{P_0 M}{\zeta}+(T+P_0)N^{1.3}\right).
\]
The cost of finding the arcs to activate and the implicit contributions
to the step systems are counted separately.
\end{lemma}
\begin{proof}
Since $N+qM=O(qM)$, the two useful consequences of the step bound are
\[
       T\sqrt{M/q}\le N^{o(1)}P_0 M/\gamma,\qquad
       T\gamma\sqrt{N+qM}\le N^{o(1)}P_0 qM .
\]
The first bounds the number of sampled flow changes, the second
their total weighted movement. More precisely,
Lemma~\ref{lem:explicit-move} gives
$J_x\le N^{o(1)}P_0M/\gamma$ and
$\mathcal A_E\le N^{o(1)}P_0 qM$.
Summing~\eqref{eq:w2} and~\eqref{eq:w3} over epochs also costs
$O(P_0(N+qM)+T\sqrt N\,\gamma)$ in variation, which is covered by
the second bound. Thus
\[
          \sum_{\rm epochs}\mathcal V(V)\le N^{o(1)}P_0qM,
          \qquad J_w\le N^{o(1)}P_0M/\zeta .
\]
For the second estimate each actual weight update uses at least
a constant times $q\zeta$ of the movement budget of~\eqref{eq:w2}.

In~\eqref{eq:w1} the count of explicit scale changes and activations
is at most $O(P_0M+J_x+J_w)$, and there are
$\widetilde O(T+P_0)$ weight rounds, including initializations.
This gives the claimed bound. It also covers the remaining work
from Section~\ref{sec:explicit}. In particular
$(N+qM)\epsilon^{-2}=O(N^{1.12+2\beta})=o(N^{1.3})$,
so building and solving on the explicit sample fits the second
term by Lemma~\ref{lem:word-solver}. Refreshing $\bar\mu$ and
initializing the lists use $\widetilde O((P_0+1/\zeta)M)$ operations.
The first inequality above pays for the other draws
in~\eqref{eq:explicit-draws}.
\end{proof}

\subsection{Order of operations}

In the basic algorithm $N=n$. Use
\[
 \begin{gathered}
 \delta=0.05,\quad\delta_D=0.04,\quad\kappa=0.019,\quad
 \beta=0.000004,\quad\chi=0.000001,\\
 q=n^{-0.95},\quad\epsilon=n^{-\beta},\quad
 P_0=\lceil n^\kappa\rceil,\quad M=\lceil n^{1.962002}\rceil .
 \end{gathered}
\]
For each ordered pair form the circulation of
Section~\ref{sec:endpoints}. Keep the return and star arcs explicit.
Set $z=0$ and represent the midpoint on the original arcs by the
rule $x_{ij}=u_{ij}/2$. All requests use the same upper bounds on
the sizes and capacities. This gives the same $\mu_0,\mu_f$ and
the same three phases of Theorem~\ref{prop:hybrid}. We can pad
a phase by steps with zero parameter change even if its offsets
vanish. The proposition gives
\[
      t_{\rm ep}\le n^{0.506004+o(1)}\quad\text{steps per epoch},
      \qquad T\le n^{0.525004+o(1)}\quad\text{steps overall}.
\]

\paragraph{Beginning an epoch.}
Classify the common arcs by the endpoint comparisons of
Section~\ref{sec:smooth}. Use Lemma~\ref{lem:dense-decompose}
to partition them. Build the index of Lemma~\ref{lem:dense-report}
on all candidate and remainder lists. List the remainder, then run
Lemma~\ref{lem:dense-prune} with an empty initial batch of requests
for deletion. Add all edges lost in this step to the remainder.
Form the new explicit table and the offsets
by comparing the old and new explicit lists as in
Section~\ref{sec:explicit}. Initialize the weights, the direction
classes and the sampling lists. This uses no full array of original
flows for an individual request.

\paragraph{One synchronized step.}
Take the next scheduled $\mu^+,\theta^+$. Perform each of the
following operations across the batch.
\begin{enumerate}
\item Compute $A^\top x-b$ by adding the stored explicit divergence,
the batched sums of Section~\ref{sec:smooth} and the offset divergence.
Use Lemma~\ref{lem:explicit-direction} to obtain $g$ and the vertex
vector $A^\top\tilde C g$.
\item Form the sampled Laplacian. Draw a fresh implicit mask as in
Lemma~\ref{lem:dense-hessian} and an independent class sample with
probabilities $p_J^{\rm wt}$ for the explicit arcs. Solve~\eqref{opt:5}
to obtain $h_*$. We now know all vertex data needed to sample the
explicit correction.
\item Draw fresh endpoint and class trials as in
Section~\ref{sec:explicit}. Record their union and the probabilities
$p_i^{\rm tot}$ before changing any list. On each hit add the rounded
$\tilde a_i(g_i-r_{*,i})/p_i^{\rm tot}$ to the flow and its signed
contribution to the divergence. Update $z$ to the rounded
$z-\mu h_*$, set the new parameters, and refresh $\bar s_i$ on
every hit using the new potentials, even on a zero increment.
The new implicit values are now defined by~\eqref{opt:3}.
\item Give the rounded price increments to the rectangle procedure.
List and activate the removed arcs at their new flow values. Save the
new state for historical queries. Supply changes of scale and membership
to Section~\ref{sec:weights}, update the explicit weights, then refresh
the remaining affected reduced costs, classes and sampling lists.
\end{enumerate}
At the last step use the rounding grid of Lemma~\ref{lem:cut-round}
to output the prices for each request. Retain the unrounded state
for the certificate algorithm in Section~\ref{sec:certificate}.

\subsection{Correctness and cost of the basic algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:prices}]
The midpoint and initial parameter give the required starting state.
Consider a prefix of the computation on which the estimates so far
hold. At the start of the next step the surviving expanders and
the scale bounds give the two implicit-arc properties of
Section~\ref{sec:optimization}. The approximations to the weights,
direction and solve therefore suffice for the one-step estimates.
In particular Section~\ref{sec:smooth} proves~\eqref{eq:dense-energy}
on the graph \emph{before} pruning. Only now do we use the deletion
procedure. It gives the new expanders and the prefix bound
\eqref{eq:dense-prefix}, and the updates in Sections~\ref{sec:weights}
and~\ref{sec:explicit} restore the hypotheses for the next step.

To see that the choice of $M$ is consistent, even for the first
step that might exceed it, apply~\eqref{opt:12} through that step.
The fixed part has exponent $2-2\kappa=1.962$, including the
permanent star and return arcs. The motion part has exponent at most
\[
           \chi+2(0.506004-\beta)+0.95=1.962001<1.962002.
\]
Both fit the cap. Theorem~\ref{prop:hybrid} thus applies
through the scheduled endpoint. Its bounds
$C_3\epsilon<1/80$ and $\|A^\top x-b\|_{H^{-1}}\le\eta\gamma/L$,
together with the leverage comparison of Section~\ref{sec:endpoints},
give~\eqref{eq:endpoint-invariants}. Lemma~\ref{lem:endpoint-range}
supplies the numerical ranges required by Theorem~\ref{thm:precision}.
We apply these bounds to each valid prefix, so the rounding guarantees
hold through the next step. Lemma~\ref{lem:cut-round} then gives the
price bound claimed in Theorem~\ref{thm:prices}.

\paragraph{Work.}
The following exponents are for the entire batch, with $n^{o(1)}$
factors suppressed.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xlr@{}}
\toprule
Operation & Upper bound on exponent & Value\\
\midrule
Setup, rounding and cut capacities & $1+2.388$ & $3.388$\\
Rectangles and reporting & $4-\kappa+0.0175+2\chi$ & $3.998502$\\
Implicit flow sums & $1+2.388+\delta_D+0.525004$ & $3.953004$\\
Implicit samples and solves & $3.2+\delta_D+0.525004$ & $3.765004$\\
Explicit arcs and weights & $4-\kappa+2\chi+7\beta$ & $3.981030$\\
\bottomrule
\end{tabularx}
\end{center}
The first row already allows for the final products in the proof of
Theorem~\ref{thm:main}. The first three rows follow respectively from Lemma~\ref{lem:cut-round},
Theorem~\ref{thm:dense-interface} and Theorem~\ref{thm:implicit-sums}.
For the fourth, Lemma~\ref{lem:dense-hessian} bounds the total implicit
sample size per step and Lemma~\ref{lem:word-solver} is nearly linear
in the size of the combined sample. For the last row,
$qM\ge n$ and $T\gamma\le n^{o(1)}P_0\sqrt{qM}$.
In the explicit work estimate, $P_0M$ has exponent $1.981002$,
whereas $(T+P_0)n^{1.3}$ has exponent at most $1.825004$.
Multiplying the leading term by $n^2\xi^{-6}/\zeta$ gives the last row.

\paragraph{Probability and the time limit.}
Analyze each random choice conditional on the history just before
it is made. This includes the comparison samples of
Lemma~\ref{lem:dynamic-leverage}, drawn only after both endpoints
are fixed. The pruning estimates hold for all the adaptive histories
specified in Section~\ref{sec:dense}. For a shared mask, each request
has the required marginal law, so we can take a union bound over
requests. For the correction multipliers, the potential calculation
averages over the whole law of the next draw. Spectral error, excess
work and timeouts are separate failure events. As in
Section~\ref{sec:optimization}, stop the analysis on the first
violation, so every conditional estimate is applied to a valid
history. The number of calls before that point is polynomial.
Choosing the failure exponents in the individual bounds sufficiently
large gives simultaneous success with probability at least $1-n^{-a}$
for any fixed $a>0$.

Stop an actual trial with failure if any checked size or precision
bound is exceeded, or after $\lceil n^{3.999}\rceil$ word operations.
Since $3.998502<3.999$, the time limit accommodates all the stated
bounds for sufficiently large $n$. Direct solution on bounded inputs
completes the proof.
\end{proof}

%% file: sections/11-verification.tex
\section{Certifying flow values and minimum cuts}\label{sec:certificate}

A cut gives an upper bound on the maximum flow. For the matching lower
bound, it suffices to exhibit arc values that satisfy the capacity
constraints and have total absolute error in conservation less than two.
Half this error bounds the shortfall across \emph{every} cut, and cut
capacities are integers. Trabelsi~\cite{Trabelsi26} also uses integrality
to pass from approximate conservation to exact values. Here we check
one global error bound and allow a sparse list of exceptions to the
flow rule. We first give a deterministic check of such a
certificate and then show how to construct it from the last path iterate.

\begin{theorem}[Zero-error computation]\label{thm:las-vegas}
The conclusions of Theorem~\ref{thm:main} hold with zero error and
with the stated running time both in expectation and with high probability.
Alternatively, for any fixed $a>0$, a trial with a deterministic time cap
of that order either returns certified answers or reports failure, with
failure probability at most $n^{-a}$.
\end{theorem}

\subsection{Checking a certificate}

Write $E_0$ for the positive-capacity nonloop arcs of the original graph.
Its incidence matrix $A_0$ has all $n$ vertex columns, with $+1$ at
the tail and $-1$ at the head of each arc. Thus $(A_0^\top p)_v$ is the
net outflow at $v$. Put $b=\mathbf e_{s_0}-\mathbf e_{t_0}$, where
$\mathbf e_v$ is the unit vector at $v$.

For the certificate we use a fixed dyadic approximation
$P(u,y_i,y_j)$ to $X(u,y_j-y_i)$ from~\eqref{eq:inverse-scalar}.
We will arrange that $0<P<u$ for every allowed input, and that
entry queries and batched sums use exactly the same dyadic values.

\begin{definition}[Certificate for a terminal pair]\label{def:pair-certificate}
The certificate consists of a source side $S$, a dyadic label $y_v$ for
each vertex, and a dictionary $\mathcal D$ of at most $M$ original arcs
with dyadic values. The dictionary gives $p_{ij}$ on its arcs. On all
other arcs set
\[
                 p_{ij}=P(u_{ij},y_i,y_j).
\]
The labels and entries lie on prescribed dyadic grids in polynomial
ranges and use $O(\log n)$ bits each.
\end{definition}

Check the size, grid and range bounds, membership $s_0\in S$, $t_0\notin S$,
and that the dictionary names distinct arcs of $E_0$ with
$0\le p_{ij}\le u_{ij}$. The formula gives $0<p_{ij}<u_{ij}$ on every
other arc. Compute the capacity $C_S$ of $S$ by
Lemma~\ref{lem:cut-round}. Accept if the following exact test passes.
\[
              \|A_0^\top p-C_S b\|_1\le 1/2 .
              \tag{V}\label{eq:verify}
\]

\begin{claim}[Soundness]\label{clm:certificate-sound}
Every accepted $S$ is a minimum cut, of value $C_S$. In fact, for
any vector $0\le p\le u$, the condition
$\|A_0^\top p-C_S b\|_1<2$ suffices.
\end{claim}
\begin{proof}
Let $r=A_0^\top p-C_S b$. Its coordinates sum to zero, since each
arc contributes once with each sign and $\sum_v b_v=0$. The positive
coordinates therefore sum to $\|r\|_1/2$ and the negative ones to
$-\|r\|_1/2$. For any terminal cut $T$, write $\delta^+(T)$ and $\delta^-(T)$ for its outgoing
and incoming arcs. Summing over $T$ cancels its internal arcs, so
\[
 c(T)\ \ge\
 \sum_{e\in\delta^+(T)}p_e-\sum_{e\in\delta^-(T)}p_e
 =C_S+\sum_{v\in T}r_v
 \ge C_S-\tfrac12\|r\|_1>C_S-1 .
\]
Both capacities are integers. Thus $c(T)\ge C_S$ for every $T$, and
Theorem~\ref{thm:mfmc} gives $\lambda_{s_0t_0}=C_S$.
\end{proof}

\begin{example}[Why the inequality is strict]\label{ex:strict-certificate}
Take just two arcs $s_0\to v$ and $v\to t_0$ of capacities two and
one, respectively. Send one unit along the path and claim the cut
$\{s_0\}$ of capacity two. The discrepancy is $-1$ at the source and
$+1$ at the sink, so the norm is two. The actual minimum cut has
capacity one.
\end{example}

\subsection{A dyadic rule for arbitrary labels}

The verifier must work even when the labels come from an unsuccessful
computation. Fix a polynomial bound $H_0\ge1$ on their magnitudes.
For any prescribed inverse-polynomial error $\epsilon_P>0$, we use
the following rule on $1\le u\le U$ and $|y_i|,|y_j|\le H_0$.

\begin{definition}[The dyadic rule]\label{def:dyadic-rule}
Use the supplied dyadic labels to select the capacity interval, its
subinterval, the signed difference range, and the two label cells of
Section~\ref{sec:smooth} by exact comparisons. For difference scale
$R$ use half-open cells starting at multiples of $R/1024$ and the
same $1024$ capacity subintervals in every use. In the polynomial
of that section round the coefficient and the three
factors of each monomial (capacity, tail, head) separately to fixed
dyadic grids. Define $P(u,y_i,y_j)$ as the \emph{exact} sum of the
resulting products. Fix the degree and the rounding conventions in
advance, independently of how the vertices are grouped. In particular,
at a given scale each endpoint power is rounded the same way regardless
of the cell occupied by the other endpoint.
\end{definition}

\begin{claim}[Uniform accuracy and strict interiority]\label{clm:dyadic-interior}
We can choose the degree and precision so that each value uses $O(\log n)$
bits and, for every admissible triple,
\[
       |P(u,y_i,y_j)-X(u,y_j-y_i)|\le \epsilon_P,\qquad
       0<P(u,y_i,y_j)<u .
\]
\end{claim}
\begin{proof}
Let $d$ be the distance of $X=X(u,y_j-y_i)$ to the nearer endpoint.
If $d\le u/4$, then
\[
 2H_0\ge |y_j-y_i|=|\phi'(X)|=\frac1d-\frac1{u-d}\ge\frac2{3d}.
\]
Otherwise $d>u/4\ge1/4$. Thus $d\ge\min(1/4,1/(3H_0))$.
Use the polynomial of Section~\ref{sec:smooth} with error smaller
than half this lower bound and at most $\epsilon_P$. After discarding
the temporary guard bits, each product has four $O(\log n)$-bit
factors. Adding polylogarithmically many such products on a common
dyadic grid still uses $O(\log n)$ bits.
\end{proof}

\subsection{Sums over intervals}

Each request may put the vertices in a different order. We share
the work by computing weighted sums over prefixes in all these orders
at once. The idea of multiplying whole blocks and scanning the
unfinished block goes back to Matou\v{s}ek's dominance product~\cite{Mat91}.
Trabelsi~\cite[Section~4.4]{Trabelsi26} uses weighted prefix sums
of this kind to verify flows from potentials. We will also use the
same products to find edges of a forest.

\begin{lemma}[Prefix products]\label{lem:prefix-products}
Fix a common $n$-by-$n$ matrix $W$. Each of $n$ requests gives an order
of the columns, a vector $v$, and, for each row $i$, a constant number
of intervals $I$ in that order. For polynomially bounded entries of
$W,v$ on fixed dyadic grids of $O(\log n)$ bits, all sums
\[
                      \sum_{j\in I} W_{ij}v_j
\]
can be computed exactly and deterministically in
$\widetilde O(n^{2.694})$ word operations. If the summands are
nonnegative, one can also return an index of a positive term in
each nonzero sum within this bound.
\end{lemma}
\begin{proof}
Split each order into blocks of $B=\lceil n^{0.694}\rceil$ columns,
allowing a shorter last block. Write $\pi(j)$ for the position of
column $j$ in one request. For each block number $\ell$, multiply
$W$ by the $n$ columns
\[
           \bigl(v_j\mathbf 1_{\pi(j)\le \ell B}\bigr)_{j=1}^n,
                 \qquad\text{one per request}.
\]
The output gives all row sums through the end of block $\ell$.
Clear the dyadic denominators before multiplication and restore them
afterwards. There are $O(n^{0.306})$ products, so by
Lemma~\ref{lem:square-product} they cost
$O(n^{0.306+\omega})=O(n^{2.694})$ operations.

The full blocks of an interval contribute a difference of two stored
prefix sums, taking the empty prefix to have sum zero. Scan at most
two partial blocks directly. For nonnegative terms, if the full
blocks contribute a positive amount, binary search for the first
block where the prefix sum exceeds the starting sum. Scanning that
block finds a positive term. All scans cost $O(n^2B)$ in total.
\end{proof}

\begin{lemma}[Divergences for arbitrary labels]\label{lem:arbitrary-labels}
For $n$ requests with labels and dictionaries as above, one can compute
all vectors $A_0^\top p$ exactly and deterministically in
\[
                  \widetilde O(n^{2.694}+nM)
\]
word operations in total. With $X$ in place of $P$ one can achieve
any fixed inverse-polynomial absolute error per entry in the same time.
\end{lemma}
\begin{proof}
First use the formula on every arc. As in Section~\ref{sec:smooth},
fix a capacity mask $[U',2U')$ and one range for $r=y_j-y_i$. Use
$|r|<1/U'$ with scale $R=1/U'$, or $R\le |r|<2R$ with a specified
sign and $R=2^\ell/U'$, $\ell\ge0$. There are $O(\log^2 n)$ choices
of mask and range. All comparisons are exact.

In one request sort the vertices by label, breaking ties by vertex
index. For a fixed tail $i$, before applying the capacity mask the
eligible heads form an interval. Split this interval at the boundaries
of the head cells. Since $|y_j-y_i|\le2R$ and the cell width is
$R/1024$, there are only constantly many pieces. Binary searches
find their endpoints.

Fix a capacity subinterval and a monomial of $P$. Let $W_{ij}$ be
its rounded capacity factor on arcs of this subinterval and zero
elsewhere. Write $l_i,v_j$ for its rounded tail and head factors,
each computed relative to the midpoint of its own cell. On one
piece $I$ for row $i$, the cell pair and hence the coefficient
$\alpha$ are fixed. The contribution to the outflow at $i$ is
\[
                       \alpha l_i\sum_{j\in I}W_{ij}v_j .
\]
Apply Lemma~\ref{lem:prefix-products} to compute the sum.
Terms from other cells in the two prefixes cancel exactly before
we multiply by $\alpha l_i$. For inflows fix a head, split its
interval of eligible tails at tail cell boundaries and use $W^\top$
with the tail factors. Thus both sums use exactly the entries of $P$.
There are only polylogarithmically many products per block number.
Finally, on each dictionary arc subtract $P$ and add the specified
flow, in $\widetilde O(nM)$ total time. For the approximation to
sums of $X$, choose $\epsilon_P$ at most the target error divided
by $2n$, since each vertex has fewer than $2n$ incident arcs.
\end{proof}

\begin{theorem}[Deterministic verification of a batch]\label{thm:certificate-check}
Given $n$ requests on one capacity matrix, each with a candidate
certificate as in Definition~\ref{def:pair-certificate}, we can check
all candidates in $\widetilde O(n^{2.694}+nM)$ word operations.
The check accepts every well-formed certificate satisfying~\eqref{eq:verify},
and every accepted cut is minimum for its request. No assumption on
how the candidates were obtained is needed.
\end{theorem}
\begin{proof}
Check the vertex data and sort each dictionary to check distinctness,
arc membership and bounds. These checks take $\widetilde O(n^2+nM)$
time. For any request rejected here, use a dummy column in the
remaining products. One square product gives the cut capacities
as in Lemma~\ref{lem:cut-round}. On the arcs outside the dictionaries,
Claim~\ref{clm:dyadic-interior} guarantees the capacity bounds.
Lemma~\ref{lem:arbitrary-labels} evaluates all divergences exactly
for this same rule. Testing~\eqref{eq:verify} takes another $O(n^2)$
operations. Claim~\ref{clm:certificate-sound} proves soundness.
\end{proof}

\subsection{Correcting conservation by vertex potentials}

Consider a successful last iterate at $\mu=\mu_f$ and $\theta=0$.
Use $x,z,s=c-Az,a_i,w_i$ and $H=A^\top C^2W^{-1}A$ for its data and
write $\rho=\eta\gamma/L$. We have $\|A^\top x\|_{H^{-1}}\le\rho$.
We want to remove the remaining imbalance while keeping a representation
by vertex labels and the explicit arcs $E$.

We can now afford to scan the explicit arcs. Give each of them
conductance $\tilde a_i^2/\tilde w_i$ using the last stored scales
and weights. On the implicit rectangles take one fresh sample
as in Lemma~\ref{lem:dense-hessian}, with conductances $a_i^2/q$
before rescaling. The scale and weight estimates of
Section~\ref{sec:optimization} and the sampling guarantee give,
with high probability, a grounded Laplacian $G$ satisfying
\[
              (1-O(\epsilon))H\preceq G\preceq(1+O(\epsilon))H.
\]
Keep $G$ fixed. For a potential change $h$ with $h_o=0$, define
\[
 \begin{aligned}
 x_i(h)&=\begin{cases}
 x_i-(\tilde a_i^2/\tilde w_i)(Ah)_i,&i\in E,\\
 X\bigl(u_i,s_i/(\mu_f q)+(Ah)_i/q\bigr),&i\notin E,
 \end{cases}\\
 F(h)&=A^\top x(h),\qquad
 \mathcal R(h)=h+G^{-1}F(h).
 \end{aligned}
\]
The offsets have vanished, so $x(0)=x$. On an implicit arc $ij$,
$s_{ij}=z_j-z_i$ and $(Ah)_{ij}=h_i-h_j$, so the new labels are
$z/(\mu_f q)-h/q$. A step solves $Gg=F(h)$ and adds $g$ to $h$.
If the change in divergence were exactly $-Gg$, one step would restore
conservation. We show that the error in $h$ shrinks geometrically.

\begin{lemma}[Contraction of the potential update]\label{lem:fixed-refinement}
Under the preceding hypotheses, $\mathcal R$ maps the ball
$\mathcal B=\{h:\|h\|_H\le4\rho\}$ into itself and contracts distances
there by a factor at most $1/2$. Its unique fixed point $h^\star$
in $\mathcal B$ gives a feasible circulation $x(h^\star)$ with
$|x_i(h^\star)-x_i|\le d_i/2$ on every arc.
\end{lemma}
\begin{proof}
\emph{Movement on one arc.}
For $h\in\mathcal B$ the leverage bound of Section~\ref{sec:optimization}
gives $a_i|(Ah)_i|/w_i=O(\rho)$ on every arc. On explicit arcs
$\tilde a_i$ and $\tilde w_i$ have relative error $O(\gamma)$, so
$|x_i(h)-x_i|=O(\rho a_i)$.

For implicit arcs $w_i/q=1+o(\epsilon)$ by
Lemma~\ref{lem:opt-weight-cover}. Put $r_0=s_i/(\mu_f q)$ and
$X=X(u_i,r)$. Differentiating $\phi_i'(X)=-r$ gives
\[
 \partial_r X=-a_i(X)^2,\qquad
 \left|\frac{d}{dr}\frac{1}{a_i(X)}\right|=|a_i'(X)|\le1 .
\]
Hence between $r_0$ and $r_0+(Ah)_i/q$ we have
\[
 \left|\frac{a_i}{a_i(X)}-1\right|
 \le a_i|r-r_0|\le a_i|(Ah)_i|/q=O(\rho).
\]
Thus $a_i(X)=(1+O(\rho))a_i$ along this interval. Integrating
$\partial_r X$ gives $|x_i(h)-x_i|=O(a_i^2|(Ah)_i|/q)=O(\rho a_i)$
here as well. Since $a_i\le d_i$ and $\rho=o(1)$, every arc stays
within $d_i/2$ of its starting value for sufficiently large $n$.

\emph{Comparing two potential vectors.}
Take $h,h'\in\mathcal B$ and put $v=h-h'$. On each arc the difference
of the two flows is a negative multiple of the potential difference
$(Av)_i$. Indeed the scalar mean-value theorem gives
\[
 x_i(h)-x_i(h')=-D_{ii}(Av)_i,\qquad D_{ii}=
 \begin{cases}
 \tilde a_i^2/\tilde w_i,&i\in E,\\
 a_i(x_i(\bar h^{(i)}))^2/q,&i\notin E ,
 \end{cases}
\]
where $\bar h^{(i)}$ denotes a point on the segment from $h$ to $h'$,
possibly different for each arc. By the preceding bounds and
$\gamma=O(\epsilon)$, every weight differs from $a_i^2/w_i$ by
relative $O(\epsilon+\rho)$. Thus $\bar H=A^\top D A$ approximates $H$
to this same relative error, by summing the weights times squared
potential differences.

Write $d=\mathcal R(h)-\mathcal R(h')$. Taking divergences gives
$F(h)-F(h')=-\bar H v$, so $Gd=(G-\bar H)v$. Since both Laplacians
approximate $H$, we have $|u^\top(G-\bar H)u|\le O(\epsilon+\rho)\|u\|_H^2$ for every
$u$. Applying this inequality to the sum and difference of two
$H$-unit vectors and subtracting the quadratic forms gives the
corresponding bound on their cross term. By rescaling,
\[
 (1-O(\epsilon))\|d\|_H^2
 \le d^\top Gd=d^\top(G-\bar H)v
 \le O(\epsilon+\rho)\|d\|_H\|v\|_H .
\]
Hence $\|d\|_H\le\|v\|_H/2$ for large $n$. The same energy estimate
with $G\mathcal R(0)=F(0)$ and Cauchy--Schwarz gives
\[
 \|\mathcal R(h)\|_H
 \le (1+O(\epsilon))\|F(0)\|_{H^{-1}}+\tfrac12\|h\|_H
 \le (1+O(\epsilon))\rho+2\rho<4\rho .
\]
Iterating from zero now gives a Cauchy sequence, since successive
differences decrease geometrically. Its limit is a fixed point by
continuity, unique by contraction. There $G^{-1}F(h^\star)=0$,
so all vertices balance. The arc bounds proved above give feasibility.
\end{proof}

\subsection{Constructing certificates and restarting on failure}

\begin{proof}[Proof of Theorem~\ref{thm:las-vegas}]
\emph{Removing the auxiliary arcs.}
The box-gap estimate of Lemma~\ref{lem:endpoint-range} applies to
any feasible circulation within $d_i/2$ of $x_i$ on each arc, hence
to $x^\star=x(h^\star)$. Write $\lambda_0=\lambda_{s_0t_0}$,
$\Delta=10m\mu_f$, and let $f,J$ be its return flow and total star flow.
By the estimate and conservation across a minimum cut
(Lemma~\ref{lem:circulation-opt}),
\[
        2J-f\le D(z)+\Delta\le-\lambda_0+\Delta,
        \qquad f\le\lambda_0+J.
\]
It follows that $J\le\Delta$ and $|f-\lambda_0|\le\Delta$.
Each star arc touches only one original vertex. Deleting these arcs
and replacing the return flow by the target value therefore gives,
for $p^\star=x^\star|_{E_0}$,
\[
       \|A_0^\top p^\star-\lambda_0 b\|_1
       \le J+2|f-\lambda_0|\le3\Delta .
\]

\emph{Computing the labels.}
Starting at $h^{(0)}=0$, perform $O(\log n)$ iterations of $\mathcal R$.
At each iteration round the modified labels $z/(\mu_f q)-h^{(t)}/q$
and the explicit flows $x_i(h^{(t)})$ to fine dyadic grids. Use the
approximation to sums of $X$ in Lemma~\ref{lem:arbitrary-labels} in
groups of $n$ requests to estimate the divergence on original arcs.
Add the $2n+1$ auxiliary contributions
directly and solve on $G$ by Lemma~\ref{lem:word-solver}. The dictionary
replacements also work for trial values outside the box, which can
arise on unsuccessful histories.

Lemma~\ref{lem:endpoint-range} supplies polynomial bounds for all
scales and norm comparisons. In particular $\|h\|_\infty\le8\rho/d_*$
on $\mathcal B$, so one polynomial bound $H_0$ suffices for all
modified labels. Thus Section~\ref{sec:precision} lets
us make the error of each step in the $H$-norm at most any prescribed
inverse polynomial $\xi_{\rm ref}$. Choose $\xi_{\rm ref}$ smaller than the margin in the
last display of Lemma~\ref{lem:fixed-refinement}. The iterates stay in
$\mathcal B$, and after $t$ steps their distance to $h^\star$ is at most
$2^{-t}4\rho+2\xi_{\rm ref}$. This gives any required inverse-polynomial coordinate
accuracy in the labels $y^\star=z/(\mu_f q)-h^\star/q$ and explicit flows.

For the final certificate take $\epsilon_P\le 1/(128m)$.
Round the labels and explicit original flows to dyadics within
$\nu_0=1/(128mU^2)$ of these targets, including the iteration error.
Clip the explicit values to their capacity intervals and put them in
$\mathcal D$. Since $|\partial_r X|\le U^2$ and a label difference
changes by at most $2\nu_0$, the resulting vector $p$ satisfies
\[
 \|A_0^\top(p-p^\star)\|_1
 \le 2\sum_{i\in E_0}|p_i-p_i^\star|
 \le 2m(2U^2\nu_0+\epsilon_P)\le 3/64 .
\]
On success Lemma~\ref{lem:cut-round} gives $C_S=\lambda_0$.
Since $\mu_f\le1/(1024nm)$, the left side of~\eqref{eq:verify} is at
most $3\Delta+3/64<1/2$ and the verifier accepts.

\emph{Time bound and failures.}
Apply Theorem~\ref{thm:certificate-check} to groups of $n$ candidates.
Across all pairs the divergence evaluations, including verification,
cost $\widetilde O(n^{3.694}+n^2M)$ operations. Forming the systems and
performing $O(\log n)$ nearly linear solves per pair add at most
$n^{3.2+\delta_D+o(1)}+n^{2+o(1)}M$, from the implicit sample and the
explicit lists. Both costs fit strictly below the time cap of
Theorem~\ref{thm:main}.
Reject any overlong or malformed candidate. Every remaining candidate
is checked deterministically, independently of all sampling and solves.
Thus a capped trial can fail only on the exceptional event of probability
at most $n^{-a}$, with $a$ chosen as large as needed.

For zero error, repeat independently until a trial passes. The
probability of needing more than $j$ trials is at most $n^{-aj}$.
Hence the expected number is bounded and a constant number suffices
with high probability. Every returned answer has a certificate.

If only the values and cuts are required, a deterministic polynomial
fallback is also possible. On a failed trial use integral augmentations
as in the proof of Theorem~\ref{thm:mfmc}. For a fallback cost
$O(n^{C_{\rm fb}})$ choose $a$ larger than both $C_{\rm fb}$ and the
desired probability exponent. Its expected extra work is then $o(1)$.
\end{proof}

%% file: sections/12-flows-and-cuts.tex
\section{Exact maximum flows and all minimum cuts}\label{sec:primal}

A dense graph can have $\Theta(n^2)$ arcs carrying flow for a single
terminal pair. Listing their values for all pairs could use quartic
space. We give a representation from which one can recover any entry
and read off the structure of the residual graph.

\begin{theorem}[Dyadic flows and minimum cuts]\label{thm:primal}
Within the bounds of Theorem~\ref{thm:main}, one can construct the
following data for each pair.
\begin{enumerate}
\item An exact maximum flow with dyadic entries, using
$\widetilde O(M+n)$ words and polylogarithmic time to read any
one entry given the input capacity matrix.
\item An ordered partition of the vertices representing \emph{all}
minimum cuts, using $O(n)$ words and the common undirected support
of the input. One can also list the inclusion-minimal and
inclusion-maximal minimum source sides.
\end{enumerate}
The data admit a deterministic check within the construction time.
\end{theorem}

We first identify which arcs must be empty or full in every maximum
flow. The remaining arcs form connected components in which we can
route small corrections along a tree. The same trees, traversable in
both residual directions, will certify the partition in the theorem.

\subsection{Separation at the optimal face}

\begin{definition}[The optimal face and its arcs]\label{def:optimal-face}
The \emph{optimal face} of the augmented circulation problem is the set
of all feasible circulations of cost $-\lambda_0$, where
$\lambda_0=\lambda_{s_0t_0}$.
An original arc $i\in E_0$ is \emph{fixed at a bound} $b_i\in\{0,u_i\}$
if it has value $b_i$ in every maximum flow. Call all other arcs
\emph{interior}.
\end{definition}

An arc is interior exactly when some maximum flow uses it strictly
between its bounds. Indeed, if two maximum flows use opposite bounds,
their average does so. An arc whose value is always the same strictly
interior number also belongs to this class.

Recall that $2J-f\ge J-\lambda_0$
by Lemma~\ref{lem:circulation-opt}. At optimality the star flow $J$
vanishes and the return flow $f$ equals $\lambda_0$. Thus restricting
to $E_0$ gives precisely the original maximum flows. Conversely each
maximum flow extends to this face by closing it on the return arc.

For these outputs run the path to a smaller endpoint before applying
the refinement of Section~\ref{sec:certificate}. We may take $\mu_f$
to be the largest power of two at most
\[
                    (2^{20}nm^3)^{-1}.
\]
Any smaller inverse-polynomial endpoint also works, for instance
one rounded down from $(2^{20}n^2m^4U^3)^{-1}$. Use common upper
bounds for $m,U$ in synchronized requests. The logarithm of
$\mu_0/\mu_f$ is still $O(\log n)$.
Only the constants in the polynomial range and precision bounds change.
Write $x$ for the last path iterate, $x^\star=x(h^\star)$ for the
refined circulation, and set
\[
 \Delta=10m\mu_f,\qquad d_{\rm sep}=\frac1{40mn}.
\]
Then $2n\Delta\le m\Delta<d_{\rm sep}/128$. As in the proof of
Theorem~\ref{thm:las-vegas},
\[
 D(z)\le-\lambda_0\le c^\top x^\star\le D(z)+\Delta,\qquad
 |x_i^\star-x_i|\le d_i(x)/2 .
\]

\begin{lemma}[Rounding and a nearby optimum]\label{lem:near-optimum}
Any arc vector $0\le y\le u$ with integral divergence and integral
capacities is a weighted average of integral vectors
with that divergence, each rounding every $y_i$ to its floor or ceiling.
For integral costs, if $y$ is within $\Delta<1$ of minimum cost at
this divergence, an optimum differs from $y$ by at most $\Delta$
on each arc.
\end{lemma}
\begin{proof}
The undirected multigraph of noninteger arcs has no vertex of degree
one, since the net outflow there would be nonintegral.
If nonempty, it has a cycle. Traverse it, adding flow on arcs used
forward and subtracting on arcs used backward. In each of the two
traversal directions stop when the first arc reaches an integer.
Both results have the old divergence, and the starting flow lies
on the segment between them. Repeat on both results. Each step
fixes another integer entry forever. No entry passes an integer,
so every descendant stays in the original intervals
$[\lfloor y_i\rfloor,\lceil y_i\rceil]$ and respects the capacities.

Apply this decomposition to any optimum. Each term of positive weight
must itself be optimal, so the minimum cost is integral. In the
decomposition of $y$, each nonoptimal term now costs at least one
more than the minimum. Their total weight is at most $\Delta<1$.
Choose an optimal term and replace all nonoptimal terms by this one.
Two terms differ by at most one in every coordinate, so the new
average is optimal and moves by at most $\Delta$ per arc.
\end{proof}

Applying Lemma~\ref{lem:near-optimum} to $x^\star$ gives an optimal
circulation $\bar x$ with
\begin{equation}\label{eq:optimal-companion}
                     \|\bar x-x^\star\|_\infty\le\Delta .
\end{equation}
We use $\bar x$ to bound the size of the correction. The algorithm
never needs to find it.

\begin{lemma}[Separation by reduced costs]\label{lem:separation}
For each interior arc $i$,
\[
         |s_i|\le\Delta,\qquad d_i(x)\ge 2d_{\rm sep},\qquad
         d_i(x^\star)\ge d_{\rm sep} .
\]
For each arc fixed at the bound $b_i$,
\[
               |s_i|\ge d_{\rm sep},\qquad |x_i-b_i|\le2\Delta ,
\]
with $s_i>0$ for $b_i=0$ and $s_i<0$ for $b_i=u_i$.
\end{lemma}
\begin{proof}
For any optimal circulation $y$, the gap identity~\eqref{eq:box-gap}
gives
\[
 \sum_i\bigl((s_i)_+ y_i+(-s_i)_+(u_i-y_i)\bigr)
 =c^\top y-D(z)=-\lambda_0-D(z)\le\Delta .
\]
As in~\eqref{eq:gap-forcing}, $|s_i|>\Delta$ would force the same
endpoint on every integral optimum, since one unit away from that
endpoint would exceed the entire gap. This also holds on every
optimum, since each term of its decomposition must itself be optimal.
Thus $|s_i|\le\Delta$ on an
interior arc. If $d_i(x)\le u_i/4$,
the endpoint estimate in Lemma~\ref{lem:endpoint-range} gives
\[
 \Delta\ge |s_i|\ge\frac{\mu_f q}{2d_i(x)},\qquad
 d_i(x)\ge\frac{q}{20m}\ge 2d_{\rm sep}
\]
since $q\ge1/n$. Otherwise $d_i(x)>u_i/4\ge1/4$. The displacement
bound gives $d_i(x^\star)\ge d_i(x)/2$.

If $i$ is fixed at $b_i$, then $\bar x_i=b_i$. By
\eqref{eq:optimal-companion},
\[
 |x_i-b_i|\le d_i(x)/2+\Delta\le |x_i-b_i|/2+\Delta .
\]
Hence $|x_i-b_i|\le2\Delta<u_i/4$. The same endpoint estimate gives
the claimed sign and $|s_i|\ge\mu_f q/(4\Delta)\ge d_{\rm sep}$.
\end{proof}

\subsection{Ordering the components and finding a forest}

We can tell which arcs are interior using just one integer per vertex.
Apply the common shift of Lemma~\ref{lem:shift-floor}
to the prices $80mn\,z_v$ and call the
resulting integers $Z_v$. On original arcs $s_{ij}=z_j-z_i$. Since
\[
            80mn\,\Delta<1/n,\qquad 80mn\,d_{\rm sep}=2,
\]
Lemma~\ref{lem:separation} implies that $Z_i=Z_j$ exactly on interior
arcs. On each fixed arc $Z_j-Z_i$ has the strict sign of $s_{ij}$.
Also $Z_{s_0}>Z_{t_0}$, since the unit of unused return capacity
at optimality gives $z_{s_0}-z_{t_0}\ge1-\Delta$ as
in~\eqref{eq:gap-forcing}.

Ignore orientations and form the connected components of the interior
arcs, including isolated vertices. Each component has a single price
$Z_v$. Order the components by increasing price, breaking ties
arbitrarily. Number the components consecutively from $1$, and give
each vertex $v$ the rank $k_v$ of its component.
There is no arc between distinct components of the same price, so the
order preserves every strict comparison and $k_{s_0}>k_{t_0}$.

We will construct one maximum flow that obeys the following rules on
\emph{all} original arcs simultaneously. Recall that an arc admits a
forward residual step if it has unused capacity, and a backward step
if it carries positive flow.
\begin{equation}\label{eq:rank-rules}
\begin{array}{c|c|c}
 \text{Ranks for }ij & \text{Flow} & \text{Residual directions}\\\hline
 k_i<k_j & 0 & i\to j\\
 k_i>k_j & u_{ij} & j\to i\\
 k_i=k_j & \text{strictly between the bounds} & i\leftrightarrow j
\end{array}
\end{equation}

\begin{lemma}[A forest on vertices of equal price]\label{lem:rank-forest}
For $n$ requests with arbitrary integer prices of $O(\log n)$ bits,
one can deterministically find a spanning forest of the equal-price
edges of the common undirected support in each request. The total
time is $\widetilde O(n^{2.694})$.
\end{lemma}
\begin{proof}
Use the common undirected support matrix, with a one at $ij$ if
either $ij$ or $ji$ is in $E_0$, and zero otherwise.
In each request start with a forest $F$ of singleton trees.
At the start of a round order the vertices by price $Z_v$, then
by current tree, then by vertex index. For a vertex $v$, the vertices
with the same price outside its tree occupy at most two intervals.
Lemma~\ref{lem:prefix-products} with the support matrix and the
all-ones vector finds a neighbor there if one exists.

For each tree having such a neighbor, select one edge to another
tree. Contract the current trees and take a spanning forest of the
selected edges by breadth-first search in $O(n)$ time. Add the
corresponding edges to $F$, recording one input arc for each.
In any connected component of the equal-price edges still split among
several trees, every tree selects an edge. Each new tree in that
component therefore contains at least two old trees.
After $O(\log n)$ rounds $F$ spans each component. Sorting, contraction
and breadth-first search cost $\widetilde O(n^2)$ per round across
all requests, so the prefix products give the claimed bound.
\end{proof}

Using the rounded prices above, Lemma~\ref{lem:rank-forest} finds the
components of interior arcs over all pairs in $\widetilde O(n^{3.694})$
time. Indeed, there are $n-1$ batches of $n$ requests each.

Alternatively, the explicit arcs and the implicit arcs sampled
for $G$ in Section~\ref{sec:certificate} suffice with high probability.
Each surviving rectangle consists entirely of one class of arcs.
Indeed, its scales are comparable by Section~\ref{sec:smooth}, whereas
interior scales are at least $\sqrt2\,d_{\rm sep}$ and fixed scales
at most $2\Delta$. Lemma~\ref{lem:dense-hessian} preserves exactly
the zero-weight cuts of each rectangle on its vertex copies, hence
its components. Identifying copies and keeping only edges with equal
prices now gives the desired components.

\subsection{Summing the flow within and between ranks}

Use the dyadic rule $P$ of Definition~\ref{def:dyadic-rule} with
$\epsilon_P\le d_{\rm sep}/(512m)$. Its strict inequalities
$0<P<u$ will matter here, since we want residual steps in both
directions inside a rank.

\begin{lemma}[Exact divergence evaluation by rank]\label{lem:rank-divergence}
Use~\eqref{eq:rank-rules} between ranks. Within ranks use $P$, except
on a dictionary $\mathcal D$ of at most $M+n$ arcs with prescribed
dyadic values of $O(\log n)$ bits. For any such ranks, admissible labels
and dictionaries, one can compute the divergences exactly over all
terminal pairs in $\widetilde O(n^{3.694}+n^2M)$ time.
\end{lemma}
\begin{proof}
Order the vertices first by rank and then by label. Restrict the
intervals of Lemma~\ref{lem:arbitrary-labels} to the rank of the
vertex whose outflow or inflow we are computing. Each interval
remains contiguous in that rank, so the same products and dictionary
replacements give the exact contributions from within ranks.

For the saturated arcs, the heads of lower rank than a given tail
form a prefix, and the tails of higher rank than a given head form
a suffix. Apply Lemma~\ref{lem:prefix-products} to the
capacity matrix and its transpose with all vector entries one.
The other arcs between ranks contribute zero. Summing over $n$
batches gives the bound, including the extra $O(n)$ dictionary
entries per request.
\end{proof}

\subsection{Exact correction and verification}

Round the refined labels $y^\star$ of Section~\ref{sec:certificate}
finely enough to change any scalar root by at most $d_{\rm sep}/(512m)$.
This is possible since $|\partial_r X|\le U^2$. Use $P$ on implicit
interior arcs, and put approximations within $d_{\rm sep}/(256m)$ of $x_i^\star$
on explicit interior arcs in the dictionary. Between ranks impose
the fixed bounds in~\eqref{eq:rank-rules}. The preliminary vector $p^0$
agrees with $\bar x$ on all arcs between ranks. On each interior arc,
\[
 |p_i^0-x_i^\star|\le d_{\rm sep}/(256m),\qquad
 |p_i^0-\bar x_i|\le d_{\rm sep}/(256m)+\Delta .
\]

\paragraph{Routing the remaining imbalance.}
Compute $A_0^\top p^0$ exactly by Lemma~\ref{lem:rank-divergence}.
Its sum on the source rank is
$\lambda_0$, since the sink lies outside this rank and every arc
crossing its boundary agrees with $\bar x$. We can now form
\[
      \delta=\lambda_0(\mathbf e_{s_0}-\mathbf e_{t_0})-A_0^\top p^0
             =A_0^\top(\bar x|_{E_0}-p^0).
\]
The second expression is used only in the proof. It shows that
$\sum_{v\in C}\delta_v=0$ on every component $C$, since the two flows
agree on all arcs leaving or entering $C$.

Root each tree of $F$. For a nonroot vertex $v$ let $T_v$ be its
subtree. If its tree arc $e$ points from $v$ to its parent, add
$\Delta p_e=\sum_{w\in T_v}\delta_w$ to $p_e^0$. If $e$ points the
other way, negate this sum. These corrections give each subtree its
required net outflow. Subtracting the contributions of the child
subtrees proves the same at each vertex, including the root by the
zero sum on $C$. Compute the sums from leaves to roots.

Only interior arcs crossing the boundary of $T_v$ contribute to the
second expression for its imbalance. Hence
\[
       |\Delta p_e|\le\sum_{i\ \mathrm{interior}}|p_i^0-\bar x_i|
       \le d_{\rm sep}/256+m\Delta<d_{\rm sep}/64 .
\]
Each interior arc of $p^0$ starts at distance at least
$d_{\rm sep}-d_{\rm sep}/(256m)$ from either endpoint by
Lemma~\ref{lem:separation}. Thus every such arc stays strictly
interior. Store the new values for the at most $n-1$ forest arcs in
$\mathcal D$, overwriting old entries as needed. All corrections
are exact dyadic sums. The resulting flow $p$ has value $\lambda_0$.
An entry query uses two rank lookups, at most one dictionary lookup
and possibly one polylogarithmic-time evaluation of $P$.

\begin{theorem}[Certifying flows and residual components]\label{thm:rank-certificate}
Let $\Lambda$ be a proposed value. Suppose $k_{s_0}>k_{t_0}$,
$p$ follows~\eqref{eq:rank-rules} and its divergence equals
$\Lambda(\mathbf e_{s_0}-\mathbf e_{t_0})$.
If each rank induces a connected subgraph of the undirected support,
then $\Lambda=\lambda_0$, $p$ is a maximum flow and the ranks are exactly its residual
strongly connected components. With $p$ represented as in
Lemma~\ref{lem:rank-divergence} and one spanning tree supplied per
rank, we can verify these hypotheses deterministically for all
terminal pairs in $\widetilde O(n^{3.694}+n^2M)$ time.
\end{theorem}
\begin{proof}
Given $(\Lambda,k,y,F,\mathcal D)$, check the following conditions.
\begin{enumerate}
\item All sizes, grids and ranges are valid. The distinct ranks form
an initial interval of $\{1,\ldots,n\}$. Dictionary arcs are distinct
original arcs of equal endpoint rank with strictly interior flow values.
\item The forest uses actual original arcs and induces a spanning tree
on each rank, with no edges between ranks.
\item We have $k_{s_0}>k_{t_0}$ and, by Lemma~\ref{lem:rank-divergence},
$A_0^\top p=\Lambda(\mathbf e_{s_0}-\mathbf e_{t_0})$.
\end{enumerate}
The first two tests take $\widetilde O(n+M)$ time per request.
The last test gives the stated total bound. The checks
imply~\eqref{eq:rank-rules} by strict interiority of $P$.
The cut $\{v:k_v\ge k_{s_0}\}$ has every outgoing arc full and every
incoming arc empty. Thus its capacity is $\Lambda$ and the flow is
maximum. Each tree edge can be traversed in both residual directions,
while all residual arcs between ranks go upwards. The ranks are
therefore exactly the strongly connected components of the residual
graph, regardless of how the candidate was obtained.
\end{proof}

\subsection{All minimum cuts}

Picard and Queyranne~\cite{PQ80} describe all minimum source sides
as sets closed under outgoing residual arcs and separating the
terminals. Here the ranks and the shared input support suffice to
recover that description.

Contract each rank to one vertex. For every edge of the common
undirected input support joining distinct ranks, direct the edge
from the lower rank to the higher. This is precisely the residual
graph after contraction and removal of loops and duplicate arcs.
Indeed, an upward input arc is empty and a downward one is full, so
both give the same upward residual direction.

\begin{claim}[Minimum source sides]\label{clm:rank-closure}
A set $S$ is a minimum source side if and only if it is a union of
ranks containing $s_0$ and omitting $t_0$, and whenever it contains a
rank it contains every out-neighbor of that rank in the contracted graph.
\end{claim}
\begin{proof}
For a terminal cut the excess of capacity over flow value equals
the unused outgoing capacity plus the incoming flow. It vanishes
exactly when no residual arc leaves the cut. Closure under residual
arcs forces whole strongly connected components to lie on one side
and is then exactly the stated condition.
\end{proof}

Only the rank vector, of $O(n)$ words per request, and the shared
support are needed. The ranks reachable from $k_{s_0}$ give the
smallest minimum source side. The complement of the ranks that reach
$k_{t_0}$ gives the largest. Each satisfies closure, and every closed
terminal set must include the former reachable ranks and exclude the
latter.

\paragraph{Batched reachability.}
For the forward search let $B=\lceil n^{0.694}\rceil$. Place each rank
larger than $B$ in a block by itself. In every intervening run, pack
consecutive ranks greedily into blocks of at most $2B$ vertices.
All but the last block of each run have at least $B$ vertices, and
there are at most $1+n/B$ runs. Thus there are $O(n^{0.306})$ blocks.

Process block numbers in order in batches of $n$ requests. For each
block number multiply the common undirected support matrix by the
columns indicating vertices already reached in earlier blocks, one
column per request. A positive entry in the current block marks its
entire rank as reachable. Mark the source rank when present. In a
block of several ranks scan all its vertex pairs in increasing order
of the lower rank, propagating each mark to higher adjacent ranks.
A singleton rank needs no internal scan. This finds all reachable
ranks by induction, since every step between ranks increases rank.
Search backwards from the sink in decreasing order for the other set.
The products cost $O(n^{1+0.306+\omega})=O(n^{3.694})$ over all
pairs. The scans cost $O(nB)$ per request and $O(n^{3.694})$ overall.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:primal}]
The labels, ranks and forest use $O(n)$ words in addition to the
dictionary. Theorem~\ref{thm:rank-certificate} verifies the flow
and its components. Claim~\ref{clm:rank-closure} then gives the
representation of every minimum cut. These checks and the two
searches fit the construction bound. Restart independently on
rejection or timeout. A capped trial
succeeds with probability at least $1-n^{-a}$, giving zero error with
the same expected and high-probability bounds.

For bounded $n$, start with an integral maximum flow. For each original
arc at a bound whose endpoints are in the same residual component,
take a separate copy of the flow. Send one unit around a residual cycle
using the available direction of that arc and a simple return path
within the component. Integrality gives enough residual capacity.
Average the original and these copies, duplicating the original until
the count is a power of two. The average is dyadic and strictly interior
on every arc within a component, since each such arc either started
strictly interior or moved away from its bound in one copy.

Add a temporary arc from the sink component to the source component
in the original residual condensation. It remains acyclic, since
maximality rules out a residual source-to-sink path. A topological order
now gives $k_{s_0}>k_{t_0}$ and~\eqref{eq:rank-rules}, as the averaging
left all arcs between components unchanged. Store all within-component
flows explicitly for these bounded sizes, changing only the space
constant.
\end{proof}

%% file: sections/13-batches.tex
\section{Smaller batches and private arcs}\label{sec:applications}

For a fixed source we have only $n-1$ destinations. Do these
requests already fill the products that pay for the computation?
For the square products the answer is immediate. For the search
trees we must also count the incomplete blocks from different
coordinate intervals.

\begin{definition}[Private arcs]\label{def:private-arcs}
Each request uses the common directed graph and may add a list of
arcs on the same vertices. The added arcs are private to this request.
A common arc and a private arc may have the same endpoints. We give
them different names.
\end{definition}

\begin{corollary}[Batches on a common graph]\label{cor:private-cuts}
Let $1\le Q\le n^2$ requests on a common $n$-vertex graph each
specify two distinct terminals and at most $O(n^{1.96})$ private
arcs. Suppose all capacities are nonnegative polynomially bounded
integers. A zero-error randomized algorithm returns the exact
maximum-flow value and a minimum cut for each request in
\[
                        O((Q+n)n^{1.999})
\]
time in expectation and with high probability. In particular, all
destinations from one source take $O(n^{2.999})$ time.
\end{corollary}
\begin{proof}
Group the requests into batches of size $n$, padding the last one by
repetition. We show that one batch takes $O(n^{2.999})$ time. Work
charged per request in Section~\ref{sec:assembly} immediately fits
this bound. We check the shared costs.

\paragraph{Filling the products.}
Each round of degree or implicit-flow computations now uses
$n^{1+\delta_D+o(1)}$ columns and $n^{o(1)}$ shared matrices. Thus
there are $n^{\delta_D+o(1)}$ square blocks, including incomplete
ones. Over $n^{0.525004+o(1)}$ steps the cost is at most
$n^{2.953004+o(1)}$. Generating the shared masks takes at most
$n^{2.525004+o(1)}$. The final cut capacities use one square product.

For the index of Lemma~\ref{lem:dense-report}, the lists contain
$n^{2+o(1)}$ vertex occurrences and give $n^{2-a+o(1)}$ nodes,
where $a=0.0175$. Group their indicator columns by coordinate interval
and shared matrix. Full blocks number at most $n^{1-a+o(1)}$.
Incomplete blocks number at most $n^{1-\delta_D+o(1)}$, which is
smaller since $a<\delta_D$. Thus all index constructions in this
batch cost
\[
              n^{3+\kappa-a-0.075\delta_D+o(1)}
                         =n^{2.9985+o(1)} .
\]

\paragraph{Keeping the private arcs explicit.}
Discard loops and zero capacities, and aggregate parallel private
arcs by sorting. The private arcs need two additional simple undirected
layers, one for each orientation relative to a fixed vertex ordering.
Use sorted dictionaries for membership. Give the arcs cost zero and
include them in the midpoint imbalances and total capacity $U_0$.
Use common bounds $m_{\max}$ and $U_{\max}$ for the path parameters,
the grids and the accuracy of the certificate.

The private arcs contribute $O(n^{2-\delta_D})$ to the initial
explicit count. This fits~\eqref{opt:12} because $2\kappa<\delta_D$.
Only common arcs enter the dense rectangles. Even scanning all private
lists once per epoch costs $O(n^{1+1.96+\kappa})=O(n^{2.979})$
per batch. Sorting the final prices to find the cut uses no arc scan.
Add the private crossing capacities directly to the shared product.

Finally the certificate dictionary in Section~\ref{sec:certificate}
includes the private arcs by their separate names. Evaluate the
polynomial rule on the common matrix, correct the common dictionary
entries and add the private entries directly. By
Lemma~\ref{lem:arbitrary-labels} this takes
$n^{2.694+o(1)}+\widetilde O(nM)$ time. The refinement solves use
the same explicit lists and the same estimates as before.
The deterministic check and independent restarts of
Theorem~\ref{thm:las-vegas} apply to each batch. Summing over
$\lceil Q/n\rceil$ batches and taking a union bound proves the result.
\end{proof}

\begin{corollary}[All minimum cuts for a short batch]\label{cor:short-primal}
For $1\le Q\le n^2$ requests on a common graph without private arcs,
the time and success guarantees of Corollary~\ref{cor:private-cuts}
also cover the dyadic flows and the representation of all minimum cuts
in Theorem~\ref{thm:primal}. For one source and all destinations the
cut representation uses $O(n^2)$ words in total.
\end{corollary}
\begin{proof}
Use the smaller final parameter of Section~\ref{sec:primal}.
For $n$ requests the forest searches,
reachability products and exact checks use one group of columns at
a time, costing $\widetilde O(n^{2.694}+nM)$ in all. Refinement adds
$n^{2.2+\delta_D+o(1)}+n^{1+o(1)}M$ work for the implicit sample
and explicit arcs. With $M=\lceil n^{1.962002}\rceil$, both bounds
fit the time per batch. For one source, store the support graph once
and a vector of $n$ ranks per destination. Claim~\ref{clm:rank-closure}
shows that these data suffice.
\end{proof}

For integral flows with constant-time entry queries see
Corollary~\ref{cor:small-integral}.

Gale's flow theorem~\cite{Gale57} characterizes feasibility by the
cut inequalities $\sum_{v\in S}b_v\le c(S)$. We can find a most
violated inequality for each of many demand vectors in one batch.

\begin{corollary}[Batched feasible divergences]\label{cor:balances}
Given $1\le Q\le n^2$ integral zero-sum vectors $b$ of polynomial
magnitude, one can determine which are divergences of flows
$0\le f\le u$ on a common graph. For each vector one can also
compute the maximum deficit
\[
                \max_{S\subseteq V}\left(\sum_{v\in S} b_v-c(S)\right)
\]
and a maximizing set, within the bound of
Corollary~\ref{cor:private-cuts}.
\end{corollary}
\begin{proof}
Add two isolated common vertices $s',t'$. For each $b$, add private
arcs $s'\to v$ of capacity $b_v$ where $b_v>0$ and arcs $v\to t'$
of capacity $-b_v$ where $b_v<0$. Write $B=\sum_{v:b_v>0}b_v$.
A flow has value $B$ precisely when all private arcs are saturated.
Its restriction then has divergence $b$, and any realization of $b$
extends in this way. The cut $\{s'\}\cup S$ has capacity
\[
        \sum_{v\notin S:\, b_v>0} b_v
          +\sum_{v\in S:\, b_v<0}(-b_v)+c(S)
              =B-\sum_{v\in S} b_v+c(S).
\]
Subtract the minimum cut value from $B$ and drop $s'$ from its source
side. This gives the desired deficit and witness. The deficit vanishes
exactly in the feasible case.
\end{proof}

\begin{corollary}[Offline changes of capacities]\label{cor:offline}
Suppose a sequence of $L=n^{O(1)}$ operations is known in advance.
Each operation changes one capacity or asks for a maximum-flow value
and a minimum cut for a specified terminal pair. All capacities stay
in the prescribed range. If $Q$ of the operations are queries, a
zero-error randomized algorithm answers them in
\[
             O\bigl((Q+n)n^{1.999}+L n^{1.039}\bigr)
\]
time in expectation and with high probability. In particular the time
is $O((L+n)n^{1.999})$.
\end{corollary}
\begin{proof}
Use consecutive blocks of at most $\lfloor n^{1.96}\rfloor$
operations. In each block zero out the positions changed anywhere
in that block to obtain a common capacity matrix. As the block is
scanned, keep the current values at these positions. At each query
supply them as private arcs, so the request uses exactly the
capacities at the query time.

There are at most $n^{1.96}$ private arcs and at most $n^2$ queries
in a block. Writing the private lists costs $O(n^{1.96})$ per query.
The matrix and changed positions take $O(n^2)$ time per block, which
also suffices to prepare the next starting matrix. If $Q_j$ queries
fall in block $j$, Corollary~\ref{cor:private-cuts} takes
$O((Q_j+n)n^{1.999})$ time there. Sum over the
$O(1+L/n^{1.96})$ blocks. The extra term has exponent
$2.999-1.96=1.039$. The probability bound follows by a union bound
over the polynomially many blocks.
\end{proof}

\input{sections/13a-incremental.tex}

%% file: sections/13a-incremental.tex
\subsection{Incremental maximum flow}\label{sec:incremental}

Fix terminals $s,t$. After each insertion we want the exact value
of a maximum $s$--$t$ flow. In simple graphs with unit capacities,
Gupta and Khan~\cite[Theorem~B.2]{GK18} give $O(mn)$ total time
for $m$ insertions. For general capacities, approximate values can
be maintained in almost-linear total time for fixed relative
error~\cite[Theorem~1.6]{Inc23}.

For exact values, Saranurak and Wang~\cite[Theorem~1.1]{SW26}
show that under the combinatorial $4$-Clique hypothesis, a
\emph{combinatorial} algorithm needs $n^{4-o(1)}$ total time in the
worst case over $O(n^2)$ insertions. Their reduction specifies the
entire sequence from the input. Thus it also applies when the sequence
is known in advance. The algorithms in this subsection use fast
matrix multiplication. They handle arbitrary insertions offline
and the sequences of the reduction online. Hence these bounds are
consistent with the combinatorial lower bound.

Appendix~\ref{sec:online-extensions} develops the online case further.
Theorem~\ref{thm:online-tails} gives a combinatorial algorithm when
few vertices occur as tails or as heads of new arcs.
Proposition~\ref{prop:two-tests} handles arbitrary insertions, but
its running time depends on how often the algorithm has to replace
its cut certificate.

\begin{definition}[Access to the insertion sequence]\label{def:stream}
An \emph{online} algorithm reports the value after each insertion
before seeing the next insertion. With \emph{blocks of length $B$},
it sees the next $B$ insertions together and reports all their prefix
answers before seeing the next block. The last block can be shorter.
In the \emph{offline} case the whole sequence is given at the start.
Parallel insertions add their capacities. All capacities and the
sequence length are polynomially bounded in $n$.
\end{definition}

\begin{corollary}[Insertions given in blocks]\label{cor:insertion-blocks}
For $L$ insertions given in blocks of length $1\le B\le n$, all
$L$ exact values and one minimum cut at each time can be computed in
\[
          O\bigl(\lceil L/B\rceil n^{2.999}\bigr)
\]
time in expectation and with high probability, with zero error.
This holds for directed and undirected graphs, even if each new block
depends on previous answers.
\end{corollary}
\begin{proof}
Take the graph at the start of a block as the common graph. For its
$i$th request supply the first $i$ insertions as private arcs.
Replace an undirected edge by two opposite arcs of the same capacity,
which preserves every cut capacity. Constructing the matrix and all
lists takes $O(n^2+B^2)$ time. Corollary~\ref{cor:private-cuts} now
applies to each block. Use fresh randomness conditionally on the graph
and the block, and sum the conditional expectations and failure
probabilities.
\end{proof}

For $B=n$ and $L=O(n^2)$ the bound is $O(n^{3.999})$.
Theorem~\ref{thm:offline-fast} gives $O(n^{3.9955})$ for an arbitrary
offline sequence of that length, including deletions. Taking $B=1$
in the corollary loses the saving. The products used to compute the
next prices need columns from different requests at the same step.
Thus this argument alone gives no subquadratic amortized bound for
arbitrary online insertions.

\paragraph{An online case.}
There is a useful exception that includes the reduction itself.
Suppose an arbitrary directed graph $H$ is fixed on the vertices
other than $s,t$. Insertions supply capacities $\alpha_v$ on $s\to v$
and $\beta_v$ on $v\to t$, initially zero. We allow direct arcs
$s\to t$ of total capacity $d$ as well. A path $s\to v\to t$
accounts for $\min(\alpha_v,\beta_v)$ units independently of $H$.
Only the difference at $v$ can interact with the graph.

\begin{theorem}[Online insertions at the terminals]\label{thm:online-terminal}
Suppose that at every prefix there is at most one vertex $u$ with
$\alpha_u>\beta_u$ and at most one vertex $v$ with $\beta_v>\alpha_v$.
After $O(n^{3.9955})$ preprocessing of $H$ in expectation and with
high probability, the exact value after each insertion is available
in deterministic worst-case $O(1)$ time. The answers are always correct,
and the sequence may be adaptive.
\end{theorem}
\begin{proof}
Precompute the directed values $\lambda_H(u,v)$ by
Theorem~\ref{thm:apmf}. Put $C=d+\sum_i\min(\alpha_i,\beta_i)$.
If both exceptional vertices exist, put $a=\alpha_u-\beta_u$ and
$b=\beta_v-\alpha_v$. Then
\begin{equation}\label{eq:two-excess}
             \lambda(s,t)=C+\min\{a,b,\lambda_H(u,v)\}.
\end{equation}
Indeed, the capacity of a cut with source side $\{s\}\cup S$ is
\[
       C+c_H(S)+a\mathbf 1_{\{u\notin S\}}
                   +b\mathbf 1_{\{v\in S\}} .
\]
If $u\in S$ and $v\notin S$ the least additional cost is
$\lambda_H(u,v)$. Otherwise at least one of the two penalties is paid,
and the empty and full choices of $S$ attain $a$ and $b$, respectively.
If either exceptional vertex is absent, one of those choices attains
$C$, the universal lower bound. An insertion changes at most one
summand of $C$ and one signed difference. Update the two vertex
identifiers by removing the old sign and recording the new one.
\end{proof}

\begin{corollary}[The insertion sequences of Saranurak and Wang]
\label{cor:sw-stream}
Consider the directed construction of~\cite[Section~3]{SW26}
and its undirected simulation in Section~4 of that paper, with
each group of insertions in the order given below. All intermediate
values can be reported online in $O(n^{3.9955})$ total time in
expectation and with high probability, with zero error. The order of
the queried pairs need not be supplied in advance.
\end{corollary}
\begin{proof}
The directed construction uses the idea of adding terminal arcs
after each query to preserve its contribution to later cuts, as
in Dahlgaard~\cite[Section~4]{Dah16}. The first insertions build $H$ while
$s,t$ are isolated, so all initial answers are zero. Preprocess $H$
when the first terminal arc arrives. Each pair $u,v$ gives four
arcs of equal capacity $W$ in the order
\[
       s\to u,\qquad v\to t,\qquad u\to t,\qquad s\to v.
\]
The successive differences are supported on $\{u\}$, $\{u,v\}$,
$\{v\}$ and the empty set. Theorem~\ref{thm:online-terminal} applies
after every insertion. In particular, when $W\ge\lambda_H(u,v)$
the second answer is the previous balanced value plus $\lambda_H(u,v)$.

The undirected construction uses the standard reduction described
by M\k{a}dry~\cite[Theorem~3.6.1]{Mad11}. A directed arc $i\to j$ of capacity
$w$ is inserted as three edges $sj,ji,it$ of capacity $w$ in that
order. For a cut with $s$ inside and $t$ outside, the contribution
of a complete triple is
\[
                w+2w\mathbf 1_{\{i\ \mathrm{inside},\,j\ \mathrm{outside}\}} .
\]
This follows by the four choices of sides for $i,j$. After building
$H$ the contribution of its triples is therefore $U_H+2c_H(S)$,
where $U_H$ is its total arc capacity. During construction of $H$,
after just one or two edges of the next triple, the answer remains
the sum of the capacities of the completed arcs. The cut containing
all vertices except $t$ attains this lower bound.

For a terminal arc $s\to u$ the triple is $su,us,st$, and for $v\to t$
it is $st,tv,vt$. Each individual edge now contributes exactly the
cut cost of a terminal or direct arc in the directed model above.
Use~\eqref{eq:two-excess} with the precomputed values $2\lambda_H$,
adding $U_H$. Each doubled terminal capacity arrives in two equal
increments. When canceling an excess these increments move its
difference monotonically to zero, so the sign condition holds even
within a triple. The change of phase can be recognized online. A first
edge $su$ of a new triple leaves the value unchanged, and the next
edge $us$ identifies the first terminal triple since $H$ avoids $s,t$.
The first two edges can then be charged to the terminal capacities.
Thus no answer needs a later insertion.
\end{proof}

%% file: sections/14-full-batch.tex
\section{Improving the bound for a full batch}\label{sec:wide}

In Lemma~\ref{lem:dense-report} every node of a search tree contributes
one indicator column. Taken over all $n(n-1)$ terminal pairs, there can
be nearly $n^3$ such columns, all tested against just $n$ rows of a
common matrix. What do we gain by grouping $n^2$ columns at a time?
The larger groups allow wider intervals. We then examine fewer
intervals per vertex and can afford to rebuild the index more often.

\begin{theorem}[A full batch of terminal pairs]\label{thm:wide}
Under the hypotheses of Theorem~\ref{thm:main}, the running time
for all ordered pairs is $O(n^{3.996})$. This bound includes the
verification and zero-error guarantees of Theorem~\ref{thm:las-vegas}
and the additional outputs of Theorem~\ref{thm:primal}.
\end{theorem}

\subsection{Single entries with unequal outer dimensions}\label{sec:thin-wide}

Only the width of a column group and the parameters of the index
change. For the smaller batches in Section~\ref{sec:applications}
we keep Lemma~\ref{lem:thin-entry}.

\begin{lemma}[An index for $n^2$ columns]\label{lem:thin-wide}
Let $2\le r\le n^{0.07}$, and let $X\in\mathbb Z^{n\times r}$ and
$Y\in\mathbb Z^{r\times n^2}$ have polynomially bounded entries.
A deterministic index using $\widetilde O(n^3/r^{0.116})$
preprocessing time and space returns any specified entry of $XY$ in
$\widetilde O(r^{0.442})$ word operations.
\end{lemma}

\begin{proof}
Use the row $c=22$ of Table~\ref{tab:thin-parameters}
with $w=n^2$. Both panel dimensions fit,
since $0.07(14+0.116)<1$ and $0.07(26+0.116)<2$.
\end{proof}

\subsection{The cost of a batch}

The same calculation works for values and cuts here and for integral
flows in Section~\ref{sec:integral}. For values and cuts put $N=n$
and $g=0$. In a digit stage of the integral-flow construction, $N$
counts vertices after making copies. There can be a factor $N^g$
more entries in the vertex lists, but a factor $N^g$ fewer arcs.
We will use the latter saving to reduce the number of epochs.

Let $N$ be the number of vertices before grounding. We will check
three ways of organizing the same computation. A short batch can use
the products of the basic algorithm. A full batch can choose
between square and rectangular products. Write $\ell=1$ for a short
batch and $\ell=2$ for a full one.

\begin{definition}[Synchronized batch]\label{def:synchronized-batch}
Fix $\ell\in\{1,2\}$ and $0\le g<1/210$. A batch consists of at
most $N^\ell$ instances of the path algorithm of
Sections~\ref{sec:optimization}--\ref{sec:assembly} on $N$ vertices
before grounding. The instances use a common schedule of epochs and
steps, with the initialization, drift and representation guarantees
of those sections. We allow the following bounds.
\begin{itemize}
\item The common Boolean matrices number at most $N^{g+o(1)}$.
Their rectangles have total vertex-list length $N^{1+g+o(1)}$
per instance, including the scale refinements.
\item Each instance has $m=O(N^{2-g})$ arcs, including $O(N)$
permanently explicit arcs. As in Section~\ref{sec:weights}, one can
test an arc name and evaluate a saved implicit entry in $N^{o(1)}$
time, with a constant number of simple undirected layers of arc names.
\end{itemize}
The rectangles partition the implicit arcs in each instance.
\end{definition}

Even when vertices occur
in many lists, each arc enters the energy and leverage estimates once.

Put $r=\lfloor N^x\rfloor$ and take chunks of size $\lceil N^a\rceil$.
Write $\eta_{\rm idx},\nu_{\rm idx}$ for the exponents in an index with
construction cost $\widetilde O(N^{1+\ell}/r^{\eta_{\rm idx}})$
and query cost $\widetilde O(r^{\nu_{\rm idx}})$. Let
$N^{\alpha_{\rm prod}}$ bound the work of multiplying an $N$-by-$N$
matrix by an $N$-by-$N^\ell$ matrix, up to subpolynomial factors.
The first two schedules in Table~\ref{tab:batch-parameters}
use Lemmas~\ref{lem:thin-entry} and
\ref{lem:thin-wide}, respectively, and $N^{\ell-1}$ square products
from Lemma~\ref{lem:square-product}. The last column uses the two
product bounds proved in Appendix~\ref{sec:faster}.

All three columns allow $0\le g<1/210$. Use the same sample for
decomposition and pruning within a candidate, with fresh masks at
each decomposition level. Draw independent samples for the leverage
comparisons. These rates are $\Theta(N^{-0.7})$. For the implicit
Laplacian use rate $\Theta(N^{-0.8})$ and relative error $N^{-0.03}$.
\begin{table}[htbp]
\centering
\caption{Parameters for the three schedules. The Short schedule
uses up to $N$ instances. Both other schedules allow $N^2$.}
\label{tab:batch-parameters}
\begin{tabular}{@{}lccc@{}}
\toprule
Parameter & Short & Square & Rectangular\\
\midrule
$\ell$ & $1$ & $2$ & $2$\\
$\delta$ & $0.05$ & $0.0704$ & $0.117$\\
$\delta_D$ & $0.04$ & $0.0701$ & $0.113$\\
$x$ & $0.04$ & $0.07$ & $0.112$\\
$b$ & $0.019$ & $0.035$ & $0.056$\\
$a$ & $0.0175$ & $0.03096$ & $0.05144$\\
$\eta_{\rm idx}$ & $0.075$ & $0.116$ & $0.0815$\\
$\nu_{\rm idx}$ & $0.40$ & $0.442$ & $0.459$\\
$\alpha_{\rm prod}$ & $2.388$ & $3.388$ & $3.272$\\
\bottomrule
\end{tabular}
\end{table}

Choose the epoch exponent $\kappa=b-g$.
Keep $\beta=0.000004$, $\chi=0.000001$ and $\epsilon=N^{-\beta}$. Set
\[
 \begin{aligned}
 q&=N^{-1+\delta},& D&=\lceil N^{1-\delta_D}\rceil,\\
 P_0&=\lceil N^{b-g}\rceil,&
 M&=\lceil N^{2+g-2b+2\chi}\rceil .
 \end{aligned}
\]
Here $P_0$ counts epochs, $D$ is the degree threshold and $M$ caps
the number of explicit arcs in one instance in one epoch.

\begin{theorem}[Running time for a synchronized batch]\label{lem:batch-work}
For a batch as in Definition~\ref{def:synchronized-batch}, choose a
compatible schedule from Table~\ref{tab:batch-parameters} and the
parameters above. The number of synchronized steps is at most
$N^{s+o(1)}$ in total and at most $N^{t_0+o(1)}$ per epoch, where
\[
 s=(1+\delta-g)/2+\beta,\qquad t_0=s-b+g .
\]
With high probability all instances reach the final parameter with
the centrality and feasibility guarantees of Theorem~\ref{prop:hybrid}
and at most $M$ explicit arcs per instance throughout each epoch.
On the same event the total work over the batch is at most
$N^{2.998502+o(1)}$ in the Short column,
$N^{3.995962+o(1)}$ in the Square column and
$N^{3.995442+o(1)}$ in the Rectangular column.
\end{theorem}

\begin{proof}
All exponents in this proof are upper bounds in base $N$, with
$o(1)$ suppressed. We first check the step budget using the cap $M$,
then verify the cap on every prefix.

\paragraph{Step counts.}
Use the schedule in the proof of Theorem~\ref{prop:hybrid},
with $B_0=C N^{1+\delta-g}\ge N+mq$ for a sufficiently large constant
$C$. We replace the exponent $2-2\kappa$ in the prefix
bound~\eqref{opt:12} by $2-g-2\kappa=2+g-2b$, as verified below.
Since $\delta>2b$, the exponent of $N+qM$ is
$1+\delta+g-2b+2\chi$. Thus the centering and offset-removal term
in the epoch budget satisfies
\[
 \epsilon(1+\sqrt{N+qM})
   =O\left(N^{\chi-\beta}\frac{\sqrt{B_0}}{P_0}\right)
   =o\left(\frac{\sqrt{B_0}}{P_0}\right).
\]
Dividing $\sqrt{B_0}/P_0$ by $\gamma=N^{-\beta+o(1)}$ gives the
per-epoch exponent $t_0$. Multiplication by $P_0$ gives $s$.

\paragraph{Decomposition and pruning.}
There are at most $N^{\delta_D+g+o(1)}$ large parent blocks and
candidate rectangles per instance, by the vertex-list bound and
the threshold $D$. Write $p=\Theta(N^{-0.7})$.
In each column
\[
       1-0.7-2\delta_D\ge0.074 .
\]
Thus $pD^2$ exceeds $N$ by a polynomial factor and $pD$ grows
polynomially. In units of original edge volume, the uniform cut error
in Section~\ref{sec:dense} is $N^{1.7+o(1)}=o(D^2)$.
This gives $M_{\rm cut}=o(p\psi D^2)$ for the transfer of expansion.
The two aggregate degree tests of Lemma~\ref{lem:dense-prune} pay
$N^{1.7+o(1)}$ original volume per candidate for all marks, including
the initial ones.

\paragraph{Explicit arcs and reporting volume.}
Apply the argument of~\eqref{eq:dense-prefix} after any $u$ completed
steps of an epoch. Both the number of explicit arcs and the sum of
original degrees charged to reporting, including the initial remainder,
are bounded by
\[
 N^{o(1)}\left(
 N^{2-\delta_D+g}+N^{1.7+\delta_D+g}
                   +u^2N^{-2\beta}/q\right).
\]
The first term pays for short vertex lists and the initial remainder.
The second sums the pruning volume over all rectangles. The motion
term uses the energy summed over actual arcs in the instance, so it
has no extra factor for the number of matrices.
The first exponent is below $2+g-2b$ since $\delta_D>2b$, and the
second is smaller still. At epoch end the motion exponent is
\[
             2(t_0-\beta)+1-\delta=2+g-2b .
\]
Even with the extra $\chi$ in the cap comparison of
Theorem~\ref{prop:hybrid}, the bound is strictly below the
exponent of $M$. This proves the cap inductively up to every step.

\paragraph{Leverage and spectral errors.}
The surviving degree $k$ and conductance $\varphi$ satisfy
\[
        qk\varphi^2\epsilon
        \ge N^{\delta-\delta_D-\beta-o(1)}\to\infty ,
\]
since $\delta-\delta_D\ge0.0003$. Thus Lemma~\ref{lem:opt-weight-cover}
gives relative weight error $o(\epsilon)$.
An implicit arc has leverage at most $N^{-1+\delta_D+o(1)}$,
which is $o(q\zeta)$ for $\zeta=N^{-\beta+o(1)}$.
In particular, the implicit leverage is at most $q$, and
$N^{-0.95}\le q\le N^{-0.88}$ as required by
Lemma~\ref{lem:dynamic-leverage}. For the implicit Hessian each sampled
row contributes a fraction at most $N^{\delta_D-0.2+o(1)}$ of the
original energy. The
matrix Chernoff estimate of Lemma~\ref{lem:dense-hessian} applies
because
\[
         0.2-\delta_D-2(0.03)\ge0.027>0.
\]
The resulting error $N^{-0.03}$ is $o(\epsilon)$.

\paragraph{Building and searching the index.}
The trees on intersections larger than one chunk in
Lemma~\ref{lem:dense-report} have at most
$N^{1+\ell+g-a+o(1)}$ nodes across the batch in one epoch. Group
their columns in sets of $N^\ell$. There are at most $N^{1+g-a+o(1)}$
full groups and $N^{1+g-x+o(1)}$ incomplete groups, one for each
matrix, interval and orientation. Since $a<x$, the first bound
suffices for both. The construction exponent across epochs, including
writing the input matrices, is
\[
        (b-g)+(1+g-a)+(1+\ell)-\eta_{\rm idx}x
             =2+\ell+b-a-\eta_{\rm idx}x.
\]
The query exponents $\nu_{\rm idx}x$ in column order are $0.016$,
$0.03094$ and $0.051408$, each strictly below the corresponding $a$.
A call returning $d$ neighbors therefore takes
$N^{a+o(1)}(N^{1-x}+d)$ time by the same tree search.
There are at most $N^{1+g+o(1)}$ calls per instance per epoch.
The interval scans contribute $N^{2+g-x+o(1)}$ before the factor
$N^a$. Since $x\ge 2b$, this fits in $M$, which also bounds
the sum of the degrees. The total reporting exponent is at most
\[
           \ell+(b-g)+a+(2+g-2b+2\chi)=2+\ell-b+a+2\chi .
\]
In each calculation, the extra factor $N^g$ in an epoch is exactly
offset by the smaller number of epochs.

\paragraph{Explicit work per instance.}
Write $T=N^{s+o(1)}$ for the total number of steps. We have
\[
     N\le qM,\qquad T\gamma\le P_0\sqrt{qM},
\]
since $T\gamma$ has exponent $(1+\delta-g)/2$ and the right side
has an extra $\chi$. With $\xi,\zeta=N^{-\beta+o(1)}$,
Lemma~\ref{lem:explicit-account} therefore bounds the cost of the
explicit updates and weight maintenance by
\[
   N^{o(1)}\xi^{-6}\left(P_0M/\zeta+(T+P_0)N^{1.3}\right)
       \le N^{2-b+2\chi+7\beta+o(1)}.
\]
Here $P_0M$ has exponent $2-b+2\chi\ge1.944$, while
$s+1.3\le1.858504$.

\paragraph{Shared products and samples.}
A round of degree or smooth-divergence products has at most
$N^{\ell+\delta_D+g+o(1)}$ columns. Group them by common matrix
in sets of $N^\ell$, paying also for at most $N^{g+o(1)}$ incomplete
groups. Each round takes $N^{\alpha_{\rm prod}+\delta_D+g+o(1)}$
operations. Compute degrees at epoch setup and decrement them
when removed edges are reported. Smooth sums require a round
at each step. The respective total exponents are therefore
$\alpha_{\rm prod}+\delta_D+b$ and
$\alpha_{\rm prod}+\delta_D+g+s$.

Per rectangle the decomposition and pruning samples inspect
$N^{1.3+o(1)}$ positions per epoch and the implicit Hessian samples inspect
$N^{1.2+o(1)}$ positions per step. Including the near-linear solve
cost, the resulting exponents over all instances are
$\ell+1.3+\delta_D+b$ and $\ell+1.2+\delta_D+g+s$.
These bounds also cover forming the shared masks at cost
$N^{2+g+o(1)}$ per round and scanning the vertex lists and
sorting for medians at cost $N^{1+\ell+g+o(1)}$ per step.

Substitution gives the total exponents in Table~\ref{tab:batch-exponents}.
\begin{table}[htbp]
\centering
\caption{Exponents of $N$ for the total work over all instances and
epochs. Each entry suppresses an additive $o(1)$.}
\label{tab:batch-exponents}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Operation & Short & Square & Rectangular\\
\midrule
Index construction & $2.998500$ & $3.995920$ & $3.995432$\\
Neighbor reporting & $2.998502$ & $3.995962$ & $3.995442$\\
Degree products & $2.447$ & $3.4931$ & $3.441$\\
Smooth sums & $2.953004+g/2$ & $3.993304+g/2$ & $3.943504+g/2$\\
Decomposition and pruning & $2.359$ & $3.4051$ & $3.469$\\
Implicit samples and solves & $2.765004+g/2$ & $3.805304+g/2$ & $3.871504+g/2$\\
Explicit work and weights & $2.981030$ & $3.965030$ & $3.944030$\\
\bottomrule
\end{tabular}
\end{table}
Since $g/2<1/420$, reporting gives the largest exponent in each
column. The indices are deterministic. The conditional probability
bounds and union bounds of Section~\ref{sec:assembly} apply to the
polynomially many states and samples with the margins checked above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wide}]
Apply Theorem~\ref{lem:batch-work} with the Square schedule,
$N=n$ and $g=0$. The representation
in Sections~\ref{sec:dense} and~\ref{sec:smooth} meets the required
bounds. We have $q=n^{-0.9296}$, $P_0=\lceil n^{0.035}\rceil$ and
$M=\lceil n^{1.930002}\rceil$. The total and per-epoch step exponents
are $0.535204$ and $0.500204$, respectively.

Cut recovery proceeds as in Section~\ref{sec:assembly}. We still have
$q\ge1/n$ as required for Theorem~\ref{thm:primal}. The sample for
refinement in Section~\ref{sec:certificate} has the same size bound
as one step of implicit Laplacian sampling. The deterministic forest
and the checks in Section~\ref{sec:primal} use prefix products.
Together refinement, recovery and verification take at most
\[
     n^{3.2+\delta_D+o(1)}+n^{3.694+o(1)}+n^{2+o(1)}M
             \le n^{3.930002+o(1)}
\]
further operations.
Since $3.995962<3.996$, we may cap each trial at
$\lceil n^{3.996}\rceil$ word operations for sufficiently large $n$.
Independent restarts on timeout or rejection give the stated
zero-error bound in expectation and with high probability.
\end{proof}

\begin{remark}[Parameters for the case without vertex copies]\label{rem:square-parameters}
For $g=0$ one may also take $(\delta,\delta_D)=(0.073,0.0705)$
as in the concise version. This gives $q=n^{-0.927}$, step
exponents $0.536504$ and $0.501504$, and an exponent of $3.995004$
for the smooth sums. Even the stronger Hessian accuracy $n^{-0.06}$
works, since $0.2-0.0705-2(0.06)>0$. The largest exponent is still
$3.995962$ for reporting.
\end{remark}

%% file: sections/15-integral-flows.tex
\section{Random access to integral maximum flows}\label{sec:integral}

\begin{theorem}[Integral flows selected by a common cost]\label{thm:integral}
Within the time bound of Theorem~\ref{thm:wide}, in expectation
and with high probability, one can also construct integral maximum
flows with zero error. Given $O(n^2)$ words of shared data, each
returned flow uses $O(n)$ words and supports entry queries in
worst-case constant time. The algorithm constructs a single
polynomially bounded integer cost matrix for which the returned
flow is the unique minimum-cost maximum flow for its pair.
This claim is for the aggregated capacity matrix. All these properties
admit a deterministic check within the construction bound.
\end{theorem}

Why might a dense integral flow have a short description? Suppose we
knew costs and vertex potentials that forced each arc with positive
reduced cost to be empty and each arc with negative reduced cost to be
full. If the remaining arcs formed a forest, their flows would be
determined by conservation. We could then record a single parent arc
and its flow at each nonroot vertex.

We obtain this description in stages. At each stage we minimize a new
cost over the optima of the previous stages. Integer vertex labels
let us fix the arcs on which a strict comparison holds. We choose costs
so that few arcs can still tie after all comparisons, whatever the
labels. A final random cost on these arcs leaves a forest with high
probability. Each stage uses only the final potentials of the optimizer.

\subsection{Costs with few ties}

\begin{definition}[Digit costs and active arcs]\label{def:digit-costs}
Number the vertices $0,\ldots,n-1$. Set
\[
 d_0=210,\qquad k=1000,\qquad
 D_0=2^{\lceil(\log_2 n)/(kd_0)\rceil},\qquad K=D_0^k.
\]
For $0\le a<k$, let $\tau_a(j)=\lfloor j/D_0^a\rfloor\bmod D_0$
be digit $a$ of the head $j$, starting at the least significant digit.
Use the stage costs
\[
                          h^a_{ij}=i\,\tau_a(j).
\]
Given integer vertex labels $Z_i^a$ for $0\le a<j_0$, call the
ordered pair $ij$ a \emph{tie} after $j_0$ stages if
\begin{equation}\label{eq:digit-equality}
              h^a_{ij}=Z_i^a-Z_j^a \qquad(0\le a<j_0).
\end{equation}
The \emph{active set} $T_{j_0}$ consists of the arcs of $E_0$ that
are ties after $j_0$ stages. In particular $T_0=E_0$.
\end{definition}

For a fixed tail $i$ there are at most $D_0$ possible costs.
More importantly, two different head digits give two different
coefficients of $i$. This limits the number of tails that two
heads can share after the comparisons.

\begin{lemma}[Counting ties]\label{lem:integral-colors}
Let $0\le j_0\le k$, $P=D_0^{j_0}$, and take arbitrary integer vertex
labels $Z_i^a$ for $0\le a<j_0$. At most $O(n^2/P)$ ordered pairs
satisfy~\eqref{eq:digit-equality}.
All such pairs can be listed in
$O(nP\log n+n^2/P)$ time for labels of $O(\log n)$ bits.
\end{lemma}
\begin{proof}
Group the heads by $\pi=j\bmod P$. These classes specify all the
digits used so far. For a class $\pi$ and a vector $v$ of $j_0$
integers, form the two sets
\[
 \begin{aligned}
 I_{\pi,v}&=\{i:(Z_i^a-i\,\tau_a(\pi))_{a<j_0}=v\},\\
 J_{\pi,v}&=\{j:j\bmod P=\pi,\ (Z_j^a)_{a<j_0}=v\}.
 \end{aligned}
\]
The pairs satisfying~\eqref{eq:digit-equality} are exactly the disjoint
rectangles $I_{\pi,v}\times J_{\pi,v}$. For a fixed class the tail
sets are disjoint. For different classes $\pi,\pi'$ choose a digit $a$
on which they differ. Any common tail of $I_{\pi,v},I_{\pi',v'}$
satisfies
\[
             i\bigl(\tau_a(\pi)-\tau_a(\pi')\bigr)=v'_a-v_a .
\]
This determines at most one tail.

Choose one largest tail set in each nonempty class. The chosen sets
have total size at most $n+\binom P2$, since a tail appearing $r$ times
contributes $r-1\le\binom r2$ repetitions and each pair of sets
intersects at most once. Each class has at most $\lceil n/P\rceil$
heads. Thus the total rectangle area is at most
\[
             \lceil n/P\rceil\left(n+\binom P2\right)=O(n^2/P),
\]
as $P\le K=\Theta(n^{1/d_0})$ and $K^2=O(n)$. Sorting keys separately
for each class takes $O(nP\log n)$ time, since $k$ is fixed.
Listing the resulting rectangles takes time proportional to their area
in addition to the sorting work.
\end{proof}

\subsection{One optimization per digit}

First use Theorem~\ref{thm:wide} for the exact values and minimum cuts.
For one request let $\lambda$ be its value and prescribe net outflows
$b=\lambda(\mathbf e_{s_0}-\mathbf e_{t_0})$. At the start of stage
$j_0$, the vector $b$ gives the divergence still to be supplied
by $T_{j_0}$. Our invariant is that their feasible completions are
exactly the maximum flows minimizing all earlier costs in order.
That is, we minimize the first cost among maximum flows, then the
second among those attaining the first minimum, and so on.

\paragraph{Placing costs on explicit arcs.}
For $0\le j_0<k$, minimize $\sum_{ij\in T_{j_0}}h_{ij}^{j_0}f_{ij}$
subject to the remaining capacities and divergence $b$. To keep
the dense set of arcs at cost zero, make one copy $i_c$ of every
tail $i$ for each $0\le c<D_0$, for a total of
\[
               N=n(1+D_0)=\Theta(n^{1+1/(kd_0)})
\]
vertices before grounding. For $ij\in T_{j_0}$ with $c=\tau_{j_0}(j)$
put a zero-cost arc $i_c\to j$ of capacity $u_{ij}$. Include a single
explicit connector $i\to i_c$ of cost $ic$ and capacity $U_0+1$
for each $i,c$ (Figure~\ref{fig:tail-copy-gadget}), where $U_0$ is the sum of original capacities.
Give the copies zero demand and the original vertices their demands
$b_i$. Conservation at $i_c$ forces the connector to carry exactly
the sum on its outgoing arcs, at most $U_0$. Thus the construction
preserves the cost and the prescribed divergence, and every connector
has at least one unit of unused capacity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Latex,
  origv/.style={circle,draw=guideborder,fill=guidebg,minimum size=7.5mm,
                 inner sep=1pt,font=\small,line width=.6pt},
  copyv/.style={origv,draw=noteborder,fill=notebg,minimum size=8.5mm},
  cost/.style={->,line width=.7pt,draw=noteborder},
  zero/.style={->,line width=.7pt,draw=algoborder}]
  \node[origv] (il) at (0,0) {$i$};
  \node[origv] (jl) at (2.8,1.2) {$j$};
  \node[origv] (jl2) at (2.8,0) {$j'$};
  \node[origv] (jl3) at (2.8,-1.2) {$j''$};
  \draw[cost] (il) -- node[above,sloped] {$ic$} (jl);
  \draw[cost] (il) -- node[above,pos=.68] {$ic$} (jl2);
  \draw[cost] (il) -- node[below,sloped] {$ic'$} (jl3);
  \draw[->,line width=.8pt,draw=guideborder] (3.6,0) -- (4.9,0);
  \node[origv] (ir) at (5.7,0) {$i$};
  \node[copyv] (ic) at (8.3,.6) {$i_c$};
  \node[copyv] (ic2) at (8.3,-1.2) {$i_{c'}$};
  \node[origv] (jr) at (11.1,1.2) {$j$};
  \node[origv] (jr2) at (11.1,0) {$j'$};
  \node[origv] (jr3) at (11.1,-1.2) {$j''$};
  \draw[cost] (ir) -- node[above,sloped] {$ic$} (ic);
  \draw[cost] (ir) -- node[below,sloped] {$ic'$} (ic2);
  \draw[zero] (ic) -- node[above,sloped] {$0$} (jr);
  \draw[zero] (ic) -- node[below,sloped] {$0$} (jr2);
  \draw[zero] (ic2) -- node[below] {$0$} (jr3);
\end{tikzpicture}
\caption{Arc labels are costs. The heads $j,j'$ have the same current
digit $c$, so their flows share a single connector of cost $ic$.
The head $j''$ has digit $c'$ and uses a different copy of $i$.
Each zero-cost arc inherits its original capacity.}
\label{fig:tail-copy-gadget}
\end{figure}

\paragraph{Path parameters for prescribed divergences.}
Use $A^\top x=b$ in Section~\ref{sec:optimization}. If $b^0$ is the
divergence at half capacity before adding the ground star, set
\[
 u_{vo}=2+2\max(0,b_v-b_v^0),\qquad
 u_{ov}=2+2\max(0,b_v^0-b_v).
\]
The new midpoint has divergence $b$. Give every star arc cost
$C_\star=nD_0(U_0+1)+1$. A feasible solution using no star arc
exists by the invariant and costs at most $nD_0U_0$. An integral
solution using a star arc costs at least $C_\star$.
Lemma~\ref{lem:near-optimum} decomposes every feasible solution
into integral ones, since $b$ is integral, including the implied
divergence at the ground. Hence every optimum has zero star flow.

Apply Remark~\ref{rem:prescribed}, with lower bound and auxiliary feasible
point
\[
 \begin{aligned}
 D_b(z)&=b^\top z+\sum_i u_i\min(0,c_i-(Az)_i),\\
 \widehat x&=x-C^2W^{-1}A H^{-1}(A^\top x-b).
 \end{aligned}
\]
Here $C$ is the barrier scale matrix. The gap~\eqref{eq:box-gap} for
each feasible $y$ is now $c^\top y-D_b(z)$. The range proof gives
$\|z\|_\infty\le C_\star+8(C_\star mU+10m\mu_0)$, where $m,U$
count the augmented rows and bound their capacities.
With common upper bounds on $m,U$, take
\[
 \mu_0\ \text{rounded up from }\frac{100 C_\star U_{\max}}{q\epsilon},
 \qquad
 \mu_f\ \text{rounded down from }
 \frac{1}{2^{20}N m_{\max}^3}
\]
to powers of two. The ratio is polynomial. Starting with $z=0$ gives
normalized centrality residual at most $\epsilon/100$. All nonzero-cost
arcs stay explicit. At the end every optimal $y$ has total gap
$c^\top y-D_b(z)\le\Delta=10m\mu_f$.

\begin{claim}[The next comparison]\label{clm:digit-default}
From the final potentials one can obtain integer labels $Z_i^{j_0}$
so that every optimum at stage $j_0$ satisfies, for $ij\in T_{j_0}$,
\begin{equation}\label{eq:digit-default}
 \begin{array}{lll}
   f_{ij}=0      &\text{if }h_{ij}^{j_0}>Z_i^{j_0}-Z_j^{j_0},\\
   f_{ij}=u_{ij} &\text{if }h_{ij}^{j_0}<Z_i^{j_0}-Z_j^{j_0}.
 \end{array}
\end{equation}
The feasible completions on the remaining arcs are precisely the
optima at this stage.
\end{claim}
\begin{proof}
Fix an arc $ij\in T_{j_0}$ and abbreviate $h=h_{ij}^{j_0}$.
The reduced costs on $i\to i_c\to j$ sum to $r=h-z_i+z_j$.
In an integral optimum, positive flow on $ij$ puts at least one
unit on both arcs. The nonnegative gap terms then bound both reduced
costs above by $\Delta$, so $r\le2\Delta$. If $ij$ is below capacity,
both arcs have at least one unit unused, including the connector.
Their reduced costs are then at least $-\Delta$, so $r\ge-2\Delta$.

Apply the common shift of Lemma~\ref{lem:shift-floor}
to the $n$ original vertex potentials.
Write $Z^{j_0}$ for the resulting integer prices. Since
$2\Delta<1/n$, positive flow implies $h-Z_i^{j_0}+Z_j^{j_0}\le0$,
and unused capacity implies $h-Z_i^{j_0}+Z_j^{j_0}\ge0$. The
contrapositives give~\eqref{eq:digit-default} for integral optima,
hence for all optima by the decomposition above.

Subtract the divergence of the fixed entries from $b$. Some optimum
exists, so the updated $b$ is feasible on the remaining arcs
$T_{j_0+1}$. On these arcs the cost is a potential difference. Thus
for every feasible completion its contribution is
\[
        \sum_{ij\in T_{j_0+1}}(Z_i^{j_0}-Z_j^{j_0})f_{ij}
                     =\sum_i Z_i^{j_0}b_i .
\]
This is constant, proving the claim and the stage invariant.
\end{proof}

\subsection{Implementing a digit stage}

The stages have to produce the labels without listing the arcs that
become fixed. There could be quadratically many such arcs in the
very first stage. We need only their divergence, which we compute by
the same interval sums used for verification.

\begin{theorem}[Reduction to a sparse set of ties]\label{thm:digit-reduction}
Given the exact values for all ordered terminal pairs, the Square
schedule computes the following data for every pair, in a total of
at most $n^{3.995982+o(1)}$ operations with high probability.
\begin{enumerate}
\item Integer labels for the $k$ stages that specify the flows on
every arc of $E_0\setminus T_k$ by the first strict comparison
in~\eqref{eq:digit-default}.
\item The list $T_k$ of $O(n^{2-1/210})$ remaining arcs and an integral
divergence vector $b$ on the original vertices.
\end{enumerate}
The feasible completions on $T_k$ with divergence $b$ are nonempty
and, together with the fixed entries, give exactly the maximum flows
minimizing the $k$ digit costs in order.
\end{theorem}
\begin{proof}
Claim~\ref{clm:digit-default} preserves the invariant at each stage.
We show that the optimizations and all updates of $b$ fit the bound.
Put $g=j_0/(kd_0+1)$, so $P=D_0^{j_0}=\Theta(N^g)$ and
$0\le g<1/210$. There are at most $N^2$ requests. We check the
hypotheses of Theorem~\ref{lem:batch-work}.

\paragraph{Common matrices and vertex lists.}
For each of the $P$ head classes $\pi$ form a common Boolean matrix
on the expanded vertices. Include $i_c\to j$ exactly when $ij\in E_0$,
$j\bmod P=\pi$, and $c=\tau_{j_0}(j)$. Building these matrices
takes $O(N^2P)$ time. For a request, use the rectangles of
Lemma~\ref{lem:integral-colors}, replacing each tail in $I_{\pi,v}$
by all its copies. The common matrix selects the right copy for each
head. Each copy occurs at most once per class and every head in just
one class. Hence the total vertex-list length is $O(NP)$ before the
polylogarithmic refinements of Section~\ref{sec:smooth}. The matrices
are disjoint on actual arcs.

There are $O(n^2/P)$ active arcs by Lemma~\ref{lem:integral-colors} and $O(N)$
permanently explicit connectors and star arcs. Thus $m=O(N^{2-g})$.
The active arcs, connectors and two star directions have a constant
number of simple undirected layers, separating orientations when
needed. A name can be tested from the input, digits and labels in
constant time. An implicit entry at a saved step can then be read
as in Section~\ref{sec:smooth} in $N^{o(1)}$ time.

\paragraph{Exact divergences.}
For the midpoint divergence $b^0$, weight each class matrix by the
original capacities. Within the class, matching keys form intervals
in sorted order. Apply Lemma~\ref{lem:prefix-products},
divide by two and add the connector
contributions directly. This takes $N^{3.694+g+o(1)}$ time in total.

To subtract the divergence of the saturated arcs
in~\eqref{eq:digit-default}, split the original capacity matrix
by the earlier class $\pi$ and the current head digit $c$.
Within a matching earlier key, saturation is the strict inequality
\[
                    Z_j^{j_0}<Z_i^{j_0}-ic .
\]
Thus the eligible heads for each tail form a prefix of the matching
group ordered by $Z_j^{j_0}$, and the eligible tails for each head
form a suffix in the order by $Z_i^{j_0}-ic$. This gives exact
integer interval products on the original vertices for any supplied
labels. There are at most $PD_0\le K$ matrices. Their total work over
all requests is $n^{3.694+1/d_0+o(1)}$.

\paragraph{Work over the stages.}
Use the Square column of Table~\ref{tab:batch-parameters}. In particular
\[
 \begin{aligned}
 q&=N^{-0.9296},&
 P_0&=\lceil N^{0.035-g}\rceil,&
 M&=\lceil N^{1.930002+g}\rceil .
 \end{aligned}
\]
The total and per-epoch step exponents are $0.535204-g/2$ and
$0.500204+g/2$. Each stage draws fresh randomness after the earlier
stages are fixed. Thus the conditional success bounds apply, and
the total work over the fixed $k$ stages with high probability is
at most
\[
 N^{3.995962+o(1)}
 =n^{3.995962(1+1/210000)+o(1)}
 \le n^{3.995982+o(1)} .
\]
Here we use the exponent before the time cap of
Theorem~\ref{thm:wide} to allow for the vertex copies.

At $j_0=k$ use Lemma~\ref{lem:integral-colors} with $P=K$ and filter
out loops and zero capacities. This lists $T_k$ in
$O(nK\log n+n^2/K)=O(n^{2-1/d_0})$ time per request, for arbitrary
labels. Over all pairs the exponent is $4-1/210<3.995982$.
\end{proof}

\subsection{Isolating one solution on the last ties}

Once the lists and divergences of Theorem~\ref{thm:digit-reduction}
are fixed for all requests, draw one common matrix
of independent integer costs $r_{ij}$ uniform on $[0,R)$, where $R$
is the smallest power of two at least $(1+U_0)n^{24}$. Minimize
$\sum_{ij\in T_k}r_{ij}f_{ij}$ subject to the remaining capacities
and divergence $b$. Use the prescribed-divergence construction on the
$n$ original vertices without copies, with star cost $R(U_0+1)+1$.
The same comparison of integral costs forces zero star flow.

We use the isolation lemma of Mulmuley, Vazirani and Vazirani~\cite{MVV87}
in the form for bounded integer coefficients due to Klivans and
Spielman~\cite{KS01}. Here the coefficients are arc flows, and a
union bound lets us use the same costs for every request.

\begin{claim}[Simultaneous uniqueness]\label{clm:simultaneous-uniqueness}
For any feasible demands left by the digit stages, the probability
that every request has a unique optimum is at least $1-n^{-20}$.
\end{claim}
\begin{proof}
Fix one request and an arc $ij\in T_k$. Reveal all costs except
$r_{ij}$. Among integral feasible flows with $f_{ij}=a$, the minimum
cost has the form $c_a+a r_{ij}$ for some constant $c_a$, ignoring
empty classes. As $r_{ij}$ increases the minimizing slope can only
decrease. Indeed, of two lines that tie, the one with smaller slope
is strictly cheaper to the right of the tie. Since the slopes belong
to $\{0,\ldots,u_{ij}\}$, at most $u_{ij}$ real values of $r_{ij}$
allow distinct minimizing slopes. Thus two optimal integral flows
differ on this arc with probability at most $u_{ij}/R$.

There are at most $n^4$ choices of request and arc. The union bound
gives probability at most $n^4U_0/R\le n^{-20}$, even though requests
share costs. Every optimum is an average of integral optima, so
uniqueness among integral flows implies uniqueness among all flows.
\end{proof}

\paragraph{Cost of the sparse optimization.}
Use one epoch with all arcs explicit. A constant number of simple
undirected layers, indexed by sorted lists, suffice. Put
\[
 \rho_0=1/d_0,\qquad q=n^{-0.95},\qquad \beta=0.000004,\qquad
 M'=C_1\lceil n^{2-\rho_0}\rceil
\]
with $C_1$ large enough to cover all augmented arcs. Use the starting
parameter above with the new capacity and cost bounds. For the endpoint
use the common upper bound $m_{\max}=n(n-1)+2n$ on the number $m$
of arcs, including the star. Round $\mu_f$ down from
$(2^{20}n m_{\max}^3)^{-1}$ to a power of two. The ratio of the
endpoints remains polynomial. For the step count we use the sharper
bound $M'$. Now $B_0=n+qM'=\Theta(qM')$ has exponent $1.05-\rho_0$.
With no offsets or activations, \eqref{opt:4}, \eqref{opt:9}
and~\eqref{opt:10} give $t=\widetilde O(\sqrt{B_0}/\gamma)$ steps.
Lemma~\ref{lem:explicit-account} applies with one epoch, $T=t$ and $M=M'$.
Indeed,
\[
 n\le qM',\qquad t\gamma=\widetilde O(\sqrt{qM'}),\qquad
 B_0\epsilon^{-2}\le n^{1.2}.
\]
The term $(t+1)n^{1.3}\le n^{1.826}$ is below $M'$. With
$\xi,\zeta=n^{-\beta+o(1)}$, the work over all requests, including
sampled solves, is bounded with high probability by
\[
     n^{2+o(1)}\xi^{-6}M'/\zeta
      =n^{4-1/210+7\beta+o(1)}
      \le n^{3.995267+o(1)} .
\]

\begin{remark}[Choosing $d_0$]\label{rem:digits-choice}
The choice $d_0=225$ also gives the $O(n^{3.996})$ bound.
It reduces the cost of making copies, but even the bound for listing
the last ties then has exponent $4-1/225>3.9955$. The final
optimization takes $n^{4-1/225+7\beta+o(1)}\le n^{3.995584+o(1)}$.
We use $d_0=210$ throughout to cover Appendix~\ref{sec:faster} as well.
\end{remark}

\subsection{Recovering the forest}

After isolation, a comparison at the right scale identifies every arc
that carries a strictly interior flow. The proof uses a nearby feasible
point, but reconstructing the flow uses just the prices and tree sums.

\begin{theorem}[Recovery from the last potentials]\label{thm:forest-recovery}
Suppose the sparse problem on $T_k$ has a unique optimum and the
last iterate satisfies~\eqref{eq:endpoint-invariants} at the preceding
$\mu_f$, measuring the imbalance by $A^\top x-b$ as in
Remark~\ref{rem:prescribed}. Given the final $O(\log n)$-bit dyadic
potentials $z'$, the list $T_k$ with capacities, the costs $r$ and
the remaining divergence $b$, we can
recover the optimum deterministically in $O(n\log n+|T_k|)$ time.
For the common integer scale $H_{\rm int}=80n m_{\max}$, we obtain
integer labels $Z^k$ such that on $T_k$ the sign of
\[
              H_{\rm int}r_{ij}-Z_i^k+Z_j^k
\]
is positive on empty arcs, negative on full arcs and zero exactly
on the strictly interior arcs. These last arcs form an undirected
forest and all flow values are integral.
\end{theorem}
\begin{proof}
Set
$\Delta'=10m\mu_f$ and $d_{\rm sep}=1/(40mn)$ for this problem.
The proof of Lemma~\ref{lem:separation} applies with the analytical point
$\widehat x$ in place of $x^\star$. Indeed $\widehat x$ is feasible,
has displacement at most $d_i(x)/2$ and costs at most $D_b(z')+\Delta'$.
Lemma~\ref{lem:near-optimum} gives the same nearby optimum bound
as~\eqref{eq:optimal-companion}. Under uniqueness every bound attained
by the optimum is fixed. Thus, for $s'_{ij}=r_{ij}-z'_i+z'_j$,
\[
\begin{array}{ll}
 |s'_{ij}|\le\Delta' & \text{if }0<f_{ij}<u_{ij},\\
 s'_{ij}\ge d_{\rm sep} & \text{if }f_{ij}=0,\\
 s'_{ij}\le-d_{\rm sep} & \text{if }f_{ij}=u_{ij}.
\end{array}
\]
We can turn these three cases into an integer comparison. Use one
scale for all requests, setting
\[
 H_{\rm int}=80n m_{\max},\qquad h^k_{ij}=H_{\rm int}r_{ij}.
\]
We rescale only after solving, on the feasible flows with zero star
flow. This preserves the optimizer. Since $m\le m_{\max}$,
\[
 H_{\rm int}\Delta'\le\frac{800}{2^{20}m_{\max}}<\frac1{2n},
 \qquad H_{\rm int}d_{\rm sep}=\frac{2m_{\max}}m\ge2 .
\]
Apply the common shift of Lemma~\ref{lem:shift-floor} to the prices
$H_{\rm int}z'_i$ to obtain $Z_i^k$. The rounding lemma turns every
interior reduced cost into zero and preserves the strict sign on
every arc at a bound. Thus one scan of $T_k$ detects the interior
arcs by testing $h^k_{ij}=Z_i^k-Z_j^k$.

The strictly interior arcs form an undirected forest, counting opposite
arcs as a cycle of length two. Otherwise a small signed change around
a cycle in either direction would preserve feasibility. One direction
would improve the cost, or both would preserve it, contradicting
optimality or uniqueness. Assign the bound values by the signs and
subtract their divergence from $b$. On the forest each edge value
is now forced by the sum of the remaining divergence on one side of
the edge. These signed subtree sums are integral and realize the
unique optimum.

Root each tree. Store at every nonroot vertex its parent, the original
arc direction and the flow value. Sorting for the common shift costs
$O(n\log n)$, scanning the list costs $O(|T_k|)$ and the tree
computations take $O(n)$ time.
\end{proof}

\subsection{One common cost matrix and constant-time queries}

\begin{definition}[Combined costs and labels]\label{def:combined-costs}
Let $B$ be the smallest power of two exceeding $16$ times the largest
of one and the magnitudes of all $h^a_{ij},Z_i^a$ for $0\le a\le k$
across the requests. Put
\[
   C^{\rm out}_{ij}=\sum_{a=0}^k B^{k-a}h^a_{ij},
   \qquad
   Y_i=\sum_{a=0}^k B^{k-a}Z_i^a .
\]
The cost matrix is common to all requests. Only $Y$ depends on
the request. Set the cost of a loop to one and its flow to zero.
\end{definition}

\begin{claim}[The sign test]\label{clm:combined-sign}
On each positive-capacity nonloop arc, the sign of
$C^{\rm out}_{ij}-Y_i+Y_j$ is the first nonzero sign in the list
\[
          \bigl(h^a_{ij}-Z_i^a+Z_j^a\bigr)_{0\le a\le k}.
\]
All tests vanish precisely on the forest. The constructed flow is
the unique minimum-cost maximum flow for $C^{\rm out}$.
\end{claim}
\begin{proof}
Every difference is integral and has magnitude at most $3B/16$.
If the first nonzero difference occurs at weight $B^p$, it contributes
at least $B^p$ in magnitude. All lower positions together contribute
at most
\[
            \frac{3B}{16}\,\frac{B^p-1}{B-1}<B^p .
\]
The first $k$ tests leave exactly $T_k$, and the last test gives
equality exactly on the forest there.

For every maximum flow $f$, summing the potential differences over
arcs gives
\[
       \sum_{ij}(Y_i-Y_j)f_{ij}=\lambda(Y_{s_0}-Y_{t_0}).
\]
Thus minimizing total cost is equivalent to minimizing total reduced
cost. Our flow minimizes each reduced-cost term separately, taking
zero at a positive sign and capacity at a negative sign. Another
optimum could differ only on the forest, where a prescribed divergence
has at most one realization.
\end{proof}

\paragraph{Storage and queries.}
Store the common capacity and cost matrices $u,r,C^{\rm out}$ and,
per vertex of each
request, the $k+1$ integer labels, their combined value $Y_i$ and
a parent record. Since $k,d_0$ are fixed and the labels and costs
are polynomially bounded, even the combined integers have $O(\log n)$
bits. A query returns zero for a loop or missing arc. Otherwise test
the sign of $C^{\rm out}_{ij}-Y_i+Y_j$, inspecting both parent records
on equality. This takes constant time in the worst case.

\begin{proof}[Proof of Theorem~\ref{thm:integral} (conclusion)]
Start with the values and cuts of Theorem~\ref{thm:wide}.
Theorem~\ref{thm:digit-reduction} leaves the sparse problems.
On the event of Claim~\ref{clm:simultaneous-uniqueness} and successful
optimization, Theorem~\ref{thm:forest-recovery} supplies the last labels
and parent records. We can verify the returned data independently of
the random choices and the history of the optimization.
\begin{enumerate}
\item Check the sizes, ranges and bit bounds. All labels $Z_i^a$ must be
integers. Check one common integer matrix $r$ with entries in $[0,R)$.
Recompute the digit costs and use $H_{\rm int}=80n(n(n-1)+2n)$ for
every last cost $h^k_{ij}=H_{\rm int}r_{ij}$. Recompute $B$ and check
the common matrix $C^{\rm out}$, including the loop convention, and
all combined labels $Y_i$.
\item Compute the divergence of all entries fixed
by~\eqref{eq:digit-default} with the exact interval products above.
List $T_k$ from the first $k$ labels and scan it using $h^k_{ij}$ and
$Z^k$. Check that all equalities form an undirected forest, counting
opposite arcs as parallel edges. Check that the nonempty parent
records correspond bijectively to its arcs, with correct orientations
and integral values strictly between their bounds. Use the sign test
on all other listed arcs.
\item Check that the total divergence equals
$\lambda(\mathbf e_{s_0}-\mathbf e_{t_0})$. Check the terminal
constraints and the cut capacity $\lambda$ as in
Lemma~\ref{lem:cut-round}.
\end{enumerate}
The last checks certify maximality. The argument of
Claim~\ref{clm:combined-sign} proves uniqueness for any accepted data.
Verification costs at most
$n^{4-1/d_0+o(1)}+n^{3.694+1/d_0+o(1)}$ operations.

Cap each trial at $O(n^{3.996})$ operations. Reject on timeout or
malformed data. Choosing sufficiently large individual success
exponents gives trial success probability $1-O(n^{-20})$ for large
$n$. Thus the probability of needing more than $j$ independent
trials is at most $(O(n^{-20}))^j$. The expected number is bounded
and a constant $j$ suffices for any prescribed tail exponent.

For bounded initial sizes use explicit tables. If $U_0>0$, distinct
powers of $1+U_0$ on the positive nonloop arcs distinguish all
integral flow vectors by uniqueness of the base-$(1+U_0)$ expansion.
Enumerate the feasible integral flows for construction and verification.
The cycle decomposition proves uniqueness over real flows as well.
Record the strictly interior forest as above. If $U_0=0$, take the
zero flow and empty forest. Enlarging the constants covers this finite
range of inputs.
\end{proof}

\begin{remark}[Keeping the last costs unscaled]\label{rem:unscaled-costs}
One can instead use $r_{ij}$ as the last digit and adjust the prices
along each tree. Keep the root price $z'_v$ and propagate from the
root so that $z''_i-z''_j=r_{ij}$ on each tree arc $ij$.
An edge requires a change of at most $\Delta'$ in its price
difference, so $|z''_v-z'_v|\le n\Delta'$ on a root path. This
preserves strict signs off the forest since $2n\Delta'<d_{\rm sep}$.
The prices are dyadic. Use $z''$ for the final label and choose $B$
by the same magnitude rule. If the first strict comparison is before
the last digit, it is integral and dominates the remaining positions
as before. If it is at the last digit there are no remaining positions.
The same forest and divergence checks apply with this sign test.
\end{remark}

\subsection{Integral flows for smaller batches}

For one source and all destinations, even a single pass over the
capacity matrix per destination could take cubic time. We can adapt
the digit construction to this case. The key is to use the narrower
index from Section~\ref{sec:dense} and to shorten the list of epochs
as the head classes grow in number.

\begin{corollary}[Integral flows for a batch of terminal pairs]
\label{cor:small-integral}
For $1\le Q\le n^2$ requests on one common graph, the conclusions
of Theorem~\ref{thm:integral} hold in $O((Q+n)n^{1.999})$ time
in expectation and with high probability. The algorithm uses one
common cost matrix for all $Q$ requests. In particular it constructs
integral maximum flows from a single source to all other vertices
in $O(n^{2.999})$ time, with $O(n^2)$ total output space and
constant-time access to any arc value.
\end{corollary}
\begin{proof}
Use batches of at most $n$ requests. The values and cuts come from
Corollary~\ref{cor:private-cuts} with no private arcs. Keep the costs,
digit stages and certificate of Theorem~\ref{thm:integral}. We first
bound the work for one batch, omitting $o(1)$ in the exponents.

In stage $j_0$ put $N=n(1+D_0)$ and $g=j_0/(kd_0+1)$ as before.
Thus $P=\Theta(N^g)$ and $g<1/210$. We have at most $N$ requests.
The common matrices, vertex lists and arc counts are exactly as for
the full batch in Theorem~\ref{thm:digit-reduction}. Apply
Theorem~\ref{lem:batch-work} with the Short schedule. In particular we use
\[
 q=N^{-0.95},\qquad P_0=\lceil N^{0.019-g}\rceil,\qquad
 M=\lceil N^{1.962002+g}\rceil .
\]
There are $N^{0.525004-g/2}$ steps in total and the largest work
exponent is $2.998502$. For the products of Lemma~\ref{lem:prefix-products}
one group of requests suffices, padded to $N$ for the
midpoint computation. The two divergence bounds become
$\widetilde O(N^{2.694+g})$ and $\widetilde O(n^{2.694+1/d_0})$.

There are $k=1000$ stages. In the original vertex count
their largest exponent is
\[
           2.998502(1+1/210000)<2.998517 .
\]
The last list costs $n^{3-1/210}$ per batch, and the final sparse
optimization costs $n^{3-1/210+7\beta}$. These are both below
$n^{2.999}$ by a polynomial factor. Verification uses the same
prefix products and scans of the last lists.

Finish all digit stages in all batches before drawing the single
matrix $r$. Claim~\ref{clm:simultaneous-uniqueness} still covers all
requests since $Q\le n^2$. Choose the combining base $B$ using the
largest magnitude over the entire collection and verify all outputs
with this same base. For a single request even scanning all $n^2$
entries for the checks costs less than the stated bound.
Cap the whole trial at $O(\lceil Q/n\rceil n^{2.999})$
operations and restart on rejection or timeout. The conditional
failure bounds and union bound of Theorem~\ref{thm:integral} apply
to all batches, giving zero error and the asserted time bounds.
\end{proof}

\input{sections/15b-modular.tex}

%% file: sections/15b-modular.tex
\subsection{An alternative using modular costs}\label{sec:modular-costs}

For completeness we give a second choice of costs with the same
running time.

\begin{definition}[Modular costs]\label{def:modular-costs}
Represent each vertex $i$ by its $d_0$ base-$K$ digits,
including leading zeros. Let
\[
     h_{ij}=\langle i,j\rangle\bmod K
            =\sum_{a=0}^{k-1}D_0^a h^a_{ij},\qquad 0\le h^a_{ij}<D_0 ,
\]
where $\langle i,j\rangle$ is the sum of the products of corresponding
digits. Use the successive $h^a_{ij}$ as costs.
\end{definition}

Cancellation between
two halves of a residue class gives the count needed in place of
Lemma~\ref{lem:integral-colors}.

\begin{lemma}[Modular coincidences]\label{lem:modular-coincidences}
For $P=D_0^{j_0}$, $0\le j_0\le k$, and arbitrary residues $b_i^{\rm key}$
modulo $P$, there are $O(n^2/P)$ ordered pairs with
$h_{ij}\equiv b_i^{\rm key}-b_j^{\rm key}\pmod P$.
\end{lemma}
\begin{proof}
Write $b_i=b_i^{\rm key}$ in this proof. For each power of two
$Q\le P$ let $A_Q$ count the pairs satisfying the congruence modulo
$Q$, so $A_1=n^2$. For $Q\ge2$ define $\psi_Q$ to be $1$ on residue
$0$, $-1$ on $Q/2$, and zero elsewhere modulo $Q$. Then
\[
 2A_Q-A_{Q/2}=\sum_j F(j,b_j),\qquad
 F(v,b)=\sum_i\psi_Q(\langle i,v\rangle-b_i+b).
\]
Here $i,j$ range over the $n$ chosen vertices. To bound the last
sum allow $v$ to range over all $K^{d_0}$ words and $b$ over all
residues modulo $Q$. Take differences of words coordinate by
coordinate, without borrowing. Expanding the square and summing
first over $b$ gives
\[
 \sum_{v,b}F(v,b)^2
    =2\sum_{i,i'}\sum_v
       \psi_Q\bigl(\langle i-i',v\rangle-b_i+b_{i'}\bigr).
\]
Indeed, the first factor is nonzero for just two choices of $b$.
Going from one to the other changes the signs of both factors.

If the words $i,i'$ differ modulo $Q$ in any coordinate, write the
difference there as $2^r$ times an odd integer with $2^r<Q$. Add
$Q/2^{r+1}$ to that coordinate of $v$ modulo $K$. This permutes
the words and changes the argument by $Q/2$ modulo $Q$, reversing
the sign. Hence the inner sum vanishes. For each $i$ at most
$(K/Q)^{d_0}$ words agree with it in every coordinate modulo $Q$.
Cauchy--Schwarz now gives
\[
 \begin{aligned}
 \sum_{v,b}F(v,b)^2&\le2n(K/Q)^{d_0}K^{d_0},\\
 |2A_Q-A_{Q/2}|&\le\sqrt{n\sum_{v,b}F(v,b)^2}
             \le\sqrt2\,nK^{d_0}Q^{-d_0/2}.
 \end{aligned}
\]
Multiply the last inequality by $Q/2$ and sum over $Q=2,4,\ldots,P$.
The differences $QA_Q-(Q/2)A_{Q/2}$ telescope. Since $d_0>2$ and
$K^{d_0}\le2^{kd_0}n$, we obtain
\[
       P A_P\le n^2+O(nK^{d_0})\sum_{\ell\ge1}2^{\ell(1-d_0/2)}
                 =O(n^2).
\]
\end{proof}

\begin{proposition}[Digit stages with modular costs]\label{prop:modular-costs}
The conclusion of Theorem~\ref{thm:digit-reduction} holds with
the digit costs of Definition~\ref{def:modular-costs}. The final
list of ties can still be computed in $O(n^{2-1/d_0})$ time per
request for arbitrary $O(\log n)$-bit integer labels.
\end{proposition}
\begin{proof}
The equalities~\eqref{eq:digit-equality} imply the congruence with
$b_i^{\rm key}=\sum_{a<j_0}D_0^a Z_i^a\bmod P$.
Lemma~\ref{lem:modular-coincidences} bounds the active set by
$O(n^2/P)$. At stage $j_0$ use copy $i_c$ for an arc
with $c=h^{j_0}_{ij}$ and charge $c$ on its connector. The smaller
star cost $D_0(U_0+1)+1$ suffices. Use one common matrix for each
possible pattern $\pi=(h^a_{ij})_{a<j_0}$ of earlier digits, placing
each arc at its prescribed copy. Within this matrix match tail keys
$(Z_i^a-\pi_a)_{a<j_0}$ with head keys $(Z_j^a)_{a<j_0}$. This uses
$O(NP)$ vertex occurrences. Splitting further by $c$ for the
fixed-entry divergences gives the same intervals, with test
$Z_j^{j_0}<Z_i^{j_0}-c$. The preceding schedule and sign proof apply.

\paragraph{Listing the final ties.}
At $P=K$ write $i=(I,r)$ and $j=(J,t)$, separating the least
significant base-$K$ digit. There are $\lceil n/K\rceil$ possible
head prefixes $J$. For each such $J$ and each $0\le r<K$, distribute
its heads into $K$ buckets indexed by $(b_j^{\rm key}+rt)\bmod K$.
For each tail $i=(I,r)$ and each $J$ read the bucket for that $J,r$
indexed by
$(b_i^{\rm key}-\langle I,J\rangle)\bmod K$. These are exactly the
modular coincidences for this tail and prefix. Check each one for
membership in $E_0$ and for all the integer equalities
in~\eqref{eq:digit-equality}. Including empty buckets, the work per
request is $O(nK+n^2/K)=O(n^{2-1/d_0})$ by
Lemma~\ref{lem:modular-coincidences}.
The last optimization and verification are unchanged.
\end{proof}

%% file: sections/A-spectral-estimates.tex
\section{Two energy inequalities}\label{sec:concentration}

We used two ways of comparing energies. Sampling must preserve the
energy of every potential vector at once. Expansion must control how
far the potentials at individual vertices can be from a common value.
We give the details of both statements.

\subsection{Why small edge contributions suffice}

For a single fixed vector we could use a scalar concentration bound.
There are too many directions to check them separately. For a symmetric
matrix $Z$ with eigenvalues $\lambda_j$, however,
\[
              \|Z\|_2^{2k}=\max_j|\lambda_j|^{2k}
                 \le\operatorname{tr}(Z^{2k})
                 =\sum_j\lambda_j^{2k}.
\]
The trace is the sum of the diagonal entries, unchanged by a change
of orthonormal basis. Using a high even power makes this sum a good
way to detect a single large eigenvalue.

\begin{proof}[Proof of Lemma~\ref{lem:sample-concentration}]
This is a form of matrix Chernoff~\cite[Corollary~5.2]{Tropp12}.
We use the exchangeable-pair moment argument of Mackey et al.%
~\cite[Sections~2.4 and~7.3]{MJCFT14}, resampling one summand at a
time. Inequality~\eqref{eq:trace-secant} below is the case
$g(t)=t$, $h(t)=t^p$ of their Lemma~3.4. First observe that for real $x,y$
and an odd integer $p\ge1$,
\[
       (x-y)(x^p-y^p)
             \le \frac p2(x-y)^2(x^{p-1}+y^{p-1}).
\]
Indeed the secant slope of $t^p$ is the average of its derivative
on the interval, and $p t^{p-1}$ is convex. Its average is at most
the average of its endpoint values.

For symmetric matrices $A,B$ this implies
\begin{equation}\label{eq:trace-secant}
 \operatorname{tr}\bigl((A-B)(A^p-B^p)\bigr)
 \le \frac p2\operatorname{tr}\bigl((A-B)^2(A^{p-1}+B^{p-1})\bigr).
\end{equation}
To see why, use orthonormal eigenvectors $u_i$ of $A$ and $v_j$ of
$B$, with eigenvalues $x_i,y_j$. In these two bases the $(i,j)$
entry $u_i^\top(A-B)v_j$ equals $(x_i-y_j)u_i^\top v_j$.
The same expression for the difference of powers uses $x_i^p-y_j^p$.
Thus the left side is the sum of the scalar left sides weighted by
$(u_i^\top v_j)^2$. On the right,
$\operatorname{tr}((A-B)^2A^{p-1})
=\sum_i x_i^{p-1}\|(A-B)u_i\|_2^2$.
Expand the squared lengths in the $v_j$ basis and do the same with
$A,B$ interchanged. This gives the scalar right sides with exactly
the same weights.

Put $Y=\sum_i X_i$, $Z=Y-I$ and $p=2k-1$. Let $X_i'$ be an
independent copy of $X_i$ and let $Z_i'=Z-X_i+X_i'$.
Write $\tau(M)=\operatorname{tr}(M)/d$.
Since $X_i'$ is independent of $Z$ and
$\sum_i\mathbb E X_i'=I$, swapping $X_i$ and $X_i'$ gives
\[
 \begin{aligned}
   \mathbb E\tau(Z^{2k})
     &=\sum_i\mathbb E\tau((X_i-X_i')Z^p)\\
     &=\tfrac12\sum_i\mathbb E\tau\bigl((Z-Z_i')
                                     (Z^p-(Z_i')^p)\bigr)\\
     &\le\tfrac p2\sum_i\mathbb E\tau\bigl((X_i-X_i')^2 Z^{2k-2}\bigr).
 \end{aligned}
\]
The last line uses~\eqref{eq:trace-secant} and the same swap to
identify its two terms. Now
\[
         (X_i-X_i')^2
              \preceq2(X_i^2+(X_i')^2)
              \preceq2R(X_i+X_i').
\]
The first inequality follows by adding the square $(X_i+X_i')^2$,
and the second by applying $t^2\le Rt$ to the eigenvalues.
Inside a trace we can multiply this order inequality by $Z^{2k-2}$
because the latter is positive semidefinite. In its eigenbasis this
just sums diagonal inequalities with nonnegative weights.
Averaging over the copies gives
\[
        \mathbb E\tau(Z^{2k})
             \le pR\,\mathbb E\tau\bigl((Z+2I)Z^{2k-2}\bigr).
\]

Let $z=(\mathbb E\tau(Z^{2k}))^{1/(2k)}$. Equivalently $z$ is the
$2k$-th moment norm of a uniformly chosen eigenvalue of the random
matrix $Z$. For $0\le j\le2k$ the absolute $j$-th moment is at most
$z^j$ by the scalar power mean inequality. If $z>0$, division by
$z^{2k-2}$ therefore gives
\[
                         z^2\le(2k-1)R(z+2).
\]
Choose $k=\lceil\log_2(d n^a)\rceil+1$. With $c_a$ small enough,
$(2k-1)R\le e^2/12$, forcing $z\le e/2$ since $e\le1$. The same
holds if $z=0$. Markov's inequality and the opening trace bound
give $\Pr(\|Z\|_2>e)\le d(z/e)^{2k}\le n^{-a}$.
\end{proof}

\subsection{Expansion controls the spread of prices}

\begin{proof}[Proof of Lemma~\ref{lem:conductance-gap}]
This is the expansion direction of Cheeger's inequality~\cite{Chung97}.
Take nonnegative labels $y$ supported on at most half the volume.
For every $t\ge0$ the set $\{v:y_v^2>t\}$ has at least $\varphi$
times its volume in crossing edges. Sum this inequality over the
intervals between consecutive squared labels, weighting by interval
length. Each vertex contributes $d_v y_v^2$ to the volume sum, and
edge $uv$ crosses for total length $|y_u^2-y_v^2|$. Consequently
\[
 \begin{aligned}
   \varphi\sum_v d_v y_v^2
       &\le\sum_{uv\in E}|y_u-y_v|(y_u+y_v)\\
       &\le\left(\sum_{uv\in E}(y_u-y_v)^2\right)^{1/2}
                  \left(2\sum_v d_v y_v^2\right)^{1/2}.
 \end{aligned}
\]
Square and cancel the common factor, with the zero case immediate.

Apply this result to $(x-m)_+$ and $(m-x)_+$ separately. Their
supports have at most half the volume. On each edge the two squared
differences sum to at most $(x_u-x_v)^2$, with equality when the two
endpoints are on the same side of $m$. Adding proves the median bound.
The mean minimizes the weighted sum of squared deviations.

For the final assertion write $D=\operatorname{diag}(d)$ and let $L$
be the unweighted Laplacian. With $z=D^{1/2}x$, the energy of
$D^{-1/2}LD^{-1/2}$ at $z$ is $\sum_{uv\in E}(x_u-x_v)^2$.
Orthogonality to its null vector $D^{1/2}\mathbf1$ means $\bar x=0$.
Apply the mean bound to each nonzero eigenvector.
\end{proof}

%% file: sections/B-square-products.tex
\section{Exact square products on a word RAM}\label{sec:square-product}

Our graph algorithms multiply integer matrices and use individual
output entries as exact counts. We give the bit bounds along with
the multiplication algorithm.

Our goal is to prove Lemma~\ref{lem:square-product}. Stronger arithmetic
exponents are known for both shapes we need~\cite[Table~1]{ADWXXZ}.
We include direct proofs to specify the uniform algorithm and its
bit costs.

We use the arithmetic-progression method of Coppersmith and
Winograd~\cite{CW90} and the reduction from simultaneous products
to one product of Sch\"onhage~\cite{Schonhage81}. We prove the
construction also for the rectangular shape used in
Appendix~\ref{sec:long-product}. Write $\langle a,b,c\rangle$ for
multiplying an $a$-by-$b$ matrix by a $b$-by-$c$ matrix.

\paragraph{What operations do we count?}
As in Section~\ref{sec:thin}, take integer linear combinations of
the left inputs $x$ and, separately, of the right inputs $y$.
Multiply corresponding combinations and add up the results with
integer coefficients to get the outputs $z$. With $R$ multiplications
the rule has the form
\[
   P_\rho=L_\rho(x)M_\rho(y)\quad(1\le\rho\le R),\qquad
   z_{ij}=\sum_{\rho=1}^R h_{ij,\rho}P_\rho .
\]
To check that this computes a matrix product, expand an output.
The coefficient of $x_{uv}y_{wt}$ in $z_{ij}$ should be one
when $u=i$, $v=w$ and $t=j$, and zero otherwise. We allow a common
multiplier $C$ on all outputs, in which case one is replaced by $C$.

We also allow a batch of $s$ \emph{independent} matrix products.
Each has its own inputs and outputs. The combinations can mix inputs
from different products, but in the expansion of a final output
every term involving another product's inputs must cancel.
Our first lemma explains how to exploit such a batch even when we
want only one product. It also counts the work of the additions.

\begin{lemma}[From a batch to one product]\label{lem:single-product}
Fix $p\in\{1,2\}$ and $N\ge2$. Suppose an integer formula as above
computes $s$ independent products of shape $\langle N,N,N^p\rangle$,
each multiplied by the same fixed power of two $C$, using $R$
products of linear forms. For any fixed
\[
                \omega'>\max\{1+p,\log_N(R/s)\},
\]
one product of shape $\langle n,n,n^p\rangle$ on polynomially
bounded integers takes $O(n^{\omega'})$ word operations.
\end{lemma}

\begin{proof}
The formula holds for compatible matrix blocks. Indeed, in every
output the integer coefficient of each ordered pair of inputs is
either $C$ or zero as required, and every left factor precedes
every right factor.
Pad the dimensions to $N^k,N^k,N^{pk}$ for
$k=\lceil\log_N n\rceil$.

At level $j$ let $f_j$ count the requested products of shape
$\langle N^{k-j},N^{k-j},N^{p(k-j)}\rangle$. Initially $f_0=1$.
The input combinations at the next level depend only on the present
operands. Thus we can collect all $f_j$ requests before doing any
of the multiplications. Divide them into batches of $s$, padding
the last batch with zeros. Splitting each matrix into blocks gives
\[
             f_{j+1}=R\lceil f_j/s\rceil\le (R/s)f_j+R.
\]
At level $k$ multiply scalars. Then form the output combinations
in reverse order of the levels. Divide each completed combination
entrywise by $C$ before returning it to the preceding level. This
division is exact by the formula and takes a fixed bit shift.

For $A=\max\{N^{1+p},R/s\}$ this recurrence gives $f_j=O(A^j)$,
since $A>1$ and the formula is fixed. The largest operand or output
at level $j$ has $N^{(1+p)(k-j)}$ entries. The scalar work is at most
\[
       O\left(\sum_{j=0}^k f_j N^{(1+p)(k-j)}\right)
                          =O((k+1)A^k).
\]
The maximum input magnitude grows by at most a constant factor
per level, hence stays polynomial in $n$. Each completed block
product sums at most $N^k=O(n)$ products of such entries. Its output
combinations incur only another constant factor before the next
completed product is available. Consequently all integers and
indices have $O(\log n)$ bits. Any polylogarithmic arithmetic
overhead fits the strict inequality for $\omega'$.
\end{proof}

\paragraph{Which products can we select?}
Make three lists of vertices, one for blocks of left inputs, one
for blocks of right inputs and one for blocks of outputs. Draw an
edge through three vertices if a product of two entries from their
input blocks contributes to their output block. Each edge in our
construction will carry one matrix product.

We need many disjoint edges with no additional edge on the selected
vertices. Then setting the other inputs to zero and reading only the
selected outputs gives independent products. An additional edge
could mix inputs from different selected products. Such a collection
of edges with no additional edge on its vertices is called an
\emph{induced matching}.

\begin{lemma}[An induced matching of label triples]\label{lem:induced}
In a three-partite hypergraph let the vertices within each part have
distinct labels in $\{0,1,2\}^L$, $L\ge1$. Suppose every edge $(u,v,w)$
satisfies $u+v+w=2\mathbf 1$ coordinatewise. If there are $E>0$
edges and the maximum degree is $D$, then there is an induced
matching of size at least
\[
                  (E/D)\exp(-O(\sqrt L)).
\]
\end{lemma}

\begin{proof}
Any two vertices in different parts determine the third on an edge.
In particular $D\le3^L$. Assign each vertex a vector so that on
each edge the third vector is the midpoint of the first two, with
arithmetic modulo an odd integer $q$. We will keep only vectors in
a set $B$ where this relation forces all three vectors to agree.

Take $d=\lceil\sqrt L\rceil$ and let $q$ be the smallest odd integer
at least $(6D)^{1/d}$. Use vectors of $d$ residues modulo $q$.
Their number $M=q^d$ satisfies
\[
          6D\le M\le 6D\cdot3^d,\qquad \log q=O(\sqrt L),
\]
since $q\le (6D)^{1/d}+2$. Following Behrend~\cite{Behrend46},
take a largest set $B$ of vectors in $\{0,\ldots,\lfloor q/3\rfloor\}^d$
with the same squared Euclidean length. The possible squared lengths
are integers between $0$ and $dq^2$, so
\[
           |B|\ge\frac{(q/3)^d}{1+dq^2}
                  \ge M\exp(-O(\sqrt L)).
\]
If $a+a'=2a''$ modulo $q$ for vectors in $B$, the equality holds
over the integers since every coordinate of each side is below $q$.
Two distinct points on a sphere have a midpoint strictly inside the
sphere, so $a=a'=a''$.

Choose $\alpha,\beta,r_1,\ldots,r_L$ independently and uniformly
from the $M$ vectors. Write $r^\top u=\sum_{i=1}^L u_i r_i$ and use
the following hashes, with all coordinates taken modulo $q$.
\[
 \begin{aligned}
 H_X(u)&=\alpha+r^\top u,& H_Y(v)&=\beta+r^\top v,\\
 H_Z(w)&=\tfrac12\big(\alpha+\beta+r^\top(2\mathbf 1-w)\big).
 \end{aligned}
\]
Division by $2$ is valid since $q$ is odd. On any edge,
$H_X(u)+H_Y(v)=2H_Z(w)$. Keep the vertices with hashes in $B$.
An edge survives precisely when all three hashes equal some
$b'\in B$. For each fixed $r$ and $b'$ exactly one pair
$(\alpha,\beta)$ makes this happen. Thus the survival probability
of a fixed edge is $|B|/M^2$, and conditional on survival $r$
remains uniform.

If a different edge meeting this edge also survives, it has the
same hash at their common vertex and hence at every vertex.
The two edges share only one vertex. Thus they force a collision
between two distinct labels on the $X$ or the $Y$ side. For their
difference $v_0$ this requires $r^\top v_0=0$ modulo $q$. A nonzero
coordinate $(v_0)_i$ is $\pm1$ or $\pm2$, invertible modulo $q$.
For fixed values of the other vectors $r_j$, exactly one
choice of $r_i$ gives a collision. The conditional
probability is therefore $1/M$.

Each edge meets at most $3(D-1)$ others. By the union bound, the
expected number of surviving edges that meet no other surviving
edge is at least
\[
 E\,\frac{|B|}{M^2}\left(1-\frac{3(D-1)}M\right)
       \ge (E/D)\exp(-O(\sqrt L)).
\]
Here $M/D\le6\cdot3^d$. The isolated edges form an induced
matching in the original hypergraph. Any additional edge on their
vertices would have survived and met an isolated edge.
\end{proof}

\paragraph{Producing the triples.}
We will index the two input lists and the output list by words of
length $L$. Each position of a word has a label $0,1$ or $2$.
The label word determines the block, and the remaining information
in the word specifies a matrix entry inside that block. The last
two columns of the table give the numbers of each label, in order
$0,1,2$ and in units of $m$. Both shapes use the same rule for one
coordinate.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$p$ & $L/m$ & $N$ & $X$ counts & $Y,Z$ counts\\
\midrule
$1$ & $90$ & $7^{29m}$ & $(31,58,1)$ & $(31,58,1)$\\
$2$ & $38$ & $7^{9m}$ & $(20,18,0)$ & $(10,27,1)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Independent products]\label{lem:independent}
For either row of the table and any positive integer $m$, let $V$
be the smallest of the three counts of label words with the prescribed
multiplicities. There is an integer formula for
$s\ge V\exp(-O(\sqrt L))$ independent products of shape
$\langle N,N,N^p\rangle$, each multiplied by $8^L$, using at most
$R=9^L$ products of linear forms.
\end{lemma}

\begin{proof}
We first give a formula for one position of a word. Its useful terms
will all have label sum two. We then use the counts in the table
to remove the extra terms in all positions at once.

\paragraph{Eight sign patterns and one correction.}
For one coordinate use left inputs $x_0,\ldots,x_8$, right inputs
$y_0,\ldots,y_8$ and outputs $z_0,\ldots,z_8$. Label index $0$
by $0$, indices $1,\ldots,7$ by $1$, and index $8$ by $2$.
For a term $x_i y_j$ in output $z_k$, add the labels of $i,j,k$
to get its \emph{label sum}.

Write the integers $0,\ldots,7$ as three-bit strings. For two such
strings $a,i$ let $a\cdot i$ count the positions in which both have
a one. Compute eight products and combine them with the same signs,
\[
 \begin{aligned}
    L_a(x)&=\sum_{i=0}^7(-1)^{a\cdot i}x_i,&
    P_a&=L_a(x)L_a(y),\\
    z_k&=\sum_{a=0}^7(-1)^{a\cdot k}P_a
       &&(0\le k\le7).
 \end{aligned}
\]
In output $z_k$ the coefficient of $x_i y_j$ for $i,j\le7$ is
\[
            \sum_{a=0}^7(-1)^{a\cdot i+a\cdot j+a\cdot k}.
\]
If every bit position has an even number of ones among $i,j,k$,
the coefficient is eight. Otherwise flip one bit of $a$ where
the count is odd. This pairs terms of opposite signs, giving zero.
For example, $z_0=8\sum_{i=0}^7 x_i y_i$ since the two strings must
then be equal.

The only surviving term of label sum below two is $8x_0y_0$ in $z_0$.
Use a ninth product to cancel it and introduce the index $8$,
\[
   P_*=(x_0-x_8)(y_0-y_8),\qquad
   z_0\gets z_0-8P_*,\qquad z_8=8P_* .
\]
Now every term has label sum at least two. The terms of sum
exactly two are
\[
 \begin{array}{c|l}
  \text{Output}&\text{Terms of label sum two}\\\hline
  z_0 & 8\bigl(\sum_{i=1}^7 x_i y_i+x_8y_0+x_0y_8\bigr)\\
  z_i,\ 1\le i\le7 & 8(x_0y_i+x_i y_0)\\
  z_8 & 8x_0y_0 .
 \end{array}
\]

\paragraph{Taking products over coordinates.}
Now use words $I,J,K$ of length $L$ over $0,\ldots,8$ to index
the left inputs, right inputs and outputs. As in Section~\ref{sec:thin},
apply the input combinations one coordinate at a time, holding the
other coordinates fixed. This gives one entry per word over the
nine choices $0,\ldots,7,*$ on each side. Multiply corresponding
entries using $9^L$ products. Apply the output combinations in the
same way, one coordinate at a time.

Write $F_{ijk}$ for the coefficient of $x_i y_j$ in the one-coordinate
output $z_k$. Then the coefficient of $x_I y_J$ in $z_K$ is
\[
                       \prod_{d=1}^L F_{I_d J_d K_d}.
\]
Indeed, in one coordinate we sum over the nine products, multiplying
the left input coefficient, the right input coefficient and the
output coefficient for each choice. In $L$ coordinates the choices
are independent, so the sum over words factors by distributivity.
For instance, with $L=2$ and $i,j\in[7]$, the term
$x_{(i,j)}y_{(i,0)}$ in $z_{(0,j)}$ has coefficient $8^2$, using
the first two rows of the table of terms.

\paragraph{Why the extra terms disappear.}
Replace each index in a word by its label. Keep only the words with
the label counts prescribed for their side, setting other inputs to
zero and ignoring other outputs.
For any triple of retained words the total label sum is $2L$.
Indeed the three sides contribute $(60,60,60)m$ for $p=1$ and
$(18,29,29)m$ for $p=2$. Each position in a nonzero term contributes
at least two, so every position must contribute exactly two.
Consequently all remaining terms have coefficient $8^L$.
In the terminology of~\cite{CW90}, the terms of label sum two in
one coordinate give eight times the Coppersmith--Winograd tensor
with parameter seven.

Make each retained label word a vertex on its side. Three such
vertices form an edge if some term uses these labels. By the
one-coordinate calculation the allowed patterns are precisely
$110,101,011,200,020,002$, so the edge condition is that the
three label words sum coordinatewise to $2\mathbf 1$.

The number of occurrences of each pattern in an edge is forced.
First count the twos on each side to get the numbers of $200,020,002$.
Of the remaining positions, the zeros on each side give the
numbers of $011,101,110$, respectively. The counts in units of $m$ are
\[
 \begin{array}{c|rrr|rrr}
 p&110&101&011&200&020&002\\ \hline
 1&29&29&29&1&1&1\\
 2& 9& 9&18&0&1&1
 \end{array}
\]
Conversely any ordering of these patterns gives an edge.

At a position with a two, all three indices are fixed. In each
remaining position the two sides with label one must use the same
digit in $[7]$, independently of all other positions. Which index
of a matrix product is shared by the two inputs? It is the inner
index $k$. Read the digits at $110$ positions as a string naming
$k$. Similarly, the left input and output share the row $i$, given
by the $101$ positions. The right input and output share the column
$j$, given by the $011$ positions. The respective numbers of choices
are $N,N,N^p$. For a fixed output the only free digits are those of
$k$, so the contribution from this edge is exactly
\[
              \text{contribution to }z_{ij}
                =8^L\sum_{k=1}^N x_{ik}y_{kj}
                    \qquad (i\in[N],\ j\in[N^p]).
\]

Within each side all words have the same label counts. A permutation
of positions can therefore take any vertex to any other on that
side and, applied to all three sides, it preserves the edges.
Thus all vertices on a side have equal degree. If there are $E$
edges, this degree is $E$ divided by the number of vertices on
that side, so the maximum degree is $E/V$.
Lemma~\ref{lem:induced} supplies $s\ge V\exp(-O(\sqrt L))$
edges. Set inputs outside the matching to zero and read only its
outputs. Exactly the selected edges remain, on disjoint sets of
inputs and outputs. This gives the simultaneous formula without
increasing the number of products.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:square-product}]
For $p=1$ we have $L=90m$, $N=7^{29m}$ and
\[
           V=\frac{(90m)!}{(31m)!\,(58m)!\,m!}.
\]
Choose the positions of the zeros first, then those of the ones.
This gives $V=\binom{90m}{31m}\binom{59m}{58m}$. By the binomial
estimate of Section~\ref{sec:thin}, up to factors polynomial in $m$
this is
\[
   \big(F(31,59)F(58,1)\big)^m
       =\left(\frac{90^{90}}{31^{31}58^{58}}\right)^m .
\]
In general, for label counts $(am,bm,cm)$, the numerator is the
total $(a+b+c)$ raised to itself, and the denominator is
$a^a b^b c^c$, omitting zero counts. Therefore in the square case
\[
       \frac Rs\le
       \left(\frac{9^{90}\,31^{31}\,58^{58}}{90^{90}}\right)^m
       \exp(o(m))
       =\left(\frac{31^{31}\,58^{58}}{10^{90}}\right)^m\exp(o(m)).
\]
The loss from the induced matching enters the $\exp(o(m))$ factor.
The integer comparison $(31^{31}\,58^{58})^4<10^{360}7^{277}$ gives
\[
 \limsup_{m\to\infty}\log_N(R/s)
       \le\frac{277}{4\cdot29}=\frac{277}{116}<2.388 .
\]
Fix one $m$ and one induced matching with $(R/s)^{250}<N^{597}$.
This is a finite deterministic search independent of $n$. Try
$m=1,2,\ldots$ and, for each $m$, enumerate all the vector choices
in the matching proof. Count the isolated edges $s$ and test
$R^{250}<s^{250}N^{597}$ using integers. The lower bound on the
expected number of isolated edges guarantees some choice attaining
that bound. Thus the search terminates, and all coefficients are
then determined by the construction. The algorithm is uniform.
Apply Lemma~\ref{lem:single-product} with any fixed
$\omega$ strictly between $\max\{2,\log_N(R/s)\}$ and $2.388$.
\end{proof}

%% file: sections/C-sensitivity.tex
\section{Sensitivity to a change of one capacity}\label{sec:sensitivity}

If we decrease the capacity of $u\to v$, the only cuts that get
cheaper have $u$ on the source side and $v$ outside. How many such
constrained cuts must we compute to handle \emph{every} possible
arc? We will find that for all but $n-1$ arcs it suffices to ask for
a cut separating the endpoints in either order. A single tree can
store the answers to all of these unordered questions.

\begin{theorem}[One capacity change for fixed terminals]\label{thm:single-change}
Fix distinct terminals $s,t$ in a graph as in Theorem~\ref{thm:main}.
There is a zero-error algorithm with $O(n^{2.999})$ preprocessing
time in expectation and with high probability that builds an
$O(n^2)$-word data structure for the following queries.
Given a directed arc and a new nonnegative polynomially bounded
integer capacity, report the resulting maximum-flow value and a
pointer to a minimum cut in $O(1)$ time. Membership of any vertex
in the reported source side takes $O(1)$ time. Queries refer to the
original graph independently and include deletion and insertion.
\end{theorem}

For fixed terminals, Baswana and Bhanja~\cite[Theorems~20, 21 and~30]{BB24}
already give constant-time value queries for capacity decreases, with
linear space for a valid decrement and a quadratic-space version that
also reports a cut. They discuss increases in Note~4 and use $O(n)$
maximum-flow computations for preprocessing.

We obtain the stated preprocessing time by building an ancestor tree
of Cheng and Hu~\cite{CH91} in logarithmically many batches. The
saturated-arc argument follows~\cite{BB24}, with one distinction.
Their tightness criterion asks whether \emph{some} maximum flow
saturates an arc. We classify arcs using \emph{one chosen} maximum
flow with at most $n-1$ strictly interior arcs.

\subsection{Separating two additional vertices}

Write $c(S)$ for the outgoing capacity of an $s,t$ source side.
Order all source sides lexicographically by
\[
                 \bigl(c(S),|S|,\mathbf 1_S\bigr),
\]
using a fixed vertex order for the membership vector. For distinct
vertices $x,y$, let $C(x,y)$ be the first side separating them in
either order, and let $\nu(x,y)$ be its key. Set $\nu(x,x)=+\infty$.

It helps to imagine a table with one row per vertex and one column
per source side, in this order. The entry in row $x$ and column $S$
is $\mathbf 1_S(x)$. Then $C(x,y)$ is the first column where rows
$x,y$ differ. We never construct the table. If two rows each agree
with a third up to some column, they agree with each other up to that
column. In particular,
\begin{equation}\label{eq:sens-transitive}
           \nu(x,y)\ge\min\{\nu(x,z),\nu(z,y)\}.
\end{equation}
When the two keys on the right differ, the earlier column separates
$x,y$, giving equality. When the keys coincide and are finite,
$x,y$ both differ from $z$ in that same column. As the entries are
binary, they agree there, and the inequality is strict.

\paragraph{Requesting one separating side.}
Use at most two terminal-cut requests, one for each feasible order
of $x,y$. In the common graph multiply capacities by $n+1$ and add
one unit of capacity on $v\to t$ for every $v\ne t$. This charges
$(n+1)c(S)+|S|$. To force $x\in S$ and $y\notin S$, require
$x\ne t$ and $y\ne s$, then add private arcs $s\to x$ and $y\to t$,
omitting loops. Give each capacity greater than the total common
capacity. A feasible side avoids both penalties. Since $|S|<n$,
integer division by $n+1$ recovers its original capacity.

Within a fixed order the minimizing side is unique. Indeed, for
two feasible sides $S,T$, their intersection and union are feasible,
and counting each arc gives
\[
          c(S\cap T)+c(S\cup T)\le c(S)+c(T).
\]
If both sides minimize capacity, so does the intersection. Two
distinct minimizers of least size would therefore give a smaller one.
Compare the winners of the feasible orders by their full keys.

\begin{definition}[Ancestor tree]\label{def:ancestor}
On a set $A$ of vertices, an ancestor tree is a rooted binary tree
with one leaf per vertex of $A$. Each internal node stores a source
side separating its two child leaf sets. For every $x,y$ in different
children this side must be $C(x,y)$. Keys increase down each path,
with key $+\infty$ at a leaf. In particular the lowest common ancestor
of $x,y$ stores their answer.
\end{definition}

\begin{lemma}[Batched construction of the ancestor tree]\label{lem:sens-separate}
Given access to requests for $C(x,y)$, a deterministic algorithm
finds all pair keys and pointers to their separating sides in
$O(\log n)$ rounds of $O(n)$ requests each. It takes
$\widetilde O(n^2)$ additional work and stores the result in $O(n^2)$
words.
\end{lemma}
\begin{proof}
\emph{One new vertex.}
Suppose we know a tree on $A$ and $x\notin A$. At each internal node
follow the child on the same side of its cut as $x$, ending at a leaf
$p=p(x)$. Request $C(x,p)$ and put $w_x=\nu(x,p)$. Then
\begin{equation}\label{eq:sens-anchor}
            \nu(x,z)=\min\{w_x,\nu(p,z)\}\qquad(z\in A).
\end{equation}
Indeed, for $z\ne p$ the cut at the lowest common ancestor of $p,z$
places $x$ with $p$. It therefore differs from $C(x,p)$, so the two
keys on the right differ and the earlier cut is the answer by
\eqref{eq:sens-transitive}. For $z=p$ the formula holds directly.
In particular $w_x=\max_{z\in A}\nu(x,z)$.

Given all pair answers on a set, this rule builds its tree by successive
insertions. Start with a single leaf. To insert $x$, find $p$ as above
and the first node on the root-to-$p$ path with key greater than $w_x$.
Such a node exists because $p$ has infinite key. Every leaf $z$ below
it satisfies $\nu(p,z)>w_x$, so $C(x,p)$ separates $x$ from the
entire subtree. Make a new parent with this cut, the old subtree as
one child and $x$ as the other. Higher cuts place $x$ with $p$, and
\eqref{eq:sens-anchor} proves their keys correct. None of their keys
can equal $w_x$, since those cuts do not separate $x,p$. This proves
the tree invariant.

\emph{Merging two trees.}
Split the vertex set into halves $A,B$ of sizes differing by at most
one. Construct both trees recursively in parallel, with a singleton
as the base case. For each $x\in B$, follow the tree on $A$ to get
$p(x)$ and request $C(x,p(x))$. These requests form a single batch.
Equation~\eqref{eq:sens-anchor} gives \emph{every} pair between $x$ and
$A$ from this one answer. All pairs within each half are already
known. Rebuild the combined tree by the preceding insertion rule.

\emph{Storage and work.}
At each recursion depth the subproblems are disjoint, so at most $n$
requests suffice. There are $\lceil\log_2 n\rceil$ depths. Store each
returned side by its $n$ membership bits and key. At a merge sort the
cuts of the two trees and the new batch by key, allowing $O(n)$ time
per comparison. Merge equal keys, redirect every pointer to the retained
record and assign integer ranks. Each pair table points to its cut record, so all further comparisons take
constant time. On $k$ vertices the searches, table entries and insertions
take $O(k^2)$ time in addition to sorting $O(k)$ keys. Summing gives
$\widetilde O(n^2)$ work. Keep just the $n-1$ cuts in the final tree
and the table of pair pointers.
\end{proof}

\begin{remark}[Reducing the number of requests in expectation]\label{rem:ancestor-requests}
There is also an exact variant using $O(n)$ requests in expectation.
It illustrates what a single sample tells us about the cuts.
A singleton needs no requests. On $k\ge2$ vertices choose a uniform
subset $A$ of size
$\lceil k/2\rceil$ and recurse only on $A$. Fill all pairs between
$A$ and its complement $B$ as above.

For $x,y\in B$ compare $\nu(x,p(x))$ and $\nu(y,p(x))$. If they differ,
the earlier cut answers the query. If they coincide, request $C(x,y)$
in a second batch. In this case, by~\eqref{eq:sens-transitive},
\[
 \nu(x,y)>\nu(x,p(x))=\max_{z\in A}\nu(x,z).
\]
Before sampling, order the other vertices by decreasing $\nu(x,\cdot)$,
breaking ties arbitrarily. Every such $y$ precedes the first sampled
vertex in this order. The probability that the first $b$ vertices
all miss $A$ is at most $2^{-b}$. Summing this tail gives $O(1)$
expected requests per $x$ in the second batch. The subproblem sizes
sum to $O(n)$, proving the expectation bound. A union bound also
gives $O(n\log n)$ total requests with high probability.
\end{remark}

\subsection{Building the oracle}

Let $\lambda$ be the original maximum-flow value. Say a side $S$
\emph{crosses} $e=uv$ if $u\in S$ and $v\notin S$. For decreases
we need a cheapest crossing side only if some such side has capacity
below $\lambda+u_e$. Even deletion cannot reduce a larger capacity
below $\lambda$.

\begin{lemma}[The exceptional arcs form a forest]\label{lem:exceptional-forest}
In $O(n^{2.999})$ time in expectation and with high probability,
one can find an undirected forest $F$ of original arcs with the
following property. If $e=uv\notin F$ admits a crossing side of
capacity below $\lambda+u_e$, then $C(u,v)$ crosses $e$.
\end{lemma}
\begin{proof}
Apply Corollary~\ref{cor:small-integral} with one request $(s,t)$.
Its certified maximum flow $f$ comes with a forest $F$ containing
all arcs strictly between their bounds. The parent records specify
these arcs and their orientations in $O(n)$ time.

For every source side $S$, the difference $c(S)-\lambda$ is the
sum of the unused outgoing capacity and the incoming flow.
If $e\notin F$ and $f_e=0$, every side crossing $e$ therefore
costs at least $\lambda+u_e$. If $f_e=u_e$, every side separating
$u,v$ in reverse order costs at least $\lambda+u_e$. Thus a crossing
side of smaller capacity rules out the first case and beats every
reverse separator in the second case. The least separating side
must cross $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single-change}]
Build the table of Lemma~\ref{lem:sens-separate} and take $S_0=C(s,t)$.
It is a minimum source side since every source side separates $s,t$.
For each of the at most $n-1$ forest arcs $e=uv$, request a cheapest
crossing side by forcing $u$ inside and $v$ outside as above. Use a
single batch. Omit impossible candidates throughout, assigning them
capacity $+\infty$. A loop affects no cut.

\emph{Increase by $d\ge0$, including insertion.}
Return the cheapest under the new capacities among
\[
                       S_0,\qquad C(s,u),\qquad C(v,t).
\]
Here $C(s,u)$ is unavailable if $u=s$, and $C(v,t)$ if $v=t$.
A side avoiding the increase either excludes $u$ or contains $v$.
The latter two candidates minimize the old capacity under exactly
these two constraints. Every crossing side now costs at least
$\lambda+d$, and $S_0$ costs at most that.

\emph{Decrease by $0\le d\le u_e$, including deletion.}
On a forest arc compare $S_0$ with its stored crossing side.
On every other arc compare $S_0$ with $C(u,v)$. In both cases
return the cheaper side under the new capacities. Only crossing
sides get cheaper. If any side drops below $\lambda$, its old capacity
was below $\lambda+u_e$. By the preceding lemma the second candidate
then minimizes the old capacity over crossing sides, so the comparison
suffices.

A membership test at each endpoint determines the change in a stored
cut's capacity. Thus each query takes constant time. The $O(n)$ retained
cuts and the pair pointers use $O(n^2)$ words.

The $O(\log n)$ deterministic rounds contain $O(n\log n)$
requests, hence need $O(\log n)$ batches of $n$ even with padding.
The proof of Corollary~\ref{cor:private-cuts} gives
$n^{2.998502+o(1)}$ work per certified batch, leaving room for this
logarithmic factor below the $O(n^{2.999})$ cap. The one forest
construction fits this cap as well, by the exponent $2.998517$ in
Corollary~\ref{cor:small-integral}. Use fresh randomness
for each adaptive batch, verify each answer, and restart the entire
trial on rejection or timeout. The construction is correct for every
completed trial. A union bound on the conditional failure probabilities
gives the stated expected and high-probability bounds.
\end{proof}

\begin{lemma}[Value queries in linear space]\label{lem:sens-values}
If the old arc capacity is supplied or available in the input,
the value-only oracle in Theorem~\ref{thm:single-change} needs
just $O(n)$ words, with the same preprocessing and query times.
\end{lemma}
\begin{proof}
Store $\lambda$ and the two arrays of constrained capacities for
increases. The new value after an increase is
\[
          \min\{\lambda+d,\ c(C(s,u)),\ c(C(v,t))\}.
\]
Indeed, if $S_0$ avoids the increase then one of the last two terms
is already $\lambda$.

For a decrease use $\min\{\lambda,c-d\}$, where $c$ is the stored
crossing capacity for a forest arc. Otherwise take $c=c(C(u,v))$
if $C(u,v)$ crosses $uv$ and $c=+\infty$ if it does not. The preceding
proof shows that this gives the exact value. Root each tree of $F$ and
store every arc at its child, together with its direction and constrained
capacity. Inspecting both endpoints finds any forest entry.

In the ancestor tree store just the capacity at each internal node.
Order its two children with the source-side child first. In the
resulting leaf order every subtree occupies an interval. At the lowest
common ancestor of $u,v$, the child intervals determine whether $u$
is inside and $v$ outside, without storing membership arrays.

\emph{Constant-time lowest common ancestors.}
We use the method of Bender and Farach-Colton~\cite{BFC00}.
Record the nodes and their depths along an Euler tour of the tree and
the first position of each leaf. Between the first visits to two leaves
the tour stays in their common ancestor's subtree and passes through
that ancestor. Thus the shallowest visited node gives the answer.
Consecutive depths differ by one.

Divide the tour into blocks of
$b=\max(1,\lfloor(\log_2 n)/2\rfloor)$ entries, padding the last
by increasing depths. In a block the $b-1$ step signs determine the
position of a minimum on every subinterval. Tabulate these positions
for all patterns in $O(2^b b^2)=O(n)$ words, storing each block's
pattern in one word. For the sequence of block minima store a minimum
position for every interval of power-of-two length. This takes
$O((n/b)\log n)=O(n)$ words. A whole-block range is covered by its
prefix and suffix of the largest fitting power-of-two length, found
from a table of integer logarithms. Compare their minima and those
of the at most two partial blocks, or use a single pattern lookup
within one block. These tables take linear time to build by extending
intervals one position at a time or combining their two halves.
\end{proof}

\subsection{Unit changes for all terminal pairs}

For a change of one unit, integrality reduces the question to the
old minimum cuts. An increase matters if the arc crosses every such
cut, and a decrease matters if it crosses at least one.
For fixed terminals, Baswana, Bhanja and Pandey~\cite[Section~4]{BBP22}
use prefixes of a topological order of the reversed residual
condensation. Our ranks give this chain for every pair. For unweighted
undirected graphs, Baswana and Pandey~\cite{BP22} give an all-pairs
oracle with quadratic space and constant-time value queries.

\begin{corollary}[Unit changes for arbitrary terminals]\label{cor:unit-sensitivity}
Within the bound of Theorem~\ref{thm:wide}, and also with the schedule
of Theorem~\ref{thm:faster}, one can construct an $O(n^3)$-word oracle
answering the following queries in constant time. Choose distinct
terminals and increase or decrease a single directed capacity by one,
keeping it nonnegative. Return the new value and a minimum cut with
constant-time membership. The preprocessing admits the zero-error
guarantee.
\end{corollary}
\begin{proof}
Fix a terminal pair. Write $L,R$ for the least and greatest minimum
source sides and $k$ for the ranks of Theorem~\ref{thm:primal}.
Store the value $\lambda$ and just one integer per vertex,
\[
 p_v=\begin{cases}
       0&v\notin R,\\
       k_v&v\in R\setminus L,\\
       n+1&v\in L.
     \end{cases}
\]
Minimum source sides are closed under residual arcs. In particular
a residual step cannot leave $L$ or $R$. Within $R\setminus L$ it
cannot decrease $k$ by~\eqref{eq:rank-rules}. Thus $p$ never decreases
along a residual arc. Every threshold
\[
                  S_h=\{v:p_v\ge h\},\qquad 1\le h\le n+1,
\]
is a minimum source side, since it contains the source, omits the sink
and has no residual arc leaving it. The two extremes are $S_1=R$
and $S_{n+1}=L$. Although this chain need not contain every minimum
cut, it supplies all the witnesses we need.

\emph{Increasing $u\to v$.}
Every minimum side is crossed precisely when $p_u=n+1$ and $p_v=0$.
Indeed, every such side contains $L$ and lies in $R$. If either test
fails, one of $L,R$ avoids the increase. Return that witness and the
old value. When both tests hold, return $L$ and $\lambda+1$, since
all formerly nonminimum sides already cost at least $\lambda+1$.

\emph{Decreasing $u\to v$.}
The arc has positive original capacity. Some minimum side is
crossed precisely when $p_u>p_v$. Sufficiency is witnessed by
$S_{p_u}$. For necessity let a minimum side contain $u$ and omit $v$.
Then $u\in R$ and $v\notin L$. Unless $u\in L$ or $v\notin R$, both
vertices are in $R\setminus L$. If $k_u\le k_v$, the original arc
admits a forward residual step, contradicting closure. This proves
necessity. In the strict case return $S_{p_u}$ and $\lambda-1$.
Otherwise return $L$ and $\lambda$, since every crossing side had
capacity at least $\lambda+1$.

A threshold and the stored array support constant-time membership.
The $O(n)$ work and words per pair give the stated bounds.
\end{proof}

\paragraph{Weighted sums over terminal pairs.}
Give each request $q$ a polynomially bounded integer weight $W_q$.
In $\widetilde O(n^{3.694})$ additional deterministic time one can
compute the weighted sum of the new values for every possible unit
change. Start from $\sum_q W_q\lambda_q$. For increases add the entries
of the product
\[
    \bigl(W_q\mathbf 1_{p_{q,u}=n+1}\bigr)_{u,q}
    \bigl(\mathbf 1_{p_{q,v}=0}\bigr)_{q,v},
\]
summing over groups of $n$ requests by Lemma~\ref{lem:square-product}.

For decreases we need the sum of $W_q$ over $p_{q,u}>p_{q,v}$. Make
two copies of each vertex, as tail and head. Sort the $2n$ copies by
increasing $p$ within each request, with tails before heads on ties.
The head $v$ now precedes the tail $u$ exactly for the desired strict
comparisons. Split the list into blocks of $\lceil n^{0.694}\rceil$
positions. For each block number, multiply the weighted indicators of
tails in this block by indicators of heads in earlier blocks, grouping
requests as above. Within a block scan the pairs directly, adding $W_q$
when the head precedes the tail. Each qualifying pair occurs once.
Products take $\widetilde O(n^{1+0.306+\omega})$ time and scans take
$O(n^{3.694})$. Subtract these sums only on positive-capacity arcs.

%% file: sections/D-rectangular-products.tex
\section{A further improvement using rectangular products}\label{sec:faster}

The smooth sums in Section~\ref{sec:wide} take almost as much time
as reporting neighbors. We compute these sums in groups of $n^2$
columns. Multiplying each group in one rectangular product lets us
lower the degree threshold $D$ and use wider intervals in the
reporting index.

\begin{theorem}[Directed all-pairs maximum flow]\label{thm:faster}
Let $G$ be an $n$-vertex directed graph with polynomially bounded
nonnegative integer capacities. In the word RAM model of
Theorem~\ref{thm:main}, a zero-error randomized algorithm computes
the exact maximum-flow value and a minimum cut for every ordered
pair of distinct vertices in $O(n^{3.9955})$ time in expectation
and with high probability. The same bound covers the outputs of
Theorems~\ref{thm:wide} and~\ref{thm:integral}.
\end{theorem}

\subsection{Long products for the full batch}\label{sec:long-product}

\begin{proof}[Proof of Lemma~\ref{lem:long-product}]
Take the row $p=2$ of Lemma~\ref{lem:independent} in
Appendix~\ref{sec:square-product}. The $9m$ positions of type
$110$ and $9m$ of type $101$ name the inner and row indices.
The $18m$ positions of type $011$ give the column index twice
as many digits. Thus $L=38m$, $N=7^{9m}$, and the construction
computes $s\ge V\exp(-O(\sqrt L))$ independent products of shape
$\langle N,N,N^2\rangle$ with
\[
 V=\min\left\{\frac{(38m)!}{(20m)!\,(18m)!},
              \frac{(38m)!}{(10m)!\,(27m)!\,m!}\right\},
 \qquad R=9^L .
\]
Here $V$ is the smallest number of vertices on a side and $R$
counts the products of linear forms. Lemma~\ref{lem:single-product} removes the
common factor $8^L$ by an exact shift. With
$C=\max\{20^{20}18^{18},10^{10}27^{27}\}$, the label count estimate
of Appendix~\ref{sec:square-product} gives
\[
          \frac Rs\le
          \left(\frac{9^{38}C}{38^{38}}\right)^m\exp(o(m)).
\]
The integer inequality $(9^{38}C)^9<38^{342}7^{265}$ implies
\[
             \limsup_{m\to\infty}\log_N(R/s)
                  \le\frac{265}{81}<3.272.
\]
As in the square case, a finite deterministic search independent of
$n$ finds a formula with $(R/s)^{125}<N^{409}$. The batch lemma of
Appendix~\ref{sec:square-product} applies with $1+p=3$ and
$\omega'=409/125=3.272$.
\end{proof}

\subsection{An index for wider intervals}

The other product is used to ask for a few entries at a time.
Shortening the words in Section~\ref{sec:thin} makes the panels
small enough to accommodate larger $r$.

\begin{lemma}[Single entries for wider intervals]\label{lem:thin-faster}
Let $2\le r\le n^{0.112}$, and let $X\in\mathbb Z^{n\times r}$
and $Y\in\mathbb Z^{r\times n^2}$ have polynomially bounded entries.
A deterministic index with $\widetilde O(n^3/r^{0.0815})$
preprocessing time and space returns any specified entry of $XY$
in $\widetilde O(r^{0.459})$ word operations.
\end{lemma}

\begin{proof}
Use $w=n^2$ and the row $c=14$ of the
Table~\ref{tab:thin-parameters} in
Section~\ref{sec:thin}. It gives $\nu=0.459$, $\eta=0.0815$ and
panel sizes $A_0=O(r^{8.84})$, $B_*=O(r^{17.5})$. Thus
$A_0r^\eta=O(n)$ and $B_*r^\eta=O(n^2)$, since
\[
  0.112(8.84+0.0815)=0.999208<1,\qquad
  0.112(17.5+0.0815)=1.969128<2 .
\]
\end{proof}

\subsection{Revised schedule and work}

\begin{proof}[Proof of Theorem~\ref{thm:faster}]
Lemmas~\ref{lem:long-product} and~\ref{lem:thin-faster} supply the
two product bounds in the Rectangular column of Section~\ref{sec:wide}.
The wider intervals raise $x$ to $0.112$ and the epoch exponent to
$\kappa=0.056-g$. In particular
\[
    q=N^{-0.883},\qquad D=\lceil N^{0.887}\rceil,\qquad
    M=\lceil N^{1.888002+g}\rceil .
\]
Theorem~\ref{lem:batch-work} gives the step exponents
$s=0.558504-g/2$ and $t_0=0.502504+g/2$. The smooth sums now
have total exponent $3.272+\delta_D+g+s=3.943504+g/2$.
With the same intervals and the square product bound this estimate
would be $4.059504+g/2$. The two largest exponents are now
$3.995432$ for constructing the index and $3.995442$ for searching it.

\paragraph{Values, cuts and dyadic flows.}
Put $N=n$ and $g=0$ as in Theorem~\ref{thm:wide}.
The optimization takes $n^{3.995442+o(1)}$ operations.
The refinement, verification and additional outputs of
Theorems~\ref{thm:las-vegas} and~\ref{thm:primal} take at most
\[
 n^{3.694+o(1)}+n^{2+o(1)}M+n^{3.2+\delta_D+o(1)}
                  \le n^{3.888002+o(1)}
\]
further operations.

\paragraph{Integral flows.}
Keep $d_0=210$ and $k=1000$ from Section~\ref{sec:integral}.
In digit stage $0\le j_0<k$ we have
\[
     N=n(1+D_0)=\Theta(n^{1+1/210000}),\qquad
     g=\frac{j_0}{kd_0+1}<\frac1{210}.
\]
The counts of common matrices, vertex occurrences and active arcs
are unchanged. Applying the Rectangular column in each of the
$k$ stages gives a total of at most
\[
        N^{3.995442+o(1)}
        =n^{3.995442(1+1/210000)+o(1)}
        \le n^{3.995462+o(1)} .
\]
The remaining costs in Section~\ref{sec:integral} already fit.
The exact divergences, listing of the last ties and deterministic
verification cost at most
$N^{3.694+1/210+o(1)}+n^{4-1/210+o(1)}$ operations. The final
optimization on the listed arcs has total exponent
$4-1/210+7\beta<3.995267$.

The conditional success estimates are unchanged.
The largest exponent $3.995462$ is strictly below
$3.9955$. For sufficiently large $n$ cap a trial at
$\lceil n^{3.9955}\rceil$ word operations, restarting independently
on timeout or rejection. This gives the zero-error bound in
expectation and with high probability.
\end{proof}

\begin{remark}\label{rem:rectangular}
The decomposition and pruning rate $\Theta(N^{-0.63})$ of the
concise version also works here. It increases the margin
$1-0.7-2\delta_D=0.074$ to $0.144$ and the sampling exponent
$3.469$ to $3.539$. The leverage and Hessian samples are unchanged.
\end{remark}

\input{sections/D2-offline.tex}

%% file: sections/D2-offline.tex
\subsection{Long offline sequences of capacity changes}\label{sec:offline-fast}

In Corollary~\ref{cor:offline} each block can have more than $n$
queries. We can use the rectangular products even though the block
is too short to supply $n^2$ queries. The reason is that a query
can contribute many columns. The sums and the neighbor searches
contribute different numbers of columns, so we group them separately.

\begin{theorem}[Long offline sequences]\label{thm:offline-fast}
Under the hypotheses of Corollary~\ref{cor:offline}, a zero-error
randomized algorithm answers the queries in
\[
                   O\bigl((L+n^{1.887})n^{1.9955}\bigr)
\]
time in expectation and with high probability. In particular, a
sequence of $n^2$ updates and queries takes $O(n^{3.9955})$ time.
\end{theorem}
\begin{proof}
Put $\ell=1.887$ and $B=\lfloor n^\ell\rfloor$. As in
Corollary~\ref{cor:offline}, split the sequence into blocks of at most
$B$ operations. Zero out all positions changed in a block and supply
their current capacities as private arcs at each query. Skip the flow
computation in blocks without queries and pad the others to $B$
requests by repetition. Preparing the input takes $O(n^2+B^2)$ time
per block. We show that the time per block is $O(n^{3.8825})$.
All work exponents below suppress an additive $o(1)$.

\paragraph{Schedule.}
We adapt the proof of Theorem~\ref{lem:batch-work} to this intermediate
batch size. Use $N=n$, $g=0$ and the Rectangular parameters from
Table~\ref{tab:batch-parameters}, changing only the batch exponent
$\ell$ and
\[
                 x=0.1106,\qquad b=0.0553,\qquad a=0.05079 .
\]
Thus $\delta_D=0.113$, $\delta=0.117$, $2b=x<\delta_D$ and
$M=\lceil n^{1.889402}\rceil$. As in Corollary~\ref{cor:private-cuts},
keep the private arcs explicit, in two additional undirected layers.
They contribute at most $n^{2-\delta_D}$ to the first term of the
explicit count in the proof of Theorem~\ref{lem:batch-work}.
The total arc count is still $O(n^2)$. Only the common arcs enter the
rectangles. Thus the decomposition, leverage and sampling estimates
are unchanged. The step exponents are $s=0.558504$ in total and
$t_0=s-b$ per epoch. The motion term in the explicit count has exponent
$2(t_0-\beta)+1-\delta=2-2b$, so the same prefix argument keeps the
count below $M$.

\paragraph{Neighbor searches.}
Use intervals of length $r=\lfloor n^x\rfloor$ and groups of
$w=\lceil n^{1.945}\rceil$ columns. Apply Lemma~\ref{lem:thin-general} at this width.
The row $c=14$ of
Table~\ref{tab:thin-parameters} meets both panel bounds since
\[
 x(8.84+0.0815)=0.9867179<1,\qquad
 x(17.5+0.0815)=1.9445139<1.945 .
\]
Each group therefore costs $\widetilde O(nw/r^{0.0815})$ to index.
In one epoch the vertex lists have total length $n^{1+\ell+o(1)}$.
Using chunks of size $\lceil n^a\rceil$ in the tree construction of
Lemma~\ref{lem:dense-report} gives at most $n^{1+\ell-a+o(1)}$ columns.
Full groups number at most
$n^{1+\ell-a-1.945+o(1)}=n^{0.89121+o(1)}$.
There is at most one incomplete group per matrix, interval and
orientation, hence at most $n^{1-x+o(1)}=n^{0.8894+o(1)}$ in total.
The exponent for construction across all epochs is at most
\[
                2+\ell+b-a-0.0815x=3.8824961 .
\]
A lookup costs $\widetilde O(r^{0.459})$ and $0.459x=0.0507654<a$.
The $n^{1+o(1)}$ searches per request per epoch inspect at most
$n^{2-x+o(1)}$ intervals and report at most $M$ neighbors in total by
the same prefix bound. Since $x=2b$, this takes $n^{a+o(1)}M$ time.
Over the block the exponent is at most $2+\ell-b+a+2\chi=3.882492$.

\paragraph{Remaining work.}
Each round of degree or smooth sums has at most
$n^{\ell+\delta_D+o(1)}=n^{2+o(1)}$ columns spread over $n^{o(1)}$
common matrices. Padding the last group for each matrix to $n^2$
columns still uses only $n^{o(1)}$ products of
Lemma~\ref{lem:long-product}. Together these rounds cost at most
$n^{3.272+s+o(1)}=n^{3.830504+o(1)}$.
For the remaining work of Theorem~\ref{lem:batch-work}, the exponents
per request are at most
\[
 \begin{aligned}
  1.3+\delta_D+b &=1.4683 &&\text{for decomposition and pruning},\\
  1.2+\delta_D+s &=1.871504 &&\text{for implicit samples and solves},\\
  2-b+2\chi+7\beta &=1.94473 &&\text{for explicit updates and weights}.
 \end{aligned}
\]
Scanning the private lists once per epoch has exponent $\ell+b=1.9423$
per request. For cut recovery, refinement and verification, use groups
of $n$ requests as in Corollary~\ref{cor:private-cuts}, padding the
last group. Add the private contributions directly. The resulting
cost per block is at most
\[
            n^{\ell+o(1)}(n^{1.694}+M+n^{1.2+\delta_D}).
\]
All exponents for a block are strictly below $3.8825$. Cap each trial
at that exponent and restart independently on rejection or timeout
as in Theorem~\ref{thm:las-vegas}. This gives the claimed zero-error
bound per block. Sum the expectations and take a union bound over the
$O(1+L/B)$ blocks for the high-probability guarantee.
\end{proof}

%% file: sections/E-incremental.tex
\section{Online insertions for fixed terminals}\label{sec:online-extensions}

Section~\ref{sec:incremental} gives an algebraic algorithm for the
particular online sequences used in~\cite{SW26}. Here we record what
survives when we relax those restrictions. Throughout, $s,t$ are fixed,
the initial directed graph is arbitrary, and we report the exact value
after each of $Q=O(n^2)$ insertions, before learning the next one.
Parallel arcs are allowed and their initial capacities are given in
aggregate. All capacities, including their sums, are
polynomially bounded nonnegative integers.

Proposition~\ref{prop:online-fixed} uses batched cuts.
Theorem~\ref{thm:online-tails} gives a combinatorial algorithm for
insertions with few distinct tails or heads.
Proposition~\ref{prop:two-tests} allows arbitrary insertions but
charges for every failed cut certificate. These distinctions matter because
\cite[Theorem~1.1]{SW26} concerns the worst case over unrestricted
sequences for \emph{combinatorial} algorithms.

\subsection{Two varying vertices outside a fixed set}

\begin{proposition}[Online queries from constrained cuts]\label{prop:online-fixed}
Fix a known set $K$ of $k=O(\log n)$ nonterminal vertices.
Allow insertions within $K$ and insertions of the form $s\to v$
or $v\to t$ for any nonterminal $v$. Let $\alpha_v,\beta_v$ be the
total capacities of the latter two kinds of insertions at $v$,
excluding the initial graph. Suppose that at each prefix at most two
vertices outside $K$ satisfy $\alpha_v\ne\beta_v$. Then a zero-error
algorithm takes $O(2^k n^{3.999})$ total time in expectation and with
high probability, even for adaptive queries.
\end{proposition}
\begin{proof}
For every set $P$ of at most two nonterminals outside $K$, tabulate
the minimum initial cut capacity for every assignment of $K\cup P$
to the two sides. To force a vertex onto the source side, add a
private arc from $s$ of capacity greater than the total initial
capacity. To force it onto the sink side, add such an arc to $t$.
A cut respecting all assignments exists and is cheaper than any
violation. There are $O(2^k n^2)$ requests, each with at most $k+2$
private arcs. In groups of at most $n^2$, Corollary~\ref{cor:private-cuts}
gives the claimed preprocessing bound. Take a union bound over groups.

Maintain $C=\sum_v\min(\alpha_v,\beta_v)$ and the current exceptional
set $P$. A terminal insertion changes just one summand and one
membership. For a source side $S$, the additional terminal charge
beyond $C$ is
\[
  \sum_{v\in(K\cup P)\setminus S}(\alpha_v-\beta_v)_+
       +\sum_{v\in(K\cup P)\cap S}(\beta_v-\alpha_v)_+ .
\]
This charge and the contribution of the new arcs within $K$
depend only on the assignment of $K\cup P$. Add both to the
corresponding table entry, minimize over assignments and add $C$.
Keeping the new internal capacities in a matrix gives
$O(2^k(k+2)^2)$ time per update. All possible assignments were
answered exactly before the first update.
\end{proof}

In particular $k\le0.0005\log_2 n$ gives $O(n^{3.9995})$ total time.
Unlike Theorem~\ref{thm:online-terminal}, this allows the two
differences to have the same sign and permits arbitrary initial
incidences at the terminals.

\subsection{Online insertions with few distinct tails}\label{sec:online-tails}

We combine the preflow method of Goldberg and Tarjan~\cite{GT88}
with the monotonicity underlying the parametric flow
algorithm of Gallo, Grigoriadis and Tarjan~\cite{GGT89}. We give
the details for individually revealed insertions, since the number
of updates may be quadratic even when only one tail is used.

\begin{theorem}[Few distinct tails]\label{thm:online-tails}
Fix a directed graph on $n$ vertices with distinct terminals $s,t$
and nonnegative polynomially bounded integer capacities. Allow
$Q=O(n^2)$ online arc insertions with capacities in the same range,
including parallel arcs. The initial graph is given with parallel
capacities already summed. If at most $k=O(\log n)$ distinct
vertices other than $s,t$ occur as tails of
inserted arcs, a deterministic algorithm reports the exact maximum
$s$--$t$ flow value after each insertion in total time
$O(2^k n^3\log n)$. It needs no advance knowledge of the tails.
The same holds with heads in place of tails.
\end{theorem}

In particular, the total time is $O(n^{4-\epsilon}\log n)$ whenever
$k\le(1-\epsilon)\log_2 n$ for a fixed $0<\epsilon<1$.

We first treat updates leaving the source. We send each new unit of
capacity out of $s$ immediately. Some of this flow may stop before
it reaches $t$. Labels certify when such excess can safely stay put.

\begin{lemma}[Insertions at the source]\label{lem:online-source}
If every new arc leaves $s$ and the initial graph has $m$ arcs
after merging parallel arcs, the total time for the values is
$O((nm+n^2+Q)\log n)$, including initialization on the merged graph.
\end{lemma}
\begin{proof}
Discard loops, arcs into $s$ and arcs out of $t$, which never
contribute to the capacity of a cut. Use a \emph{preflow}, a flow
within capacities whose excess $e(v)$, the inflow minus the outflow,
is nonnegative for $v\ne s$. Initially saturate every arc leaving
$s$ and set all other flows to zero. Saturate each new source arc
on arrival. We never send flow back to $s$.

Set $h(s)=n$, $h(t)=0$ and all other integer labels initially to
zero. Maintain $0\le h(v)\le n$ and
\[
           h(u)\le h(v)+1 \qquad
           \text{on each residual arc }u\to v .
\]
Saturating a new arc introduces only a reverse residual arc into
$s$, preserving this inequality. Call a residual arc admissible if
equality holds. Give each vertex at most one selected outgoing
admissible arc. The selected arcs form a forest directed toward its
roots, since labels strictly decrease.

Process any $v\ne s,t$ with $e(v)>0$ and $h(v)<n$. Follow its
selected arcs to their root $r$.
\begin{enumerate}
\item If $r\ne t$, select any admissible arc leaving $r$ if one
exists. Otherwise increase $h(r)$ by one and remove all selected
arcs entering $r$. This relabel is valid because $h(r)\le h(v)<n$
and every outgoing residual inequality was strict. Continue from $v$
if it still has label less than $n$.
\item If $r=t$, send the smaller of $e(v)$ and the minimum residual
capacity on the path from $v$ to $t$. Remove every selected arc
whose residual capacity becomes zero. The reverse capacities grow
on arcs going up one label, so the label inequalities still hold.
Only the excesses at $v$ and $t$ change.
\end{enumerate}
Finish all such processing before reporting $e(t)$ and waiting for
the next insertion.

For correctness, every cut has capacity at least the net inflow
to its sink side, which is at least $e(t)$. Let $R$ consist of
vertices with a residual path to $t$. Every vertex in $R$ has
label at most $n-1$ by a simple path, so $s\notin R$. At termination
all vertices of $R$ except $t$ have zero excess. No residual arc
enters $R$ from its complement, so the cut with source side
$V\setminus R$ has capacity exactly $e(t)$. This proves the answer
by max-flow min-cut.

For the work bound, retain a pointer into the list of residual
directions at each vertex, resetting it only when that vertex is
relabeled. At fixed tail label a rejected direction cannot become
admissible later. Indeed, a positive direction rejected by its labels
stays ineligible as the head label increases. A zero capacity can
become positive only by a push in the reverse direction, at which
point the head label already exceeds the tail label. New reverse
directions into $s$ can be ignored. The same argument permits us to
advance past a selected arc when it is saturated or its head is
relabeled. Thus there are $O(nm+n^2)$ inspections, links and cuts
over the entire stream. Use lists of selected children to find the
links to cut on relabeling. Every path push either cuts at least one
link or exhausts an excess, and only initialization and the $Q$
insertions can create excess at an internal vertex.

The dynamic trees of Sleator and Tarjan~\cite{ST83} support finding
the root, linking, cutting, finding a minimum edge on a root path
and subtracting a common amount along it in $O(\log n)$ amortized
time per operation. Store a selected arc's residual capacity as its
tree length. While it is selected, its reverse is inadmissible.
On cutting the link, recover the reverse capacity from the fixed
sum of the two residual capacities of that original arc. Keep
antiparallel original arcs separate. After subtracting along a path,
find and cut a zero edge \emph{nearest the root} and repeat on the
remaining path from $v$, so every zero edge is removed. A queue of
vertices with excess needs only constant work per injection or
discharge. This gives the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:online-tails}]
Let $U$ be the internal vertices seen as tails so far. For each
$X\subseteq U$, consider the cuts whose source side meets $U$ in
exactly $X$. Contract $X$ into $s$ and $U\setminus X$ into $t$.
The minimum cut value in this graph is the minimum over that class.
Take the least of the $2^{|U|}$ answers.

Until a new tail appears, every insertion in each contracted graph
either leaves $s$ or leaves $t$. The latter can be ignored, so
Lemma~\ref{lem:online-source} applies. On the first appearance of a
new internal tail, include the current insertion in the stored graph,
enlarge $U$, and rebuild the instances from this graph before
answering. There are at most $\sum_{j=0}^k2^j<2^{k+1}$ instances
in total, each with $O(n^2)$ arcs and updates. Reversing all arcs
and exchanging $s,t$ proves the assertion for heads.
\end{proof}

\subsection{Reusing a minimum cut across insertions}\label{sec:reuse-cut}

A minimum cut gives an upper bound on the answer. We first show
how to keep testing whether that bound is tight when only source
arcs arrive. This gives a second way to handle such arcs and will
also let us test arbitrary insertions.

\begin{lemma}[Testing the source cut]\label{lem:source-test}
Suppose $\{s\}$ is initially a minimum source side of value $\lambda$
and only arcs $s\to v$ are inserted. A deterministic algorithm tests
after every insertion whether $\{s\}$ is still minimum, in
$(n^2+r)n^{o(1)}$ total time for $r$ insertions.
\end{lemma}
\begin{proof}
Write $d_v$ for the total added capacity to $v\ne s$.
Choose a polynomial integer $B$ larger than any possible $d_v$.
Omit zero-capacity arcs. In a copy of the initial graph add, for
each $v\ne s$, an arc $s\to v$
of capacity $B$ and an arc $v\to t$ of capacity $B-d_v$, omitting
a loop at $t$. For $v$ outside a cut the contribution is $B$, and
for $v$ inside it is $B-d_v$. Thus every auxiliary cut has its
current original capacity plus the same offset
$\sum_{v\ne s}(B-d_v)$. In particular the auxiliary cut $\{s\}$ has
constant capacity $D=\lambda+B(n-1)$. The test is whether the
auxiliary graph can route $D$ units from $s$ to $t$.

The demand is fixed and the only updates are capacity decreases.
Apply the deterministic option of van den Brand et al.%
~\cite[Theorem~1.6]{Dec24} with zero costs and cost threshold zero.
If necessary add a disjoint component of $O(n)$ unit arcs so that
the data are polynomially bounded in the initial edge count.
For a direct insertion to $t$ no auxiliary update is needed.
This proves the bound. The distinction from the incremental
threshold problem of Chen et al.~\cite[Definition~1.1]{Inc23}
is the direction of the test. Feasibility here can be lost as
the original graph grows.
\end{proof}

\begin{corollary}[Nested source sides]\label{cor:source-phases}
If every inserted arc leaves $s$, the tests above give a deterministic
$n^{3+o(1)}$ total bound.
\end{corollary}
\begin{proof}
At the start of each phase find the inclusion-minimal minimum source
side $S$ by residual reachability after a maximum flow.
This costs $n^{2+o(1)}$ deterministically by
\cite[Theorem~1.1]{Det23}, using a return arc of cost $-1$
and capacity greater than the sum of the current capacities.
Write $f$ for the cut capacity at that moment and $g$ for the
contribution of subsequent source insertions. The function $g$
is nonincreasing under inclusion. For any later minimum source side $Z$,
submodularity of $f$ and optimality give
\[
 f(S)+(f+g)(Z)\ \ge\ f(S\cap Z)+(f+g)(S\cup Z)
                   \ \ge\ f(S)+(f+g)(Z).
\]
Thus $S\cap Z$ was initially minimum, forcing $S\subseteq Z$.
Contract $S$ into $s$, discard loops and run
Lemma~\ref{lem:source-test}. While the
test passes, report the current capacity of $S$. On failure recompute
on the full graph including the triggering insertion, report that
value and start a new phase. Each failure strictly enlarges $S$.
There are at most $n$ phases.
\end{proof}

\begin{proposition}[Two tests for unrestricted insertions]\label{prop:two-tests}
Start each phase with a minimum source side $S$ in the current graph.
In a test graph initialized to this graph, keep only those subsequent
insertions that leave $S$. End the phase on the first insertion
after which $S$ is no longer minimum in the test graph.
If there are $p$ phases, the values in the actual graph can be
reported online in deterministic total time $(pn^2+Q)n^{o(1)}$.
\end{proposition}
\begin{proof}
In the test graph, $S$ is minimum if it minimizes over both its
supersets and its subsets. Indeed, if both tests pass, submodularity
gives $c(Z)+c(S)\ge c(Z\cup S)+c(Z\cap S)\ge 2c(S)$ for every
terminal cut $Z$. For supersets contract $S$ into $s$. For subsets
contract the complement of $S$ into $t$, reverse all arcs and
exchange the terminals. In each graph the reference source side
is a singleton, and every retained insertion leaves the source.
Apply Lemma~\ref{lem:source-test} twice.

Restoring the omitted insertions cannot decrease any cut and does
not change $c(S)$. Thus, while both tests pass, report $c(S)$.
On failure, recompute on the actual graph before answering, as in
Corollary~\ref{cor:source-phases}. Adding the cost of the tests and
one static computation per phase proves the bound.
\end{proof}

\begin{example}[Quadratically many phases]\label{ex:alternating}
Start with $x\to t$ of capacity one and alternately add capacity two
to $s\to x$ and $x\to t$. Each insertion changes which of the two
arcs is the cheaper one. It crosses every current minimum cut and
invalidates all of them. Parallel insertions therefore allow
$\Theta(n^2)$ phases, even with a dense disjoint component.
\end{example}

\subsection{Why two direct approaches fall short}

\begin{example}[Two insertions and the same initial tables]\label{ex:two-insertions}
Let $s$ be isolated. Both graphs have arcs $x\to y,y\to x,y\to t,a\to x$
of capacities $1,1,2,1$. Add one unit arc from $b$, to $x$ in the
first graph and to $y$ in the second. All ordered-pair flow values
agree. Each of $a,b$ can separately send one unit to each of $x,y,t$,
and neither can be reached from another vertex. All single-insertion
$s$--$t$ answers agree as well. Only a new arc from $s$ can help, and
its capacity and the flow value from its head determine the answer.

Even after inserting a unit arc $s\to a$, the all-pairs values still
agree. Now insert a unit arc $s\to b$. In the first graph $x\to y$
limits the value to one. In the second the two units reach $y$
by separate paths and both can continue to $t$. The table of values
alone therefore lacks the joint cut information needed for this update.
\end{example}

\begin{proposition}[Evaluating arbitrary online labels]\label{prop:online-labels}
Suppose one can evaluate the implicit divergences of
Section~\ref{sec:smooth} for arbitrary successively revealed labels
to coordinate error at most $n^{-6}$. Even on a single expanding
rectangle with zero offsets and increments obeying~\eqref{eq:dense-energy},
one such evaluation per vector and $\widetilde O(n)$ additional
work suffice for online Boolean matrix--vector multiplication
in the sense of~\cite{HKNS15}, after preprocessing the matrix.
Here the Boolean matrix is fixed and the product with each Boolean
vector must be returned before the next vector is revealed.
\end{proposition}
\begin{proof}
For an $N$-by-$N$ Boolean matrix $M$, use a complete bipartite graph
directed left to right with $n=2N$ and capacities $u_{ij}=U+M_{ij}$,
where $U=2048$. The two capacities lie in the same subinterval of
$[U,2U)$. A set of $a$ left and $b$ right vertices with $a+b\le N$
has $N(a+b)-2ab\ge N(a+b)/2$ crossing edges. Hence the conductance
is at least $1/2$.

For each Boolean vector $v$, give the left vertices price zero and
the right vertices normalized prices $\rho v_j$ with
$\rho=2^{-3\lceil\log_2 n\rceil}$. For large $n$ the labels stay
in one cell of the central range of scale $1/U$. Drift is at most
$\rho$ and the weighted energy per transition is at most
$q n^2 U^2\rho^2$. By~\eqref{eq:inverse-scalar} the decrease of
outflow at left vertex $i$ from the precomputed zero-price value is
\[
 D(U)\sum_j v_j+\bigl(D(U+1)-D(U)\bigr)(Mv)_i,\qquad
 D(u)=\frac{\sqrt{4+u^2\rho^2}-2}{2\rho}.
\]
Here $Mv$ uses integer arithmetic. Rationalizing gives
\[
 D(U+1)-D(U)=
 \frac{(2U+1)\rho}
 {2\bigl(\sqrt{4+(U+1)^2\rho^2}+\sqrt{4+U^2\rho^2}\bigr)}
 =\Theta(\rho).
\]
Evaluate the two constants to error $n^{-8}$. After subtracting
the first term and dividing by the difference, the error is
$O((n^{-6}+n\cdot n^{-8})/\rho)=o(1)$. Round to the nearest
integer and test positivity to obtain the Boolean product.
\end{proof}

The reduction chooses the labels freely. We have no guarantee that
these labels occur on an optimization path, so the reduction gives
no lower bound for online maximum flow.